\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[letterpaper,hmargin=1in,top=1in,bottom=1in,headheight=14pt,headsep=16pt,footskip=28pt]{geometry}
\usepackage{xcolor,enumitem,fancyhdr}
\definecolor{link}{HTML}{183B62}
\usepackage{titlesec}
\usepackage[unicode,colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,bookmarksnumbered=true]{hyperref}
\titleformat{\section}{\large\bfseries}{\thesection}{.68em}{}
\titleformat{\subsection}{\normalsize\bfseries}{\thesubsection}{.62em}{}
\titlespacing*{\section}{0pt}{14pt plus 2pt minus 2pt}{6pt}
\titlespacing*{\subsection}{0pt}{10pt plus 1pt minus 1pt}{4pt}
\setlist{topsep=3pt,itemsep=2pt,parsep=1pt,leftmargin=1.85em}
\newcommand{\paper}[1]{\thispagestyle{plain}\begin{center}{\LARGE\bfseries #1\par}\end{center}\vspace{3pt}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.12em#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi\kern.16em#1}}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem*{auxlem}{Lemma}
\newtheorem*{auxprop}{Proposition}
\theoremstyle{definition}
\newcommand{\E}{\mathbb E}
\newcommand{\eps}{\varepsilon}

\newcommand{\step}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newtheorem*{twoaxes}{Proposition (Two directions)}
\newcommand{\Prb}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\law}{\mathcal L}
\newcommand{\tv}{d_{\rm TV}}
\newcommand{\fre}{\mathrm{free}}

\newtheorem{cor}[thm]{Corollary}
\newcommand{\shorttitle}{Density Hales--Jewett and quantitative inverse theorems}
\hypersetup{pdftitle={Density Hales--Jewett and quantitative inverse theorems},bookmarksdepth=2}

\newcommand{\finish}{\unskip\nobreak\hfill\(\square\)}
\allowdisplaybreaks[2]
\newtheorem{mainthm}{Theorem}

\newtheorem{maincor}{Corollary}[mainthm]
\numberwithin{thm}{section}
\numberwithin{equation}{section}

\makeatletter
\renewcommand{\l@section}{\@dottedtocline{1}{1.35em}{2em}}
\renewcommand{\l@part}[2]{\addvspace{7pt}{\noindent\bfseries #1\hfill #2\par}\nobreak\vskip2pt}
\makeatother
\newcommand{\paperpart}[3]{%
  \clearpage\refstepcounter{part}\label{#1}%
  \addcontentsline{toc}{part}{\thepart. #2}%
  \renewcommand{\shorttitle}{Part \thepart.\enspace #2}%
  {\noindent\color{link}\small\bfseries\MakeUppercase{Part \thepart}\par}
  \vspace{3pt}{\noindent\LARGE\bfseries #2\par}\vspace{5pt}
  \noindent #3\par\smallskip}
\newcommand{\frontheading}[2]{\subsection*{#1}\phantomsection\label{#2}%
  \addcontentsline{toc}{section}{#1}}
\begin{document}
\paper{Density Hales--Jewett and\\quantitative inverse theorems}
\begin{abstract}
For each fixed $k$, we bound the density Hales--Jewett number
$\operatorname{DHJ}(k,\delta)$ by a tower of exponentials in $1/\delta$
whose height depends only on $k$. It follows that for any fixed finite
$F\subset\mathbb Z^d$, a subset of $[N]^d$ containing no translate of a
positive integer dilate of $F$ has density at most the reciprocal of an
iterated logarithm of $N$ for all sufficiently large $N$.

Let $X_1,\ldots,X_k$ be the rows of a random matrix with independent,
identically distributed columns over finite alphabets. If the correlation
$|\E\prod_i f_i(X_i)|$ of $1$-bounded functions is large, then each $f_i$
correlates with the product of a low-degree function and a bracket polynomial
phase of weight at most $k-2$. These two factors may depend on the information
that $X_i$ shares separately with each of the other rows.

Both proofs use an inverse theorem for box averages over random partitions
of the coordinates. We obtain a polynomial map to a nilmanifold and a
Lipschitz function on it whose composition correlates with the given
function on a positive proportion of random restrictions. The same map and
function work for all these restrictions. We also obtain elementary bounds
in the Gowers inverse theorem for finite abelian groups.
\end{abstract}

\section*{Introduction}
\pdfbookmark[0]{Introduction}{start}
\frontheading{Combinatorial lines}{intro:lines}

Write $[k]=\{1,\ldots,k\}$. Fix a nonempty $I\subseteq[n]$ and a letter at
each position outside $I$. For $i\in[k]$, let $w^{(i)}$ be the word obtained
by filling every position in $I$ with $i$. The $k$ words $w^{(i)}$ form a
\emph{combinatorial line}. Let $\operatorname{DHJ}(k,\delta)$ be the least $n$
such that every subset of $[k]^n$ of density at least $\delta$ contains a line.

Hales and Jewett~\cite{HJew} proved the coloring theorem. Furstenberg and
Katznelson proved the density theorem for $k=3$~\cite{FK89} and then for
all $k$~\cite{FK}. At the 2004 AIM workshop on additive combinatorics,
Graham asked for ``reasonable'' bounds for both the coloring and the density
versions~\cite[Problem~1.13]{CL04} (see also~\cite[Section~2.5]{CL07}).

D.~H.~J.~Polymath~\cite[Theorem~1.5]{Pol} gave the first explicit bounds for the density
theorem. For $k=3$ their bound is a tower of height $O(\delta^{-2})$.
Bhangale, Khot, Liu and Minzer~\cite[Theorem~1]{BKLM} reduced the height
to four. We obtain a bound of constant height for every fixed $k$.

Let $E_0(x)=x$ and $E_{j+1}(x)=\exp(E_j(x))$. We call a bound
\emph{elementary} in nonnegative parameters $t_1,\ldots,t_m$ if it is at
most $E_h((2+\sum_i t_i)^C)$, where $h,C$ may depend on the fixed orders.
For a positive lower bound we apply this convention to its reciprocal.

\begin{mainthm}[Density Hales--Jewett]\label{main}
For every $k\ge2$ there is an effective integer $C_k$ such that
\[
 \operatorname{DHJ}(k,\delta)\le E_{C_k}\big((2/\delta)^{C_k}\big)
 \qquad (0<\delta\le1).
\]
\end{mainthm}
For $J\subseteq[k]$, the positions occupied by each letter of $J$ are the
same in all the words $w^{(i)}$ with $i\notin J$. The main difficulty in the density
increment argument is to control correlations between conditions on
overlapping sets of letters. Section~\ref{sec:players} illustrates this for $k=5$.

For $k\le4$ we need only the inverse theorems for three functions
in~\cite[Theorems~1 and~2]{VI}. For $k\ge5$ we also use
Theorem~\ref{thm:B} for box averages of orders $3,\ldots,k-2$.
\clearpage
\frontheading{The multidimensional Szemer\'edi theorem}{sec:szemeredi}
Green~\cite[Problem~20]{Green} asks for bounds of finite logarithmic type in the multidimensional
Szemer\'edi theorem of Furstenberg and Katznelson~\cite{FK78}, in particular for squares and
three-dimensional corners. The standard deduction from the density Hales--Jewett theorem
\cite[p.~1285]{Pol} preserves the height of the tower.
\begin{maincor}[Multidimensional Szemer\'edi]\label{cor:szemeredi}
Let $F=\{v_1,\ldots,v_k\}\subset\mathbb Z^d$ have $k\ge2$ points and put
$D=\max_{u,v\in F}\|u-v\|_\infty$. For $0<\delta\le1$, every $A\subseteq[N]^d$ of density
at least $\delta$ contains $a+tF$ for some $a\in\mathbb Z^d$ and positive integer $t$
provided that
\[
 N\ge D\,\operatorname{DHJ}(k,\delta/2^d).
\]
By Theorem~\ref{main} it therefore suffices that
$N\ge D\,E_{C_k}\big((2^{d+1}/\delta)^{C_k}\big)$.
\end{maincor}

\begin{proof}
Translating $F$ changes only $a$, so assume $F\subseteq\{0,\ldots,D\}^d$.
Put $n=\operatorname{DHJ}(k,\delta/2^d)$ and $B=\{1-nD,\ldots,N\}^d$.
For each word $w\in[k]^n$ exactly $|A|$ choices of $b\in B$ give
$b+\sum_{i=1}^n v_{w_i}\in A$, since every point of $A$ determines one such $b$.
By averaging, for some $b$ the proportion of such words is at least
$|A|/(N+nD)^d\ge\delta/2^d$. These words contain a line. If $I$ is its set of
variable positions, the image of the line is
\[
 \left(b+\sum_{i\notin I}v_{w_i}\right)+|I|F.
\]
The dilation $t=|I|$ is positive since $I$ is nonempty.\end{proof}

Write $\log^{(j)}$ for the $j$-fold natural logarithm. Inverting the bound for fixed $F$
and sufficiently large $N$, we see that any $A\subseteq[N]^d$ containing no such copy satisfies
\[
 \frac{|A|}{N^d}
 <\frac{2^{d+1}}{(\log^{(C_k)}(N/D))^{1/C_k}}
 \le\frac{1}{\log^{(C_k+1)}N}.
\]
A subset of $\mathbb Z^d$ of positive upper Banach
density has density bounded away from zero on arbitrarily large translates of $[N]^d$.
Applying Corollary~\ref{cor:szemeredi} in these boxes gives a translate of a positive
integer dilate of every finite $F\subset\mathbb Z^d$. The singleton case is immediate.

\step{Examples}
Here $e_i$ denotes the $i$th standard basis vector. In the first three examples $D=1$.
\begin{center}
\small\renewcommand{\arraystretch}{1.27}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\textbf{Configuration} & \textbf{Alphabet $F$} & \textbf{Points of $a+tF$}\\ \hline
Axis-parallel square & $\{0,1\}^2$ & $(x,y), (x+t,y), (x,y+t), (x+t,y+t)$\\
Three-dimensional corner & $\{0,e_1,e_2,e_3\}$ & $(x,y,z), (x+t,y,z), (x,y+t,z), (x,y,z+t)$\\
Corner in fixed dimension $d$ & $\{0,e_1,\ldots,e_d\}$ & $a, a+te_1,\ldots,a+te_d$\\
Any finite configuration in $\mathbb Z^d$ & $\{v_1,\ldots,v_k\}$ & $a+tv_1,\ldots,a+tv_k$
\end{tabular*}
\end{center}
Thus both squares and three-dimensional corners reduce to the case $k=4$ of Theorem~\ref{main}.

\step{The finite field case}
For each of the first three configurations the same argument over $\mathbb F_p^m$
gives a bound with no loss in density. Suppose $m\ge\operatorname{DHJ}(|F|,\delta)$.
View $A\subseteq(\mathbb F_p^m)^d$ of density at least $\delta$ as a set of $d\times m$ matrices.
For a uniform matrix $B$ and each fixed word $w\in F^m$, the matrix $B+(w_1,\ldots,w_m)$
is uniform. Hence for some $B$ the words mapping into $A$ have density at least $\delta$
and contain a line. Its variable positions $I$ give the common nonzero step
$h=\ind_I\in\mathbb F_p^m$ in place of $t$.

\clearpage
\frontheading{Random boxes and local correlation}{intro:boxes}
\emph{A random partition.} Let $x\in\{0,1\}^n$ and $\sigma\in[r]^n$ be independent
uniform words, with $r\ge2$. Player $j$ knows the coloring $\sigma$ and all
bits except those of color $j$. Write $x_{-j}$ for the visible bits. For
real functions $g,f_1,\ldots,f_r$ bounded in absolute value by one, suppose that
\[
  \left|\E_{x,\sigma}\,g(x)\prod_{j=1}^r f_j(\sigma,x_{-j})\right|\ge t>0 .
  \tag{H}\label{eq:hidden}
\]
For each color take two independent copies of the bits in that class.
The word $X_\omega$ at $\omega\in\{0,1\}^r$ uses copy $\omega_j$ in class $j$.
Then
\[
 \E\prod_{\omega\in\{0,1\}^r} g(X_\omega)\ \ge\ t^{2^r}.
 \tag{H'}\label{eq:hiddenbox}
\]
Indeed, fix $\sigma$. Average first over class $1$ and apply Cauchy--Schwarz
in the other classes. This removes $f_1$ and duplicates class $1$.
Every copy of $f_j$ still omits class $j$, so at step $j$ the same argument
removes all its copies together. Average in $\sigma$ and use Jensen's inequality.
For fixed $\sigma$ this is the number-on-the-forehead model of Chandra, Furst and
Lipton~\cite{CFL}. The repeated Cauchy--Schwarz argument is the cylinder intersection
estimate of Babai, Nisan and Szegedy~\cite{BNS} and Chung~\cite{Chung}.
See also Chung and Tetali~\cite{CT93} and Raz~\cite{Raz}.

In the proof of Theorem~\ref{main}, $g$ is the error in approximating an
indicator function. We can also view \hyperref[eq:hidden]{(H)} as a correlation
of $r+1$ functions of correlated random words, as we explain after
Theorem~\ref{thm:C}.

\step{The general box average}
Fix a product measure on $\prod_{i=1}^n\Sigma_i$ and $0<p\le1/s$. Independently
for each coordinate $i$, assign $i$ to class $j$ with probability $p$ for each
$j\in[s]$, leaving it unassigned with probability $1-sp$. In class $j$ sample
two independent letters $x_i^0,x_i^1$ from the $i$th marginal and set
$(X_\omega)_i=x_i^{\omega_j}$ for $\omega\in\{0,1\}^s$. At each unassigned
coordinate use the same random letter at every vertex. All samples at distinct
coordinates are independent. With $\mathcal C$ denoting complex conjugation, put
\[
 \mathcal R_s(f;p)=\E\prod_{\omega\in\{0,1\}^s}\mathcal C^{|\omega|} f(X_\omega).
\]
A random restriction $U$ of rate $u$ leaves each coordinate free independently
with probability $u$ and fixes the others according to the product measure.
Write $\E_U$ for expectation over the free coordinates.

The left side of \hyperref[eq:hiddenbox]{(H')} is $\mathcal R_r(g;1/r)$.
On $\Sigma^n$ with the uniform measure, $\mathcal R_2(f;1/2)$ is the fourth power
of the swap norm~\cite[Lemma~3.3]{VI}. The corresponding inverse theorem
\cite[Theorem~5]{VI} gives a product function that may depend on the restriction.

\step{The order of the box average}
Let $X_j(w)=\{i:w_i=j\}$. We call a function of $(X_j(w))_{j\in J}$ a
\emph{label} on the letters in $J$. At the point of a line corresponding to
$i\notin J$, the label depends only on the fixed coordinates. Thus the same
label occurs in the tests at all $r=k-|J|$ such points. In Section~\ref{sec:mask}
these tests play the roles of the $r$ functions in \hyperref[eq:hidden]{(H)}.
If the approximation to the label fails a correlation test,
\hyperref[eq:hiddenbox]{(H')} gives a lower bound for an $r$-dimensional
box average of the error.

For $k=5$, labels on three letters lead to two-dimensional boxes and labels
on two letters lead to three-dimensional boxes. The induction uses a line on
$r+1$ letters. Since $r+1<k$ precisely when $|J|\ge2$, we treat single
letters separately.

\clearpage
\frontheading{The local inverse theorem}{intro:local}
We seek a function that correlates with $f$ after a random restriction and
whose structure is preserved under further restrictions.

\step{Polynomial maps}
Let \(b\ge0\) and let \(1\le w_1\le\cdots\le w_b\le d\) be integers.
Consider a group law on \(\mathbb R^b\) of the form
\[
       (t*u)_i=t_i+u_i+R_i(t,u),                               \tag{M1}\label{eq:M1}
\]
where \(R_i\) is a rational polynomial of weighted degree at most
\(w_i\), each monomial involving both arguments. Consequently it
uses only coordinates of strictly smaller weight. Require \(R_i\)
to be integer-valued on integer tuples. The identity is zero and
the inverse is again given by triangular polynomials, by solving the equations
in order. The integer points \(\Gamma\) form a subgroup.
The target \(Y\) consists of the cosets \(t*\Gamma\).

A function has \emph{product degree} at most $D$ if it is a sum of functions
each depending on at most $D$ coordinates. The polynomial maps below have
real lifts whose coordinate degrees are bounded by the corresponding weights.

\begin{mainthm}[Local inverse theorem]\label{thm:B}
Let $s\ge2$, $0<p\le1/s$, and $0<\eta\le1$. The marginal distributions may vary across
coordinates, with every positive atom of mass at least $\alpha$. Suppose that $|f|\le1$ and
$\mathcal R_s(f;p)\ge\eta$. There exist a map $\pi$ on the entire product space, a function
$F$ with values in the closed unit disk, and $u,a,\lambda>0$ such that
\[
 \Pr_{U\text{ of rate }u}\big[\Re\E_U f\,\overline{F\circ\pi}\ge\lambda\big]\ge a .
\]
The target of $\pi$ is a quotient of a nilpotent group of step at most $s-1$ by its integer
lattice, with the triangular group law in \hyperref[eq:M1]{(M1)} and weights at most $s-1$. The map $\pi$ preserves
cubes in the sense of Section~\ref{sec:coordinates}. It has a lift whose $i$th real coordinate
has product degree at most $w_i$, the weight of that coordinate, and coefficients in $[0,1)$
in the expansion \hyperref[eq:M2]{(M2)}. The function $F$ is Lipschitz for the metric
\hyperref[eq:M3]{(M3)}. The dimension, the coefficient height of the group law, the Lipschitz
constant and $u^{-1},a^{-1},\lambda^{-1}$ are elementary in $\alpha^{-1},p^{-1},\eta^{-1}$
for fixed $s$.
\end{mainthm}
The important point is that $F$ and $\pi$ are fixed before the restriction $U$ is chosen.

\step{Application to combinatorial lines}
Consider the linear phase $e(P(x))$, where $e(t)=\exp(2\pi i t)$ and
$P(x)=\sum_i a_i x_i$ on $\{0,1\}^n$. Interchanging $x_i$ and $x_j$ changes
$P(x)$ by $(a_i-a_j)(x_j-x_i)$. Hence the phase changes little if $a_i$
and $a_j$ are close modulo one. For higher-degree polynomials the change can
depend on the other coordinates. Lemma~\ref{sym} gives subsets of coordinates
on which $F\circ\pi$ is approximately invariant under all permutations
once we fix the remaining coordinates.

\step{From local to global correlation}
Since $F\circ\pi$ is independent of $U$, we can approximate it by the same
finite linear combination of bracket polynomial phases on every restriction.
One phase then correlates with $f$ on a positive proportion of the restrictions.
Averaging over these restrictions and projecting onto the low-degree
subspace gives the multiplier in Theorem~\ref{thm:C}.

\clearpage
\frontheading{Products of functions on correlated words}{intro:global}

Let $X_1,\ldots,X_k$ be the rows of a matrix whose columns are independent
samples from a distribution on $k$-tuples. What does a lower bound on
$|\E\prod_i f_i(X_i)|$ imply about each $f_i$? This question arises in the
study of satisfiable constraint satisfaction problems~\cite{I,V} and
parallel repetition~\cite{Rep}. If the bipartite support graph between
one row and the tuple of all other rows is connected, a spectral gap
forces nonnegligible Fourier mass on low degrees for the function on
that row~\cite{Mos}. Pairwise connectivity alone does not suffice.

For example, let $(x,y,z)$ be uniform on the solutions of $x+y+z=0$
in a nontrivial finite abelian group. The letters are pairwise independent.
For a nontrivial character $\chi$, the function $f(w)=\prod_j\chi(w_j)$
satisfies $f(X_1)f(X_2)f(X_3)=1$ identically, yet $f$ is orthogonal to
every function of degree less than $n$. More generally,
an \emph{abelian embedding} consists of maps from the row alphabets to a
common abelian group, at least one nonconstant, whose sum vanishes on the
support. In the absence of such an embedding, large correlation forces a
low-degree witness for three rows~\cite{II} and for arbitrary
arity~\cite[Theorem~1]{VII}.

For three rows with pairwise connected support graphs, \cite{IV} gives
finite-group characters times a low-degree function when there is no
embedding into $\mathbb Z$. Bhangale, Khot, Liu and Minzer~\cite{FOCS}
treated all pairwise connected distributions on three rows. Their witness
is $LP$, with $L$ of bounded degree and $P(x)=\prod_iP_i(x_i)$ a
\emph{product phase}, meaning $|P_i|=1$~\cite[Theorem~1]{VI}.

Minzer~\cite[Question~2.6]{Lens} asks what structure is forced by large
correlation under pairwise connectivity for general $k$ (see also~\cite[Section~1]{VII}). Even for a restricted
four-term progression, quadratic phases can cancel identically while
having negligible correlation with every product phase times a low-degree
function of unit norm (Section~\ref{sec:examples}). For general distributions
there is a further obstruction. Two functions can contain conjugate phases
of any random variable determined by both rows. We therefore condition on
the common information between the chosen row and each of the others.

\step{Shared information}
Let \(k\ge2\), and let \(\mu\) be a probability measure on a product
of \(k\) finite alphabets. Every positive atom has mass at least
\(\alpha>0\). Discard letters of probability zero. Let \(X_1,\ldots,X_k\) be the rows
of \(n\) independent columns with law \(\mu\), and let
\(|f_i|\le1\) on the respective product spaces. Suppose that
\[
           \left|\E\prod_{i=1}^k f_i(X_i)\right|\ge\eps>0 .
                                                               \tag{1}\label{eq:main}
\]
Fix any target, say \(X=X_1\), and write \(f=f_1\). Norms and
\(\langle f,h\rangle=\E f\overline h\) use its marginal law.
Let \(C_j\) label the connected components of the bipartite support
of the target letter and player \(j+1\)'s letter, for \(1\le j<k\).
Apply these maps coordinatewise and write \(C=(C_1,\ldots,C_{k-1})\).
These are the common information variables of G\'acs and K\"orner~\cite{GK}.
Indeed, any function determined by either endpoint is constant on each
connected component. Each $C_j$ is determined by both $X_1$ and $X_{j+1}$.

An \emph{additive statistic} is a real constant plus a sum of real functions of individual
coordinates. Form a \emph{bracket monomial} from real constants and additive statistics by
multiplication and the operation $t\mapsto\{t\}_{\rm c}=t-\lfloor t+1/2\rfloor$.
A \emph{bracket polynomial} $B$ in our theorem is a sum of these monomials. Thus the only
additions inside fractional parts are those within additive statistics. Constants have weight
zero and additive statistics have weight one. Multiplication adds weights and taking a fractional
part preserves weight. The weight of $B$ is the maximum weight of its monomials. Its complexity
counts terms, inputs and operations, with each additive statistic counted as a single input.
The associated phase is $e(B)=\exp(2\pi i B)$.

\clearpage
\pdfbookmark[1]{The global inverse theorem}{globalstatement}
\begin{mainthm}[Global inverse theorem]\label{thm:C}
Under assumption \hyperref[eq:main]{(1)}, let \(d=k-2\). There are \(c>0\) and finite \(D,R\) depending only
on \(k,\alpha,\eps\) such that
\[
   \Re\,\E f(X)\overline{L_{C(X)}(X)e(B_{C(X)}(X))}\ge c .          \tag{2}\label{eq:firstmain}
\]
On each fiber \(C(X)=z\), the multiplier \(L_z\) has product degree
at most \(D\) and conditional \(L^2\) norm at most one. Each \(B_z\)
has complexity at most \(R\) and weight at most \(d\). All fractional
parts have weight at most \(\lfloor d/2\rfloor\).
For \(d=0\) take \(B_z=0\).
If every target--player graph is connected, \hyperref[eq:firstmain]{(2)} uses a single
\(L\) and a single \(B\) on the original product space.
For $k$ fixed, one can take an effective $C_k$ and $h_k=2^{100(k+1)^2}$ such that
\[
 \max(c^{-1},D,R)\le E_{h_k}\big((2/(\alpha\eps))^{C_k}\big).
 \tag{3}\label{eq:height}
\]
\end{mainthm}

In the terminology of~\cite[Section~1.1]{VI}, Theorem~\ref{thm:B} is
\emph{local}, since the correlation holds after a random restriction.
Theorem~\ref{thm:C} is \emph{global}, since the correlation holds on the
original product space. For pairwise connected distributions the common
information is trivial, giving the following consequence.

\begin{maincor}[Pairwise connected distributions]\label{cor:pairwise}
Assume \hyperref[eq:main]{(1)} and suppose that $\mu$ is \emph{pairwise connected}, meaning that
the bipartite support graph of every two-coordinate marginal of $\mu$ is connected.
For each $i\in[k]$ there exist a function $L_i$ and a bracket polynomial $B_i$ on the full
product space of $X_i$ such that
\[
 \Re\,\E f_i(X_i)\overline{L_i(X_i)e(B_i(X_i))}\ge c,
 \qquad \|L_i\|_2\le1,\qquad \deg L_i\le D .
\]
Each $B_i$ has complexity at most $R$ and weight at most $k-2$, with fractional parts of
weight at most $\lfloor(k-2)/2\rfloor$. For $k=2$ take $B_i=0$. The constants $c,D,R$ are
uniform in $i$ and satisfy \hyperref[eq:height]{(3)}.
\end{maincor}
\begin{proof}
Apply Theorem~\ref{thm:C} with $X_i$ as the target. All its component labels are constant,
so the unique fiber is the whole product space.
\end{proof}
When $k=2$ the conclusion is a statement of noise stability on components. When $k=3$ all nonconstant monomials have
weight one and the phase is a product phase. Under pairwise connectedness the quantitative estimates
of~\cite[Theorem~1]{VI} are much sharper. At $k=4$ one may encounter $A\{B\}_{\rm c}$ for additive $A,B$. At $k=5$ all
fractional parts still have weight at most one. At $k=6$ they may have weight two.

\step{A correction to Minzer's conjecture}
Minzer~\cite[Conjecture~3.13]{Lens} proposed a conclusion of the form
$|\langle f_i,L_iP_i\rangle|\ge c$, where $L_i$ has low degree and $P_i$ is a
product of factors each depending on at most $r=r(k)$ coordinates, with both
functions of unit $L^2$ norm. The five-atom example in the AI-generated note
curated by Paata Ivanisvili~\cite[Theorem~1]{Iva} disproves the conjecture
for $k=4$. Theorem~\ref{thm:C} gives a correction. In the pairwise connected
case, Corollary~\ref{cor:pairwise} replaces $P_i$ by a bracket polynomial
phase of weight at most $k-2$. Section~\ref{sec:examples} gives the phase
explicitly for this example.

\step{The random partition example}
In \hyperref[eq:hidden]{(H)}, the target row receives a bit $x$ at a given
coordinate. If the color is $i$, player $i$ receives $(i,*)$ and every other
player receives $(i,x)$. Each atom has mass $1/(2r)$. All players know the
color, but the support graph between the target and player $j$ is connected
through $(j,*)$. Hence Theorem~\ref{thm:C} gives a single bracket polynomial
phase of weight at most $r-1$ times a low-degree function on the full cube.

In the proof of the density Hales--Jewett theorem we apply Theorem~\ref{thm:B}
to \hyperref[eq:hiddenbox]{(H')}. This gives us the polynomial map $\pi$,
so we can use the same approximate invariance under permutations at every
point of the line.
\clearpage
\frontheading{Related results}{intro:prior}

\step{Line-free sets}
On two letters, a line is a pair of distinct comparable subsets of $[n]$.
Sperner's theorem~\cite{Sp} gives the exact maximum size
$\binom{n}{\lfloor n/2\rfloor}$ of a line-free set. For larger alphabets,
D.~H.~J.~Polymath~\cite{PLB} gives constructions and lower bounds.

Austin~\cite{Aus} deduced the density Hales--Jewett theorem from an infinitary
removal lemma. Dodos, Kanellopoulos and Tyros~\cite{DKT} simplified the
combinatorial proof of~\cite{Pol}. Dodos and Tyros~\cite{DT} gave a proof
using the joint distributions of events indexed by words.

Dodos and Kanellopoulos~\cite[Appendix~F, Problem~2]{DK} asked whether
$\operatorname{DHJ}(k,\delta)$ admits a primitive recursive upper bound
in $k$ and $\lceil1/\delta\rceil$ jointly. Shelah~\cite{Shelah} announces
such a bound. For fixed $k$, Theorem~\ref{main} gives the bound
asked for in~\cite[Problem~6.2]{Lens}. There is an $m=m(k)$ such that,
for sufficiently large $n$, every line-free $A\subseteq[k]^n$ satisfies
$|A|/k^n\le 1/\log^{(m)} n$.

\step{Polynomial lines}
In the polynomial density Hales--Jewett problem one considers words
indexed by tuples of coordinates. In the formulation of
Gowers~\cite[Conjecture~3]{GowP}, one seeks a nonempty $B\subseteq[n]$
such that the letters on $B,B^2,\ldots,B^d$ can be varied independently,
with one common letter on each $B^j$ and all other letters fixed.
See Bergelson~\cite[pp.~56--57]{Ber} for the original problem and
\cite{PDHJ} for a proposed proof. Theorem~\ref{main} treats $d=1$.

\step{Corners and other configurations}
For $F=\{0,\ldots,k-1\}$, Corollary~\ref{cor:szemeredi} concerns the arithmetic
progressions of Szemer\'edi's theorem~\cite{Sz}. In higher dimensions the
hypergraph approach to the Furstenberg--Katznelson theorem proceeds by
regularity, counting and removal~\cite{RS,NRS,Gow07,Tao}. In the proof of
Corollary~\ref{cor:szemeredi}, we use the points of $F$ as the alphabet and
apply the density Hales--Jewett theorem once.

For the planar corner, Ajtai and Szemer\'edi~\cite{AS} established the density
theorem and Shkredov~\cite{Shkr} gave quantitative bounds. See Green~\cite{GrCo}
and Lacey and McClain~\cite{LM2} for finite field versions of Shkredov's argument.
Shkredov measures density relative to Cartesian products. The analogous
sets for three letters have the form $\{w:X_1(w)\in\mathcal A,\,
X_2(w)\in\mathcal B\}$~\cite{BKLM}. For larger alphabets we need conditions
on several letter classes at a time. Section~\ref{sec:players} explains how
we handle two such conditions when their sets of letters overlap.
For a box norm approach to three-dimensional corners over finite fields
see Lacey and McClain~\cite{LM}.

\step{Inverse theorems for affine cubes}
The average $\mathcal R_s$ is defined using a random partition of the coordinates.
For the Gowers norm the vertices instead have the form $x+\omega\cdot h$.
Affine cubes satisfy the consistency conditions of Section~\ref{sec:finite-setup}
exactly. For random boxes we first change the sampling rate to obtain approximate
consistency for the values of a discretized function. This lets us apply the
same inverse theorem to arbitrary finite alphabets.

For intervals and cyclic groups, see Green and Tao~\cite{GT3} and Green,
Tao and Ziegler~\cite{GTZ}, and the quantitative results of Manners~\cite{Mann}
and Leng, Sah and Sawhney~\cite{LSS}. Over finite fields, Tao and
Ziegler~\cite{TZ,TZlow} obtain polynomial phases, allowing nonclassical
polynomials in low characteristic. For quantitative results on $U^4$ see
\cite{GM,Tidor,Mil4,GP} and for higher orders in high characteristic
see~\cite{Milk}. The conclusion of Corollary~\ref{cor:affine} uses a
nilmanifold and is uniform over all finite abelian groups. We discuss its
relation to the Jamneshan--Tao conjecture in Section~\ref{cor:gowers}.

\clearpage
\pdfbookmark[0]{Contents}{TOC}\hypertarget{contents}{}
\begingroup\small
\setlength{\parskip}{1.5pt}
\tableofcontents
\endgroup
\medskip
\noindent\textbf{Reading guide.}
Parts~\ref{pt:lines} and~\ref{pt:global} use Theorem~\ref{thm:B} independently.
After the introduction, the case of at most four letters requires only Part~\ref{pt:lines}.
The Gowers inverse theorem for finite abelian groups
(Corollary~\ref{cor:affine}) follows directly from the finite cube
theorem (Theorem~\ref{thm:FI}).

% --------------------------------------------------------------------
% Part I
% --------------------------------------------------------------------
\paperpart{pt:lines}{Density increments on combinatorial subspaces}{%
We prove Theorem~\ref{main} using the binary case of Theorem~\ref{thm:B}
in dimensions $3\le r\le k-2$. We give a separate argument for two
directions, so that the proof for $k\le4$ only needs the three-function
estimates of~\cite{VI}.}

\section{Comparing labels at the endpoints of a line}\label{sec:players}

For $x\in[k]^n$, the \emph{letter class} $X_i(x)=\{t:x_t=i\}$ records the positions occupied by $i$.
We write $X_i$ when the word is understood and identify a set with its indicator vector when convenient.
In the three-letter problem one measures density relative to intersections of conditions on individual
letter classes~\cite[Sections~2.2--2.3]{BKLM}. If one condition correlates with the others, can we find
a large combinatorial subspace on which its density changes?

We use a local inverse theorem to find a restriction on which the indicator
of the condition correlates with a structured function. A further restriction
then gives the density increment.

For one letter class the structured function is a product of one-coordinate phases.
We follow the argument for restricted $3$-APs in~\cite[Section~8.1]{VI}. Identifying
the coordinates in each of a collection of disjoint blocks makes the phase nearly
constant. Repeating a variable on a block preserves the allowed differences in that
problem and takes lines to lines here. We must also keep the distribution of the
sampled word close to uniform.

For several letter classes we must preserve the information used at different endpoints of a line.
We describe a line by a word with blanks in the variable positions. Filling all blanks
with $i$ leaves $X_j$ unchanged for every $j\ne i$. We represent the test at endpoint $i$ by
a player who knows the classes $X_j$ for $j\ne i$. A label is a function of a specified tuple
of classes. A player can evaluate every label whose tuple omits that player's letter.
Chattopadhyay et al.~\cite{CKK} used the coloring theorem to study the
communication cost of deciding whether $k$ subsets form a partition of $[n]$.
Shraibman~\cite[Theorem~4]{Shr} proved that for $k\ge3$ the largest line-free
subset of $[k]^n$ has the same size as the largest $1$-monochromatic cylinder
intersection for this predicate.

\subsection{The comparison principle}
Suppose that $L$ is a label on $d$ letter classes, with $2\le d\le k-2$. The $r=k-d$
players whose letters lie outside this tuple can all use $L$. We replace it by a single random
value, common to these players, whose conditional distribution $D$ depends only on functions of
proper subtuples. The required lower bound on the probability of joint acceptance must be
independent of the number of possible values of $L$. The comparison has four steps.

\begin{enumerate}
\item Split off a small random set of coordinates indexed by a row in $[d]$ and a column in $[N]$. In each column a coordinate can be
active in its row or belong to an outside letter assigned to the column. For every assignment simultaneously, a player's
other labels miss one position in each column assigned to it.
\item Approximate the joint distribution of the labels by generating them from independent random variables indexed by sets
of array positions. A variable indexed by a set containing several whole columns is split into independent shares, one per such
column. Each player lacks the share corresponding to every column assigned to that player. We bound the approximation error explicitly in terms of the array size.
\item Conditional on common information we now have independent inputs $x_t$. The target label is a function of all the
inputs. Each player sees the inputs outside its own random class. Unless there is an energy increment, averaging in any one
coordinate nearly gives $D$.
\item We use the local inverse theorem to approximate the label by Lipschitz
functions composed with polynomial maps. We then find blocks of coordinates
on which the approximation is nearly invariant under permutations.
We use these blocks to construct an array of binary words indexed by
$\{0,1,\ldots,r\}^m$. Each combinatorial line gives a base word and $r$ other words.
The $j$th of these differs from the base word only on coordinates hidden
from player $j$, and the predictions on the $r$ words are close to one another.
\end{enumerate}
Since $d\ge2$, we have $r+1<k$ and can apply the induction hypothesis.
We treat $d=1$ separately in Section~\ref{sec:finish}.

In step~4 each player misses one of $r$ random classes of bits.
Averaging over the missing bits and applying Cauchy--Schwarz in the
remaining bits removes the player's test. Repeating this for each
player gives the $r$-dimensional box average of Section~\ref{sec:input}.
We can then restrict the polynomial map further without increasing the degrees
of its coordinates.
\subsection{The case of five letters}
Write $X,Y,Z,U,V$ for the five letter classes. Suppose we are replacing the label on $XYZ$. In addition to this label the two players have access to
\[
 \begin{array}{c|ccc}
 \text{player} &\multicolumn{3}{c}{\text{other triples}}\\ \hline
 U&XYV&XZV&YZV\\
 V&XYU&XZU&YZU .
 \end{array}
\]
For example, consider $(-1)^{Y^\top M_X Z}$, where the matrix $M_X$ may depend arbitrarily
on $X$. Over $\mathbb F_2$ the identity $Z=\mathbf 1+X+Y+U+V$ expresses this sign as a product
of a function of $(X,Y,U)$ and a function of $(X,Y,V)$. Correlation with such a product therefore
places no restriction on the complexity of the matrices $M_X$.

Instead assign each auxiliary column to $U$ or $V$. In a column assigned to $U$, the $XYV$ query does not see the switch
$Z\leftrightarrow U$, the $XZV$ query misses $Y\leftrightarrow U$, and the $YZV$ query misses $X\leftrightarrow U$. There
is no single switch missed by all three. The point of the joint simulation is that the \emph{whole column} can
nevertheless supply an independent random variable unavailable to that player. If resampling this
variable fails to give the required conditional distribution for the label, averaging over the $2^3$
vertices of a box yields an energy increment using functions of fewer classes. Otherwise a three-letter
line gives the comparison for independent inputs. At the next level, $d=2$, there are three players
using the label. This step uses a four-letter line and the local inverse theorem for three-dimensional boxes.

\step{Organization}
The comparison for the original labels is Theorem~\ref{replace}. Its proof combines the estimate for independent inputs,
Theorem~\ref{game}, with the finite approximation of the joint distribution in Lemma~\ref{simulation}. The rest of the density increment is in
Section~\ref{sec:finish}. The bound on the height is in Section~\ref{sec:dhjheight}.

\section{Binary boxes and permutations of coordinates}\label{sec:input}
We specialize $\mathcal R_r(g;p)$ to fair bits and $p=1/r$.

For a uniform coloring $\sigma\in[r]^n$, take two independent uniform binary words
$x^0,x^1$ independently of $\sigma$. At vertex $\omega\in\{0,1\}^r$ use the word
$X_\omega$ with $(X_\omega)_i=x_i^{\omega_{\sigma_i}}$. For real $g$ put
\begin{equation}\label{boxavg}
 \mathcal R_r(g)=\E_{\sigma,x^0,x^1}
       \prod_{\omega\in\{0,1\}^r}g(X_\omega).
\end{equation}
A random restriction $R$ of rate $u$ retains each bit independently with probability
$u$ and fixes the others to independent fair bits. Write $\E_{\fre}$ for the uniform
average over the remaining bits.

\step{Polynomial maps and Lipschitz functions}
Let $G=\mathbb R^b$ have the triangular group law \hyperref[eq:M1]{(M1)}, with
weights $1\le w_i\le h$ and integer lattice $\Gamma$. We call a map $P$ from the
binary cube to $G/\Gamma$ polynomial if it has a lift whose $i$th coordinate is
a polynomial of degree at most $w_i$ in the bits. We use functions
\[
       \psi=F\circ P,\qquad F:G/\Gamma\longrightarrow[-1,1].
\]
We say that $\psi$ has complexity at most $M$ at order $h$ if $b$, the absolute
values of the coefficients in the group law and the Lipschitz constant of
$v\mapsto F(v\Gamma)$ on $[-2,2]^b$ in the sup norm are at most $M$.
We impose no size bound on the coefficients of the lift of $P$.
Thus fixing bits preserves both the order and the complexity.

\begin{cor}[Binary boxes]\label{cor:binary}
Let $r\ge2$, $0<\theta\le1$ and $g:\{0,1\}^n\to[-1,1]$. If
$\mathcal R_r(g)\ge\theta$, there exist $u,a>0$ and an observable $\psi$ of
order $r-1$ such that for a random restriction of rate $u$,
\begin{equation}\label{xone}
      \Prb_R\big\{\E_{\fre}g_R\psi_R\ge a\big\}\ge a .
\end{equation}
The complexity of $\psi$ and $1/u,1/a$ are elementary in $1/\theta$ for fixed $r$.
\end{cor}
\begin{proof}
For $r=2$ we give a direct proof below. For $r\ge3$ take $s=r$,
$p=1/r$ and $\alpha=1/2$ in Theorem~\ref{thm:B}.
Since $g$ is real, the conjugations in the box average have no effect and we may
take the real part of the observable. Use the smaller of the two lower bounds for
correlation and probability as $a$. The theorem supplies the polynomial lift.

For the metric in \hyperref[eq:M3]{(M3)}, projection to the quotient on $[-2,2]^b$
has Lipschitz constant bounded by a polynomial in the dimension and the coefficient
bound at fixed order, by Section~\ref{sec:geometry}. This gives the required control.
\end{proof}

\begin{twoaxes}
For $r=2$ the local inverse theorem above holds with $u=1/2$ and
a single affine circle as target.
\end{twoaxes}
\begin{proof}
Write $X=X_{00}$, $Y=X_{11}$ and regard $Z=(X_{10},X_{01})$ as a word of
ordered pairs. The one-site law of $(X,Y,Z)$ is
\[
\begin{array}{c|c}
 (0,0,00),\ (1,1,11)& 1/4\ \text{each}\\
 (0,1,01),\ (0,1,10),\ (1,0,01),\ (1,0,10)& 1/8\ \text{each}.
\end{array}
\]
The support of $(X,Y)$ is complete. In either graph involving $Z$,
both mixed pairs are adjacent to both bits, and each remaining pair has a
neighbor. Thus the law is pairwise connected. Its columns are independent.
With $H(Z)=g(X_{10})g(X_{01})$ we have
$\E g(X)g(Y)H(Z)=\mathcal R_2(g)\ge\theta$.

Apply~\cite[Theorem~1]{VI} with atom bound $1/8$ and threshold $\theta/2$.
We obtain a product phase $P$ and a function $L$ of degree at most $D$
and $L^2$ norm at most one with $|\E g\overline{LP}|\ge\beta$, where
$D\le\exp((C/\theta)^C)$ and $\beta^{-1}\le\exp(\exp((C/\theta)^C))$
for an absolute $C$. Put $f=g\overline P$ and write $\widehat f(S)$ for
its Walsh coefficients. By Cauchy--Schwarz,
$\sum_{|S|\le D}|\widehat f(S)|^2\ge\beta^2$.
For a random restriction $R$ of rate $1/2$, put $m_R=\E_{\fre} f_R$.
Orthogonality in the frozen bits gives
\[
 \E_R|m_R|^2=\sum_{S\subseteq[n]}2^{-|S|}|\widehat f(S)|^2
              \ge 2^{-D}\beta^2=:A .
\]
Indeed a Walsh character contributes precisely when all its bits are frozen.
The sum of $(\Rea(zm_R))_+$ over $z\in\{1,-1,i,-i\}$ is at least $|m_R|^2$.
For one fixed $z$ the mean positive part is at least $A/4$. As $|m_R|\le1$,
we have $\Prb_R(\Rea(zm_R)\ge A/8)\ge A/8$.
Since $g$ is real, this proves~\eqref{xone} with $a=A/8$ and
$\psi=\Rea(z\overline P)$, fixed before sampling $R$. Write $z\overline P=e(Q)$ with $Q$ affine in the bits.
Then $\psi=\cos(2\pi Q)$, and $t\mapsto\cos(2\pi t)$ has Lipschitz constant $2\pi$.
\end{proof}

\step{Approximate invariance under permutations}
Let $m$ disjoint classes of binary coordinates carry independent fair bits. A tuple selects one coordinate from each class. A box of
tuples is a product of subsets, one in each class, of a common size $L$. Begin with a uniform distinguished tuple
independent of the bits. At each stage a rule may pack the current tuple set by disjoint boxes, returning the one
containing the tuple, or failing if there is none. It may then reveal the bits outside the chosen box. The history
records the previous boxes and revealed bits. The next packing uses only this history. The tuple is used solely to select
its box after the packing is chosen. Conditional on any successful history the tuple is still uniform in the returned box
and its bits are independent and uniform, independently of the tuple.

\begin{lem}[Permutations within classes]\label{sym}
Let $\psi_1,\ldots,\psi_\ell$ be observables of order at most $h$ and complexity
at most $M$. Given $0<\gamma,\rho<1$ and $L\ge2$, the rule above can return
a box of side $L$ with failure probability at most $\rho$ such that, with the
exterior fixed,
\[
     \max_{j\le\ell}|\psi_j(z')-\psi_j(z)|\le\gamma
\]
whenever $z'$ is obtained from $z$ by permuting bits within each class of the box.
The required initial class sizes are elementary in $m,\ell,M,L,1/\gamma,1/\rho$
for fixed $h$.
\end{lem}
\begin{proof}
Apply Lemma~\ref{group} of Section~\ref{app:pack} to the product of the polynomial
maps. In each factor \eqref{leftsmall} gives $P(z)=(E(z)*S(z))\Gamma$ with
$\|E(z)\|_\infty\le\varepsilon$ and $S(z')=S(z)$. Choose a common representative
$v\in[0,1)^b$ of $S(z)\Gamma$ by multiplying on the right by a lattice element,
reducing coordinates in order of weight. The two points have representatives
$E(z)*v$ and $E(z')*v$.

For $\|e\|_\infty\le\varepsilon\le1$ the triangular law gives
$\|e*v-v\|_\infty\le K\varepsilon$, with $K$ polynomial in $M$ for fixed $h$.
Indeed each correction monomial contains a coordinate of $e$, has degree at most
$h$, and there are at most $(2b+1)^h$ such monomials per coordinate.
Take $\varepsilon=\gamma/(2K(1+M))$ with $K\ge1$. Both representatives belong
to $[-2,2]^b$, so the two values of $F$ differ by at most $2MK\varepsilon$.
The product has dimension at most $\ell M$, giving the stated size bound.
\end{proof}

\section{Coupling a random restriction to a line}\label{sec:couple}
Let $x\in\{0,1\}^n$ and $\sigma\in[r]^n$ be independent uniform words. Player $j$ knows $\sigma$ and the entries $x_t$ with
$\sigma_t\ne j$. Let $p(x)$ be a probability vector on $[q]$ given by a Lipschitz
function of a list of observables of order at most $h$ as in Section~\ref{sec:input}.
Use the maximum norm on the list of values and the $\ell^1$ norm on probability vectors.

\begin{lem}[Switch coupling]\label{switch}
Fix $m,b\ge1$ and $0<\tau<1$. For sufficiently large $n$ there is a random $\sigma$ and an array of words $x(w)$ for
$w\in\{0,1,\ldots,r\}^m$ with the following properties.
\begin{enumerate}
\item On every line, writing $w^0,w^1,\ldots,w^r$ for its words, player $j$ sees the same data at $w^0$ and $w^j$.
\item On every line the vectors $p(x(w^j))$, $1\le j\le r$, are within $\tau$ of $p(x(w^1))$ in $\ell^1$.
\item At every vertex the law of $(x(w),\sigma)$ is within $\tau$ in total variation of the uniform product law.
\item For a fixed line of wildcard set $W\subseteq[m]$, the law of
$(x(w^0),\sigma,x(w^1))$ is within $\tau$ in total variation of this experiment. Choose disjoint uniform $b$-sets
$I_l\subset[n]$ for $l\in W$. Start with independent uniform words $x,\sigma$. Overwrite $(x_i,\sigma_i)=(0,1)$ for every
$i\in\bigcup_{l\in W}I_l$. This gives the base word and colors. Obtain the last word by replacing the prescribed zeros
with fresh independent fair bits.
\end{enumerate}
The threshold is elementary in $m,b,q,1/\tau$, the list length, the maximum complexity and the Lipschitz constant at fixed $h,r$.
\end{lem}
\begin{proof}
Partition the coordinates uniformly into $mb$ classes of sizes differing by at most one, grouped into $m$ batches of $b$
classes. Draw the independent bits $x$ and a distinguished uniform tuple, with representative $i_c$ in each class $c$.
Write $K_p$ for the Lipschitz constant of the predictor. Apply Lemma~\ref{sym} to the
$mb$ classes with $\rho=\tau/10$ and $\gamma=\tau/(1+K_p)$. Take $L\ge2r$ large enough
for the total variation estimates below. On failure use the original word at
every vertex and a single independent uniform coloring throughout. The first
two properties then hold identically.

Given a successful history the representatives are still independent uniform in the final classes and the interior bits
are independent and uniform. In each such class $c$ choose $r$ uniformly distinct coordinates $i_{c,1},\ldots,i_{c,r}$ starting with
$i_{c,1}=i_c$ and choosing the rest uniformly without replacement. Draw independent uniform colors, overwriting
$\sigma_{i_{c,j}}=j$. Draw one independent uniform bit $y_c$ per class. In a class in batch $l$ set all $r$ selected bits to
zero, except that at word $w$ with $w_l\ne0$ write $y_c$ at $i_{c,w_l}$. All other bits are unchanged. This proves the
first property.

On each line the words $x(w^j)$ and $x(w^1)$ agree outside the wildcard batches.
In every class of those batches they differ only by interchanging the bits at
$i_{c,j}$ and $i_{c,1}$. Lemma~\ref{sym} applies to all these permutations at once,
so the two predictions differ by at most $K_p\gamma\le\tau$. This proves the
second property simultaneously for every line on every successful history.

\step{Total variation after prescribing bits}
In a class of $L$ independent uniform symbols on a $2r$-letter alphabet (bit, color), prescribing any $a\le r$ symbols at
hidden uniformly chosen distinct coordinates costs at most $C_r/\sqrt L$ in total variation. Indeed the likelihood ratio is the
average over ordered lists of the indicators of the prescriptions multiplied by $(2r)^a$. For two disjoint lists the
contribution to its second moment is one. Intersecting lists have probability at most $a^2/L$ and contribution at most
$(2r)^{2a}$. This also works off one exposed coordinate, with an adjusted constant.

At any vertex, condition on the successful history and the replacement bits and hide all the representative indices. The
comparison with the original word and colors costs at most $mbC_r/\sqrt L$. For the fourth property, retain the representative
indices in the wildcard batches. In these classes compare to the original word and colors overwritten with $(0,1)$ at the
representatives. This agrees with the constructed base word there. The other $r-1$ prescriptions cost the stated error
off the exposed coordinate. In the other classes hide all the indices as before. In both experiments the second word is
obtained from the first by writing $y_c$ at the exposed coordinates. The comparison is joint with those fresh bits.

For both comparisons keep the reference experiment on \emph{all} histories.
On failure it still uses the initial tuple, original bits and independent colors,
with the prescribed overwrites in the fourth property. If $\mathcal H$ is the
history and $G$ denotes success, averaging the conditional comparisons bounds
the variation by
\[
 \Prb(G^c)+\E\big[\ind_G\,mb C_r/\sqrt L\big].
\]
We can sample the replacement bits even on failure. In the resulting
unconditional reference law the original representatives are uniform distinct
indices independent of the bits and colors, by the uniform initial partition.
This gives exactly the law in the fourth property. Take $L$ with $mbC_r/\sqrt L\le\tau/2$. All size bounds follow from Lemma~\ref{sym}.
\end{proof}

\section{A comparison theorem for independent inputs}\label{sec:game}
Fix $r\ge2$ and suppose $\operatorname{DHJ}(r+1,\cdot)$ has an elementary bound. Inputs $x_1,\ldots,x_N$ are independent.
A target $Z=Z(x)$ takes values in $[q]$. Draw $\sigma\in[r]^N$ independently uniformly. Player $j$ produces a message $A_j$
with at most $Q$ values from $\sigma$ and $(x_t:\sigma_t\ne j)$. Let
\[
 B_v=\prod_{j=1}^r b_j(v,A_j),\qquad
 M_D=\sum_v D_v B_v,\qquad b_j\in\{0,1\},
\]
where $D$ is a fixed probability vector. Write
\[
 e(Z,D)=\frac1N\sum_t\E\big\|\law(Z\mid x_{-t})-D\big\|_1 .
\]
We allow arbitrary finite input spaces.

\begin{thm}[Hidden inputs]\label{game}
For $0<s<1$ there are $\eta(s)>0$ with elementary reciprocal in $1/s$ alone, $\xi(q,s)>0$ with elementary reciprocal in
$q,1/s$, and an elementary threshold $N_0(q,Q,1/s)$, such that for $N\ge N_0$,
\[
 e(Z,D)\le\xi(q,s)
 \quad\Longrightarrow\quad
       \Prb(B_Z=1,\ M_D<\eta(s))<s .
\]
\end{thm}

\begin{proof}
Choose
\[
 m=\operatorname{DHJ}(r+1,s/16),\quad
 H=(r+2)^m,\quad
 \eta=\frac{s}{1000H},\quad
 \beta=\frac{\eta}{10},\quad
 C=\frac{20q}{\beta^2},\quad \xi=\frac{1}{2q}\bigg(\frac{s}{100C}\bigg)^2.
\]
Suppose the event has probability at least $s$. Denote its probability by $P_0$ on the current input space and by $z(x)$
the unit vector of $Z(x)$.

\step{Using just two choices per input}
Independently at each position sample two possible input values from its law. Fix these tables on each branch, using a
uniform bit $x_i$ to choose between the two values. Players may use the fixed tables. The mean of $P_0$ over tables is
unchanged. Choose $b=\lceil\log_2(2/\xi)\rceil$ and take $N_0\ge b$. For the resulting function of independent bits define
\[
 e_b=\E_{I,x}\|\E_{x_I}z-D\|_1 ,
\]
where $I$ is a uniform $b$-subset of the current coordinates and $\E_{x_I}$ averages the bits on $I$, fixing the rest. We claim
\[
            \E_{\rm tables}e_b\le\sqrt{q(2^{1-b}+e(Z,D))}.
\]
On the right $e$ refers to the original inputs. To see the bound, expand the squared Euclidean norm using two choices of
the bits in $I$. With probability $2^{-b}$ the choices agree and the inner product is at most two. Otherwise mark a
uniformly random differing index $t$ among the $b$ positions. In the original input space the two values at $t$ are
independent, even given all other inputs and the bit choices. Thus the mean inner product of the two copies of $z-D$ is
at most the mean $\ell^1$ conditional error at $t$, by integrating one of these values and bounding the other vector in
sup norm by one. The marked index is uniform over all positions. Cauchy--Schwarz now proves the claim.

\step{A bounded approximation}
Starting with the constant probability vector $p=D$, maintain the potential
\[
     \mathcal V=P_0-Ce_b-\frac{s}{16}\E\|z-p\|_2^2 .
\]
Since $\sqrt{2q\xi}\le s/(100C)$, there is an initial choice of tables with $\mathcal V\ge3s/4$. We only increase this
potential. In particular $P_0\ge 3s/4$ and $e_b\le1/C$.

Require the following two estimates on the current $n$ bits. The first tests the effect of using a draw from $p$ in place of $Z$.
\begin{align}
  \left|P_0-\E\ind_{\{M_D<\eta\}}\sum_v p_v B_v\right|&\le s/8, \label{appone}\\
  \E_{I,x}\|\E_{x_I}p-D\|_1&\le\beta. \label{apptwo}
\end{align}
If \eqref{apptwo} fails, put $h_I=\E_{x_I}p-D$. Then
\[
  \E_{I,x}\langle p-z,h_I\rangle
       \ \ge\ \beta^2/q-e_b\ \ge\ \beta^2/(2q)
\]
by Jensen and $\|h_I\|_\infty\le1$. Use a successful $I$ and update $p$ by subtracting $\beta^2 h_I/(4q)$ and projecting
onto the probability simplex in Euclidean distance. Since $\|h_I\|_2^2\le2$, nonexpansiveness of projection gives a loss
decrease at least $\beta^4/(8q^2)$. For completeness, if $y$ projects to $z$ on the simplex, minimizing squared distance
along each segment from $z$ to a point $v$ of the simplex gives $\langle y-z,v-z\rangle\le0$. Applying this to two
projections in opposite orders and adding proves nonexpansiveness. Computing $h_I$ uses $2^b$ copies of the current
predictor with the indicated bits set to constants.

If \eqref{appone} fails, expand by $v$ and the tuple of messages. For some $v$ the
real function $g=z_v-p_v$ has absolute correlation at least $t=s/(8qQ^r)$ with
a product of $r$ indicators. Each indicator may depend on $\sigma$ and omits
the bits of its own color. Hence \hyperref[eq:hidden]{(H)} applies, and
\hyperref[eq:hiddenbox]{(H')} gives $\mathcal R_r(g)\ge t^{2^r}$.

Apply Corollary~\ref{cor:binary} with $\theta=t^{2^r}$.

Take the restriction in \eqref{xone} and freeze the colors of the discarded
coordinates independently and uniformly. Each player still uses only the coordinates
available to that player. On a successful branch add $a\psi_R$ to coordinate $v$
of the restricted predictor. The decrease in squared loss is
$2a\E_{\fre}g_R\psi_R-a^2\E_{\fre}\psi_R^2\ge a^2$ by \eqref{xone}.
Projecting onto the simplex can only improve this bound. On other branches just
restrict. The old loss and $P_0$ are unchanged in expectation. At each surviving
size at least $b$, the mean of $e_b$ is also unchanged, since a uniform $b$-subset
of the survivors is uniform among the old sites and frozen letters have the original
product law. Set $e_b=0$ for smaller sizes. The potential gain $\Delta$ therefore
satisfies $\E\Delta\ge sa^3/16$ and $\Delta\le1$ since $0\le\mathcal V_{\rm old}$
and $\mathcal V_{\rm new}\le1$. Let $B$ be the event of fewer than $un/2$ survivors. For large enough $n$,
$un/2\ge b$ and $\Prb(B)<sa^3/32$ by the binomial tail bound~\cite{Ho}.
Thus $\E[\Delta\ind_{B^c}]>sa^3/32$, so some branch outside $B$ gains at least $sa^3/32$.

Both gains are bounded below by an elementary positive quantity fixed before the iterations, using uniform lower bounds
for $a,u$ in \eqref{xone}. Thus the number $T$ of iterations is elementary. The predictor remains a Lipschitz
function of a list of observables of order at most $r-1$. The update for
\eqref{apptwo} uses at most $2^b+1$ copies of the list with some bits fixed.
The update for \eqref{appone} adds at most one observable. Restricting the list
does not increase the complexity of any entry. If the old Lipschitz constant is
$K_p$, the new one is at most $4\sqrt q(1+K_p)$ by nonexpansiveness of projection.
Thus all list parameters are elementary.
Taking the initial dimension larger by a factor $(2/u)^T$ than the final requirements and binomial thresholds suffices.
We may assume both tests pass and $n\ge2mb$.

\step{Application of the induction hypothesis}
Use Lemma~\ref{switch} with the chosen $m,b$, $\tau=\eta/(100rq)$ and the final predictor. Draw a single additional
uniform number in $[0,1]$, independent of the array. At every vertex use it to sample from $p$ by cumulative intervals in
the fixed order on $[q]$. Mark a vertex if its sampled label is accepted by all players and $M_D<\eta$ there. The expected marked
density is at least $3s/4-s/8-\tau\ge s/2$ by \eqref{appone}. With probability at least $s/4$ the density is at least
$s/16$, so some line is fully marked. There are at most $H$ candidate lines.

Fix one candidate. Except for an event of probability at most $rq\tau$, all the nonzero endpoints have the same
sampled value. Indeed a mismatch with endpoint one requires crossing one of at most $q$ cumulative boundaries displaced
by at most $\tau$. On a fully marked line this common value is accepted by every player at the base vertex by the first property of the
coupling. Thus the probability of a fully marked line is at most
\[
 rq\tau+
 \E\ind_{\{M_D(x(w^0),\sigma)<\eta\}}\sum_v
            p_v(x(w^1)) B_v(x(w^0),\sigma).
\]
In the last expectation use the fourth property at cost $\tau$. In the ideal experiment condition on the base, colors and
chosen sets. Average the fresh bits in the wildcard batches. The expected $\ell^1$ distance of the resulting probability
vector from $D$ is at most $\beta$. Indeed choose one wildcard batch and integrate its fresh bits first. Its index set is
a uniform $b$-subset, and all other inputs of the modified word are independent fair bits after averaging, including
those refreshed in the other wildcard batches. Apply Jensen and \eqref{apptwo}. The line probability is at most
$(1+rq)\tau+\eta+\beta<3\eta$. Summation would give $s/4\le 3H\eta=3s/1000$, a contradiction.
\end{proof}

\section{Simultaneous simulation of the label tables}\label{sec:simulation}
Let $I$ be a set of $l$ array positions. Given a finite background variable $U$, the primary variables $(Y_i:i\in I)$ are
independent, with arbitrary conditional laws. A bit of support $E$ is any function of $U$ and $Y_E$. Fix a downward
closed collection $\mathcal I$ of supports containing $\varnothing$. Call these supports common. A bit is assigned a
support, possibly larger than the set it genuinely uses.

\begin{lem}[Approximation of the joint distribution]\label{simulation}
Start with $b$ designated common bits and $a$ other bits of arbitrary supports. For $0<\epsilon<1$ we can adjoin Boolean functions by
the following operations. Given $U$, take an independent copy of the primary variables, add it to the
background, and in old queries substitute this copy outside a specified set of array positions. Supports are intersected with that
set. The entire final bit vector admits a law within total variation $\epsilon$ of its actual law, generated as follows.
\begin{enumerate}
\item Draw the vector $C$ of all common bits with its actual law.
\item In increasing support size, draw the vector of bits at each noncommon support $E$ from a kernel of $C$ and the
vectors on strict noncommon subsets of $E$. Use independent randomness for different supports.
\end{enumerate}
The number of operations, the number of bits descended from the $a$ other bits (including those bits themselves), and the
ratio of the total bit count to $b+1$ are elementary in $l,a,1/\epsilon$, independently of $b$. The tower height here is
absolute even as $l$ grows.
\end{lem}
\begin{proof}
Use natural logarithms for entropy. Keep the current common vector $C$ and noncommon vectors $T_E$. At $E$ write $P_E$
for $(C,(T_F:F\subsetneq E,\ F\notin\mathcal I))$ and let $U_E$ be $P_E$ together with all remaining noncommon vectors on
supports $F$ with $E\not\subseteq F$. In particular $U_E$ does not contain $T_E$. Require
\begin{equation}\label{conditionaltv}
 \E\tv\big(\law(T_E\mid U_E),\law(T_E\mid P_E)\big)
                  \le\lambda,\qquad \lambda=\epsilon/2^l .
\end{equation}
If all tests pass, generate the stated law using the actual conditional kernels given $P_E$. The total variation chain
bound gives error $\le2^l\lambda$. Indeed each preceding list in increasing support order is between $P_E$ and $U_E$, so
its error is bounded by conditional Jensen. The chain bound follows by replacing the last kernel first and then
proceeding backwards.

If a test fails, conditional mutual information satisfies
\[
 I(T_E;U_E)-I(T_E;P_E)>2\lambda^2
\]
by Pinsker's inequality and Jensen, with information in nats~\cite{CT}. Indeed, the information difference is the mean
relative entropy of the conditional law given $U_E$ with respect to that given $P_E$. Projecting to a set attaining the
variation distance reduces to the binary relative entropy, whose second derivative in the first probability is at least
four. This gives the stated factor two. Make a copy of the variables outside $E$ as in the statement, shared by all the
queries in $U_E$. Append the substituted queries where needed. The joint law of $(T_E,U_E^{\rm sub})$ is identical to
that of $(T_E,U_E)$. Indeed, conditional on the background, all previous
copies and $Y_E$, the old variables outside $E$ and their fresh copy have
the same product law. The substitution is made with \emph{one common draw}
of this entire vector in every query, including the common queries.
This preserves all overlaps among the queries, while $T_E$ is fixed. Every substituted
vector is now in the enlarged $P_E$. Queries whose entire support was already inside $E$ need no duplication. In
particular, even common queries with supports extending outside $E$ are copied when needed. The information $I(T_E;P_E)$
increases by at least $2\lambda^2$. For every other support the corresponding information is nondecreasing, since neither
argument loses data.

\step{Bounds on the number of variables}
A new bit of noncommon support $F$ made in a test at $E$ comes from a strictly larger old support, and $F\subsetneq E$.
This strict descent on \emph{both} sides prevents a tower depending on $l$. Here are bounds applicable to every finite
prefix of the algorithm. Let $A_j$ count all bits, including original ones, at noncommon supports of size at least $j$.
Let $T_j$ count all failed tests at supports of size at least $j$. Set $A_{l+1}=T_{l+1}=0$. Then
\[
     A_j\le a+T_{j+1}A_{j+1},\qquad
     T_j\le \frac{\log 2}{2\lambda^2} A_j .
\]
The second estimate sums the information gains and uses the entropy bound on each final vector. Common bits never produce
noncommon bits. Thus $A_0,T_0$ are bounded by $(10+a+\lambda^{-2})^{2^{O(l+1)}}$, which proves termination. Including
common descendants, each operation at most doubles the number of queries. The $a$ bits have at most $a2^{T_0}$
descendants and the total is at most $(a+b)2^{T_0}$. All these bounds have the asserted form.
\end{proof}

\subsection{Passing to independent columns}
Now take $I=[d]\times[N]$, and call a support common when it contains no whole column $J_t=[d]\times\{t\}$. Put
$S(E)=\{t:J_t\subseteq E\}$. For a fixed $t$ let $V_t$ denote the vector of \emph{all} final bits whose support omits at
least one position of $J_t$. It includes $C$. Suppose a $q$-valued label $Z$ is recorded at full support, and $D$ is a
probability vector determined by the designated common bits. In the simulated law, conditional on $C$, the variables can
be generated from independent finite inputs $x_1,\ldots,x_N$ so that the following two properties hold.
\begin{enumerate}
\item A simulated bit on $E$ uses only $C$ and $(x_t:t\in S(E))$.
\item Conditional on $C$, the expected $\ell^1$ error in predicting the distribution of $Z$ by $D$ given $x_{-t}$ equals that given $V_t$.
\end{enumerate}

To prove this, give each noncommon support an independent finite seed. Assume the starting laws are rational, as they
will be in this application. A seed can then be uniform on a finite cyclic group by taking a common denominator for that
kernel. On null cells take arbitrary rational choices giving valid label encodings. All bits encoding any one label are
grouped at the same support. Represent the seed for $E$ as the sum of independent uniform shares indexed by $S(E)$ in
that group. Input $x_t$ consists of the shares indexed by $t$. Since $S(F)\subseteq S(E)$ for $F\subseteq E$, the first
assertion follows. Given $x_{-t}$, all seeds involving $t$ are still independent uniform. The other seeds only enter the
remaining conditional kernels through the generated vectors in $V_t$. This proves the second assertion, including when
some supports carry no bits. In particular the argument does not require a bound on the seed alphabets.

If the actual law satisfies
\begin{equation}\label{facet}
   \E\|\law(Z\mid V_t)-D\|_1\le\theta\qquad(1\le t\le N),
\end{equation}
the simulated law satisfies the same estimates with $\theta+4\epsilon$. Indeed the left side is the $\ell^1$ distance of
the joint law of $(Z,V_t)$ from the $V_t$ marginal followed by $D$, and both terms move by at most $2\epsilon$ in
$\ell^1$. Averaging in $t$ shows that the conditional games given $C$ have mean $e(Z,D)$ at most $\theta+4\epsilon$.

\section{A one-sided comparison for functions of letter classes}\label{sec:mask}
A combinatorial embedding repeats each variable on its own nonempty block and fixes the remaining coordinates. Write $\mu$ for
uniform measure on the current $[k]^n$. A random embedding has sampling error $\nu$ if the law of the image of a uniform
free word, averaged over the embedding, is within $\nu$ of $\mu$ in total variation. All dimension guarantees below mean
retention of at least $n^{1/A}$ variables whenever $n\ge B$, with $A,B$ elementary in the stated parameters. When an
experiment misses its dimension guarantee with very small probability we replace the embedding on that event by a fixed
valid embedding, charging the failure probability.

Fix $2\le d\le k-2$, a $d$-set $e$ of letters and $r=k-d$. On every $d$-set $f$ we have a $q$-valued label $L_f$
depending only on the letter classes in $f$. Each player reads all labels avoiding its letter and applies an arbitrary Boolean
acceptance rule. Write $L=L_e$ and let $B_v$ be the indicator that all players \emph{outside} $e$ accept if $L$ is given
the value $v$, with the other labels unchanged. Let $\mathcal B$ be a list of $b$ Boolean functions, each depending on a proper
subtuple of the letter classes of $e$. Put
\[
        D_v=\Prb_\mu(L=v\mid\mathcal B),\qquad
        M_D=\sum_v D_v B_v.
\]
Conditional distributions can be assigned any fixed probability vector on null cells.

\begin{thm}[One-sided replacement]\label{replace}
Assume the elementary bound for $r+1$ letters. There is an $\eta_*(s)>0$ with elementary reciprocal in $1/s$ alone such that if
\begin{equation}\label{bad}
          \Prb_\mu(B_L=1,\ M_D<\eta_*(s))\ge s ,
\end{equation}
then for some $v$ there is a random embedding $R$ and an enlargement of the pulled-back $\mathcal B$ by bits depending on proper subtuples such that
\begin{equation}\label{gain}
          \E_R\|D'_v-(D_v)_R\|_2^2\ge g .
\end{equation}
Here $D'$ predicts $L_R$ from the enlarged bits under the uniform measure on the free coordinates. The total number of bits is at most $K(b+1)$,
with $K$ and $1/g$ elementary in $q,1/s$ independently of $b$. The sampling error can be any $\nu>0$, with dimension
parameters elementary in $q,1/s,b+1,1/\nu$.
\end{thm}
\begin{proof}
Relabel $e$ by $[d]$ and the outside letters by $[r]$ separately. Use Theorem~\ref{game} at $s'=s/4$, with
$Q=q^{\binom{k}{d}}$. Set $\eta_*=\eta(s')$, $\xi=\xi(q,s')$, and take $N=N_0(q,Q,1/s')$, enlarged to at least two. Choose
\[
  \theta=s\xi/100,\qquad \epsilon=\min(s/100,\theta/10).
\]
We may assume $\xi\le1$. The number $N$ has already been chosen when the simulation is performed.

\step{A coupling of all colorings}
Set $p=1/\lceil n^{3/5}\rceil$ so the probabilities are rational. Independently at each coordinate, with probability
$1-p$ choose a fixed letter uniformly. Otherwise assign the coordinate to a uniformly chosen array position $(i,t)\in[d]\times[N]$ and activate it
independently with probability $d/k$. The background is the layout and the fixed letters. The primary variable of an array position
is the vector of its activation bits. For any $\sigma\in[r]^N$ form a full word by writing $i$ on active coordinates of $(i,t)$
and outside letter $\sigma_t$ on inactive coordinates. Each fixed $\sigma$ gives a law within $O_k(n^{-1/10})$ of uniform.
Indeed each single-coordinate probability changes by at most $p$, so one plus the chi-squared divergence of the product law is at most
$(1+O_k(p^2))^n$. The target classes and their law are the same for every $\sigma$.

Record $L$ at full support and the $b$ bits at their natural supports, omitting all array positions in at least one row. For every
$\sigma$ and $j$, record the tuple of other labels available to player $j$, encoding each label separately. If $f\ne e$ avoids
outside letter $j$, choose $i\in e\setminus f$. The query to $L_f$ omits position $(i,t)$ whenever $\sigma_t=j$, because both
possible letters are outside $f$. The number $a$ of original bits other than the $b$ designated ones is at most
\[
          (1+r^{N+1}\tbinom{k}{d})\lceil\log_2(2q)\rceil .
\]
All queries are put into \emph{one} joint experiment. In particular the simulation is performed before drawing the
independent coloring $\sigma$ used for testing.

Apply Lemma~\ref{simulation} with the common supports of Section~\ref{sec:simulation}. In the simulated law each player $j$
can compute its tuple using $C,\sigma$ and the inputs of colors other than $j$. This follows from the omission just
checked and the first property of the independent inputs. The target $Z=L$ in this model does not use $\sigma$.

The variation bound continues to hold jointly with $\sigma$, since we tensor
both laws with the same independent uniform coloring and then read the
corresponding entries of the tables. In particular, even conditional on $C$,
the inputs used in the game are independent of this coloring.

If \eqref{facet} holds in the actual experiment, the mean conditional error in the simulated games is at most
$\theta+4\epsilon$. By Markov's inequality, the mass of $C$ for which the error exceeds $\xi$ is at most $(\theta+4\epsilon)/\xi$. On
every other $C$, Theorem~\ref{game} bounds the probability in \eqref{bad} by $s/4$. Returning to the actual experiment
costs $\epsilon$, and returning to $\mu$ costs $O_k(n^{-1/10})$. This contradicts \eqref{bad} for sufficiently large $n$.

\step{A correlation bound independent of $b$}
Fix a column $t$ where \eqref{facet} fails. For some $v$, putting
$g_v=\ind_{\{L=v\}}-D_v$, there is a fixed real $[-1,1]$-valued function of $V_t$ correlating with $g_v$ by at least
$\theta/q$. This follows by taking the sign of the conditional mean. The bits in $V_t$ descended from the $a$ bits have
number $a'$ bounded by an elementary function of $q,1/s$ alone. Expand just these bits by literal assignments. One term gives
\begin{equation}\label{testbox}
   \left|\E g_v\,H(\mathcal B^*)\prod_{i=1}^d H_i\right|
        \ \ge\ \kappa=\theta/(q2^{a'}).
\end{equation}
Here $\mathcal B^*$ is the list in $V_t$ descended from the designated bits, and $H$ is a fixed bounded function of that
list only. Each indicator of a nondesignated bit assignment was placed in a factor $H_i$ missing the primary variable at
$(i,t)$. The $H_i$ may depend on the entire background. Every entry of $\mathcal B^*$ is an old bit evaluated with some
array positions replaced by copies. Explicitly, if $W$ is the vector of the $a'$ other bits, write the sign test as
$\sum_w H_w(\mathcal B^*)\ind_{\{W=w\}}$. Each $H_w$ is a single fixed table
on the designated descendants. In particular it has no further dependence
on the layout. The expansion costs $2^{a'}$ even when the list
$\mathcal B^*$ is arbitrarily long.

Condition on the layout, all frozen letters, the extra copies and the primary variables outside column $t$.
Cauchy--Schwarz in the $d$ independent array positions, followed by Jensen over the conditioning, gives
\begin{equation}\label{boxg}
       \E\prod_{\omega\in\{0,1\}^d}
         \big(g_v H(\mathcal B^*)\big)^{\omega}
                  \ge \kappa^{2^d}.
\end{equation}
The superscript means evaluation using the indicated one of two independent primary draws in each of these array positions. All
earlier copies are held fixed. This step does not expand the table on the designated bits.

\step{Construction of the combinatorial embedding}
We now average over the conditioning used for Cauchy--Schwarz. In particular the layout is again random. Let $T$ be the
number of copy operations in the simulation. It is fixed by the joint law before the experiment is sampled. We can
generate entire independent copies of the activation bits at every operation, even where unused. In \eqref{boxg} expose,
coordinate by coordinate, the event that the coordinate belongs to column $t$, its second primary bit is zero and each of the $T$
additional bits there is zero. This event has probability
\[
             w=\frac{p}{N}(1-d/k)^{T+1}.
\]
Leave the row and first bit on these coordinates unexposed, freezing all other data. On an exposed coordinate the row is uniform and
the first bit has probability $d/k$ of being one. Generate these data from a uniform $k$-letter free variable by using
its row if it is a target letter and an independent uniform row otherwise. In the latter case the first bit is zero. The
letter classes at the base vertex coincide with those of the free word. At every other corner at least one of these classes is empty on
\emph{all} free coordinates. After substitution, each original Boolean function depends on classes that are either unchanged or empty on the free coordinates, since the
substituted activation is zero. The unexposed row at an inactive coordinate is immaterial to all remaining functions. In
particular, every bit query in every $\mathcal B^*$ is now a function of a proper subtuple.

Use the exterior target classes of the base corner for the embedding, lifting a nontarget position there uniformly to an
outside letter. To check the sampling law, let $E$ be the exposure event at a coordinate. The first draw gives a target letter
$i$ or the outside category with joint probabilities
\[
 \Prb(E,\text{base letter }i)=w/k\quad(i\in e),\qquad
 \Prb(E,\text{base outside }e)=wr/k .
\]
Their unconditional category probabilities are $1/k$ and $r/k$, respectively. Thus off $E$ the same proportions hold.
Since the coordinates and the choices of outside letters are independent, the resulting word is uniform before we impose the lower bound on the number of free coordinates. The number $X$ of free coordinates is binomial with
mean $\mu_X=nw\ge c n^{2/5}$, where $c=(1-d/k)^{T+1}/(2N)$.
For $n\ge(2/c)^{15}$ the multiplicative binomial bound gives
\[
 \Prb(X<n^{1/3})\le\Prb(X\le\mu_X/2)\le \exp(-\mu_X/8).
\]
Indeed $\E 2^{-X}=(1-w/2)^n\le e^{-\mu_X/2}$, so Markov's
inequality gives the last estimate. This makes the exception probability
arbitrarily small above an elementary threshold. Append all the transformed bits in \eqref{boxg}, and also the old predictor bits
and the value indicator of $L$ at each nonbase corner. Each of these indicators depends on fewer than $d$ classes because one class is absent. Together
with the original pulled-back bits this costs at most $K(b+1)$ bits, for example with $K=2^{d+T+3}$. Their bounded
functions include the entire product in \eqref{boxg} except for the base residual. Choose the exception probability below
$\min(\nu,\kappa^{2^d}/4)$. Let $J_R$ be the product of the remaining factors on the retained embeddings, setting it to
zero on exceptions. Then $|J_R|\le1$ and $J_R$ is measurable for the enlarged list. Projection and Cauchy--Schwarz give
\[
 \kappa^{2^d}/2
 \le \E_R\E_{\fre}\big[(D'_v-(D_v)_R)J_R\big]
 \le \big(\E_R\|D'_v-(D_v)_R\|_2^2\big)^{1/2}.
\]
This proves \eqref{gain} with $g=\kappa^{2^{d+1}}/4$. The simulation bounds, including the estimate on $T$ independent of
$b$, give the claimed costs.
\end{proof}

\section{Density increment and proof of Theorem~\ref{main}}\label{sec:finish}
We prove Theorem~\ref{main} by induction on $k$. For $k=2$ a line-free family is an antichain of subsets. A random
maximal chain meets it at most once. Each $j$-set lies on that chain with probability $1/\binom nj$, so the density is at
most $2^{-n}\binom n{\lfloor n/2\rfloor}=O(n^{-1/2})$. For $n=2m$ the bound follows from
$\prod_{j=1}^m(1-1/(2j))\le(m+1)^{-1/2}$, and the next odd value is smaller. Suppose $k\ge3$ and assume the result for smaller alphabets.
The induction hypothesis then allows us to apply Theorem~\ref{replace}.

Use the full law $\mu$ and the partial law under which each coordinate independently is blank with probability $p=n^{-3/5}$ and
otherwise has a uniform letter. The letter classes of a partial word record only the fixed letters. Write $w_i$ for the endpoint filling the
blanks by $i$. Each endpoint is within $O_k(n^{-1/10})$ of uniform by the product estimate in Section~\ref{sec:mask}. The
chance of no blanks is at most $\exp(-n^{2/5})$.

\step{Energy increments under restriction}
On a random embedding with sampling error $\nu$, pull back the old data for a predictor $D=\E[T\mid\mathcal B]$ of a
vector of norm at most one. If the new data determine the old data and the new predictor is $D'$, then
\begin{equation}\label{energyequation}
  \E_R\|D'\|_2^2
  \ \ge\ \|D\|_2^2-6\nu+
       \E_R\|D'-D_R\|_2^2 .
\end{equation}
Indeed the first two terms on the right bound below the sampled mean of $2\langle T_R,D_R\rangle-\|D_R\|^2$. A mean
absolute correlation $t$ of a residual coordinate with a 1-bounded test of the new data therefore gives a gain at
least $t^2$ before sampling errors. Witnesses may depend on the embedding. Any function of a given tuple of letter classes pulls
back to a function of the same tuple of letter classes on the free coordinates.

\subsection{A single letter class}
Suppose under either law that a function $h$ of one letter class $X$, bounded by one, has absolute correlation at least $t$
against a product of functions bounded by one on the other individual letter classes. There is a random embedding with
\begin{equation}\label{one}
       \E_R|\E_{\fre}h_R|\ge\chi_k(t)>0 ,
\end{equation}
with elementary reciprocal in $1/t$, sampling error at most $\nu$, and dimension parameters elementary in $1/t,1/\nu$.

Keep one other letter class $Y$. Given $X,Y$, the conditional expectation of the
product over the remaining classes is a bounded function of $(X\cup Y)^c$ alone,
also under the partial law. Change the three partition probabilities to
$1/k,1/k,(k-2)/k$ at cost $O_k(n^{-1/10})$. For $n$ above an elementary threshold
the correlation is still at least $t/2$ in modulus. The indicators of the three parts
have pairwise connected support graphs, each with edges $00,10,01$.

\step{A local product phase}
Apply the local inverse theorem~\cite[Theorem~2]{VI} at threshold $t/4$.
Write $\mu_X=\operatorname{Bernoulli}(1/k)$ for the one-site law of $X$ and $U$
for the fair bit law. The theorem gives $c>0$ with $1/c\le\exp((C_k/t)^{C_k})$
and a decomposition $\mu_X=(1-c)\nu_0+cU$. Independently at each site, retain
a fair bit with probability $c$ and otherwise freeze a sample from $\nu_0$.
With probability at least $c$, the restricted $h$ has absolute correlation at least
$c$ under the fair bit law with a product of one-coordinate functions bounded by one.
Each value in the unit disk is an average of unit complex numbers. Making these
choices independently for each factor and averaging gives a product phase $P$
with at least the same absolute correlation. Choose such a $P$ on each successful
restriction and take $P=1$ otherwise.

We want free letters uniform on $[k]$. On the retained sites use the decomposition
\[
     U=\lambda\mu_X+(1-\lambda)\delta_1,\qquad
     \lambda=\frac{k}{2(k-1)},
\]
where $\delta_1$ is point mass at one. Independently retain each such site with
probability $\lambda$ and otherwise fix its bit to one. Realize each surviving bit
as the indicator of the distinguished letter in a uniform free letter. Lift every
frozen zero independently to a uniform choice among the other $k-1$ letters.
Averaging gives exactly the uniform word, and each coordinate survives independently
with probability $c\lambda$. By the triangle inequality, the expected absolute
mean of $hP$ on the surviving words is at least $c^2$. Here $P$ is chosen before
this second restriction.

As in~\cite[Section~8.1]{VI}, we make $P$ nearly constant by repeating one letter on a block.
Here $P$ depends on a single indicator vector, so we can select each block by comparing prefix sums. We also
need the resulting word to be nearly uniform after averaging over the choice of embedding.
On $n'$ remaining coordinates let $b=\lfloor(n')^{1/10}\rfloor$ and
choose a uniform pool of $b(1+\lceil 20b/\alpha\rceil)$ coordinates, divided into $b$ groups, where $\alpha>0$ is the desired
phase oscillation. The phase is the exponential with factor $2\pi i$ of a constant plus a sum of coefficients times the
indicator vector of the class. In each group two prefix sums agree to within $\alpha/(20b)$ modulo one by pigeonholing. Repeat a single
free letter on their nonempty difference and freeze everything else uniformly. The phase oscillation is at most $\alpha$.
The sampling error tends to zero at a power rate. Indeed for two independent pools $S,S'$ of size $D_0$, the second
moment of the averaged likelihood ratio is at most
\[
       \E k^{|S\cap S'|}\le\exp((k-1)D_0^2/n').
\]
Integrate off the intersection and use $\Prb(J\subset S')\le(D_0/n')^{|J|}$
in the binomial expansion. This estimate holds conditionally on the first two
restrictions. Except with exponentially small probability $n'\ge c\lambda n/2$.
Take $\alpha=c^2/16$ and make the binomial exception and the conditional sampling
error each at most $\min(\nu/4,c^2/100)$. The sampling error changes the mean
of $hP$ by at most twice that error. On each block embedding we can replace $P$
by a constant of modulus one at cost $\alpha$. Averaging absolute values proves
\eqref{one}, for example with $\chi_k(t)=c^2/4$.

\subsection{Tests and transfer for the label systems}
At level $d$, each $d$-element subset $e$ of the alphabet carries a label $L_e$ taking at most
$q$ values. Player $i$ applies a Boolean function to the labels indexed by sets omitting $i$.
We call the event that every player accepts \emph{joint acceptance}. Given a lower bound $p_0>0$
on its probability for a uniform word, we seek a lower bound $u_d(p_0)>0$ for a random partial word.
Its reciprocal must be elementary in $1/p_0$ independently of $q$.

For $d\ge2$, associate to each $e$ a list of Boolean functions, initially empty, each depending
on a proper subtuple of the classes in $e$. Write $D^e$ for the conditional distribution of $L_e$
given this list. At level one use the unconditional distribution. The energy at level $d$ is the
average over $e$ of $\sum_v\|D^e_v\|_2^2$. We give tests that imply the desired bound on joint
acceptance and show how to increase the energy when a test fails.

\step{Level one}
Take $u_1(p_0)=p_0/2$. Test whether the joint laws of the $k$ labels under full and partial sampling are within $p_0/2$
in total variation. On failure some joint atom differs by at least $p_0/q^k$ in probability. Compare its two
probabilities to the product of the full marginal probabilities, telescoping. On one law a centered marginal indicator
has correlation at least $p_0/(2kq^k)$ against functions of the other letter classes. Apply \eqref{one} and \eqref{energyequation}
to gain at least $\chi_k(p_0/(2kq^k))^2/k$ in the energy before sampling errors.

\step{Level $d\ge2$, full law}
In a fixed order replace the $m_d=\binom{k}{d}$ labels by independent draws from their predictors, sharing the draw on an
edge among all its players. Start with $p_0$ and at each replacement update the current bound $p'$ to
$(p'/2)\eta_*(p'/2)$. Test that \eqref{bad} fails for $s=p'/2$ at this edge, for all choices of the other label tables
and the acceptance rules with the given alphabet bound. The test uses the original target label and its current
predictor. If the test passes, the probability of joint acceptance with $M_D<\eta_*(s)$ is less than $s$. On the rest of the acceptance event the players in
$e$ are unchanged and the conditional acceptance probability after replacement is at least $\eta_*(s)$. For previously randomized tables, first condition on the tables alone.
If $P$ is the resulting probability of joint acceptance, the conditional
probability after replacement is at least $(P-s)\eta_*(s)$, including when
$P<s$. Averaging and using $\E P\ge p'$ gives the asserted update. A
test failure gives \eqref{gain} and hence at least $g/m_d$ in the energy before errors.

\step{Descending one level}
Let $p_*$ be the resulting bound. For each edge, fix an independent random table with one
output for each bit string. With probability at least $p_*/2$ over these tables, the probability
of joint acceptance for full words is at least $p_*/2$. Assign each bit to a $(d-1)$-subset
of the original edge containing its support. Every player who could evaluate the original label
can still evaluate each of its bits. Since the tests at level $d-1$ are uniform over the acceptance
rules, the induction hypothesis gives a lower bound of $(p_*/2)u_{d-1}(p_*/2)$ on the probability
of joint acceptance for partial words, averaged over the tables. Put
\[
                 u_d(p_0)=(p_*/4)u_{d-1}(p_*/2).
\]

\step{Reversing the replacements for partial words}
Test for every target edge $e$, output $v$ and arbitrary $[0,1]$-valued functions on the other $d$-tuples that
\begin{equation}\label{parttest}
 \left|\E_{\rm partial}
  \big(\ind_{\{L_e=v\}}-D_v^e\big)\prod_{f\ne e} h_f\right|
 \le\zeta,\qquad
 \zeta=\frac{u_d(p_0)}{m_d q^{m_d}} .
\end{equation}
Each replacement contributes at most $q^{m_d}\zeta$ to the error, by summing over assignments of
the labels. Reversing all $m_d$ replacements therefore reduces the probability of joint acceptance
by at most $u_d(p_0)$, leaving a probability of at least $u_d(p_0)$.

If \eqref{parttest} fails, retain an independent mixture component of mass $p$ on the $d$ target letters and the blank,
with probabilities $1/k$ per target and $(k-d)/k$ for the blank inside the component. Freeze the other coordinates. On free
coordinates identify the blank with all outside letters. Every $h_f$ becomes a function of a proper subtuple of the target classes.
Lift the fixed nontarget symbols uniformly to outside letters in the embedding. The target marginal gives sampling error
$O_k(n^{-1/10})$. At least $n^{1/3}$ coordinates survive except for a negligible binomial exception. By taking level sets
append one bit per factor and use \eqref{energyequation} to gain at least $\zeta^2/(4m_d)$ before errors. The sampling
error can again be made arbitrarily small.

\subsection{Endpoints and iteration}
Start with a set $S$ of density at least $\delta$ and constant labels at level $k-2$. At each endpoint take
\[
 F_i=\E_\mu[\ind_S\mid\text{labels avoiding }i],\qquad
 P=\mu(S)+\frac{\delta}{8k}\sum_i\E_\mu F_i^2 .
\]
If $P\ge7\delta/8$, then $\mu(S)\ge3\delta/4$ since $P\le(1+\delta/8)\mu(S)$. The full success probability of the rules
$F_i\ge\delta/(4k)$ is at least $\delta/2$, as each failure within $S$ costs at most $\delta/(4k)$. Put
\[
          u_*=u_{k-2}(\delta/2),\qquad
          \varepsilon=u_*(\delta/(4k))^k/(2k).
\]
Test that every endpoint residual $(\ind_S-F_i)(w_i)$ has absolute correlation at most $\varepsilon$ against products of
Boolean functions of the other endpoints. On failure retain a mixture component of mass $kp$ uniform on the blank and all
constants other than $i$. On its free coordinates $w_i$ is uniform and $w_j$ is obtained by merging $i$ into $j$. Each witness
is therefore a bit on the letter classes outside $\{i,j\}$. Use the frozen part of $w_i$ in the embedding. Append the bits at the
top level, enlarge the endpoint predictors and gain at least $\delta\varepsilon^2/(32k)$ in $P$ before errors, with the
same dimension and sampling estimates.

If all tests pass, telescoping the line average and using level sets gives
\[
  \E_{\rm partial}\prod_{i=1}^k\ind_S(w_i)
       \ge (\delta/(4k))^k u_*-k\varepsilon .
\]
Indeed the data avoiding $i$ at $w_i$ agree with the partial data used in the transfer. The lower bound exceeds the
probability of an empty wildcard set for sufficiently large $n$. A line found after embeddings gives a line in the
initial set.

\step{Choice of the parameters}
The endpoint energy has weight one. Order the remaining energies by decreasing $d$. At each level take a uniform lower bound
$g_j\le1$ on the energy increment before sampling errors, with the endpoint test at the first level. Give the next energy weight $w_{j+1}=w_jg_j/100$.
When a test fails, refine that level, pulling back the higher data, and rebuild all strictly lower levels. For the
endpoint this keeps the enlarged top labels and restarts the lists of functions of proper subtuples. The total possible loss below the active
energy is at most $w_jg_j/90$. Take the sampling errors so small that the expected loss from sampling in the retained
energies is below $w_jg_j/10$ for every possible active level. This is possible by \eqref{energyequation}. Choose a branch
of at least the expected combined energy. Every step gains at least $w_jg_j/2$. By additionally capping the second weight
at $\delta/100$, the combined contribution below $P$ is always less than $\delta/8$. Thus $P\ge7\delta/8$ throughout.

All gains can be chosen uniformly for alphabets of size at most the current bound by padding unused values. Thus they can
be fixed successively from the endpoint down. The number of changes at level $j$ is bounded by $10/(w_jg_j)$ since the
combined energy stays below three. This first bounds the top label alphabet by exponentiating a bound on the number of
endpoint bits. At each subsequent level the gain is elementary in reciprocal size in the alphabet bound and density
parameters, independently of the number of bits on proper subtuples. The bit count plus one increases by at most a fixed elementary
factor per change. Raising this factor to the step bound and then bundling and exponentiating gives the next alphabet
bound. The number of levels depends on $k$ alone. In particular no alphabet size enters the determination of $u_*$.

Finally choose common dimension parameters $A,B\ge2$ for all steps after the error bounds and the numbers of tests are fixed, including
the terminal dimension requirements in $B$. If $T$ bounds the total number of steps, $B^{A^{T+1}}$ suffices. This is
elementary, as are the previous bounds. The induction is complete.\hfill$\square$

\subsection{An explicit upper bound on the height}\label{sec:dhjheight}
Count $E_j((C_k/\delta)^{C_k})$ as height $j$, taking reciprocals when appropriate.
Fixed powers, products and sums preserve the maximum height, and $x^y$ costs at
most one more. Let $\ell_r$ bound the height of the complexity and of $1/u,1/a$
in the local inverse theorem of Section~\ref{sec:input}, as functions of $1/\theta$.
For $r=2$ one may take $\ell_2=2$ by the proposition in Section~\ref{sec:input},
since $1/a=8\cdot 2^D\beta^{-2}$. For $r\ge3$ one may take
$\ell_r=2^{100(r+2)^2}$. Indeed, the count in Sections~\ref{sec:transfer-estimates}
and~\ref{sec:height}
through \hyperref[eq:X1]{(X1)} uses the finite model estimate of order $r$, of height $2^{100(r+1)^2}$,
and the transfer estimates. Together these give a height of at most
$100(r+2)^2(2^{100(r+1)^2}+20)\le\ell_r$. Projection on a bounded box
increases the bound by at most a fixed power.
Set $H_2=1$ and for $k\ge3$ put
\[
 L_k=\max\big(\{1\}\cup\{H_i:2\le i<k\}\cup
             \{\ell_r:2\le r\le k-2\}\big),\quad
 U_k=1000(k+1)^4(L_k+1).
\]
Then one can take $H_k=(2^{k+1}+10k)U_k$ as a height for $\operatorname{DHJ}(k,\delta)$.

For detail, suppose $q,Q,1/s$ have height at most $j$. The following are upper bounds, counting each row from that same $j$.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\textbf{Quantity in the replacement argument}&\textbf{Height at most}\\ \hline
$m$ in Theorem~\ref{game} & $j+L_k$\\
$1/\eta,1/\beta,1/\xi,2^b$ & $j+L_k+2$\\
Local inverse parameters, updates, list size and Lipschitz bound & $j+2L_k+5$\\
Side $L$ and $1/\varepsilon$ in the permutation argument & $j+2L_k+6$\\
Initial class sizes and $N_0$ & $j+2L_k+50(k+1)^3$\\
All operation counts in Lemma~\ref{simulation}, $K,1/g$ & $j+U_k$\\ \hline
\end{tabular}
\end{center}
For the third row, the threshold $t^{2^r}$ is a fixed power of $s/(8qQ^r)$.
The bounds from the local inverse theorem are uniform over all updates.
The list length and the Lipschitz bound grow by at most a fixed base
depending on $b,q$ raised to the number of updates. For the fourth row take
$L=\max(2r,\lceil(2mbC_r/\tau)^2\rceil)$ in Lemma~\ref{switch}. The reciprocal
of $\gamma=\tau/(1+K_p)$ and then $1/\varepsilon$ in Lemma~\ref{sym} cost
only fixed powers of the preceding bounds.

For the fifth row, one invocation of Lemma~\ref{pack} costs at most $3k+10$ additional levels. This includes forming the
vector colors, at most $k$ reductions of Ramsey uniformity and the density estimate for a Cartesian product. Lemma~\ref{group} uses at
most $(k+1)^2$ such invocations, counting the degree inductions inside the weight induction. The binomial bounds and the
factor $(2/u)^T$ then fit in the fifth row. Finally the number of initial nondesignated bits is exponential in $N_0$
times a polynomial in $q$. The support recurrence in Lemma~\ref{simulation}, the doubling of the copy list, the expansion
into $2^{a'}$ terms and the final exposure probability each require at most three further levels.
These estimates apply simultaneously to all array positions and bits.

The joint acceptance bounds for full words involve at most $2^k$ successive replacements across all levels, each using only the first two
rows for the density loss. Allow $(2^k+1)U_k$ for their reciprocals and the endpoint parameters. At an energy level the new
gain and bit factor cost at most $U_k$ beyond the current height, followed by at most two exponentiations for the next
alphabet. The single letter class uses the exponential bound of~\cite[Theorem~2]{VI} and two independent restrictions, which satisfies the same height bound. The weights are products and the number of energy levels is at most
$k$. The binomial thresholds, reciprocal sampling errors and final dimension formula together fit within the remaining
slack in $H_k$. In particular one may enlarge a single effective constant to cover the height and the top polynomial in
Theorem~\ref{main}.

\medskip
\noindent The next section supplies the polynomial symmetry used in
Lemma~\ref{sym}. We include it here to complete the proof of
Theorem~\ref{main} from the binary box estimate.

\section{Polynomial symmetry on tuples of coordinates}\label{app:pack}
The two-block argument in~\cite[Lemma~2]{Iva} uses Ramsey's theorem to
make the top coefficients of a scalar polynomial nearly constant modulo one
at each bidegree, then descends in degree. Here we need many boxes covering
almost all tuples, symmetry in several classes, and control after projection
to a nilmanifold. We first give the packing argument and then treat the
successive weights of the group law.
\subsection{Packing tuples of coordinates}
We have $m$ disjoint classes of coordinates, and a tuple selects one coordinate from each. A box of tuples is $I_1\times\cdots\times
I_m$ with $I_j$ in class $j$. We call its side length $L$ when each $|I_j|=L$. Disjointness of boxes means disjointness
of their tuple sets. Their sets of coordinates may overlap.

The density input is the complete multipartite hypergraph bound of
Erd\H{o}s~\cite{Erd}. We include a direct estimate for the box size we need.

\begin{lem}\label{pack}
Color the $h$-subsets of the union of the classes with $Q$ colors. For any $0<\rho<1$ and $L\ge 2$, if class sizes are
sufficiently large, one can pack all but a $\rho$ fraction of the tuples by boxes of side $L$ in which the color of an
$h$-set depends only on its counts in the classes. The required sizes are elementary in $m,L,Q,1/\rho$ at fixed $h$.
\end{lem}
\begin{proof}
First, any subset of the product of density at least $\rho$ contains a box of side $K$ if the least class size exceeds
$2m K^2\rho^{-K^m}$. Indeed take $K$ independent choices in each class. The probability that every tuple is in the set is
at least $\rho^{K^m}$, by duplicating one class at a time and applying Jensen. The collision probability is smaller.

Inside this box, index each class by $[K]$. Color each $h$-set of indices by the vector of colors obtained by assigning
its increasingly ordered indices to arbitrary classes. There are at most $Q^{m^h}$ colors. The finite Ramsey
theorem~\cite{Ram} gives $mL$ homogeneous indices. Take successive groups of $L$ indices for the classes in their order.
This proves the required property, including repetitions of a class. Repeatedly take such a box from the unused tuples.
For fixed uniformity the Erd\H{o}s--Rado bound~\cite{ER} is elementary even in the number $c$ of colors. To reduce uniformity $j$
to $j-1$, select $T$ vertices successively, keeping a reservoir homogeneous for the color of the extension of each
selected $(j-1)$-tuple by a later vertex. Starting with $(T+1)c^{(T+1)^j}$ vertices suffices by pigeonholing. Apply the
bound for uniformity $j-1$ on these $T$ vertices, with one extra final vertex if necessary. At uniformity one linear size
in $c$ and the target suffices.
\end{proof}

\subsection{Polynomial maps into a quotient}
Let $G=\mathbb R^b$ have the law \hyperref[eq:M1]{(M1)} with
$1\le w_i\le h$ and $\Gamma=\mathbb Z^b$. We use only triangularity,
the weighted degree bounds and the subgroup property of $\Gamma$.

\begin{lem}\label{group}
Let $P$ be the projection to $G/\Gamma$ of a map on binary coordinates in $m$ classes whose coordinates are polynomials of
degrees bounded by their weights. With the packing rules of Section~\ref{sec:input}, we can return a box of side $L$ with
failure probability $\le\rho$ on which
\begin{equation}\label{leftsmall}
             P(z)=\big(E(z)*S(z)\big)\Gamma ,
       \qquad \|E\|_\infty\le\varepsilon ,
\end{equation}
where $E,S$ have the same degree bounds and $S$ is separately symmetric under permutations within each class. Initial
sizes are elementary in $b,m,L,1/\varepsilon,1/\rho$ at fixed $h$. Lists of groups can be treated using their direct product.
\end{lem}
\begin{proof}
We first treat a vector of ordinary real polynomials of binary degree at most $j$. We obtain on the returned box
\[
        P=J+S+E,\qquad \|E\|_\infty\le\varepsilon ,
\]
where $J$ is integer-valued, $S$ is separately symmetric within the classes, and the three functions have degree at most $j$.

For $j=0$ take a packing with one color. For $j>0$, plan a side $K$ sufficient for the result at $j-1$ with final side
$L$, error $\varepsilon/2$ and failure $\rho/2$. Color the multilinear coefficients of size $j$ by bins modulo one of
length at most $\varepsilon/(2(mK)^j)$ in every component. Use Lemma~\ref{pack} with side $K$ and failure $\rho/2$.
Freeze the exterior. The top coefficients on the box have not changed. Up to an integer polynomial and an error of sup
norm $\varepsilon/2$, the top part is separately symmetric. Apply the induction hypothesis for smaller degrees to the remaining lower part. A
symmetric polynomial remains symmetric within smaller classes when the other bits are frozen. This proves the assertion
with recursion depth bounded in terms of $j$.

For the group assertion, it matters that the small factor is on the left. Suppose this has been achieved through weight
$j-1$ on an intermediate box, with the desired error. Take any lift of $P$ through weight $j$. Its lower part and the
lower product in \eqref{leftsmall} differ on the right by a lattice-valued map, obtained by taking the corresponding
group quotient. Its coordinates are polynomials of the prescribed degrees by the triangular law. Append zeros at weight
$j$ to this lattice adjustment and multiply the lift on the right so that the lower coordinates agree exactly.

Give the two factors in \eqref{leftsmall} zero entries at weight $j$ and subtract the weight-$j$ coordinates of their
product from those of the adjusted lift. The difference is an ordinary degree-$j$ polynomial vector. Apply the ordinary
rule to this difference. Insert its error term and symmetric term into the weight-$j$ entries of $E$ and $S$,
respectively. This adds precisely their sum at that weight. The remaining integer vector is central in this truncation
and disappears on projection. This proves \eqref{leftsmall} by induction. Choose the side lengths in reverse order,
allowing a failure probability of $\rho/h$ at each weight.

The ordinary steps use only fixed-degree Ramsey bounds. Both inductions have depth bounded in terms of $h$ alone.
\end{proof}

% --------------------------------------------------------------------
% Part II
% --------------------------------------------------------------------
\paperpart{pt:global}{A global inverse theorem for arbitrary arity}{%
We now use Theorem~\ref{thm:B} to prove Theorem~\ref{thm:C}. For the
line problem a successful restriction was itself useful. Here we must keep
one phase across many restrictions and turn the probability of success
into a correlation on the full product space.}

\section{From correlations to random boxes}\label{sec:examples}
We illustrate how the law of a column affects the form and the weight of a witness.

\paragraph{Adding a fourth term to a progression.}
Let $p\ge5$ be prime. Take $x$ uniform in $\mathbb F_p^{2m}$ and $a$ independently uniform in
$\{0,1\}^{2m}$. Put $X_j=x+ja$ for $0\le j\le3$. The first three rows give the pattern used
in the restricted $3$-AP application of~\cite[Theorem~3]{VI}. We allow $a=0$ to keep the columns
independent. Each pair graph is connected, since its edges at one site are the identity and a
translation by a nonzero element of $\mathbb F_p$.
For a different extension of restricted progressions, with nonlinear
shifts in the step, see Burgin et al.~\cite{ResPoly}.

Write $e_p(t)=\exp(2\pi i t/p)$ and $Q(x)=\sum_{i=1}^m x_{2i-1}x_{2i}$. The third difference of a
quadratic vanishes, so
\[
 \prod_{j=0}^3 e_p\left((-1)^j\binom{3}{j}Q(X_j)\right)=1.
\]
Yet for every product phase $P$ and every multiplier $L$ of degree at most $D$ with $\|L\|_2\le1$,
\[
 \left|\E e_p(Q(x))\overline{P(x)L(x)}\right|^2
 \le\sum_{j=0}^{\min(D,m)}\binom mj p^{-(m-j)}.
\]
Indeed, $e_p(Q)\overline P$ factors over the $m$ pairs of sites. Each factor has norm one, and the absolute value of its mean is at most $p^{-1/2}$. For $|g|=|h|=1$, Cauchy--Schwarz and orthogonality give
\[
 \left|\E_{u,v}e_p(uv)g(u)h(v)\right|^2
 \le \E_u\left|\E_v e_p(uv)h(v)\right|^2 = 1/p .
\]
Split each factor into its mean and its mean-zero part. The resulting
terms are orthogonal, and only terms with at most $D$ mean-zero factors can contribute against $L$.
Summing their squared norms gives the bound, which tends to zero for fixed $D$ as $m$ grows.

\paragraph{Why fractional parts are needed.}
The phase $e_p(Q)$ above is itself a product of two-site factors. More generally,
expanding any bracket-free polynomial of weight two as a sum of terms on at most
two sites gives such a factorization of its phase. The counterexample of~\cite[Theorem~1]{Iva}
rules out \emph{every} fixed bound on the number of sites per factor.
Take the uniform law on
\[
             0000,\qquad 0112,\qquad 1011,\qquad 1220,\qquad 2022 .
\]
Each of the six pair graphs is a tree. The four functions in that construction
have product expectation tending to $1/256$ as $n=2m\to\infty$. Yet for every
fixed $r,d$ the supremum of $|\E f_1\overline{LP}|$ tends to zero over
$\|L\|_2=\|P\|_2=1$, $\deg L\le d$ and $P(x)=\prod_{|I|\le r}p_I(x_I)$,
even for arbitrary complex factors. The same obstruction occurs for the
restricted four-term progression law above~\cite[Section~6]{Iva}.

For the five-atom law the first test in~\cite[Section~2]{Iva} is itself a
witness of the corrected form. Write $S_j,T_j$ for the counts of $j\in\{1,2\}$ in
the first and second halves of the first word, respectively. Put
$R(t)=t-\{t\}_{\rm c}=\lfloor t+1/2\rfloor$. Then $f_1=e(B)$ with
\[
  B=\sqrt{2}\,\big((S_1+S_2)R(\sqrt{3}\,T_1)+S_1R(\sqrt{3}\,T_2)\big).
\]
Indeed, the first matrix in that construction has rows $(1,1)$ and $(1,0)$,
and only the second and third tests have cutoffs. Since the counts are
additive statistics, expanding $R$ gives a bracket polynomial of weight two
with fractional parts of weight one. Thus $L=1$ gives
$\E f_1\overline{L e(B)}=1$ for every $m$.

\paragraph{Affine cubes in abelian groups.}
Let $m\ge2$ and sample independent uniform $x,h_1,\ldots,h_m$ from a finite abelian group at one site. Take the $2^m$
letters $x+\sum_j\omega_j h_j$ indexed by $\omega\in\{0,1\}^m$. Every two letters are independent because one of the
increments occurs in just one of them. The product expectation with row functions $\mathcal C^{|\omega|} f$ is exactly
$\|f\|_{U^m}^{2^m}$ on the product group, in the notation of Gowers~\cite{Gow}. Theorem~\ref{thm:C} applies with $k=2^m$. Its
weight bound depends on this arity and makes no assertion of optimal degree for this special distribution.
The \hyperref[cor:gowers]{Gowers inverse theorem} in Section~\ref{cor:gowers} uses the affine cube laws in
all dimensions to obtain degree $m-1$ uniformly in the group.

\paragraph{Outline of the reduction.}

Put \(s=k-1\). The Cauchy--Schwarz argument \hyperref[eq:R3]{(R3)} followed
by keeping the joint component information \hyperref[eq:R4]{(R4)} reduces the
question to a random \(s\)-dimensional box. As in~\cite[Section~3.2]{VII}, we eliminate a row
by conditioning on it and drawing two independent copies of the remaining rows.
We do this on disjoint sets of sites for successive rows and keep the common
component labels. A site is either fixed or
assigned to just one axis. In the latter case it carries two
independent letters selected by its axis bit. For $s\ge2$, Theorem~\ref{thm:B}
provides one map before the restriction is sampled. Section~\ref{sec:brackets}
converts the resulting observable into a linear combination of bracket polynomial phases.

In Section~\ref{sec:mainproof} we select one phase that correlates with $f$ on a family
of restrictions of positive probability. Averaging the indicators of this family over the
free sets and projecting onto low degrees gives the multiplier in Theorem~\ref{thm:C}
(Lemma~\ref{lem:project}).

\begingroup
\providecommand{\E}{\mathbb E}
\providecommand{\eps}{\varepsilon}
\providecommand{\finish}{\unskip\nobreak\hfill\(\square\)}
\section{Arbitrary support and common information}
\label{sec:relativefull}

Let \(\mu\) be a law on \(k\ge2\) finite alphabets with positive
atom masses at least \(\alpha\). Erase all null letters. Fix a target
player with function \(f\) and one-letter marginal \(\nu\) on
\(\Sigma\). Partition the other players in any way into \(s\ge1\)
nonempty groups. Regard each group as one player by taking the tuple
of its letters and the product of its functions. This preserves the
atom bound and the correlation
\[
        \Lambda=\E_{\mu^{\otimes n}}
                   f(X)\prod_{j=1}^s g_j(Y_j),
         \qquad |f|,|g_j|\le1.
\]
Here \(X\) is the target word and \(Y_j\) the tuple word for group
\(j\). We assume \(|\Lambda|\ge\eps>0\). Our convention for the orthogonal product expansion, as in~\cite[Chapter~8]{OD},
is to take constants and their orthogonal complements separately at each site. A component indexed by $S$ uses the
orthogonal complement precisely on $S$.

Let \(C_j(a)\) be the connected component of \(a\in\Sigma\) in the
bipartite support graph of the target and group \(j\).
The component is readable from either endpoint. Every quantity
readable from both endpoints is constant on each component.
Write \(C_J=(C_j)_{j\in J}\), and apply all labels site by site to words.

\subsection{Reduction for an arbitrary partition of the coordinates}
\label{sec:coarse}

Allow different laws \(\mu_i\) at the sites, with the same
lower bound \(\alpha\) for positive one-site atom masses.
The sites are independent. Write \(\nu_i\) for the target
marginal and \(C_{j,i}\) for its component label with group \(j\).
For a set of sites \(B\), write
\(C_{j,B}(X_B)=(C_{j,i}(X_i))_{i\in B}\).
Let \(\mathcal P\) be any partition of the sites into blocks.

Mark each block independently with one of \(s\) directions,
each with probability \(q\), or freeze it.
In direction \(j\) draw two independent target words on the block
conditional on a common value of \(C_{j,B}\) drawn from its own law.
Use one common word on each frozen block. Draw independently
between blocks and choose between the two copies in direction \(j\)
by the bit \(\omega_j\) at vertex \(\omega\).
With \(\mathcal C z=\bar z\), write
\[
   \mathcal D_{\mathcal P,q}(f)=
       \E\prod_{\omega\in\{0,1\}^s}
                  \mathcal C^{|\omega|} f(X_\omega).
\]

\begin{prop}[Reduction by blocks of coordinates]\label{prop:blocks}
For every fixed partition, regardless of the sizes of its blocks,
\[
     \mathcal D_{\mathcal P,q}(f)\ge |\Lambda|^{2^s}
                    \qquad (0\le q\le\alpha^2/s).              \tag{R3}\label{eq:R3}
\]
For the singleton partition this gives the usual site test.
\end{prop}

\begin{proof}
First assign the blocks deterministically to the \(s\) groups.
Let \(I_j\) be the union assigned to group \(j\).
In block \(B\) of this group consider the following coupling.
Draw \(Y_{j,B}\) from its marginal and draw two independent
copies of the remaining players on \(B\), including the target,
conditional on it. Denote by \(P_{j,B}\) the transition kernel
from the first target word to the second.

Repeated Cauchy--Schwarz bounds \(|\Lambda|^{2^s}\) by the
box expression with directions \(I_j\) and the indicated endpoint
couplings, independent over blocks. We give the details since
the assignments need not be random.
Eliminate groups \(1,\ldots,s\) successively. At step \(j\),
condition on all draws outside \(I_j\) and on \(Y_{j,I_j}\).
Every copy of the group \(j\) function is now fixed, since
the earlier steps have made copies only on earlier direction
sets. Their product has modulus at most one. Cauchy--Schwarz
bounds the squared modulus of the current average by the
mean squared modulus of the conditional average with those
factors removed. Expand that square using two independent
draws on \(I_j\) given \(Y_{j,I_j}\), conjugating the second
copy. This appends the bit \(\omega_j\) to every remaining
factor and uses identical draws outside \(I_j\).
All unprocessed direction sets still have their original laws,
independently of each other and of the past draws, since the
conditioning variable on \(I_j\) has been integrated out.
This proves the asserted bound, including empty direction sets.
Only the target copies remain at the end.

For a single site put \(P=P_{j,\{i\}}\) and let \(\Pi\) be
conditional expectation given \(C_{j,i}\).
The kernel \(P\) is positive semidefinite and self-adjoint on
\(L^2(\nu_i)\), since its quadratic form is
\(\|\E[h(X_i)\mid Y_{j,i}]\|_2^2\). Its components are
precisely those of \(C_{j,i}\). Work in a single component with
its conditional law. For a function \(a\) of a target letter
write \(b(Y_{j,i})=\E[a(X_i)\mid Y_{j,i}]\). Every edge of the
bipartite support has conditional mass at least \(\alpha\).
Join any target vertex to a fixed target vertex \(x_0\) by
a simple path, of length at most \(1/\alpha\) since there are at
most that many edges. Cauchy--Schwarz along it gives
\[
   |a(x)-a(x_0)|^2\le
        \alpha^{-2}\E|a(X_i)-b(Y_{j,i})|^2
        =\alpha^{-2}\langle a,(\mathrm{Id}-P)a\rangle.
\]
Averaging bounds the variance by the right hand side. Hence
off the component functions all eigenvalues lie in
\([0,1-\alpha^2]\).

We use tensorization of maximal correlation on each component
as in Witsenhausen~\cite{Wit} and Mossel~\cite[Proposition~2.13]{Mos}.
The kernel on the whole block is the tensor product of the one-site kernels. In a tensor eigenbasis the eigenvalue is one
on the functions of \(C_{j,B}\), and at most \(1-\alpha^2\)
on their orthogonal complement. With \(\Pi_{j,B}\) denoting
conditional expectation given \(C_{j,B}\), we obtain the
positive semidefinite order
\[
    P_{j,B}\preceq (1-r)\mathrm{Id}+r\Pi_{j,B},
                       \qquad 0\le r\le\alpha^2.                 \tag{R3a}\label{eq:R3a}
\]
The corresponding tensor comparison holds over all blocks of
a given direction, since all these operators are positive
semidefinite. To apply the comparison, fix the draws in all
other directions. The two faces in direction \(j\) contribute
a quadratic form in that direction's kernel, on the function
obtained by taking the alternating product on the first face.
Replace the kernels one direction at a time. This only increases
the bound. The new kernel in each block freezes the block with
probability \(1-r\) and refreshes conditionally on its component
word otherwise. Average the initial assignments independently
and uniformly over the \(s\) groups, and take \(r=sq\).
This proves \hyperref[eq:R3]{(R3)}.\end{proof}

\subsection{Conditioning on the common information}
Use the singleton partition of the sites. Write \(\mathcal R_s(f;p)\)
for the test with constant component labels, so both letters at
an active site are independent with the original marginal.
Then for the joint label \(C=(C_j)_{j=1}^s\) and \(p=\alpha^2/s\),
\[
             \E_z\,\mathcal R_s(f;p\mid C(X)=z)
                                      \ge\eps^{2^s}.             \tag{R4}\label{eq:R4}
\]
Indeed conditional expectation given \(C_j\) is an orthogonal
projection whose range is contained in the range of conditioning
on \(C\). Make this replacement in each direction in \hyperref[eq:R3]{(R3)}.
The same quadratic-form argument proves the inequality, and
disintegrating gives the left hand side. On a fiber the target law
is a product. Every positive atom of each one-site marginal has
mass at least \(\alpha\). For the original i.i.d.\ columns there
are at most \(1/\alpha\) different one-site marginals, one for
each possible value of the one-letter label \(C\). The product
law may depend on the whole label word.
With probability at least \(\eps^{2^s}/2\) over the fiber the
inner test is at least \(\eps^{2^s}/2\). We may set \(L=0\)
on the unused fibers. For \(s=1\) the inner test is simply
\(\langle f,\mathsf N_{1-p} f\rangle\), where \(\mathsf N_t\)
keeps each site with probability \(t\) and independently
resamples it otherwise. For this case take \(B=0\) in the
last step. One may always decrease \(p\), so we can require
\(p<1/s\).
\endgroup
\paragraph{A sharper bound for two players.}
When \(k=2\), rotate \(\E[\overline{f_2(X_2)}\mid X]\)
by a constant phase to give real correlation at least \(\eps\)
with \(f\). On each component fiber the conditional expectation
operator is a product of contractions. On the mean-zero part
at one site its norm is at most \(\sqrt{1-\alpha^2}\) by \hyperref[eq:R3a]{(R3a)}.
By orthogonality the operator norm on degrees greater than
\(D\) is at most \((1-\alpha^2)^{(D+1)/2}\). Truncate the
rotated expectation separately on each fiber and take \(B=0\).
Orthogonality gives \(\|L_z\|_2\le1\) there and
\(c=\eps/2\) with \(D=\lceil2\alpha^{-2}\log(2/\eps)\rceil\).

\section{Polynomial maps to nilmanifolds and their lifts}
\label{sec:coordinates}
For polynomial sequences in groups and the use of filtered nilmanifolds
in quantitative arguments see Leibman~\cite{Leib} and Green and Tao~\cite{GT}.
We specify the coordinates and the bounds needed for maps on products of alphabets.

Put $V_m=\{0,1\}^m$. A \emph{cube} in a product of alphabets is an array $(x_v)_{v\in V_m}$
in which each coordinate of $x_v$ depends on at most one bit of $v$. The two possible letters
at that coordinate may coincide. A map from the product space into a nilspace is
\emph{cube-preserving} if it sends every such array, in every dimension, to a cube of the
nilspace. We specify the target cubes below.

\paragraph{Presentations.}
We use the law \hyperref[eq:M1]{(M1)} and the quotient $Y=\mathbb R^b/\Gamma$
from the introduction, with the
quotient topology. Right multiplication by integer points reduces
coordinates successively to \([0,1)\), giving unique representatives
there. This quotient is compact and Hausdorff. Indeed translations
meeting any two fixed compact sets use only finitely many integers,
as follows by applying the inverse and multiplication to those sets.

An \(m\)-cube in \(Y\) is the projection of a real array in which
coordinate \(i\) is a polynomial of ordinary degree at most \(w_i\)
in the bits, using multilinear interpolation. Such arrays upstairs
are closed under pointwise multiplication and inversion by \hyperref[eq:M1]{(M1)}.
Their projections are closed under substituting bits, complemented
bits or constants. A continuous observable \(F:Y\to\mathbb D\) is
always bounded by one, where \(\mathbb D\) is the closed complex
unit disk. A model on the product space is \(F\circ P\) with \(P\) a cube-preserving map.

\subsection{Towers, gluing and bounded polynomial lifts}

For any presentation \hyperref[eq:M1]{(M1)} let \(Y_j\) be the quotient obtained by
retaining weights through \(j\), starting at a point \(Y_0\).
The projection \(Y_j\to Y_{j-1}\) has a free transitive action in
each fiber by \(Z_j=\mathbb T^{b_j}\), \(\mathbb T=\mathbb R/\mathbb Z\),
where \(b_j\) counts the coordinates of weight \(j\). The action adds
a vector in the last coordinates. It is well-defined and continuous
since these coordinates are central at that stage. For two cubes at
stage \(j\) with the same projected cube, take real lifts \(u,v\).
In \(u^{-1}*v\) all lower coordinates are integer-valued on the
vertices. The top coordinates modulo one are therefore precisely
the fiber differences, since the lower integers with zero top form
a lattice point. These differences have degree at most \(j\) in the
bits, now with torus coefficients. Conversely adding such an array
to a cube preserves cubeness, by lifting its multilinear coefficients.
This degree condition is equivalently vanishing alternating sums
on all \((j+1)\)-faces, by inclusion-exclusion on bits. In particular,
two \(m\)-cubes in \(Y_j\), \(m>j\), agreeing off a single vertex agree
everywhere, by induction up the tower.

We will use gluing. If \((a,b)\) and \((b,c)\) are cubes, each displayed
pair listing two opposite faces, then \((a,c)\) is a cube. Choose lifts
of both cubes. On the common face the pointwise quotient of the two
lifts is a lattice-valued polynomial array. Extend it constantly in
the last direction and multiply one lift on the right to make the
two lifted common faces identical. For each coordinate the two
successive face differences have bit degree at most \(w_i-1\).
Their sum does also, which proves the assertion upstairs.

\paragraph{Corner completion.}
These presentations do give toral nilspaces. To check completion
at level \(j\), suppose all vertices except the last one of an
\(m\)-cube are given and all faces opposite that vertex are cubes.
Complete the projection by induction at level \(j-1\) and lift
this projected cube by extending a real lift by zero top coordinates.
Subtract this lift in the fibers at the given vertices. For the
resulting \(Z_j\)-valued corner, every multilinear coefficient of
degree bigger than \(j\) on a proper support is zero by considering
a face opposite the missing vertex. Set the coefficient of the
full support to zero, giving a completion. This argument works
over any prescribed completion in the base. Every pair of points
is a one-dimensional cube. Two possible final values in dimension
\(j\) can differ precisely within a fiber, by uniqueness at
level \(j-1\) and arbitrary changes to the top coefficient at
level \(j\). Thus these projections give the canonical successive
factors with structure groups \(Z_j\). Compactness of the cube
sets follows also from the next lemma.

\begin{lem}[Polynomial lifts]\label{lem:lift}
A cube-preserving map \(P\) into \hyperref[eq:M1]{(M1)} is precisely a projection of real
functions \((P_i)_{i\le b}\) of degrees in the product decomposition at most
\(w_i\). Each lift can be chosen with all its coefficients in the
reference-letter expansion in \([0,1)\).
In particular \(\|P_i\|_\infty\le C_{d}(n+1)^{w_i}\).
\end{lem}

\begin{proof}Sufficiency is immediate on substitution. For necessity
use induction up the tower. A polynomial lift to level \(j-1\)
extends by zero top coordinates, giving a cube-preserving map to
\(Y_j\). The required difference in the fiber is a torus function
with vanishing \((j+1)\)-st word differences. Fix a reference letter
at every site. For any abelian group every function has a unique
expansion as a sum of coefficients times
\[
           \prod_{i\in S}1_{x_i=a_i},
               \qquad a_i\text{ non-reference},                 \tag{M2}\label{eq:M2}
\]
including the empty product. This follows by inclusion-exclusion on
the words with reference letters outside \(S\). All coefficients of
order greater than \(j\) vanish for the difference, by differencing on
\(j+1\) sites first. Lift the remaining coefficients individually to
\([0,1)\). This proves the assertion and shows also that every cube-preserving map at a lower stage has a morphism lift through all later
stages. At a given word only one term per support can contribute,
giving the bound. In particular, cube sets in \hyperref[eq:M1]{(M1)} are compact,
by applying the lift lemma to binary words, allowing the closed
coefficient interval \([0,1]\). A single cube defines a cube-preserving map
on binary words by the substitution property.\end{proof}

\subsection{Metrics and bounds on the coefficients}

There is an effective enumeration of the presentations above. Enumerate
the weights and the rational coefficients, check associativity as
polynomial identities, and test integrality on integer tuples by
expansion in products of binomial polynomials. Integer-valuedness
is equivalent to integrality of the coefficients in that expansion,
by finite differences and integrality of binomial polynomials also
at negative integers. For every presentation the preceding direct
arguments prove all the cube properties we need. No recognition
test for abstract nilspaces is needed.

Here is a concrete compatible metric for each presentation, including
its truncations. Around finitely many rational mesh points \(a\)
covering \([0,1]^b\) by open sup balls of radius \(r=1/4\), put
\(h_a(v)=\max(0,r-\|v-a\|_\infty)\).
Embed the quotient by taking, for each \(a\), the pair of sums
\[
     \sum_{q\in\mathbb Z^b} h_a(t*q),\qquad
     \sum_{q\in\mathbb Z^b} h_a(t*q)(t*q).                         \tag{M3}\label{eq:M3}
\]
These sums are locally finite and invariant under changing the
representative. At most one term per center is nonzero, since
distinct translates differ by an integer of modulus at least one
in their first differing coordinate. Some center has positive
first sum, and dividing there recovers a representative. Thus we
have a continuous injection from a compact space. Use the induced
maximum metric with mesh \(1/8\), including the endpoints. Its diameter is at most one without rescaling. Products can
always use the maximum of constituent metrics.
For the selector circle below one may simply use circular distance.

The numerical height bounds the absolute values of the coefficients
in \hyperref[eq:M1]{(M1)}, taking at least two. Denominators divide \(d!\) by the binomial
expansion. Products can use the charts of the individual factors.
Estimates for bounded lifts and for the inverse chart maps are
given in Section~\ref{sec:alignment}. We next record the constants used
in the bracket conversion and the proof of the local inverse theorem.

\begingroup
\newcommand{\rqA}{\mathcal A}
\newcommand{\rqD}{\operatorname{dist}}
\newcommand{\rqT}{\mathbb T}
\subsection{Quantitative geometry of the presentation}\label{sec:geometry}
For fixed step $d$, put
\[
 T_d^0=10^8+2^{100(d+2)^2},\quad
 \Phi_T(x)=(100T(1+x))^{20(d+2)},\quad
 \rqA_d(T)=\Phi_T^{\circ 100(d+2)^2}(T).
\]
We round \(T\) up to an integer. In particular \(\rqA_d(T)\) is bounded
by an explicit polynomial in \(T\) for fixed \(d\). Use the total
dimension \(b\) of the presentation, including all product factors.
Let \(H\ge1\) bound the absolute values of the coefficients in \hyperref[eq:M1]{(M1)}.
For \hyperref[eq:M3]{(M3)} take the mesh \(1/8\) in the unit cube, using all endpoints
and no rescaling. The resulting maximum metric has diameter at most
one. Products use the maximum metric and a selector circle may use
circular distance.

For \(R\ge 1\) and \(T\ge T_d^0+b+H+R\), the following constants
can all be taken at most \(K=\rqA_d(T)\), including on truncations.
\begin{enumerate}
\item Projection to the quotient on the real box of radius \(R\)
is Lipschitz in the sup norm. Truncation on the quotient is Lipschitz.
For a fixed fiber, adding a top vector changes the point by at most
\(K\) times the clipped Euclidean torus norm of the vector. If two
base points are at distance \(e\), each lift of one is within
\(Ke\) of some lift of the other.
\item In any dimension through \(d+1\), the distances of \((a,b')\)
and \((b',c)\) to the cube set bound the distance of \((a,c)\)
to the cube set by \(K\) times their sum.
\item In stage \(j\) let \(B\) be an exact \((j+1)\)-cube, and
\(z\) any array of top torus elements. Then
\[
  \min(1,\|D_{j+1}z\|_*)\le
       K\rqD(B+z,C^{j+1}(Y_j)).
\]
Here $D_{j+1}z=\sum_{v\in V_{j+1}}(-1)^{|v|}z_v$ and
\(\|\cdot\|_*\) denotes the Euclidean length of centered lifts.
\end{enumerate}

To verify these claims, a multiplication on inputs of norm at most
\(r\ge1\) has sup norm and Lipschitz constant bounded by
\(\Phi_T(r)\). Indeed there are at most \((2b+1)^d\) monomials
per correction, of degree at most \(d\). A bound on intermediate
Lipschitz constants at most \(r\) may be included in the same
estimate by the product rule. Inversion needs at most \(d\) such
updates, solving simultaneously at each weight. If a translate
\(x*q\) contributes in \hyperref[eq:M3]{(M3)}, it is in the box of radius two, so
\(q=x^{-1}*(x*q)\) is bounded by these rules. At most two translates
per center enter a comparison of two points. The tent functions
and the functions \(h_a(v)v\) are Lipschitz with constants at most
four. This proves the assertion about projection.

Conversely, for bounded representatives \(x,y\) at quotient
distance \(e\), one can right translate \(y\) by a lattice vector
so that the representatives are within a constant times \(e\).
For \(e<1/32\), choose a translate of \(x\) in the unit cube and
a center with tent value at least \(1/8\) there. At the same center
for \(y\) the value is at least \(1/16\). Dividing the vector sums
by the scalar sums recovers translates \(x*q,y*q'\) at distance
at most \(64e\). Multiply both on the right by \(q^{-1}\).
For \(e\ge1/32\) simply use the original representatives.
Truncating aligned representatives proves the truncation bound.
For the lifting bound, align the lower coordinates of unit-box
lifts by this argument, lifting the lattice translation with zero
top coordinates. Replace the lower coordinates of the first by
the aligned lower coordinates of the second and keep its top
coordinates. The resulting point is in the required fiber.
Central addition by a centered vector proves the action bound.

For gluing, first approximate both arrays by nearest exact cubes.
Use polynomial lifts bounded by \(2^{d+1}\) from \hyperref[eq:M2]{(M2)}. Denote the
two real lifts of the intervening faces by \(v,w\). Their
quotient points are within the sum \(e\) of the two input errors
at each vertex. By alignment the polynomial array
\(w^{-1}*v\) is within \(C e\) of a lattice array \(q\) for a
constant \(C\) bounded by the preceding rules. If
\(2^{d+1}Ce<1\), every multilinear coefficient of \(q_i\) above
degree \(w_i\) vanishes. Indeed it is an integer within
\(2^{d+1}Ce\) of zero. Here \(w_i\) in the degree bound denotes
the presentation weight. Extend \(q\) constantly in the gluing
direction and right multiply the second lifted cube by it.
Its intervening face now differs from \(v\) by at most a constant
times \(e\). Add this real discrepancy to both faces, which
preserves their coordinate degree bounds. Exact gluing and the
projection estimate prove the assertion. In the other case use
the diameter bound.

For the last assertion, let \(u,v\) be bounded real polynomial
lifts of \(B\) and of a nearest cube to \(B+z\).
Take centered lifts \(\tilde z\) of the top vectors. By alignment
\(v\) is pointwise within a constant times the input error of
\((u+\tilde z)*q\) for lattice vectors \(q\). Thus the top
coordinates of \(u^{-1}*v\) are equally close, up to a further
Lipschitz factor, to \(\tilde z+q_{\rm top}\), by centrality.
Take their alternating sum, which is zero upstairs. Passing modulo
one, the loss is at most \(2^{d+1}\sqrt{1+b}\) times the sup error.
This proves the estimate. To check the common bound \(K\), each
of these calculations uses fewer than \(40(d+2)\) successive
updates of \(\Phi_T\), counting each inverse as \(d\) updates
and allowing an update for scalar products of bounds, division by
a tent of size at least \(1/16\), or the final sums. The definition
of \(K\) allows all these operations.

\endgroup

\begingroup
\newcommand{\tlR}{\mathbb R}
\newcommand{\tlZ}{\mathbb Z}
\newcommand{\tlT}{\mathbb T}
\newcommand{\tlQ}{\mathbb Q}
\newcommand{\tlw}{\operatorname{wt}}
\newcommand{\tlf}[1]{\lfloor #1\rceil}
\newcommand{\tlc}[1]{\{#1\}_{\rm c}}
\section{Bracket polynomials and the weights of fractional parts}
\label{sec:brackets}

The connection between bounded generalized polynomials and nilmanifolds is
developed by Bergelson and Leibman~\cite{BL}. For bracket quadratics in inverse
theory see Green and Tao~\cite{GT3}. Here the issue is which weights may
occur \emph{inside} a fractional part in an approximation on a product space.
We give the conversion with a bound on the number of digits. It applies
to arbitrary measures on words, including measures with atoms at
discontinuities. Put
\[
  e(t)=\exp(2\pi i t),\qquad
  \tlf{t}=\lfloor t+1/2\rfloor,\qquad
  \tlc{t}=t-\tlf{t}.
\]
A \emph{bracket monomial} is formed from real constants and additive
statistics by multiplication and the operation \(t\mapsto\tlc{t}\).
An additive statistic is a constant plus a sum of real one-site
functions. Constants have weight zero, additive statistics weight one,
multiplication adds weights and a fractional part preserves weight.
In particular there are no additions inside fractional parts except
within additive inputs. Complexity counts all terms and operations,
counting any one additive statistic as a single input.

\begin{thm}[Representation by bracket polynomial phases]\label{thm:bracket}
Fix a target \(Y\) of the form \hyperref[eq:M1]{(M1)} with weights at most \(d\ge1\),
a continuous \(F:Y\to\mathbb C\), and \(0<\epsilon<1\). Write
\[
                 k=\lfloor d/2\rfloor,\qquad
                 M=2+\sum_i|\Sigma_i|.
\]
There is a bound \(B=B(Y,F,d,\epsilon)\) as follows. For every
cube-preserving map \(\pi:\prod_i\Sigma_i\to Y\) in every dimension,
as in Section~\ref{sec:coordinates}, there is an approximation
\[
 \left\|F\circ\pi-\sum_{\ell=1}^{m}c_\ell e(Q_\ell)\right\|_\infty
 \le\epsilon,\qquad m+\sum_{\ell=1}^{m}|c_\ell|\le B .            \tag{J1}\label{eq:J1}
\]
Each \(Q_\ell\) is a sum of bracket monomials of weight at most \(d\)
and total complexity at most \(B\). Every fractional part in \(Q_\ell\)
has weight at most \(k\). The real inputs, including all one-site
coefficients, can be taken rational, with numerator and denominator
of at most \(B M^{d-1}\log_2 M\) bits each. When \(d=2,3\), every
nonconstant fractional part is applied directly to an additive
statistic. The constants are uniform over finitely many pairs \(Y,F\),
also over any uniformly bounded equicontinuous family of tests on
fixed \(Y\), by a finite uniform net (Arzel\`a--Ascoli, \cite[Chapter~7]{Rud}).
\end{thm}

\subsection{The coordinates and a digit calculation}

We recall exactly what we need from the coordinate description.
There are finitely many coordinates \(z_i\), all real, of
positive integer weights \(w_i\le d\), a continuous projection to
\(Y\), and a lift \(P_i(x)\) of \(\pi(x)\). Each \(P_i\) is a sum of
functions on at most \(w_i\) sites with bounded coefficients in the
reference-letter expansion. In particular \(\|P_i\|_\infty\le
M^{O(1)}\). Integer tuples act without changing the projection, on
the lattice side of the product law
\[
             (z*u)_i=z_i+u_i+R_i(z,u),
\]
with every monomial in \(R_i\) involving both arguments and having
weight at most \(w_i\). We write the action on the right. The polynomials have
rational coefficients, also clear by interpolation since products
of integer tuples are integer tuples. Thus acting by \(t\) times
the \(i\)-th coordinate vector, \(t\in\tlZ\), adds \(t\) to
coordinate \(i\), fixes all other coordinates of weight at most
\(w_i\), and changes higher ones by polynomials of the indicated
weights with \(t\) assigned weight \(w_i\). We use the polynomial
formulas on ambient real coordinates as well, invoking invariance
only at genuine lifts.

\paragraph{Digit calculation.}
Suppose \(P\) is a real sum of functions on at most \(j\) sites
each, \(j\ge1\). For any integer \(N\ge2\) we can find rational
additive statistics \(A,B_2,\ldots,B_j\) such that
\[
  \sup_x\|P(x)-A(x)B_2(x)\cdots B_j(x)\|_{\tlR/\tlZ}
        \le M^j/N,                                              \tag{J2}\label{eq:J2}
\]
with \(O_j(M^{j-1}\log N)\) bits per coefficient. List all
non-reference one-site indicators together with \(Z_0=1\) as
\(Z_0,\ldots,Z_{m-1}\), where \(m\le M\). For \(j=1\) round the
coefficients modulo one to multiples of \(1/N\). For \(j>1\)
use an ordered tensor expansion
\[
 P=\sum_{a,\beta} t_{a\beta} Z_a\prod_{l=2}^j Z_{\beta_l},
  \qquad E(\beta)=1+\sum_{l=2}^j\beta_l m^{l-2},
\]
using constant inputs for padding. The indices \(E(\beta)\) run
bijectively through \(1,\ldots,m^{j-1}\). Put
\(d_{a\beta}=\lfloor N(t_{a\beta}-\lfloor t_{a\beta}\rfloor)\rfloor\)
and set
\[
 A=\sum_a Z_a\sum_\beta d_{a\beta}N^{E(\beta)-1},\qquad
 B_l=\sum_{r=0}^{m-1}Z_r N^{-(r m^{l-2}+1_{\{l=2\}})} .
\]
At the ordered entry \((a,\beta)\), terms with larger digit index
are integers, the matching term gives \(d_{a\beta}/N\), and
all smaller indices give a nonnegative tail less than \(1/N\).
Since the \(Z_r\) are integer-valued and bounded by one, \hyperref[eq:J2]{(J2)}
follows. The largest power of \(N\) needed is at most \(m^{j-1}\).

If in addition \(\|P\|_\infty\le M^{O(1)}\), take an integer
\(D>4(1+\|P\|_\infty)\) of size \(M^{O(1)}\). Applying \hyperref[eq:J2]{(J2)} to
\(P/D\) and using its range inside \((-1/4,1/4)\), we obtain
a \emph{real} approximation
\[
                         D\tlc{A B_2\cdots B_j}                  \tag{J3}\label{eq:J3}
\]
to error \(M^{-C}\) for any fixed \(C>0\) with \(N=M^{O_C(1)}\).
For \(j=1\) and bounded reference coefficients we can instead just
round the additive input in the real line to this precision, with
\(O_C(\log M)\) bits per coefficient and no fractional part.

\subsection{Reducing the lower coordinates}

Throughout, all counts of terms and operations are bounded in
terms of the fixed data, independently of \(M,\pi\).
For \(w_i\le k\) start with real approximations to \(P_i\) of
accuracy \(M^{-C}\) as above, using ordinary rounding at weight one
and \hyperref[eq:J3]{(J3)} at higher weights. For \(w_i>k\) keep \(P_i\) exactly,
temporarily allowing it as an ordinary polynomial input of weight
\(w_i\). We will eliminate these inputs at the end.

In increasing order of weights, reduce each coordinate \(i\) with
\(w_i<d\). Write its current approximate value as a sum of
monomials \(\sum_l W_l\), by distributing products. At this stage
we temporarily allow shifted fractional parts \(\tlc{W+b}\) with
\(b\in[0,1]\cap\tlQ\) when \(\tlw(W)>k\).
Act by the integer in coordinate \(i\) given by
\[
 t_i=-\sum_l\tlf{W_l+b_l},\qquad
    b_l=0\quad\text{if }\tlw(W_l)\le k .                          \tag{J4}\label{eq:J4}
\]
The resulting value is \(\sum_l(\tlc{W_l+b_l}-b_l)\).
Reducing the terms separately suffices to bound this coordinate.
In every other updated coordinate expand each integer part as
\(W_l+b_l-\tlc{W_l+b_l}\). The product law preserves the weight
bounds, since \(t_i\) has weight at most \(w_i\) after expansion.
The coordinates of weight \(d\) have the form \(P_i\) plus
increments in lower coordinates. Every operation count up to this
point, including the number of shifted fractional parts introduced,
is bounded solely in terms of the fixed presentation. Indeed there
is a fixed finite list of polynomial substitutions, each with a
bounded number of monomials, starting with one monomial per input.

\paragraph{Discontinuities.}
At each shifted fractional part choose \(b_l\) independently and
uniformly in \(\{0,1/q,\ldots,(q-1)/q\}\), with \(q\ge2/\rho\)
for a fixed \(0<\rho<1/4\). Given all earlier choices, for each
fixed word \(x\) we have
\[
       \Pr_{b_l}\{\operatorname{dist}(W_l(x)+b_l,
                           1/2+\tlZ)<\rho\}\le 3\rho ,
\]
since \(W_l(x)\) is already determined. Use the same shift in
all copies of the same reduction. For each assignment of shifts
let \(E\) be the set of words for which every shifted argument
avoids its discontinuity by at least \(\rho\). For each fixed
\(x\) the probability of \(x\notin E\) is at most \(3H\rho\),
with \(H\) the fixed bound for the number of shifts.
No regularity is imposed on the unshifted fractional parts.

For each word apply to its \emph{true} lift the same integers \(t_i\)
computed on the approximations. The result still projects to
\(\pi(x)\). It is within \(M^{C_0-C}\) of the approximate output
in each coordinate, for a fixed \(C_0\) independent of \(C\).
Indeed after the initial approximations, treating \hyperref[eq:J3]{(J3)} as a single
input, all monomials and shifts are bounded in magnitude by
\(M^{O(1)}\), by induction using only arithmetic and bounded
fractional parts. For fixed \(t_i\) the composed action is a fixed
polynomial formula in the initial inputs and the \(t_i\), so its
Lipschitz bound on this range is \(M^{O(1)}\).
In particular the true lower coordinates lie in a fixed compact
box intersected with their coordinate domains if \(C\ge C_0+1\).
There is no continuity claim for the choices in \hyperref[eq:J4]{(J4)}.

\paragraph{A finite Fourier approximation.}
On this lower box the projection followed by \(F\) is a continuous
function of the lower coordinates and the top coordinates modulo
one. Indeed translations by integer tuples supported at weight
\(d\) preserve the projection and act there by ordinary addition.
The top quotient is a product of circles.
By the Stone--Weierstrass theorem~\cite[Chapter~7]{Rud} a finite linear combination of
\[
       e\left(\sum_{w_i<d}a_i z_i+\sum_{w_i=d}m_i z_i\right),
          \qquad a_i\in\tlQ,\quad m_i\in\tlZ,
\]
approximates the continuous function to error at most \(\epsilon/12\)
on this fixed compact set. These characters separate points and their
span is a self-adjoint unital algebra. Their coefficients can be taken
complex rational by approximation. Use the approximate output in
these terms, taking \(C\) large enough to incur at most
\(\epsilon/12\) further error. All the choices of frequencies and
bounds here can be made before choosing the input approximations.
We now have a bounded linear combination of phases of monomial sums
of weight at most \(d\), with the temporary inputs and shifts.

\subsection{Removing fractional parts above the weight cutoff}

We perform the next approximation uniformly on \(E\).
In a monomial containing a fractional part of weight greater than
\(k\), the outermost such occurrence gives the form
\(M_0\tlc{W+b}\). Indeed two disjoint such occurrences would have
total weight at least \(2k+2>d\), and no smaller-weight fractional
part can enclose one. In particular \(M_0\) has weight at most \(k\)
and contains neither shifted fractional parts nor ordinary inputs
of weight greater than \(k\).

Put \(u=\tlc{M_0}\), \(v=\tlc{W+b}\). Then
\[
       e(M_0 v)=e((M_0-u)(W+b))\,e(uv).                          \tag{J5}\label{eq:J5}
\]
For \(u\in[-1/2,1/2]\), \(v\in[-1/2+\rho,1/2-\rho]\), approximate
\(e(uv)\) to any prescribed uniform tolerance by a finite linear
combination of \(e(a u+m v)\), \(a\in\tlQ,\ m\in\tlZ\).
The same separation argument applies since these \(v\)'s form
a compact subinterval of length less than one. We can replace
\(m v\) by \(m(W+b)\) in the exponent. If \(M_0\) is uniformly
bounded we may instead approximate \(e(M_0v)\) directly in the
real variable \(M_0\) and the circular variable \(v\), without
introducing \(\tlc{M_0}\).

After \hyperref[eq:J5]{(J5)}, expand products in the new exponents. All new monomials
have weight at most \(d\), and each has strictly fewer high-weight
fractional parts than the original monomial. Any new low-weight
fractional part was applied to a single monomial. The occurrences
still to be treated are unchanged subexpressions and so satisfy the
same avoidance condition on \(E\). By induction the approximation
can be made to arbitrary uniform precision there with bounded
complexity, coefficient sum and rational frequencies. Explicitly,
for a given tolerance first choose the finite approximation of the
bounded factor to half that tolerance. Approximate the phases in
the resulting linear combination to the remaining half divided
by one plus the sum of absolute coefficients. For a phase of a
sum use the product of the individual phase approximations, taking
each error sufficiently small in terms of their number. This
induction is on the maximum number of high-weight fractional parts
in a single monomial. Apply it to achieve at most \(\epsilon/12\)
additional total error.

For \(d=2,3\) reductions of weight one in \hyperref[eq:J4]{(J4)} are applied to
additive inputs. For \(d=3\), the weight-two coordinates before
their reductions comprise the ordinary weight-two inputs and
products of two formal weight-one factors, since the increments
involve both arguments. Keep each additive input, including its
constant term, intact when distributing products. Thus no further
low-weight reductions occur in \hyperref[eq:J4]{(J4)}. In \hyperref[eq:J5]{(J5)} the multiplier \(M_0\)
in this case is a bounded constant, an additive input times a
constant, or a bounded constant times a fractional part of an
additive input. All these constants are bounded independently of
\(M\), since \hyperref[eq:J3]{(J3)} was never used and the remaining constants come
from the fixed formulas, shifts and finite Fourier approximations.
Use the bounded-variable version for the third case. Consequently
every nonconstant fractional part still has an additive argument.

\subsection{Removing the remaining ordinary inputs and counting digits}

Any ordinary input \(P_i\) of weight greater than \(k\) now occurs
outside every fractional part. In each monomial containing such an
input, expand every other fractional part using
\(\tlc{U}=U-\tlf{U}\), recursively on the first term and leaving
the integer factor in the second term intact. The result is a sum
of terms
\[
                      P(x)\prod_{a=1}^{r}\tlf{U_a(x)} ,
\]
where \(P\) is an ordinary sum of functions of at most \(j\) sites
each, \(j\ge1\), and the integer factors have total weight \(w\)
with \(j+w\le d\). This uses that products of ordinary functions
on at most \(j_1,j_2\) sites depend on at most \(j_1+j_2\) sites.
All \(U_a\) are low-weight bracket monomials with rational inputs.

The product of integer factors has magnitude at most
\[
                      2^{O(M^{\max(w-1,0)}\log M)} .
\]
To see this, every large digit input introduced by \hyperref[eq:J3]{(J3)} for a
weight \(h\) occurs within the complete block \(A B_2\cdots B_h\)
in any \(U_a\) containing it. The only operations on that block
before the present expansion used the entire expression \hyperref[eq:J3]{(J3)}.
Thus \(h\le w\) for such an occurrence. Its individual coefficients
have \(O(M^{h-1}\log M)\) bits. All other constants and coefficients
there have \(O(\log M)\) bits. Boundedly many products, fractional
parts and factors, with at most \(M\) summands in any additive
statistic, give the assertion.

Apply \hyperref[eq:J2]{(J2)} to \(P\) with \(\log N=O(M^{\max(w-1,0)}\log M)\),
taking the implied constant large enough that the error modulo
one remains as small as desired after multiplying by the integer
factors. This works because those factors preserve congruence
modulo one. The bit bound for each new coefficient is
\[
       O(M^{j-1+\max(w-1,0)}\log M)=O(M^{d-1}\log M).
\]
Finally replace \(\tlf{U_a}\) by \(U_a-\tlc{U_a}\) and distribute
products again. This only restores low-weight fractional parts
already present. The resulting sum \(T\) of phases with coefficients
has the stated form, with uniformly bounded coefficient sum and
at most \(\epsilon/12\) further error. On \(E\) its total error
against \(F\circ\pi\) is at most \(\epsilon/3\).

\paragraph{Controlling the exceptional set.}
The coefficient sum can grow as \(\rho\) decreases, so a separate
bound off \(E\) is useful. Put \(R=1+\|F\|_\infty\), and choose
\(\rho\) initially so small that \(3H\rho(2R+1)\le\epsilon/2\).
On the disk of radius \(R\) plus the bound for the coefficient sum
of \(T\), approximate
\(z\mapsto z/\max(1,|z|/R)\) uniformly by a polynomial in
\(z,\bar z\) to error \(\epsilon/6\), again by Stone--Weierstrass.
This operation on \(T\) preserves the required class, since products
of phases add exponents and conjugation negates them. It keeps the
error on \(E\) below \(\epsilon/2\) and gives a bound \(2R+1\)
on the error everywhere. Now average these approximations over
all \(q^H\) assignments of shifts, padding unused choices as
needed. For each word \(x\) the error is at most
\(\epsilon/2+3H\rho(2R+1)\), by the preceding probability bound.
All counts are still bounded in terms of the fixed data. This
proves \hyperref[eq:J1]{(J1)}.\finish

\endgroup
\begingroup
\newcommand{\rqA}{\mathcal A}
\newcommand{\rqC}[1]{\{#1\}_{\rm c}}
\subsection{An elementary bound for the bracket conversion}

We use the metrics and notation of Section~\ref{sec:geometry}, including
\(T_d^0,\Phi_T,\rqA_d\), rounding all upper bounds up to integers. For a 1-bounded observable \(F\) of
Lipschitz constant \(L\), with \(0<\epsilon<1\), set
\[
 \begin{split}
 T&=T_d^0+b+H+L+\epsilon^{-1},\qquad K=\rqA_d(T),\qquad
 U=\rqA_d(10K),\\
 V&=2^{U^{100(d+2)}},\qquad B=2^{V^{10}} .
 \end{split}
\]
Then \hyperref[eq:J1]{(J1)} holds with this \(B\), including its bit estimate. Thus
for fixed \(d\) the conversion costs at most a double exponential
of a polynomial in the displayed data. We give details because
a recursive approximation applied separately to many terms could
obscure the dependence.

\paragraph{Parallel reductions.}
In \hyperref[eq:J4]{(J4)} act on all coordinates of one weight simultaneously,
by the lattice vector with the indicated integer entries and
all other entries zero. This has the same required effect on
the current weight by \hyperref[eq:M1]{(M1)}. Expand the updates to higher weights
by \hyperref[eq:M1]{(M1)} for this vector. Every newly enclosed shifted fractional
part has been built from coordinates of strictly smaller weight
or from the current ordinary input. Along a nested chain of
shifted fractional parts, the weights at which they were introduced
therefore strictly increase. In particular there are at most \(d\)
of them in any monomial, since disjoint occurrences would have
combined weight greater than \(d\).

Starting with the low inputs of \hyperref[eq:J3]{(J3)} treated as single symbols,
the total number of operations, monomials and shifts in these
expansions is at most \(K\). The same bound applies to products
of the fixed scalar factors within a monomial, excluding the
input blocks of \hyperref[eq:J3]{(J3)} and treating all shifts as bounded by one.
To check this, if the current bound is \(r\ge T\), replacing each
integer part by its three terms costs a factor at most three
in the number of terms. A product in \hyperref[eq:M1]{(M1)} has at most \(d\)
factors chosen from these lists. There are at most \((2b+1)^d\)
products per coordinate, and each fixed coefficient has modulus
at most \(H\). The resulting bounds on expanded size and on
products of fixed coefficients are both at most \(\Phi_T(r)\).
This takes at most \(d\) updates.

Here \(M=2+\sum_i|\Sigma_i|\), as in \hyperref[eq:J1]{(J1)}. Approximate all
low inputs in the real line to precision \(M^{-C}\) with
\(C=U^3\), using \hyperref[eq:J3]{(J3)} only at weights at least two.
All initial input blocks have size at most \(2M^d\), and \hyperref[eq:J3]{(J3)}
can use a scaling integer at most \(10M^d\). Through the reductions,
all monomial values, chosen integers, and derivatives of the
composed lattice action with integers held fixed are bounded
by \(M^K\). Indeed a bound \(M^r\) for these quantities passes
to \(M^{\Phi_T(r)}\) by the same product count and the product
rule, with each fractional part bounded by one. For the derivatives
use the polynomial action on the whole segment between the input
blocks, keeping the same chosen integers. This requires at most
\(2d+2\) updates including the initial bounds. The discrepancy of
the true and approximate reduced outputs is at most \(M^{K-C}\),
including the sup operator norm in the derivative bound. The
lower coordinates of both outputs lie in \([-4K,4K]\), because
their approximate values are sums of bounded terms after reduction.
Choose the margin \(\rho=\epsilon/(1000K)\) for the random shifts
and \(q=\lceil2/\rho\rceil\). Their number of assignments is at most
\(q^K\le 2^{K^5}\), and the failure probability at any given
word is at most \(3K\rho\).

\paragraph{Uniform Fourier estimates.}
A 1-bounded \(L'\)-Lipschitz function on a product of \(m\)
unit circles with the maximum distance has a 1-bounded Fourier
polynomial approximation of uniform error at most \(\theta\),
with frequencies bounded by
\[
 N=\left\lceil(1+10mL'/\theta)^2\right\rceil .
\]
Use convolution with product Fej\'er kernels~\cite{SS} of order \(N\).
Indeed the one-dimensional kernel is bounded by
\(1/(4N\|t\|_{\mathbb T}^2)\) away from zero, so its first
absolute moment is at most \(2/\sqrt N\) by splitting at
\(1/\sqrt N\). The polynomial has Lipschitz constant at most
\(L'\), at most \((2N+1)^m\) terms and coefficients bounded
by one.

On the above lower box times the top torus, the lift of \(F\)
has Lipschitz constant at most \(LU\), by the geometric bounds
applied on radius \(4K+2\) and by top periodicity. Reflect each
lower variable across the endpoints to a circle of period
\(16K\). On unit circles the Lipschitz bound becomes \(16KLU\).
Take \(\theta=\epsilon/12\). The resulting Fourier combination
has at most \(S_0=2^{U^2}\) terms with frequencies bounded by
\(U^{10}\), of denominator dividing \(16K\).
Changing to the approximate output costs at most \(\epsilon/12\)
further by its Lipschitz bound and \(M^{K-C}\). Each exponent is
now a sum of at most \(bK\) monomials, with shifted fractional
parts as in \hyperref[eq:J5]{(J5)}.

\paragraph{Eliminating fractional parts of large weight.}
Use at most \(d\) rounds. In each round, in every monomial that
still has such a part, apply \hyperref[eq:J5]{(J5)} to the outermost one. The
bounded function to be approximated there is \(e(uv)\) for real
\(|u|\le 1/2\) and circular \(v\) away from its cut by \(\rho\).
For the variant with a bounded multiplier at \(d=3\) we may use
\(|u|\le U^{20}\), by the fixed scalar and initial frequency
bounds. At this degree the only high reductions have weight two,
so no later round at degree three needs a larger interval.
For simplicity take \(|u|\le U^{20}\) in both cases. Reflect
the real variable with period \(4U^{20}\) and interpolate linearly
in the circular gap of length \(2\rho\). This gives a 1-bounded
extension of Lipschitz constant at most \(100U^{20}/\rho\)
in unit circle coordinates.

Suppose the current number of phases and the sum of their absolute
coefficients are each at most \(S_i\). Each phase involves at
most \(7^d bK\le U\) monomials. Indeed after choosing one
frequency from the approximation in \hyperref[eq:J5]{(J5)} the new exponent is
\[
 (M_0-u)(W+b')+a u+m(W+b'),
\]
where \(b'\) is the shift. This gives at most seven monomials,
each with fewer high fractional parts. In the variant with a bounded multiplier
 the first product is absent. Apply the Fourier estimate
for the bounded factor with
\(\theta=\epsilon/(100(d+1)US_i)\). There are at most
\((US_i)^{200}\) frequency choices for each monomial.
On the set of words avoiding every cut, each replacement has
modulus at most one before distributing the product, so telescoping
costs at most \(US_i\theta\) for the round. All the remaining
shifted subexpressions are unchanged. The total cost through
all rounds is at most \(\epsilon/12\). Distribute the products
within each phase in parallel. The bounds
\[
 S_{i+1}=(US_i)^{1000U},\qquad
 \log_2 S_d\le U^{2d+4}
\]
follow by counting terms and using that each new Fourier
coefficient has modulus at most one. Each fixed rational frequency
introduced by these operations uses at most \(U^{2d+6}\) bits
per numerator and denominator. As in \hyperref[eq:J5]{(J5)}, at degree three a
fractional part of a bounded multiple of an already reduced
additive input is avoided by the variant with a bounded multiplier.

\paragraph{Digits.}
For clarity we record the dependence in the last use of \hyperref[eq:J2]{(J2)}.
Each low input of weight \(h\) used in \hyperref[eq:J3]{(J3)} needs at most
\(U^{10}M^{h-1}\log_2 M\) bits per rational coefficient, directly
from \hyperref[eq:J2]{(J2)} with precision \(M^{-C}/(10M^d)\). At weight one
use ordinary rounding. The syntax of each current exponent
has size at most \(U^2\) before opening the remaining low
fractional parts. Indeed one step of \hyperref[eq:J5]{(J5)} copies the old
monomial at most ten times and adds at most twenty symbols.
The same bound allows the initial expansions of the complete
input blocks. Opening the low parts as in the proof of \hyperref[eq:J1]{(J1)}
gives at most \(2^{U^3}\) summands per phase. In a summand
\(P\prod_a\lfloor U_a\rceil\) of ordinary degree bound \(j\)
and total integer-factor weight \(w\), the product of integers
has modulus bounded by
\[
  2^{U^{5d+50} M^{\max(w-1,0)}\log_2 M}.
\]
Indeed each digit block inside a retained integer factor occurs
in full and has weight \(h\le w\). All the remaining coefficients
there have at most \(U^{2d+10}\log_2 M\) bits, including the
scaling integers. Take logarithms of absolute sizes bounded below
by one, using a loss of \(\log_2 M\) for summing an additive input
and at most one for rounding. Summing these bounds over at most
\(U^2\) symbols gives the displayed estimate.

For the new digit calculation take the base to be a power of
two with
\[
 \log_2 N=\left\lceil U^{5d+55}
      M^{\max(w-1,0)}\log_2 M\right\rceil .
\]
This absorbs the product of integer factors, the factor \(M^j\)
in \hyperref[eq:J2]{(J2)}, the number of summands per phase, and \(12\cdot 2\pi
S_d/\epsilon\), so that this step costs at most \(\epsilon/12\)
in total. Since \(j+w\le d\), the new bit bound is at most
\(U^{6d+60}M^{d-1}\log_2 M\). Restoring the floors by subtraction
and distributing uses at most a further \(2^{U^3}\) factor in
syntax size. Thus the resulting combination \(T'\) has term
count, absolute coefficient sum, phase complexity and multiplier
of the bit bound each at most \(V\). On words avoiding the cuts
its error is at most \(\epsilon/3\).

\paragraph{Clipping and averaging.}
On \([-V,V]^2\) approximate the nearest-point projection to
the disk of radius two by its tensor Bernstein polynomial~\cite{Lor} of
order \(Q=\lceil 10^4 V^2/\epsilon^2\rceil\le V^6\) in each
variable. The projection is 1-Lipschitz. The variance bound
for each rescaled binomial variable is \(V^2/Q\), so the uniform
error is at most \(\sqrt{2}V/\sqrt Q\le\epsilon/6\).
Upon substitution of \(T'\), each affine Bernstein factor
\((V\pm\Re T')/(2V)\) or \((V\pm\Im T')/(2V)\) uses at most
\(2V+1\) phases of absolute coefficient sum at most one.
Consequently there are at most \((Q+1)^2(2V+1)^{2Q}\) terms,
with absolute coefficient sum at most \(2^{2Q+1}\). Products
add exponents without changing the individual input bit bounds.
The phase complexity increases by at most a factor \(4Q\).
The error is at most \(\epsilon/2\) on good words and at most
five on every word. Averaging over at most \(q^K\) assignments
gives error at most \(\epsilon/2+15K\rho\le\epsilon\) for each
word and all the stated bounds with \(B=2^{V^{10}}\).

\endgroup
\section{From random restrictions to the global inverse theorem}
\label{sec:mainproof}

Return to \hyperref[eq:R4]{(R4)}, take \(s=k-1\), and set
\(\eta=\eps^{2^s}/2\). We work separately on every fiber
where the test is at least \(\eta\). Denote its product law by
$\nu_*$. Write a restriction as $(M,z)$, where $M$ is the set of free coordinates and $z$
specifies the remaining letters. Under a random restriction of rate $u$, each coordinate
belongs to $M$ independently with probability $u$, and the remaining letters are sampled
independently from their marginal distributions.

\subsection{One phase for a family of restrictions}
For $s\ge2$ use Theorem~\ref{thm:B} and apply \hyperref[eq:J1]{(J1)} with error
\(\lambda/2\). Let \(K\ge1\) bound both the number of terms
and the sum of absolute coefficients. Each of the restrictions
from Theorem~\ref{thm:B} has a term in the expansion such that, after including
the phase of its coefficient, the real correlation on that
restriction is at least \(\lambda/(2K)\). Otherwise the real
correlation with the expansion would be less than \(\lambda/2\).
One term works on a family of mass at least \(a/K\).
We have obtained a single phase \(P=e(B)\), with the required
weight, fractional parts and complexity, and numbers
\(b=\lambda/(2K)\), \(q=a/K\), with
\[
  \Pr_{M,z}[(M,z)\in\mathcal A]\ge q,\qquad
  \mathcal A=\{(M,z):\Re\E_{x_M}
         f(x_M,z)\overline{P(x_M,z)}\ge b\}.
                                                            \tag{W1}\label{eq:W1}
\]
For \(s=1\), take \(u=p\) in \hyperref[eq:R4]{(R4)}. The average squared modulus of the conditional mean is
the test in \hyperref[eq:R4]{(R4)} and hence is at least \(\eta\). On a family of
probability at least \(\eta/2\) the conditional mean has absolute value
at least \(\sqrt{\eta/2}\). Use one of \(1,-1,i,-i\) for which
\hyperref[eq:W1]{(W1)} holds with \(q=\eta/8,\ b=\sqrt{\eta}/2\).
We transfer this constant rotation to \(L\) at the end.

\subsection{Projection onto low degrees}
In their work on restricted three-term progressions, Bhangale, Khot and Minzer
\cite[Lemma~2.5]{AP} deduce bias on random restrictions from a lower bound on
the low-degree Fourier mass. Section~5 of~\cite{Iva} uses this implication
to exclude low-degree multipliers in the five-atom example. Here we use the same
calculation in the reverse direction. Once $P$
is fixed, \hyperref[eq:W1]{(W1)} gives bias on a family of restrictions. Averaging the indicators
of that family recovers a low-degree multiplier after truncation.

\begin{lem}[Projection from a family of restrictions]\label{lem:project}
Suppose \hyperref[eq:W1]{(W1)} holds for a rate $u>0$. There is a real function $L$ of $L^2$ norm at most one such that
\[
 \Re\E f\overline{LP}\ge b\sqrt q/2,\qquad
 \deg L\le\left\lceil u^{-1}\log\frac{4}{b^2q}\right\rceil .
\]
\end{lem}
\begin{proof}
Let $p=\Pr(\mathcal A)\ge q$. For a mask $M$ define $R_M(x)=1_{\mathcal A}(M,x_{-M})$ and set $W(x)=\E_M R_M(x)$.
Averaging on free sites gives $\Re\E f\overline P W\ge bp$ and $\|W\|_2^2\le p$. In the orthogonal product expansion the
component $(R_M)_S$ vanishes unless $M\cap S=\varnothing$. Thus
\[
 \|W_S\|_2^2\le(1-u)^{|S|}\E_M\|(R_M)_S\|_2^2,\qquad
 \|W_{>D}\|_2^2\le e^{-uD}p.
\]
At the displayed cutoff $D$ the lost correlation is at most $b\sqrt{pq}/2\le bp/2$. Take $L=W_{\le D}/\sqrt p$.
\end{proof}

\paragraph{Proof of Theorem~\ref{thm:C}.}
Apply Lemma~\ref{lem:project} on each fiber selected in \hyperref[eq:R4]{(R4)}.
Choose $b,q$ uniformly over these fibers and let $u_*>0$ be a common lower
bound on their restriction rates. On the other fibers set both the multiplier
and the bracket polynomial equal to zero. Since the selected fibers have
total mass at least $\eta$, averaging gives \hyperref[eq:firstmain]{(2)} with
\[
 c=\frac{\eta b\sqrt q}{2},\qquad
 D=\left\lceil u_*^{-1}\log\frac{4}{b^2q}\right\rceil .
\]
For $k=2$ absorb the constant phase into the multiplier and take $B=0$.

This gives the asserted form of the global witness. Section~\ref{sec:height}
checks the explicit height in \hyperref[eq:height]{(3)} after counting the
cost of Theorem~\ref{thm:B}.

% --------------------------------------------------------------------
% Part III
% --------------------------------------------------------------------
\paperpart{pt:local}{The local inverse theorem for random boxes}{%
We prove Theorem~\ref{thm:B}. The main difficulty is to construct a
single map on the entire product space before any coordinates are frozen.
Section~\ref{sec:coordinates} gives the definitions and geometric estimates
used throughout this part.}

\section{Outline of the local inverse theorem}\label{sec:structure}
\paragraph{Choosing a scale.}
If $\mathcal R_s(f;p)$ is large, it remains large when we decrease $p$.
At one scale, the joint distributions of a discretized function
on all cubes up to a prescribed dimension are nearly invariant
under identifying, reversing or fixing directions, provided
no input direction disappears. This is \hyperref[eq:X4]{(X4)}.

\paragraph{The inverse theorem for finite distributions.}
Theorem~\ref{thm:FI} applies to any finite family of approximately consistent
cube distributions. At order two we use a covariance matrix and nearly
commuting shifts. At higher orders we study the tensor obtained by
averaging the alternating product over parallel faces. Conditioning on lower-order
data makes the remaining vertex variables approximately independent
on each face. Near invariance between two faces forces rank-one
terms with phase factors. Comparing two faces with a common
vertex gives approximately commuting operators on the space associated
with that vertex. We use their approximate common eigenvectors to obtain
a phase whose alternating product is predicted by lower-order data.

\paragraph{Integration of the approximate derivative.}
For the new phase to define a higher-order model, its predicted
derivative must be made into a cocycle. This requires more than
matching single-vertex laws. In \hyperref[eq:JA1]{(JA1)} we keep old axes and
fill new ones by Haar sampling. For these comparisons we reduce
the layer of largest weight by Fourier expansion, using only
a fixed cutoff chosen at the input scale. The correction \hyperref[eq:CC2]{(CC2)}
and the empirical correction in Section~\ref{sec:empirical-lift}
have errors controlled independently of presentation size. The
controlled extension in Section~\ref{sec:quantfree} uses a
qualitative free splitting theorem, but no estimate on that
splitting. These facts allow the model size to be chosen before
the precision required of the models used in its construction.

\paragraph{Transfer to the product space.}
A phase found on a random restriction may depend on the frozen letters. This issue already occurs for
linear functions on the Boolean cube~\cite{III} and for product functions~\cite[Theorem~9]{VI}.
Here the approximation \hyperref[eq:X5]{(X5)} is transferred to words by giving each nonzero vertex its
own auxiliary directions inside a block where it does not use the original word. The correction in
\hyperref[eq:N6]{(N6)}--\hyperref[eq:N7]{(N7)} gives a single map that works on many restrictions.
Section~\ref{sec:global-nilspace} proves the transfer estimates
\hyperref[eq:X4]{(X4)} and \hyperref[eq:X6]{(X6)}--\hyperref[eq:X8]{(X8)} for the presentations
\hyperref[eq:M1]{(M1)}.

\paragraph{Order of the proofs.}
We first prove the stability and correction results needed to obtain a
single map. We then establish the inverse theorem for finite cube distributions
and apply it to product spaces. The Gowers inverse theorem in
Section~\ref{cor:gowers} follows directly from the finite result.

\begingroup
\newcommand{\swE}{\mathbb E}
\newcommand{\swT}{\mathbb T}
\newcommand{\swP}{\mathcal P}
\newcommand{\swR}{\mathcal R}
\newcommand{\swX}{\mathcal X}
\newcommand{\swC}{\mathcal C}
\newcommand{\swV}{\operatorname{Var}}
\newcommand{\swe}{\mathrm e}
\section{Stability of the random box test}

\label{sec:stability}
Here is a dimension-free inverse theorem in the near-maximum regime.
We will use only scalar stability. The vector form gives constants
independent of the number of components for a truncated metric.

Let \(\swX=\prod_{i=1}^n\Sigma_i\) have a product probability law.
Assume all positive one-site masses are at least \(\alpha>0\) and
work on the support. Fix an integer \(s\ge1\) and \(0<p\le 1/s\).
Assign each site independently to one of \(s\) directions, each with
probability \(p\), or to the frozen set with probability \(1-sp\).
At a site assigned to direction \(i\), draw two independent letters
and use the \(\omega_i\)-th letter at vertex \(x_\omega\),
\(\omega\in\{0,1\}^s\), numbering the letters from zero. At a frozen
site use one common letter. Different sites are independent. Write
\[
 \swR_s(f;p)=\swE\prod_{\omega}\swC^{|\omega|}f(x_\omega),
 \qquad
 D_s\phi=\sum_\omega(-1)^{|\omega|}\phi(x_\omega),
\]
where \(\swC\) denotes complex conjugation. Put
\(\swT=\mathbb R/\mathbb Z\), \(\swe(t)=\exp(2\pi i t)\) and let
\(\swP_j(\swT^m)\) consist of all sums of \(\swT^m\)-valued functions
depending on at most \(j\) sites each, including constants. Each
\(Q\in\swP_{s-1}\) satisfies \(D_s Q=0\) because every summand misses
at least one direction.

\paragraph{Two directions and the product test.}
For $s=2$ and $p=1/2$, a random subset of sites is swapped between two
independent words. The two words and their two recombinations are the four
vertices. On a uniform product space, for $f=(-1)^g$ with $g$ Boolean,
the diamond test accepts with probability $(1+\swR_2(f;1/2))/2$.
Dinur and Golubev~\cite{DG} introduced this test. Westover, Yu and Zheng~\cite{WYZ}
analyzed it when the acceptance probability is close to one. Bhangale et al.
\cite[Theorem~4]{VI} proved an inverse theorem for acceptance probability at
least $1/2+\varepsilon$.

For $|f|=1$ and product law $\mu$, $\swR_2(f;1/2)$ is also the acceptance
probability of the quantum product test on the unit vector with entries
$\sqrt{\mu(x)}f(x)$. Indeed, on two copies expand the projector
$2^{-n}\prod_i(\mathrm{Id}+\mathrm{SWAP}_i)$ over subsets of sites and use
invariance of the product weights under each swap. For the product test
and its analysis see~\cite{HM,SW,BGJW}.

\begin{thm}[Stability of the box test]\label{thm:stab}
There are finite \(K_s,K_s^{\rm v}\) depending only on \(s,p,\alpha\)
such that for every \(|f|\le1\),
\[
 \inf_{Q\in\swP_{s-1}(\swT)}
       \|f-\swe(Q)\|_2^2\le(2+8K_s)(1-\Re\swR_s(f;p)).
\]
For \(s=3\) the approximating phase is an ordinary product of factors
on at most two sites. In particular a sufficiently high test value
requires no exceptional set or fractional parts in this conclusion.

For the vector form put
\(\|v\|_{\swT^m}^2=\sum_j\operatorname{dist}(v_j,\mathbb Z)^2\)
and \(d_R(v)=\min(1,\|v\|_{\swT^m}/R)\). For every \(R>0\), \(m\ge1\)
and every map \(\phi:\swX\to\swT^m\),
\[
 \inf_{Q\in\swP_{s-1}(\swT^m)}
 \swE d_R(\phi-Q)^2
 \le K_s^{\rm v}\swE d_R(D_s\phi)^2.
\]
For example, if \(\Pr(\|D_s\phi\|_{\swT^m}>C)\le1/(16K_s^{\rm v})\)
for \(C>0\), choose \(R=4\sqrt{K_s^{\rm v}}\,C\). Some \(Q\) then
satisfies \(\|\phi-Q\|_{\swT^m}\le R\) on at least \(7/8\) of the space.
For \(s=2\), \(Q\) is a sum of one-site maps. All constants are
independent of the number of target coordinates.
\end{thm}

\subsection{From local to global stability}
We treat either the scalar distance \(d(t)=|1-\swe(t)|\) or
\(d=d_R\). Both give translation-invariant metrics.
For each order \(j\le s\), using the same \(p\), set
\[
 T_j(\phi)=\swE d(D_j\phi)^2,\qquad
 \delta_j(\phi)=\min_{Q\in\swP_{j-1}}\swE d(\phi-Q)^2.
\]
The minima exist by compactness. All these quantities are defined also
on subproducts. We will use comparison factor \(M=1\) in the scalar
case and \(M=11\) in the vector case.

\paragraph{Two comparisons.}
Write \(\phi_z\) for a restriction obtained by fixing any given
set of sites to independently sampled letters \(z\). Then
\[
 \swE_z T_j(\phi_z)\le M T_j(\phi).
 \tag{S1}\label{eq:S1}
\]
For \(j\ge2\), let \(A,B,C\) be any partition of the sites, allowing
empty parts. Draw \(a,a'\) independently on \(A\) and \(c\) on \(C\).
As a function on \(B\), let
\(\psi(b)=\phi(a,b,c)-\phi(a',b,c)\). Then
\[
                  \swE_{a,a',c} T_{j-1}(\psi)
                       \le M T_j(\phi)/p .                        \tag{S2}\label{eq:S2}
\]
To prove these in the scalar case, first fix all the direction sets.
Hold the \(j-1\) other directions fixed and vary one direction \(A\).
Conditional on their letter pairs, let \(H\) be the exponential of
the alternating sum over the \(j-1\) other directions, as a function
of the remaining letters. The test error averaged over those remaining
letters is twice the expected variance in \(A\) of \(H\), since it
compares two independent copies on \(A\). In the orthogonal
product expansion of \(H\) in one-site bases beginning with the
constant, this variance counts the squared coefficients whose supports
meet \(A\). Thus enlarging a direction into frozen sites can only
increase the error. Independently retaining each site of \(A\) with
probability \(p\) preserves at least \(p\) times the error in expectation.

For \hyperref[eq:S1]{(S1)} first freeze the prescribed sites, then add their random
directions. For \hyperref[eq:S2]{(S2)} start with \(A\) as one direction and the other
\(j-1\) directions sampled on \(B\). Thin \(A\) at rate \(p\).
The resulting partial assignment extends to the full random experiment
by assigning unused sites their remaining possible directions with the
conditional probabilities of the full experiment. This proves \hyperref[eq:S2]{(S2)}.

For vectors replace \(d_R(v)^2\) temporarily by
\[
 k_R(v)=1-\exp\left(-R^{-2}\sum_i\sin^2(\pi v_i)\right).
\]
It is an average of \(1-\Re\swe(\lambda\cdot v)\), with independent
integer \(\lambda_i\) given by sums of a Poisson number of independent
fair signs of mean count \(1/(2R^2)\). Indeed, conditioning on the number of signs and summing the exponential series
gives $\swE\swe(\lambda_i v_i)=\exp((\cos(2\pi v_i)-1)/(2R^2))$. The scalar argument therefore applies to
\(k_R\). Since
\((1-e^{-4})d_R^2\le k_R\le\pi^2d_R^2\), \hyperref[eq:S1]{(S1)}--\hyperref[eq:S2]{(S2)} hold as stated.

\paragraph{Inductive step.}
For \(j=1\), taking a random constant \(\phi(x')\) with \(x'\)
independent gives \(\delta_1\le(M/p)T_1\) by the thinning argument
above. For \(j\ge2\), suppose that \(\delta_{j-1}\le K T_{j-1}\)
holds on all subproducts, and that for some \(0<b\le1\), \(A_0\ge1\),
\[
       \delta_j\le b\quad\Longrightarrow\quad \delta_j\le A_0 T_j .
                                                               \tag{S3}\label{eq:S3}
\]
We claim the unrestricted inequality
\[
 \delta_j\le
 \max\left(A_0,\frac{256 M K}{p b},\frac{128 M A_0}{b}\right)T_j.
                                                               \tag{S4}\label{eq:S4}
\]

Let \(r_l=(\swE_z\delta_j(\phi_z))^{1/2}\), leaving the first \(l\)
sites free, and set \(\eta=MK T_j(\phi)/p\).
Then \(r_0=0,\ r_n=\sqrt{\delta_j(\phi)}\) and
\[
 r_l\le r_{l+1}\le r_l+\sqrt\eta,\qquad
 \swE_z\big(\sqrt{\delta_j(\phi_z)}-r_l\big)^2\le\eta.            \tag{S5}\label{eq:S5}
\]
The first inequality follows by restricting any approximant. To prove
the second, fix the sites after \(l+1\) and choose a reference letter
\(a'\) at site \(l+1\). Take an optimal degree-\((j-1)\) approximant
to this reference slice. On slice \(a\) add an optimal degree-\((j-2)\)
approximant to the difference of the two slices. This gives a
degree-\((j-1)\) approximant on the larger product because making
each correction depend on \(a\) costs at most one extra site. Average
also over \(a'\), use Minkowski and apply \hyperref[eq:S2]{(S2)} to the single site.
Finally, for independent restrictions \(z,z'\) of the same shape,
the two distances to \(\swP_{j-1}\) differ by at most
\(\sqrt{\delta_{j-1}(\phi_z-\phi_{z'})}\), by the triangle inequality
and invariance under addition of \(\swP_{j-2}\).
Taking the reverse triangle inequality in \(L^2(z')\), then averaging
over \(z\) and using \hyperref[eq:S2]{(S2)} for the entire fixed block, proves \hyperref[eq:S5]{(S5)}.

If \(\eta>b/64\), \hyperref[eq:S4]{(S4)} follows from \(\delta_j\le4\).
Otherwise, if \(r_n\ge\sqrt b/2\), take the first \(l\) with
\(r_l\ge\sqrt b/2\). By \hyperref[eq:S5]{(S5)}, \(r_l\le5\sqrt b/8\), and at least
\(3/4\) of restrictions at this level satisfy
\(\sqrt b/4\le\sqrt{\delta_j(\phi_z)}\le\sqrt b\).
Thus \(M T_j(\phi)\ge3b/(64A_0)\) by \hyperref[eq:S1]{(S1)} and \hyperref[eq:S3]{(S3)}, enough for \hyperref[eq:S4]{(S4)}.
If \(r_n<\sqrt b/2\) apply \hyperref[eq:S3]{(S3)} directly.

\subsection{Erasure estimates for pairs of vertices}
The following estimates use hypercontractivity on products. For the
Boolean inequality see Bonami~\cite{Bon} and Beckner~\cite{Beck}, and
for general finite spaces see Wolff~\cite{Wol}. We include the argument
to give the dependence on the erasure rate and the smallest atom.
\paragraph{Erasure and independent resampling.}
Let \(X\) have our product law and let \(U\) record each of its
letters or an erasure symbol, erasing independently with probabilities
at least \(b>0\). Set
\[
   L=\lceil\log_2(2/\alpha)\rceil,\qquad h=b/(100L),
    \qquad r'=2+h,\quad r=r'/(r'-1).
\]
For nonnegative \(g,f\) we claim
\[
   \|\mathbb E[g(X)\mid U]\|_{r'}\le\|g\|_r,
       \qquad \mathbb E g(X)f(U)\le\|g\|_r\|f\|_r.               \tag{A1}\label{eq:A1}
\]
These are equivalent by duality. It suffices to prove the first
on one site, since the second then iterates by conditioning on
all other site pairs. Normalize \(\mathbb E g^2=1\) and write
\(v=1-(\mathbb Eg)^2\). On \(0<x\le\alpha^{-1/2}\) we have
\[
        (x^{r'}-x^2)''\le10hL,\qquad
        (x^r-x^2)''\ge-10hL.
\]
Indeed \(x^h\le e^{hL/2}\le1+hL\) and
\(x^{r-2}\ge e^{-hL/2}\ge1-hL\).
Taylor expansion about \(\mathbb Eg\le1\) and continuity at
zero give
\(\mathbb E g^{r'}\le1+5hLv\) and
\(\mathbb E g^r\ge1-5hLv\).
If the erasure rate is \(t\ge b\), then
\[
 \mathbb E(\mathbb E[g\mid U])^{r'}
       =(1-t)\mathbb E g^{r'}+t(\mathbb E g)^{r'}
       \le1-(b-5hL)v .
\]
Raising this bound to \(2/r'\) gives at most \(1-bv/2\),
whereas \(\|g\|_r^2\ge1-10hLv\), by the tangent bounds at one.
This proves \hyperref[eq:A1]{(A1)}.

If \(Y\) is obtained by independently refreshing each letter of \(X\)
at rate at least \(b\), take \(U\) to erase the refreshed positions.
Then \(X,Y\) are conditionally independent copies given \(U\).
Cauchy--Schwarz and \hyperref[eq:A1]{(A1)} give
\[
        \mathbb E |g(X)f(Y)|\le\|g\|_r\|f\|_r.                  \tag{S6}\label{eq:S6}
\]

In the random box, any two distinct vertices have this refreshment
law with rate equal to \(p\) times the Hamming distance between the
two vertex labels. Use \(b=p\) and write \(q=r\in(1,2)\) for the
resulting exponent in what follows.

\subsection{Scalar stability}
We verify \hyperref[eq:S3]{(S3)} for order \(j\ge2\). Let \(m_0=2^j\), let
\(Q\) achieve \(\delta=\delta_j(\phi)\), and put
\(1+h=\swe(\phi-Q)\). Hence \(\|h\|_2^2=\delta\).
For every real \(v\) of ordinary product degree below \(j\), the phase
\(Q+tv\) modulo one belongs to \(\swP_{j-1}\) for all real \(t\).
Differentiating the squared distance at \(t=0\) gives
\(\swE v\,\Im h=0\).

The linear part of \(\swe(D_j\phi)-1\) in \(h,\bar h\) is
\(Z=\sum_{\omega}\swC^{|\omega|}h(x_\omega)\).
We have
\[
          \|Z\|_2^2\ge a\delta,\qquad a=2^j j!\,p^j .
\]
For fixed direction sets, expand the real and imaginary parts in
orthogonal product components indexed by supports. Different supports
are orthogonal even across vertices, as a site in their symmetric
difference has a centered factor on just one side. Two copies of the
same real component have expected product equal to its squared norm when all
letters on its support are shared, and zero when any of them is
independently sampled. Thus the unsigned sum for \(\Re h\) contributes
at least \(2^j\|\Re h\|_2^2\). For \(\Im h\) the signed sum cancels
if the support misses a direction, and contributes \(2^j\) times its
squared norm if it meets every direction. Each such support has size
at least \(j\) by optimality, hence hits every direction with probability
at least \(j!p^j\), by considering just \(j\) of its sites.

By \hyperref[eq:S6]{(S6)} and \(|h|\le2\), two distinct vertices satisfy
\[
 \|h(x_\omega)h(x_{\omega'})\|_2
       \le \|h\|_{2q}^2 \le 4^{1-1/q}\delta^{1/q}.
\]
Bound all other factors in a term of order at least two by \(2\).
The triangle inequality in the product expansion therefore gives
\[
       \sqrt{T_j(\phi)}\ge\sqrt{a\delta}-3^{m_0}\delta^{1/q}.
\]
Consequently \hyperref[eq:S3]{(S3)} holds for
\[
 b=\min\left(1,\left(\frac{\sqrt a}{2\cdot 3^{m_0}}\right)^{2q/(2-q)}\right),
 \qquad A_0=\max(1,4/a).
\]
Use \hyperref[eq:S4]{(S4)} with \(M=1\) and \(K=K_{j-1}\) to define \(K_j\),
starting at \(K_1=1/p\).

For general \(|f|\le1\), write \(f=|f|\swe(\phi)\), with any choice at
zeros. Pointwise on each box write the product of the moduli as \(r\).
For every vertex, \((1-|f(x_\omega)|)^2\le1-r\).
Also \(1-\cos t\le2(1-r\cos t)\). Thus
\(\|f-\swe(\phi)\|_2^2\le1-\Re\swR_s(f;p)\) and
\(T_s(\phi)\le4(1-\Re\swR_s(f;p))\).
The triangle inequality proves the scalar theorem.

\subsection{Vector stability}
Let \(d=d_R\), \(m_0=2^j\), \(\tau=1/(2m_0)\), and abbreviate
\(T=T_j(\phi)\), \(\delta=\delta_j(\phi)\).
Take an optimal \(Q\) and put \(h=\phi-Q\). Set
\(E=\{x:d(h(x))>\tau\}\) and let \(h'\) agree with \(h\) off \(E\)
and be zero on \(E\). By Markov and \hyperref[eq:S6]{(S6)}, for any distinct vertices,
\[
 \swE 1_E(x_\omega)d(h(x_{\omega'}))^2
 \le (\delta^2/\tau^2)^{1/q}=:\zeta.
\]
Since \(D_j h=D_j\phi\), solve for one vertex via the alternating
sum and use the metric triangle inequality. Multiplying by its bad-set
indicator and applying Cauchy--Schwarz gives
\[
 \swE 1_E d(h)^2\le m_0 T+m_0(m_0-1)\zeta .
\]
If no vertex is in \(E\), the test of \(h'\) equals that of \(h\).
Otherwise choose a bad vertex, where \(h'=0\), and bound the squared
test distance by \(m_0-1\) times the sum of squared distances at all
other vertices. Summing over possible bad vertices gives
\[
 T_j(h')\le T+m_0(m_0-1)^2\zeta .
\]
All values of \(h'\) have torus norm at most \(\tau R\), so
\(d(D_j h')^2=\|D_j h'\|_{\swT^m}^2/R^2\) without truncation.
Apply the scalar bound with constant \(K_j\) for unit phases to each coordinate of \(h'\).
Using \(4\|t\|_{\swT}\le|1-\swe(t)|\le2\pi\|t\|_{\swT}\)
and summing yields \(V\in\swP_{j-1}(\swT^m)\) with
\[
 \swE\|h'-V\|_{\swT^m}^2/R^2
      \le (\pi^2/4)K_j T_j(h').
\]
Use the competitor \(Q+V\) in \(\delta\), with the metric triangle
inequality. The last three estimates imply
\(\delta\le A(T+\zeta)\) for \(A=8m_0^3K_j\). Hence \hyperref[eq:S3]{(S3)} holds with
\[
             b=\left(\frac{\tau^2}{(2A)^q}\right)^{1/(2-q)},
                 \qquad A_0=2A.
\]
Starting at \(K_1^{\rm v}=11/p\), apply \hyperref[eq:S4]{(S4)} with \(M=11\) and
\(K=K_{j-1}^{\rm v}\) to define \(K_j^{\rm v}\).
This proves the vector assertion. \hfill\(\square\)
\endgroup

\begingroup
\newcommand{\Tlis}{\mathbb R/\mathbb Z}
\newcommand{\Plis}{\mathbb P}
\newcommand{\Elis}{\mathbb E}
\newcommand{\dlis}{d_{\mathbb T}}
\newcommand{\mlis}{\mathfrak m}
\newcommand{\finlis}{\unskip\nobreak\hfill\(\square\)}
\section{Agreement through a connected channel}
\label{sec:agreement}
The following estimates allow us to compare local polynomial coefficients
on two independent restrictions, even when only a small fraction of restrictions
are usable. For labels in a product of circles use
\(\dlis(v,w)=(\sum_l\|v_l-w_l\|_{\mathbb R/\mathbb Z}^2)^{1/2}\),
where the one-coordinate distance is distance to the nearest integer.

\paragraph{Prediction by a connected channel.}
Suppose the two words \(U,V\) satisfy
\[
  \mathbb E f(U)^\gamma g(V)^\gamma
        \le (\mathbb E f(U))^\gamma(\mathbb E g(V))^\gamma,
           \qquad 1/2<\gamma<1,
\]
for nonnegative functions. Let \(A(U),B(V)\) be torus labels
with distance \(d\) the Euclidean norm of centered differences.
For an event \(H\) determined by \(U\), suppose
\(\mathbb P[H,\ d(A,B)\le1]\ge p>0\).
Then for some fixed center \(c\),
\[
        \mathbb P[H,\ d(A,c)\le D]\ge\zeta>0,                 \tag{A2}\label{eq:A2}
\]
where \(D,\zeta\) are computable from \(p,\gamma\) alone.

Put \(\kappa=2\gamma-1\), and embed each circle in the plane
by \(x\mapsto e^{2\pi i x}/(2\pi)\), writing \(\iota\) for
the resulting map. Its distances lie between \(2d/\pi\)
and \(d\). Take unit vectors \(v_a\) indexed by the finitely many
labels, with inner products
\[
       r(a,b)=\exp(-\|\iota(a)-\iota(b)\|^2/R^2).
\]
This kernel is positive semidefinite by expanding the exponential
of the inner product into its tensor powers and multiplying by
the two one-variable factors. Choose \(R\) so large that
\(d\le1\) gives \(r\ge1-\kappa/(4\gamma)\), then \(D\) so large
that \(d>D\) gives \(r\le\gamma/4\).

Using the standard Gaussian exponential moment formula~\cite{Dur}, with a common standard Gaussian vector \(G\), set
\(L_a=\exp(t\langle G,v_a\rangle-t^2/2)\).
Use \(f=1_H L_A,\ g=L_B\) in the displayed hypothesis and
average over \(G\). Since
\(\mathbb E_G L_a^\gamma L_b^\gamma
      =\exp(t^2(\gamma^2(1+r(a,b))-\gamma))\),
the left side is at least \(p\exp(3\gamma\kappa t^2/4)\).
Writing \(S=\mathbb E_U f\), \(T=\mathbb E_V g\), the right side
is at most
\[
   (\mathbb E_G\sqrt{ST})^{1-\kappa}(\mathbb E_G ST)^\kappa
                \le (\mathbb E_G ST)^\kappa
\]
by H\"older and \(\mathbb E_G L_a=1\). In the last mean the
two labels are sampled independently, and
\(\mathbb E_G L_a L_b=\exp(t^2 r(a,b))\).
Consequently, for \(V'\) an independent copy,
\[
  p^{1/\kappa}e^{3\gamma t^2/4}
      \le e^{\gamma t^2/4}
             + e^{t^2}\mathbb P[H,\ d(A(U),B(V'))\le D].
\]
Choose \(t^2\ge 2\log(2/p)/(\gamma\kappa)\).
The last probability is at least \(e^{-t^2}\), and averaging
over \(V'\) gives the stated center.

\paragraph{A path counting lemma (A3).}\leavevmode\hypertarget{densepath}{}
In a bipartite graph on two probability spaces, of edge density
\(\beta>0\), there is a set of left vertices of measure at least
\(\beta/4\) such that each ordered pair of its vertices has probability
at least \(c_\beta=(\beta/4)(\beta^2/1000)^2\) of being joined by
a path of four edges, with three independently sampled intermediate
vertices. Here paths can repeat vertices. To prove this, let \(\pi\)
be the left law and sample the neighborhood \(S\) of a random right
vertex. Call a pair bad if its common neighborhood has right mass
below \(\sigma=\beta^2/1000\). The expected measure of bad ordered
pairs in \(S^2\) is at most \(\sigma\). Thus some \(S\) satisfies
\[
     \pi(S)-32(\pi\otimes\pi)({\rm bad}\cap S^2)/\beta\ge\beta/2 .
\]
Remove vertices with bad degree in \(S\) greater than \(\pi(S)/4\).
At most \(\beta/8\) mass is removed. For two remaining vertices,
at least half of \(S\) is good for both. Choose the middle vertex
of the path there, and its neighbors in the two common neighborhoods.
This proves the lemma.\finish

\endgroup

\begingroup
\newcommand{\enE}{\mathbb E}
\newcommand{\enP}{\mathbb P}
\newcommand{\enT}{\mathbb T}
\newcommand{\enZ}{\mathbb Z}
\newcommand{\enA}{\mathcal A}
\newcommand{\enD}{\mathcal D}
\newcommand{\enQ}{\mathcal P}
\newcommand{\enN}[1]{\left\|#1\right\|_*}
\section{Approximation by a cube-preserving map}

\label{sec:patch}
A random restriction $U=(M,z)$ of rate $0<u<1$ leaves each coordinate free independently with
probability $u$. The set $M$ consists of the free coordinates. The letters $z_i$, $i\notin M$,
are sampled independently from the respective marginal distributions $\nu_i$.
Write $\enE_U$ for expectation over the free letters with their original distributions.
We work on the support and assume that every positive atom has mass at least $\alpha$.
If a map approximately preserves cubes on a positive fraction of the restrictions, we approximate
it on another family of positive probability by a single cube-preserving map.
The initial error tolerance is independent of $u$ and of the probability of the first family.

\subsection{Detecting the top coefficients}

Write \(\enQ_j(Z)\) for sums of maps of at most \(j\) sites each
into a closed subgroup \(Z\subseteq\enT^m\), including constants.
Use \(\enN{v}\) for Euclidean length of centered lifts,
\(d_1(v)=\min(1,\enN{v})\), concatenating entries for arrays.
Choose a reference letter at each site and set \(X_{i,a}(x)=1_{x_i=a}\) for
non-reference letters \(a\). Every \(P\in\enQ_j(Z)\) has a unique
expansion
\[
     P(x)=\sum_{|S|\le j}\sum_{\mathbf a}
                 P_{S,\mathbf a}\prod_{i\in S} X_{i,a_i}(x).
\]
Indeed recover coefficients by inclusion-exclusion from words with
reference letters off \(S\). A term depending on fewer than \(|S|\)
sites contributes zero there. Denote the array at \(|S|=j\) by
\(A(P)\). Restricting \(P\) to sites \(M\) retains exactly the
entries with \(S\subseteq M\) in this array, regardless of which
letters are frozen. Write \(A|_M\) for such a subarray.

For \(j\ge1\), we claim that for some \(b=b(j,\alpha)>0\),
\[
             \enE d_1(P)^2\ge b\min(1,\enN{A(P)}^2).             \tag{E4}\label{eq:E4}
\]
First, for arbitrary vectors \(v_{i,a}\in\enT^m\) and differences
\(\Delta X_{i,a}\) of indicators at two independent words,
\[
 \enE d_1\left(\sum_{i,a}\Delta X_{i,a}v_{i,a}\right)^2
    \ge b_\alpha\min\left(1,\sum_{i,a}\enN{v_{i,a}}^2\right).
                                                                    \tag{E5}\label{eq:E5}
\]
Take independent integer frequencies \(\lambda_l\) equal to zero
with probability \(1/2\), and to \(1,-1\) each with probability
\(1/4\). Then
\[
     1-\enE_\lambda e(\lambda\cdot v)
        =1-\prod_l\cos^2(\pi v_l)\asymp d_1(v)^2 .
\]
For fixed \(\lambda\) the expected character of the sum in \hyperref[eq:E5]{(E5)}
is the product of squared moduli of one-site means. Comparing each
letter to the reference bounds it by \(\exp(-c_\alpha Z_0)\),
where \(Z_0=\sum_{i,a}\sin^2(\pi\lambda\cdot v_{i,a})\).
We have \(\enE Z_0\asymp\sum_{i,a}d_1(v_{i,a})^2\) and
\(\enE\sin^4(\pi\lambda\cdot v)\le C d_1(v)^4\), the latter by
expanding the fourth moment using centered real lifts, or using
the bound one. Thus \(\enE Z_0^2\le C'(\enE Z_0)^2\) by Cauchy--Schwarz.
If the mean is positive, \(Z_0\ge\enE Z_0/2\) with probability at
least \(1/(4C')\). Averaging the character bound proves \hyperref[eq:E5]{(E5)}.

For the numerical estimates in Section~\ref{sec:global-nilspace}, one may take $b_\alpha=\alpha^2/10^6$. Indeed, write
$S=\sum_{i,a}d_1(v_{i,a})^2$. If $S=0$ the assertion is immediate. Otherwise $\prod_l\cos^2(\pi v_l)\le e^{-4\enN{v}^2}$,
and the centered real frequency sum has fourth moment at most $3\enN{v}^4/4$. Consequently
\[
 \enE Z_0\ge(1-e^{-4})S/2,\qquad
 \enE Z_0^2\le(3\pi^4/4)S^2.
\]
Cauchy--Schwarz on the part above half the mean gives probability greater than $1/1300$. For each site the two orders of
the reference-letter comparison give $c_\alpha=4\alpha^2$. Finally $1-\prod_l\cos^2(\pi v_l)\le\pi^2 d_1(v)^2$. Thus the
left side of \hyperref[eq:E5]{(E5)} is at least
\[
 \frac{1-\exp(-(1-e^{-4})\alpha^2 S)}{1300\pi^2}
 \ge \frac{\alpha^2}{10^6}\min(1,S).
\]
Here $\min(1,S)=\min(1,\sum_{i,a}\enN{v_{i,a}}^2)$.

For fixed partition into \(j\) directions, \(D_j P\) is the
multilinear sum over \(j\)-sets meeting every direction, with
indicators replaced by differences. Apply \hyperref[eq:E5]{(E5)} to the first direction
with the others fixed. Its output is the clipped squared norm of the
list of remaining coefficient forms, with first-direction indices
as additional target coordinates. Repeat on all directions.
This bounds the expected squared distance below by \(b_\alpha^j\)
times the clipped squared norm of the retained coefficients.
In a uniform random partition each \(j\)-set survives with probability
\(j!/j^j\). For a partial sum \(w\) of nonnegative weights of total
mass \(W>0\), \(\min(1,w)\ge(w/W)\min(1,W)\). This gives the full
array bound in expectation with an extra factor \(j!/j^j\).
Finally \(\enE d_1(D_jP)^2\le 4^j\enE d_1(P)^2\) by the metric
triangle inequality, proving \hyperref[eq:E4]{(E4)}.

Conversely an array of small norm can be realized by a torus
polynomial of small mean squared distance. Lift its entries to
centered real vectors \(a_{S,\mathbf a}\) and use
\[
      G(x)=\sum_{S,\mathbf a} a_{S,\mathbf a}
                     \prod_{i\in S}(X_{i,a_i}(x)-\nu_i(a_i)).
\]
Then \(\enE|G|^2\le\sum_{S,\mathbf a}|a_{S,\mathbf a}|^2\).
Distinct supports are orthogonal, and the one-site indicator
covariance matrices and their tensor products have operator norm
at most one. Reducing \(G\) modulo one produces the specified top
array. We call this the centered correction.

\subsection{The comparison on a sparse family}

Suppose \(0<u<1\) and a family \(\enA\) of restrictions \(U=(M,z)\)
at restriction rate \(u\) has probability at least \(a>0\).
For one map \(\psi:\prod_i\Sigma_i\to Z\) into a closed subgroup
\(Z\subseteq\enT^m\), suppose for every \(U\in\enA\) there is
\(P_U\in\enQ_j(Z)\), \(j\ge1\), with
\[
           \enE_U d_1(\psi-P_U)^2\le\tau .
\]
Use \(b=b(j,\alpha)\) from \hyperref[eq:E4]{(E4)}. If
\(\tau\le b/100\) there is a subfamily of probability bounded below
and one global top array \(A\) with values in \(Z\) such that for
every \(U\) in that subfamily, for some \(W_U\subseteq M\),
\[
    |W_U|\le B,\qquad \enN{(A(P_U)-A)|_{M\setminus W_U}}\le B .   \tag{N1}\label{eq:N1}
\]
The new probability bound and \(B\) may depend on \(u,a,j,\alpha\).
The essential point is that the required smallness of \(\tau\)
does not depend on \(a,u\).

\paragraph{Comparison with a least-squares approximation.}
Let \(0<\gamma\le1/2\) be chosen below. Sample a random restriction \(U\) by choosing a set of free coordinates \(M\) and freezing its complement
to the corresponding letters of an independent word \(X\).
Retain \(J\subseteq M\) at rate \(u\gamma\), independently on \(M\).
For each \(J,X_{J^c}\) choose a best degree-\(j\) fit to \(\psi\)
on \(J\), freezing the other letters to \(X_{J^c}\).
The fit minimizes mean squared \(d_1\)-error on the remaining
letters, and exists by compactness. Denote its top array by \(A'\).
For \(U\in\enA\) the conditional expected error of the restriction
of \(P_U\) is at most \(\tau\), by averaging also over \(X_{M\setminus J}\).
By Markov's inequality, with probability at least \(a/2\),
\(U\in\enA\) and the restricted error is at most \(2\tau\).
Then the squared distance between the two fits averaged over
\(X_J\) is at most \(8\tau<b\). Thus by \hyperref[eq:E4]{(E4)}
\[
               \enN{A(P_U)|_J-A'}\le1 .
\]

For \(J\)'s of probability at least \(a/4\), the conditional
probability of the last comparison and \(U\in\enA\) is at least
\(a/4\). Conditional on \(J\), the channel from \(X_{J^c}\) to the
restriction \(U\) is an independent erasure channel, with the free symbol
recording an erasure. The erasure probability off \(J\) is
\(u(1-u\gamma)/(1-u^2\gamma)\ge u/2\). Thus \hyperref[eq:A1]{(A1)} at \(b=u/2\)
gives the hypothesis in \hyperref[eq:A2]{(A2)} by applying it to the two functions
raised to power \(1/r\), in the notation of \hyperref[eq:A1]{(A1)}. With admissible
event \(U\in\enA\), apply \hyperref[eq:A2]{(A2)} to the labels \(A(P_U)|_J\)
and \(A'\), extending the first arbitrarily outside the family.
For each such \(J\) there is a center \(c_J\) with
\[
 \enP[U\in\enA,\ \enN{A(P_U)|_J-c_J}\le C\mid J]\ge\zeta>0 .    \tag{N2}\label{eq:N2}
\]
The constants \(C,\zeta\) can be chosen independently of \(\gamma\).

\paragraph{Independent comparisons.}
Now draw independent restrictions \(U,V\) with sets of free coordinates \(M,N\), and
retain \(J\subseteq M\cap N\) at rate \(\gamma\).
The law of \((J,U)\) and likewise \((J,V)\) is the preceding law.
Conditional on \(J\), the free bits off \(J\) have common mean
\(q=u(1-u\gamma)/(1-u^2\gamma)\), and the probability of both
bits being free is \(u^2(1-\gamma)/(1-u^2\gamma)\).
Their correlation is therefore
\(-u(1-u)\gamma/(1-u\gamma)\), of magnitude at most \(\gamma\).
Given these bits, the frozen letters are independent.
Thus the norm of the conditional expectation operator on centered
functions of the two restrictions is at most \(\gamma\). Indeed this
holds on each site by the two-bit calculation, and taking tensor
products preserves the bound on nonconstant supports.
Take \(\gamma\le\zeta^2/2\). For each \(J\) in \hyperref[eq:N2]{(N2)}, both restrictions
then satisfy the event in \hyperref[eq:N2]{(N2)} simultaneously with conditional
probability at least \(\zeta^2/2\). In particular, with probability
bounded below, \(U,V\in\enA\) and the two top arrays differ on
\(J\) in norm by at most \(2C\).

\paragraph{Averaging over a random subset.}
Call two arrays compatible with bound \(D\) on their common site
set if, after discarding at most \(D\) sites, their difference has
norm at most \(D\). The bounds add along a path on the common
sites of all its vertices. If a random thinning at rate \(v>0\)
gives compatibility with bound \(D\) with probability at least
\(\beta>0\), the original arrays are compatible with a new bound
depending only on \(j,v,D,\beta\).

Indeed let \(w_S\) be the squared norm of the difference on the
block of entries indexed by the \(j\)-set \(S\). Choose
\(0\le w'_S\le w_S\) maximizing \(Z_0=\sum_S w'_S\) subject to
\(\sum_{S\ni i}w'_S\le1\) at each site. The mass of the \(w'_S\)
surviving the thinning has mean \(v^jZ_0\) and variance at most
\(\sum_i(\sum_{S\ni i}w'_S)^2\le jZ_0\), by independence for
disjoint supports. On success this mass is at most \(D+D^2\).
By Chebyshev,
\[
        Z_0\le \max\{2v^{-j}(D+D^2),\,4j/(\beta v^{2j})\}.
\]
Delete the at most \(jZ_0\) sites of saturated mass one.
All weights on remaining sets satisfy \(w'_S=w_S\) by maximality.
This proves the assertion.

By averaging over pairs of restrictions in the preceding comparison, a
positive fraction have positive conditional success probability over
the thinning, with uniform bounds. Thus joint membership in
\(\enA\) and compatibility on \(M\cap N\) with a fixed bound
is a symmetric edge relation of positive density. As in \hyperlink{densepath}{(A3)}
there is a family \(\enD\subseteq\enA\) of probability at least
\(a_0>0\) in which every pair has a uniformly positive probability
of a successful four-edge path with three independently sampled
internal vertices. Before testing success, these three masks retain
common sites independently at rate \(u^3\). On success the endpoint
arrays are compatible on the retained intersection with four times
the edge bound by telescoping along the path. Removing this thinning gives a common compatibility bound
\(D\) for every pair in \(\enD\).

\paragraph{The comparison law.}
Let $Q$ be the law of a random restriction $V=(N,z')$ conditioned on $V\in\enD$.
Every pair in its support is compatible. For any event $B$ depending only on the mask,
\[
 Q(N\in B)=\frac{\Pr(N\in B,\ V\in\enD)}{\Pr(V\in\enD)}
             \le a_0^{-1}\Pr(N\in B).
\]
This bound lets us estimate how often the mask covers a given set of sites.

\paragraph{Choosing one array.}
All expectations over \(V\) in this paragraph use \(Q\).
Every \(j\)-set \(S\) outside a bounded exceptional set of sites
has \(Q[S\subseteq N]\ge u^j/2\).
Indeed if \(l\) disjoint \(j\)-sets violate this, the number
covered by \(N\) has unrestricted mean \(lu^j\) and variance
at most \(lu^j\). By Chebyshev and the mask density bound, under
\(Q\) the number is at least \(3lu^j/4\) with probability at least
\(1-32/(a_0lu^j)\), contradicting the upper bound on its mean if
\(l>96/(a_0u^j)\). Use the union of a maximal disjoint collection
of violating sets as the exceptional set.

For each remaining \(S\), choose \(A_S\) in the product of copies
of \(Z\) minimizing the expected distance to \(A(P_V)_S\)
given \(S\subseteq N\). Set all other entries to zero.
Fix any \(U=(M,z)\in\enD\). Write \(W_{UV}\) for the sites
deleted in the pairwise comparison. Discard from \(M\) also
every site with \(Q\)-probability above \(u^j/(8j)\) of belonging
to \(W_{UV}\). This adds at most \(8jD/u^j\) sites.
For each surviving \(S\subseteq M\), conditional on coverage,
\(G=\{S\cap W_{UV}=\varnothing\}\) has probability at least \(3/4\).

Put \(h_S=\enN{A_S-A(P_U)_S}\) and
\(b_S=\enN{A(P_V)_S-A(P_U)_S}\) on coverage.
The distance to \(A(P_V)_S\) of the minimizer minus that of
\(A(P_U)_S\) is at least \(h_S-2b_S\) on \(G\) and at least
\(-h_S\) everywhere. Its conditional expectation is nonpositive.
Thus
\[
       h_S\le4\enE_Q[1_G b_S\mid S\subseteq N].
\]
Square by Cauchy--Schwarz, remove the coverage conditioning at cost
\(2/u^j\), and sum over surviving \(S\subseteq M\).
The sum is at most \(32D^2/u^j\) by pairwise compatibility,
proving \hyperref[eq:N1]{(N1)}.

\subsection{Iterating the comparison}

For the iteration let \(Z=\enT^m\). Suppose \(\psi:\prod_i\Sigma_i\to Z\) is a common map and
\(H\) is 1-bounded. On every restriction of a family of probability at
least \(a\) and restriction rate \(u\), suppose that
\[
  \Re\enE_U H\ge\delta,\qquad
  \enE_U d_1(\psi-P_U)^2\le\tau,\quad P_U\in\enQ_j(Z).           \tag{N3}\label{eq:N3}
\]
Given \(\sigma>0\), for sufficiently small \(\tau\) depending only
on \(Z,\alpha,j,\delta,\sigma\), there are a single
\(P\in\enQ_j(Z)\), a new positive restriction rate and a family of
positive probability at that rate with
\[
    \Re\enE_U H\ge\delta/2^j,\qquad
    \enE_U d_1(\psi-P)^2\le\sigma^2 .                           \tag{N4}\label{eq:N4}
\]
The new rate and probability lower bound may depend additionally
on \(a,u\). They are uniform in \(n\).
The conclusions hold also if we impose finitely many additional
nonnegative error conditions on restrictions, under the following rule.
For each auxiliary error and each desired positive bound on it,
sufficiently small initial error on \(U\) must imply arbitrarily
small expected error on a further independent thinning of \(U\),
uniformly in its rate. We can require any positive final bounds
by taking sufficiently small initial bounds, independent of \(a,u\).

To prove this, at \(j=0\) pigeonhole a net of constants of mesh
\(\sigma/2\), taking \(\tau\le\sigma^2/4\).
At \(j\ge1\) apply \hyperref[eq:N1]{(N1)} and give a global \(Q\) the top array
constructed there, using no lower terms. This array takes values
in \(Z\) by the constrained minimization in \hyperref[eq:N1]{(N1)}.
On each selected restriction thin further at a common rate \(v\).
For any prescribed \(\xi>0\),
with probability at least \(\delta/4\) we have
\[
  \Re\enE_{\mathcal U}H\ge\delta/2,\qquad
  \enE_{\mathcal U}d_1(\psi-Q-q_{\mathcal U})^2\le\xi^2,
        \qquad q_{\mathcal U}\in\enQ_{j-1}(Z).                  \tag{N5}\label{eq:N5}
\]
Take \(\tau\le\min(b/1000,\delta\xi^2/1000)\). The desired mean
condition has probability at least \(\delta/2\).
The probabilities of retaining an exceptional site, of the old
error exceeding \(\xi^2/4\), and of the surviving squared top norm
exceeding \(\xi^2/4\) off the exceptional sites are bounded by
\(vB,4\tau/\xi^2,4v^j B^2/\xi^2\), respectively.
Choose \(v\) small so both \(v\)-dependent terms are at most
\(\delta/32\). On success apply the centered correction of
Section~\ref{sec:patch} to the surviving top array of \(P_U-Q\).
This correction has \(L^2\) distance at most \(\xi/2\) from zero.
Subtract it from \(P_U-Q\) on the further restriction
to get \(q_{\mathcal U}\) of degree at most \(j-1\), and use the
\(L^2\) triangle inequality to obtain \hyperref[eq:N5]{(N5)}. Each of the finitely many auxiliary errors can fail
its new bound with probability as small as needed by Markov's
inequality and its uniform thinning property.

The unconditional law after the thinning has restriction rate \(uv\).
If several old restrictions yield the same further restriction, only existence of
an approximant there is needed. Thus the set satisfying \hyperref[eq:N5]{(N5)}
and the new auxiliary conditions has probability bounded below
at that rate. Apply the induction hypothesis to the common map
\(\psi-Q\), choosing \(\xi^2\) at most its permitted input error.
Adding back \(Q\) proves \hyperref[eq:N4]{(N4)}. This proof chooses all tolerances
backwards through a finite number of steps, without any dependence
of the input tolerances on the small probabilities or rates.

\paragraph{Producing \hyperref[eq:N3]{(N3)} from a cube test.}
If on each restriction the mean of \(d_1(D_{j+1}\psi)^2\) at rate
\(1/(j+1)\) is sufficiently small, \hyperref[eq:N3]{(N3)} holds to any desired accuracy.
Indeed use scalar stability on each circle coordinate.
For \(e(t)=\exp(2\pi i t)\) we have
\(4\|t\|_{\mathbb T}\le|1-e(t)|\le2\pi\|t\|_{\mathbb T}\).
Thus summed squared coordinate errors are bounded by
\(m(\pi^2/4)K_{j+1}\) times the mean squared clipped defect,
using the unit-phase form of scalar stability.
This gives the required input, including a computable tolerance.

\subsection{Successive nilspace layers}

Let \(Y\) be as in Section~\ref{sec:coordinates}, with weights at most
\(d\). Use its tower \(Y=Y_d\to\cdots\to Y_0\), torus actions
\(Z_j\) and bounded metrics there. We will use the lift lemma,
the description of differences of cubes in the same fibers and
the gluing property proved in that section.

\begin{thm}[Correction on a family of restrictions]\label{thm:corr}
Given \(Y,\alpha,\delta,\sigma\), there is \(\eta>0\) such that
the following holds. Let \(\pi:\prod_i\Sigma_i\to Y\) be one map,
and let \(H\) be a 1-bounded function.
Suppose a family of restrictions of probability at least \(a>0\) at
restriction rate \(0<u<1\) satisfies
\[
 \Re\enE_U H\ge\delta,\qquad
 \enE_{\text{box on }U}
     \operatorname{dist}\big((\pi(x_\omega))_\omega,C^s(Y)\big)
        \le\eta\quad (1\le s\le d+1),                           \tag{N6}\label{eq:N6}
\]
where each \(s\)-test uses rate \(1/s\) on its free sites, and
distances on finite products use the maximum metric.
Then there are a global morphism \(\pi_*\) to \(Y\), a positive
new rate, and a family of probability bounded below at that rate
on which
\[
   \Re\enE_U H\ge \delta\,2^{-d(d+1)/2},\qquad
   \enE_U\operatorname{dist}(\pi,\pi_*)\le\sigma .                \tag{N7}\label{eq:N7}
\]
The new rate and probability may depend on \(a,u\), but the required
\(\eta\) is independent of them.
\end{thm}

The test errors in \hyperref[eq:N6]{(N6)} have the uniform thinning property required
above. For a fixed partition into directions, thin just one
direction, freezing the discarded letters. The resulting pair of
opposite faces has the following description. Conditional on all
letter pairs in the other directions and all originally frozen
letters, the two words on this direction have the original marginal,
but some letters are shared. Draw an independent third word on the
original direction. Joining each of the first two faces separately
to the face from this third word has the original cube law.
By reflection and gluing, if both joined arrays are cubes then so
is the first pair. Compactness gives the approximate implication
with a uniform modulus. Indeed a sequence violating it would have
a converging subsequence with two exact joined cubes and a failed
conclusion. Markov's inequality and boundedness of the metric
therefore give small mean error after thinning, uniformly in the
retention rate. Iterate over the \(s\) directions. Assigning
directions uniformly and then thinning is precisely the law of a
further random restriction tested at rate \(1/s\). Ordinary errors that are
averages of a fixed function of a single word are unchanged in
expectation under thinning.

To prove the theorem, maintain a morphism into \(Y_{j-1}\) close
in conditional mean to the corresponding projection \(\pi_{j-1}\) of
\(\pi\). Start at \(Y_0\). Lift the morphism globally to a morphism
\(B\) into \(Y_j\). For every word define \(\psi(x)\in Z_j\) to
minimize
\[
            \operatorname{dist}(\pi_j(x),B(x)+\psi(x)).
\]
Choose ties arbitrarily. This is a common map on the product space.
The minimum is uniformly small if the two base points are close.
Indeed it is continuous by compactness and equals zero whenever
the base points coincide.

On the current restrictions, small mean error at the base and sufficiently
small retained errors in \hyperref[eq:N6]{(N6)} give arbitrarily small mean squared
\(d_1(D_{j+1}\psi)\) on the full \((j+1)\)-test.
To see this, each vertex has the restriction marginal. Outside a set of
small probability all minima above are small, and the projected
\(\pi_j\) array is close to the cube set by uniform continuity.
The \(B\) array is an exact cube. If the resulting alternating sum
of the \(Z_j\)-values were not uniformly small, take a convergent
subsequence of these arrays as all errors tend to zero. The two
limiting arrays would be exact cubes with identical projection,
differing by the limiting \(Z_j\)-array. Its alternating sum must
be zero, a contradiction.

Apply \hyperref[eq:N3]{(N3)}--\hyperref[eq:N4]{(N4)}, using its cube-test version, to obtain
\(P\in\enQ_j(Z_j)\). Retain the errors in \hyperref[eq:N6]{(N6)} and the mean of
the pointwise minimum above as auxiliary conditions.
Then \(B+P\) is a morphism into \(Y_j\), since \(P\) has zero
\((j+1)\)-st differences on every face of a product cube. By uniform
continuity of the group action and the triangle inequality it has
arbitrarily small mean distance to \(\pi_j\) on the new restrictions.
This gives the induction step, decreasing the mean threshold for
\(H\) by a factor \(2^j\). Choosing the error tolerances in reverse
order through these \(d\) steps proves \hyperref[eq:N7]{(N7)}.\hfill\(\square\)

\paragraph{Correlation form.}
Let \(F:Y\to\mathbb C\) be continuous and 1-bounded and take
\(H=f\,\overline{F\circ\pi}\) with \(|f|\le1\), allowing a constant
rotation. Choose \(\sigma\) sufficiently small in terms of \(F\)
and the lower bound in \hyperref[eq:N7]{(N7)}. Uniform continuity then gives a fixed
positive lower bound \(\lambda\) on the real part of the conditional mean of
\(g=f\,\overline{F\circ\pi_*}\) on the final family.
Writing \(v\) for the final restriction rate and \(c\) for its probability
lower bound, the orthogonal product expansion gives
\[
       \sum_S(1-v)^{|S|}\|g_S\|_2^2
          =\enE_{U=(M,z)}|\enE_{x_M}g(x_M,z)|^2\ge c\lambda^2 .
\]
\endgroup

\section{Distributions on cubes and the main induction}
\label{sec:finite-setup}
For a finite set \(K\), take probability laws \(\lambda_m\)
on \(K^{V_m}\) for \(0\le m\le N\), including the one-point
law $\lambda_0$. A \emph{cube morphism} $V_i\to V_j$ is a map whose output coordinates
are constants, input bits or complements of input bits. It is injective precisely when
every input bit occurs. The system is \emph{$\rho$-consistent} if the pullback of a random
array of law $\lambda_j$ along any injective cube morphism $V_i\to V_j$ has distribution
within $\rho$ of $\lambda_i$ in total variation. We use half the sum of the absolute
differences of the atom probabilities.

Exact consistency in all dimensions is cubic exchangeability in the sense
of Candela and Szegedy~\cite[Definition~6.3]{CSex}. Their representation
theorem~\cite[Theorem~1.3]{CSex} expresses such laws as mixtures of laws
obtained from Haar cubes on compact nilspaces by sampling independently
at the vertices conditional on the cube. Here we have only finitely many
dimensions and allow an error in consistency. We seek a single map whose
composition with a Lipschitz function correlates with $f$.

For a vertex function \(f\) define the moment
\[
                U_s(f)=\Re\E \prod_{v\in V_s}
                               \mathcal C^{|v|} f_v ,
                \qquad \mathcal C z=\overline z .
\]
Thus for uniform affine cubes in a finite abelian group, \(U_s(f)=\|f\|_{U^s}^{2^s}\). We allow any table of \(h\) auxiliary
directions as a new vertex variable by reading at \(v\) the same
function of \((x_{v,\omega})_{\omega\in V_h}\).
The enlarged system is still \(\rho\)-consistent through
dimension \(N-h\) by appending identity bits to each morphism.
All experiments below use this convention. In particular an
assertion about an arbitrary test of the old variables may
use an arbitrary finite auxiliary alphabet. The number of
remaining directions bounds the dimension of subsequent tests.

\begin{thm}[Inverse theorem for approximately consistent cube distributions, FI]\label{thm:FI}
Fix \(s\ge2\), \(0<\eta\le1\). There are bounds \(M,c^{-1}\)
depending only on \(s,\eta\). Given any \(0<\sigma<1\) and
\(D_0\ge s\), for sufficiently large \(N\) and sufficiently
small \(\rho>0\), the following holds for every \(\rho\)-consistent system through dimension \(N\). If the vertex
function satisfies \(|f|\le1\) and \(U_s(f)\ge\eta\), there are a toral target \(Y\)
as in \hyperref[eq:M1]{(M1)} of step at most \(s-1\), a disk-valued Lipschitz
test \(G\), and a vertex table \(P\) such that
\[
 \Re\,\E f\overline{G(P)}\ge c,\qquad
 \E\operatorname{dist}((P_v)_{v\in V_j},C^j(Y))\le\sigma
                                     \quad(1\le j\le D_0).
\]
The dimension, height and Lipschitz bound are at most \(M\).
All bounds are elementary for fixed \(s\), with \(M,c^{-1}\)
independent of \(D_0,\sigma\). The bounds on the required
\(N,\rho^{-1}\) and the number of new auxiliary directions
may also use \(D_0,\sigma^{-1}\). One may take
\(c=2^{-90}\eta^{18}\).
\end{thm}

At order one we will use a finite label almost constant across
every edge, of size bounded in terms of \(\eta\), with a
bounded function of that label correlating with \(f\).
Take the empirical mean at many disjoint new singleton vertices.
Its correlation with \(f\) has real part at least \(\eta-2\rho\).
The off-diagonal terms in the squared difference of two such means
at neighboring vertices cancel up to \(O(\rho)\), since every
distinct pair has the law of an edge up to \(\rho\). Thus the
mean-square difference is \(O(1/h+\rho)\) for \(h\) samples.
Round with a translate of a grid of mesh \(\eta/10\), increasing
\(h\) first and decreasing \(\rho\) as required. This proves the
order-one version with arbitrary subsequent precision.

\paragraph{Convention on bounds.}
An elementary upper bound has the form \(E_h(T^C)\) for finite
\(h,C\) at fixed order, with \(T\ge 2\) the sum of the indicated
parameters, using reciprocals for small positive bounds. The same
convention for a lower bound means an elementary upper bound on
its reciprocal. The number of entries of a table on \(m\)
auxiliary directions may be as large as \(|K|^{2^m}\). To make the bounds independent of the original alphabet, we first round the
values of $f$ to a finite net in the unit disk. Use radius at most
\(\min(\eta/2^{s+3},2^{-70}(\eta/2)^{18})\), decreasing it
further to be less than one tenth of the order-two correlation
bound at \(\eta/2\) if necessary. This convention preserves
at least half the final correlation by \hyperref[eq:V1]{(V1)} and the order-two
estimate, whose correlation bounds are independent of alphabet
size. The resulting loss in moment is at most
\(\eta/4\) by telescoping. In applications of the assertion to a
residual, the same rounding is applied to the residual itself.
It does not enumerate the preceding arrays. A precision bound
always refers to the mean maximum distance to the cube set,
with all entries on the same cube, rather than a list of separate
vertex distances to possibly unrelated cubes.

\paragraph{Induction for Theorem~\ref{thm:FI}.}
We first prove two correction statements and a quantitative
form of the free presentation for a single extension. The
order-two argument uses the finite correction with circle
structure group. For \(s=d+1\), \(d\ge2\), use \hyperref[thm:FI]{(FI)} at
orders at most \(d\) to extract \hyperref[eq:V1]{(V1)} and to build the joint
models in \hyperref[eq:JA1]{(JA1)} up to step \(d-1\). Then combine the two in
Section~\ref{sec:closing}. Neither \hyperref[eq:V1]{(V1)} nor \hyperref[eq:JA1]{(JA1)} assumes \hyperref[thm:FI]{(FI)}
at order \(d+1\). The two different levels of precision will
be essential. The model bounds are chosen to preserve a fixed
part of a correlation. Only after that do we make the cube
errors small enough for the next use of the model.

\paragraph{Nilspace background.}
For the origins of the cube structures used here see Host and Kra~\cite{HK}
and Antol\'in Camarena and Szegedy~\cite{ACS}. The structure theory is developed
in~\cite{GMV1,GMV2,GMV3}. For abelian layers and Haar cubes we follow
Candela~\cite{Alg,Ctop}. In this argument every compact
base can be obtained by starting at a point and successively
adjoining a compact abelian Lie group \(Z\) in degree \(r\).
In a Borel section, fibers are copies of \(Z\). An array
above a base cube is a cube precisely when its section
coordinates have prescribed alternating sums on all
\((r+1)\)-faces. Those sums form the extension cocycle,
with the sign chosen to match \(\mathrm D_{r+1}\).
The algebraic extension theorem~\cite[Section~3.3.3]{Alg} and \cite[Propositions~2.4.2, 2.4.4]{Ctop} give such a compact extension
from an exact Borel cocycle. Two lifts of a fixed cube thus
differ by a Boolean polynomial of degree at most \(r\) into
\(Z\). Haar sampling at that step uses one independent
uniform coefficient for each support of size at most \(r\).
These descriptions also follow by the cube coordinates above
for a toral presentation. In particular our measurable
choices on finite arrays can be taken on compact metrizable
spaces and their Borel sections. We use the Borel uniformization theorem for compact sections and the Lusin--Souslin
theorem for injective Borel maps in the form given in~\cite[Sections~15 and~18]{Kec}. For Haar probability and Fourier
analysis on compact abelian groups we use~\cite{Kat}. Only the splitting of an
extension pulled back to a free space uses the separate
structural input \cite[Theorem~4.1]{Free}.

\subsection{Affine cubes and the Gowers inverse theorem}\label{cor:gowers}

The inverse theorem for cube distributions used to prove Theorem~\ref{thm:B} also applies to
\emph{affine cubes} \((x+v\cdot h)_{v\in V_m}\) in a finite abelian group \(A\), where
\(V_m=\{0,1\}^m\). For independent uniform \(x,h_1,\ldots,h_s\) in \(A\), the
Gowers norm~\cite{Gow} satisfies
\[
 \|f\|_{U^s(A)}^{2^s}=\E_{x,h}\prod_{v\in V_s}\mathcal C^{|v|} f(x+v\cdot h).
\]
Here a cube-preserving map sends every affine cube, including those with repeated
vertices, to a cube of the target in the sense of Section~\ref{sec:coordinates}.

\begin{cor}[Gowers inverse theorem]\label{cor:affine}
Let \(s\ge2\), \(0<\delta\le1\) and \(f:A\to\mathbb C\) with \(|f|\le1\).
If \(\|f\|_{U^s(A)}\ge\delta\), there are a filtered nilmanifold \(Y\) of degree at most
\(s-1\) as in \hyperref[eq:M1]{(M1)}, a cube-preserving map \(\pi:A\to Y\) and a
Lipschitz function \(F:Y\to\mathbb C\) with \(|F|\le1\) such that
\[
       \Re\E_{x\in A} f(x)\overline{F(\pi(x))}
                  \ge 2^{-90}\delta^{18\cdot 2^s}.
\]
For fixed \(s\) the dimension and coefficient height of \(Y\) and the Lipschitz
constant of \(F\) for \hyperref[eq:M3]{(M3)} are elementary in \(1/\delta\), uniformly in \(A\).
\end{cor}

This gives a quantitative form of the finite-group case of the conjecture
of Jamneshan and Tao~\cite[Conjecture~1.11]{JT}, who treated $U^3$
in~\cite[Theorem~1.10]{JT}. For the inverse theorem with compact nilspace
targets see Szegedy~\cite{SzNil} and Candela and Szegedy~\cite[Theorem~1.6]{CSinv}.
Candela, Gonz\'alez-S\'anchez and Szegedy obtained an inverse theorem with
projected nilsequences~\cite{Proj}, proved the conjecture for groups of
bounded rank~\cite{Rank}, and proved it in general, including second-countable
compact abelian groups, by embedding compact finite-rank nilspaces in filtered
nilmanifolds~\cite{CGS}. The bounds here are elementary at each fixed order.

For groups of bounded exponent see~\cite{Tors,JST}. For quantitative
$U^4$ results using almost-cubic phases on Bohr sets when the group order
is coprime to six, see Mili\'cevi\'c~\cite{MilA}.

\begin{proof}
Sample affine cubes uniformly in each dimension. Fixing, reversing or identifying
directions gives independent uniform increments, since each new increment is a signed
sum over a disjoint nonempty set of old ones. The translated root is uniform conditional
on all the old increments. Thus these laws are exactly consistent.

Apply Theorem~\ref{thm:FI} with alphabet \(A\) and moment threshold \(\eta=\delta^{2^s}\).
For each integer \(r\ge s\) request error \(r^{-3}\) through dimension \(r\).
The complexity bound \(M\) and correlation \(c=2^{-90}\eta^{18}\) are independent of \(r\).
Write \(Y_r,F_r,T_r\) for the target, test and table. The auxiliary increments
\(t=(t_1,\ldots,t_{a_r})\) are independent of \((x,h)\) and shared by every vertex.
Fixing them therefore gives a single map
\[
 P_{r,t}(y)=T_r\big((y+\alpha\cdot t)_{\alpha\in V_{a_r}}\big).
\]
Let \(E_m(P)\) be the mean distance of the image of a random affine \(m\)-cube from
the set \(C^m(Y_r)\) of exact cubes. The mean correlation over \(t\) is at least \(c\) and
\(\E_t E_m(P_{r,t})\le r^{-3}\) for \(1\le m\le r\). Hence some \(P_r=P_{r,t}\) satisfies
\[
 \Re\E_x f(x)\overline{F_r(P_r(x))}-r\sum_{m=1}^r E_m(P_r)\ge c-1/r .
\]
Hence \(E_m(P_r)\le(1-c+1/r)/r\) for every \(m\le r\), since the correlation is at most one.

Only finitely many presentations occur. The dimension, weights and coefficients are
bounded, and by the binomial expansion in Section~\ref{sec:coordinates} the
denominators in \hyperref[eq:M1]{(M1)} divide \((s-1)!\). The filtration at level \(i\)
sets coordinates of weight below \(i\) to zero. The mixed terms in \hyperref[eq:M1]{(M1)}
give the commutator condition. Upper face generators give polynomial arrays upstairs.
Conversely, we obtain every such array by inserting monomials in increasing weight.

Pass to a subsequence with common target \(Y\). With \(A\) now fixed, compactness of
\(Y^A\) and Arzel\`a--Ascoli give a further subsequence with \(P_r\to\pi\) pointwise
and \(F_r\to F\) uniformly. The limit \(F\) is disk-valued and \(M\)-Lipschitz.
Each \(C^m(Y)\) is closed and every affine cube has positive probability, so
\(E_m(\pi)=0\) gives exact cube preservation. Passing to the limit gives correlation at least \(c\).
\end{proof}

We now turn to the proof of Theorem~\ref{thm:FI}.

\begingroup
\newcommand{\ccE}{\mathbb E}
\newcommand{\ccP}{\mathbb P}
\newcommand{\ccT}{\mathbb T}
\newcommand{\ccD}{\mathrm D}
\newcommand{\ccV}{\{0,1\}}
\newcommand{\ccN}[1]{\|#1\|_{\ccT}}
\newcommand{\ccB}{\mathcal B}
\section{A dimension-free correction of circle cocycles}
\label{sec:cc}
We give a quantitative correction argument using the Haar
sampling of cubes. All constants in this section are independent of the
dimension and the structure groups.

For the principle that a uniformly small cocycle is a coboundary, see
\cite[Lemma~3.19]{ACS} and \cite[Theorem~4.11]{GMV2}.
Candela and Szegedy~\cite[Proposition~4.4]{CSinv} treat cocycles small
in mean. Here we also correct errors in the cocycle identities and, for
an exact small circle cocycle, bound the mean size of a primitive.
For the related stability problem for approximate nilspace morphisms,
see~\cite[Theorem~4.2]{CSinv}.

Let \(Y\) be an ergodic compact metrizable nilspace of finite step, with its Haar cube laws.
In fact it suffices to have the sampling properties recalled below.
Write \(V_j=\ccV^j\), \(C^j=C^j(Y)\), \(\chi(v)=(-1)^{|v|}\).
For \(a:Y\to\ccT=\mathbb R/\mathbb Z\) set
\[
                      \ccD_j a(c)=\sum_{v\in V_j}\chi(v)a(c_v).
\]
On the circle use the distance to zero \(\ccN{\cdot}\).
Fix \(s\ge1\). A cocycle is a Borel map
\(\rho:C^s\to\ccT\) changing by the sign \(\chi(\theta(0))\)
under a cube automorphism \(\theta\), and satisfying
\[
                    \rho(c_{02})=\rho(c_{01})+\rho(c_{12})
                    \tag{CC1}\label{eq:CC1}
\]
for all three parallel \((s-1)\)-faces \(0,1,2\) that can be
joined in one distinguished direction. Here \(c_{ij}\) uses faces
\(i,j\) in that order and all the other directions are common.

For the random test of \hyperref[eq:CC1]{(CC1)}, choose a Haar \((s+1)\)-cube.
Keep \(s-1\) axes common and use the other two axes at
\(00,10,01\) to give the three faces. Changing the order of the
three or using \(11\) in place of \(01\) gives the same joint law.
Indeed, conditionally on the common first face, the other two
are independent fresh parallel faces. Their sampling kernel is
constant in a class of parallel faces.

\begin{lem}[Correction of circle cocycles]\label{lem:coc}
Suppose a Borel function \(b:C^s\to\ccT\) has mean circular
error at most \(\lambda\) in each random \hyperref[eq:CC1]{(CC1)} and each adjacent transposition of axes on a Haar cube.
There is a cocycle \(\rho\) with
\[
                \ccE_{c\in C^s}\ccN{\rho(c)-b(c)}
                     \le C_s\lambda .                           \tag{CC2}\label{eq:CC2}
\]
Also there is
\(\lambda_s>0\) such that an exact cocycle with
\(\ccE\ccN{\rho}\le\lambda\le\lambda_s\)
is \(\ccD_s a\) for a Borel map satisfying
\(\ccE\ccN{a}\le C_s\lambda\).
Both constants are effective.
\end{lem}

\paragraph{Sampling conventions.}
We recall the relevant consequences of sampling successively
along the abelian structure groups of \(Y\).
Given a cube on some axes, we may append fresh axes, keeping the
given cube as the face where all new bits are zero.
One may prescribe several faces through zero on disjoint sets of
axes, provided the prescribed values at zero agree.
This conditional Haar rule works at every choice of the prescribed
cubes, including choices of measure zero. Subarrays on a subset of
axes are sampled by the same rule with the corresponding faces
prescribed. Given only the root, cubes on disjoint sets of axes are
independent. Conditioned on individually prescribed cubes on
disjoint axes through that root, extra parameters involving two
specified groups of axes can be sampled independently for different
pairs of groups.

Here and below a set of fresh bits can replace an axis by a path
of alternatives \(0,e_1,e_2,\ldots\), where \(e_i\) is the \(i\)-th
unit vector. In a cube with prescribed old axes, consider a new
array using the old bits at a fixed old vertex \(v\) when its input
is zero. For each varying input bit, changing it either turns on a
private fresh bit, possibly also changing some of the old bits,
or switches between two private fresh bits. The old bits are
constant or copies or complements of individual input bits.
If each varying bit turns on a private fresh bit from zero and no
fresh bits are initially on, the array is Haar rooted at \(c_v\).
If some fresh bit is always on, the array is unrooted Haar,
provided all its directions have private fresh bits.
The same rules hold for the tests on three faces when two alternatives
are used for one direction. For three alternatives all using fresh
bits, no fixed bit is needed to obtain unrooted Haar.

To verify the rules, at a layer with structure group \(Z_i\) any
two lifts of a given lower array differ by a cube with values
in \(Z_i\) of Boolean polynomial degree at most \(i\). Its coefficients
on supports of size at most \(i\) are independent Haar, except for
those prescribed on the given faces. Prescribing faces through zero
just prescribes the coefficients whose supports are in those faces.
The existence of a lift with those values follows by adjusting any
lift on these supports. For a rooted array, products of the private
fresh bits give every nonconstant monomial of the required degree.
For an unrooted array with a fixed fresh bit one gets the constant
as well. A switch between two private alternatives uses their sum
to supply the constant. In a test on three faces use the indicator of
each alternative and allow at most one such indicator in a monomial.
These coefficients give exactly the Haar distribution of the test,
including when the first alternative has no indicator and is taken
as origin. This proves the assertions by induction over layers.
For independent sampling on prescribed faces, at each layer first
sample the lifts on the desired unions of faces on the appropriate
axes, then extend on the remaining supports. The kernels can be
taken Borel, by using Borel sections of the continuous maps of
compact metric spaces involved. These arguments apply equally to
finite structure groups.

\paragraph{Repair at one root.}
For each \(x\in Y\), let \(\ell(x)\) be the sum of the expected
errors in the \(s\) tests conditioned on the zero vertex in the
initial face being \(x\). Thus \(\int\ell\le s\lambda\).
We construct Borel functions \(r_x\) on \(s\)-cubes rooted at \(x\)
such that, in each of these rooted tests,
\[
 \begin{split}
  \ccE\ccN{ r_x(c_{02})-r_x(c_{01})-b(c_{12})}&\le C_s\lambda
                         \quad\text{for every }x,\\
  \ccE_x\ccE_{c\mid x}\ccN{r_x(c)-b(c)}&\le C_s\lambda .
 \end{split}                                                     \tag{CC3}\label{eq:CC3}
\]
The subscript \(x\) in the second line averages over Haar roots.
The point is that the complementary face \(c_{12}\) in the first
line is unrooted.

Take two independent Haar \(s\)-cubes \(A,B\) rooted at \(x\).
Fill a \(2s\)-cube on their disjoint sets of axes by the conditional
Haar rule. Starting with \(A\), replace its axes one at a time by
the corresponding axes of \(B\). At a replacement in slot \(i\),
use the \(s\)-cube joining the old and new far faces in that slot,
with the other axes as currently selected. Sum \(b\) on these
joining cubes and denote the result by \(w(A,B)\), leaving the
random cross-coefficients implicit. We claim
\[
 \begin{split}
  \ccE\ccN{w(A,B)-b(B)+b(A)}&\le s\ell(x),\\
  \ccE\ccN{w(A,B)+w(B,C)-w(A,C)}&\le C_s\lambda .
 \end{split}\tag{CC4}\label{eq:CC4}
\]
In the second line start with three independent cubes through \(x\)
and use one Haar filling of all the axes. The first line is just the
sum of the rooted tests.

For the second line it suffices to commute consecutive replacements
in different slots and combine consecutive replacements in one slot.
The latter is an unrooted test on three faces since all three alternatives
are fresh axes. To see the commutation, call the slots \(i,j\) and the
old and new far ends \(a,b'\) and \(u,v'\), respectively.
Let \(W_i(t)\) be \(b\) on the joining cube in slot \(i\) with
slot \(j\) going from zero to \(t\). Define \(W_j(t)\) analogously.
The difference \(W_i(v')-W_i(u)\) is, up to a single test error,
\(b\) on the cube with slots \(a\to b'\) and \(u\to v'\).
The difference \(W_j(b')-W_j(a)\) is the same quantity up to one
test error. Both tests are unrooted because the other slot already
uses two fresh alternatives. At most \(s^2\) commutations and
\(s\) combinations are required. This gives \hyperref[eq:CC4]{(CC4)}.

Conditional on \(A,B,C\), the three fillings on the pairs are
independent. By resampling the first of them in \hyperref[eq:CC4]{(CC4)}, two samples
of \(w(A,B)\) given \(A,B\) have expected distance at most
\(2C_s\lambda\) on average. Choose \(W(A,B)\) minimizing the
conditional expected distance. This is a Borel choice, for example
using the least representative in \([0,1]\) among the minimizers.
It changes \hyperref[eq:CC4]{(CC4)} by at most \(O_s(\lambda)\) in mean.
One can now fix the first cube \(A\) to obtain the desired
potential \(r_x(B)=b(A)+W(A,B)\). Here are details ensuring that
even the rooted tests hold uniformly in \(x\).

In the second line of \hyperref[eq:CC4]{(CC4)} one may replace \(B,C\) by two rooted
cubes differing in only one slot and use just the complementary
\(b(c_{12})\) for the link from \(B\) to \(C\). Sample a third
independent cube \(A\) and use the \(2s+1\) fresh axes for this
configuration. Commute the last replacement past the other slots,
then combine it with the previous replacement in the same slot.
All the resulting errors are still in unrooted tests. Each of the
two paths starting at \(A\) separately has the original law, so
one may replace their sums by \(W\) as before.

In particular, averaging the choice of \(A\), the first error
in \hyperref[eq:CC3]{(CC3)} summed over all slots is at most \(K_s\lambda\).
The mean distance to \(b\) for the resulting candidate is at most
\(K_s(\ell(x)+\lambda)\), by the first line of \hyperref[eq:CC4]{(CC4)}.
One may take \(K_s=100(s+1)^4\). A single choice can satisfy
both bounds with a factor four. To ensure Borel dependence, use
the countable family of simple maps on \(Y^{V_s}\) from the algebra
of a countable base with rational circle values. They are dense
in the mean distance for every rooted law. Both sides to be
controlled depend continuously on this metric since the two
rooted marginals are the same. Thus for \(\lambda>0\) we may take
the first simple map satisfying both estimates with a factor eight.
For zero error use instead the following Borel construction.
With rooted law \(\nu_x\) the unit kernel \(e(W(A,B))\) has rank
one almost surely under \(\nu_x^{\otimes 2}\), by the triangle
identity. Here \(e(t)=\exp(2\pi i t)\). Integrate it in \(A\)
against the first indicator of a set from the countable algebra
giving a nonzero \(L^2(\nu_x)\) integral as a function of \(B\).
Normalize to modulus one to obtain a phase satisfying the first
identity exactly almost surely. Where \(\ell(x)=0\) use \(b\)
itself instead. For a cyclic component of order \(q\) embed
it as the \(q\)-th roots of unity. The normalized phase just
obtained has almost surely constant \(q\)-th power. Divide
by the principal \(q\)-th root of this constant, using an
arbitrary value on exceptional inputs. These choices give \hyperref[eq:CC3]{(CC3)}.

\paragraph{Uniformization.}
We use the tricube identity for exact cocycles
\cite[Lemma~3.3.31]{Alg} and estimate the error in its approximate version.
Fix any \(s\)-cube \(c\), with no typicality requirement.
Append \(s\) fresh axes. For \(v\in V_s\) use the rooted cube
\(c_v^*\) obtained by reading the old and fresh axes at
\[
                    (v_i(1-u_i),u_i)_{i=1}^s
                   \qquad (u\in V_s).
\]
Set
\[
         T(c)=\sum_{v\in V_s}\chi(v)r_{c_v}(c_v^*).
\]
Two extra sets of fresh axes give \(T,T'\). Replace one fresh
axis at a time. In a single summand, \hyperref[eq:CC3]{(CC3)} evaluates the change
by \(b\) on the joining far faces, with mean error at most
\(8K_s\lambda\). For the two vertices differing only in the
replaced slot these joining cubes are identical and the signs
opposite. Summing gives, uniformly in \(c\),
\[
                 \ccE\ccN{T(c)-T'(c)}
                       \le s2^s\,8K_s\lambda .                  \tag{CC5}\label{eq:CC5}
\]
The two fresh batches are conditionally independent given \(c\).
In the successive abelian layers their free coefficients use disjoint
supports, since the only common face is the prescribed old cube.
Take \(b_1(c)\) to minimize the mean distance to \(T(c)\).
Its mean distance to \(T(c)\) is bounded by \hyperref[eq:CC5]{(CC5)}. Under Haar \(c\),
the mean distance to \(b(c)\) is \(O_s(\lambda)\) as well. Indeed
replace \(r\) by \(b\) using the second part of \hyperref[eq:CC3]{(CC3)} and use the
relation between three faces successively in all the slots. In each slot
the value on the original segment is the difference of the two
values with the respective endpoints as starts and the fresh point
as common end. Every test has the unconditioned Haar law.
The number of such differences is at most \(2^s-1\).

For any three prescribed joinable faces, couple the three
\(T\)'s so that \hyperref[eq:CC1]{(CC1)} holds exactly for them. Use the same
fresh far end in the distinguished slot for all three faces,
and use the same fresh directions in all other slots. More
explicitly, place the prescribed faces at \(0,e_1,e_2\) on
two extra bits and take a third fresh bit with far end \(e_3\).
Complete the old corner and append all fresh bits. In a summand
starting at an old vertex, switch its slot from the corresponding
old alternative to \(e_3\). In the other slots use the rule in
\hyperref[eq:CC5]{(CC5)}. The same middle summands now cancel. To see that every
pair has the correct law for its sum, work layer by layer on
this array of alternatives. The old values on the pair are
prescribed. A coefficient involving a fresh bit is free.
For each monomial in the other slots involving a fresh bit,
a constant and one old alternative indicator span the affine
functions on the selected old pair, with the degree cost of
the indicator equal to one. The third alternative has its own
fresh indicator. Products of two alternatives in one slot are
never read. These are precisely the freedoms obtained by
appending a fresh end to the ordered pair itself, including
when neither endpoint is the original zero. This is the
coefficient argument of the sampling conventions above and
also proves existence of the old corner filling by prescribing
the coefficients of the two individual alternatives at each layer.

Consequently \(b_1\) has error bounded by \(3s2^s\,8K_s\lambda\)
in \hyperref[eq:CC1]{(CC1)} \emph{uniformly}. Reversals and permutations of the
old axes need a little care, since the \(r_x\) were not assumed
symmetric. Reversal follows from \hyperref[eq:CC1]{(CC1)}, including repeated faces.
For permutations one uses the hypothesis discussed below.

\paragraph{From uniform to exact.}
Repeat the construction of \(T\) with \(b_1\) at every root.
Write \(T_1(c)\) for this random sum. Pointwise, even for a
prescribed filling,
\(\ccN{T_1(c)-b_1(c)}\le (2^s-1)3s2^s\,8K_s\lambda\).
When this is less than \(1/10\), set
\[
       \rho(c)=b_1(c)+
           \ccE\{T_1(c)-b_1(c)\}_{\rm c}\pmod1 .
\]
In a coupled test on three faces, the real signed sum of the three
centered errors is congruent to a fixed number modulo one and
has magnitude at most \(3/10\). Thus it is constant, so averaging
preserves \hyperref[eq:CC1]{(CC1)} exactly.

\paragraph{Invariance under permutations.}
For an adjacent transposition \(\theta\), put
\(U=\rho-\rho\circ\theta\). On any \((s+1)\)-cube, the difference
between the values of \(\rho\) on two opposite faces, taken in the
order zero minus one, is unchanged if the extra direction exchanges
its role with any of the \(s\) ordered slots. Indeed, keeping all
other slots, evaluate the cocycle on the diagonal from \(00\) to
\(11\) in that square in both orders, using \hyperref[eq:CC1]{(CC1)}.
Three exchanges realize the transposition while returning the extra
direction. Hence \(U\) has identical values on opposite faces.
For a fixed \(c\), append one fresh axis. Each vertex of the new
parallel face is Haar, although the whole face need not have Haar
cube law. The next
argument gives the needed uniform estimate even when the parallel
class is very small.

We record the small-cocycle argument first. It uses only \hyperref[eq:CC1]{(CC1)}.
If \(U\) is exact for \hyperref[eq:CC1]{(CC1)} and \(\ccE\ccN{U}\le h\), set
\(a(x)\) to a minimizer of the mean distance to \(U(A)\) for a
Haar cube \(A\) rooted at \(x\).
In the first line of \hyperref[eq:CC4]{(CC4)} applied to \(U\) the error is zero.
Along the path from \(A\) to an independent \(B\) through that
root, all \(s\) joining cubes are Haar. Thus for every \(x\)
\[
          \ccE_{A\mid x}\ccN{U(A)-a(x)}\le sh,\qquad
          \ccE\ccN{a}\le(s+1)h.
\]
Using the sum over the new directions on any \(c\), this gives
\(\sup_c\ccN{U(c)-\ccD_s a(c)}\le 2^s sh\).
For \(h\) sufficiently small this last difference has a unique
small real lift on all cubes, satisfying \hyperref[eq:CC1]{(CC1)} over the reals by
the triangle inequality. Averaging the sum over the new directions gives this
real lift exactly as \(\ccD_s a'\) where \(a'(x)\) is its rooted
mean. This proves the small-cocycle assertion even without any
permutation hypothesis.

Return to \(U=\rho-\rho\circ\theta\). By the mean transposition
test and \hyperref[eq:CC2]{(CC2)} its mean norm is \(O_s(\lambda)\), hence
\(U=\ccD_s a_0\) with a small mean norm potential.
Since \(U\) is unchanged on parallel faces, append just one fresh
axis to an arbitrary cube \(c\). The values of \(a_0\) at the
vertices on the opposite face have the one-point Haar law.
Thus \(\sup_c\ccN{U(c)}\le2^s\ccE\ccN{a_0}=O_s(\lambda)\).
But \(U=\ccD_s a_0\) is symmetric, and interchanging the slots
negates \(U\). For sufficiently small \(\lambda\) it must be
zero. This proves all the symmetries.

For example, increasing \(C_s\) to \(2^{30(s+1)}\) and taking
\(\lambda_s=2^{-30(s+1)}\) suffices throughout, using the zero
cocycle in \hyperref[eq:CC2]{(CC2)} when \(\lambda\) is large.
All constructions can be made Borel in further Borel parameters.
For a product of circles with the maximum metric the same proof
works verbatim, using coordinatewise lifts only in the two
small real averaging steps. Finite abelian groups with the
discrete metric can be included, since a uniformly small error
in these coordinates is zero. The same estimates hold with the
maximum metric on this product.
\hfill\(\square\)
\endgroup
\begingroup
\newcommand{\qsT}{\mathbb T}
\newcommand{\qsZ}{\mathbb Z}
\newcommand{\qsR}{\mathbb R}
\newcommand{\qsE}{\mathbb E}
\newcommand{\qsP}{\mathcal P}
\newcommand{\qsD}{\mathrm D}
\newcommand{\qsG}{\mathcal G}
\newcommand{\qsN}{\mathcal N}
\newcommand{\qsB}{\mathcal B}
\newcommand{\qsL}{\mathcal L}
\section{Quantitative free presentations for extensions}
\label{sec:quantfree}

This section gives quantitative control of the free-presentation
construction of Candela, Gonz\'alez-S\'anchez and Szegedy
\cite[Section~4]{CGS}. The starting point is a Borel cocycle on an
already presented compact nilspace. Its approximation in mean
controls both the new presentation and a change of fiber coordinates.
In this estimate the mean error has no factor depending on rank,
presentation height or mesh size.

\paragraph{Coordinates.}
A free space \(F\) has coordinates \(x_j\) in \(\qsR\) or \(\qsZ\)
with assigned weights \(w_j\ge1\). Its cubes have ordinary
Boolean degree at most \(w_j\) in coordinate \(j\).
We use a pure presentation \(Y=F/\Gamma\) with \(b\) coordinates
of weights at most \(r-1\), \(r\ge1\).
Write \(\pi:F\to Y\) for the quotient. We use normalized
lattice generators \(\gamma_i\), one per coordinate. At weight
\(w_i\) the generator shifts coordinate \(i\) by \(l_i\),
fixing all the other coordinates of this and lower weights.
Here \(l_i=1\) on real coordinates and \(l_i\) is a positive
integer on discrete ones. In coordinate \(j\) of higher weight
it adds a polynomial of weighted degree at most \(w_j-w_i\).
The leading shifts at each weight generate the corresponding
layer lattice, with no additional elements fixing that layer
except those of higher height. These hypotheses hold starting
from a point and are preserved in the construction below.
Let \(H\ge2\) bound the periods and the absolute values of all
polynomial coefficients in ordinary powers. Use the box
\[
   D=\{x\in F:0\le x_j<l_j\},\qquad s:Y\longrightarrow D
\]
of canonical representatives. Haar measure is product Lebesgue
measure and uniform counting measure on this box, normalized.
Indeed the conditional law on each successive fiber is its
normalized Haar measure.

Let \(Z=\qsT^a\times B\) with
\(B=\prod_{j=1}^c\qsZ/q_j\qsZ\). Use the maximum of circular
distances on the torus and discrete distance on \(B\), denoting
distance to zero by \(\|\cdot\|\). Write
\(Q=\max(1,q_1,\ldots,q_c)\).
Let \(\rho:C^{r+1}(Y)\to Z\) be an exact Borel cocycle.
Use the sign convention that a lift with section labels \(t_v\)
is a cube precisely when \(\qsD_{r+1}t=\rho\) on faces of
dimension \(r+1\). Equivalently, the same equation is imposed on
every such face of higher-dimensional cubes.

\begin{thm}[Presentation of an extension]\label{thm:ext}
Suppose \(0<\xi\le 2^{-200(r+2)^2}\). Assume that \(\rho\)
is within \(\xi\) in Haar mean distance of a table on the
canonical representatives of its vertices. The table uses all
discrete coordinates and at most \(L\ge2\) equal intervals on
each real coordinate. It may also be \(L\)-Lipschitz on each
such box. Put
\[
         T=10+b+H+a+c+Q+L+\xi^{-1}.
\]
The degree-\(r\) extension has a normalized pure presentation
of dimension at most
\[
 b+(a+c)\left(1+
    \#\{\beta\in\qsZ_{\ge0}^b:1\le|\beta|_w\le r-1\}\right),
 \qquad |\beta|_w=\sum_i w_i\beta_i ,
\]
and height at most \(T^{C_r}\). It embeds in an ambient toral
presentation \hyperref[eq:M1]{(M1)} of the same dimension and height at most
\(T^{C_r}\). In the coordinates specified below the point with
original labels \((y,t)\) is represented by
\[
                 (s(y),\widetilde{t-g(y)},0).
\]
The tilde denotes any lift to \(\qsR^a\times\qsZ^c\).
The function \(g:Y\to Z\) is within \(C_r\xi\) in Haar mean
of a table on the base box of resolution at most \(T^{C_r}\).
The constants here are effective and depend on \(r\) alone.
In particular the dimension and resolution statements refer
to the number of coordinates and the number of intervals per
coordinate, respectively. The number of table entries may be
exponential in the dimension.
\end{thm}

\paragraph{Which bounds are needed.}
We use the splitting theorem to choose a section on \(F\).
Neither its modulus of continuity nor the size of any of its polynomial
coefficients will enter a bound. We first subtract a polynomial from this
section. Two different consequences of the subtraction will be needed.
Small translations then change the new section little in Haar mean,
which gives the table approximating \(g\). For two lifts of the
\emph{same} base point the uncontrolled terms cancel pointwise. This gives
a polynomial lift of the change of fiber coordinates with bounded
coefficients, even at exceptional points.

The only regularity of \(\rho\) used is the following consequence
of the table hypothesis. For the small face translations defined
below, the mean change in \(\rho\) is at most \(3\xi\) for
translations in a ball of radius at least \(T^{-C_r}\).
One may assume this condition directly instead, adjoining the
reciprocal radius to \(T\).

\subsection{Polynomial coordinates and commuting translations}

We give some quantitative details of the ambient group. Use
the convention that \(\Gamma\) acts on the left as a group
of maps, so its law is opposite to that of its right-translation
vectors in the group coordinates below. Use ordered generator powers \(m\in\qsZ^b\) for the lattice, writing
their action as \(\gamma_m x\). The representation is unique
and exhaustive by reading successive weights. Both
\(\gamma_m x\) and \(J(m)=\gamma_m 0\) are weighted
polynomial, now allowing real \(m\) by polynomial extension.
Indeed on polynomials the operator
\(U_i f=f\circ\gamma_i-f\) lowers weighted degree by at least
\(w_i\). The pullback of any power is the finite sum
\(\sum_j\binom{m_i}j U_i^j\) on coordinate polynomials, also
for negative powers by the binomial identity. In expanding
all the powers together at most \(r\) applications of difference
operators survive in any term. There are at most
\((b+1)^{O_r(1)}\) such terms. This bounds the coefficients
by \((10+b+H)^{C_r}\). The map \(J\) is triangular, with
leading entries \(l_i m_i\), and its weighted polynomial inverse
has the same type of bounds by solving in increasing weights.

On the ambient real coordinates define
\[
                 x*y=\gamma_{J^{-1}(y)} x .
\]
This is an associative group law. Associativity holds when
the last two arguments belong to \(J(\qsZ^b)\) by composition
of the lattice transformations, and thus everywhere by polynomial
identity. The identity is zero, and inversion is triangular.
The law is of the form \hyperref[eq:M1]{(M1)} with real coefficients. In the
coordinates \(J^{-1}\), it preserves the integer lattice, hence
has rational integer-valued correction polynomials by binomial
interpolation. Their denominators divide a constant depending
only on \(r\), and the coefficient bounds are still polynomial.
The map \(J^{-1}\) thus embeds the quotient into a toral
presentation by taking all real coordinates modulo this right
lattice. It is injective because equal cosets differ by a deck
transformation. It preserves cubes by the weight bounds. It also reflects cubes.
Each ambient lift of any image point differs from a free lift by
an integral deck transformation, so in the original coordinates
it belongs to \(F\). Apply this pointwise to an ambient cube
lift and use the weight bounds on \(J\). These
coordinate changes and the ambient projection have Lipschitz
bounds \((10+b+H+R)^{C_r}\) on boxes of radius \(R\), by the
product rule and the bounded translates in \hyperref[eq:M3]{(M3)}.

Let \(N\) consist of the points whose integer coordinates are all zero. Integer output coordinates of \(x*y\) are independent of
the real coordinates of \(x\). For \(y=J(m)\) with integral
\(m\) this follows from continuity and integer-valuedness on
every real component of \(F\). It then holds by polynomial
identity in the integer coordinates of \(x\) and in \(m\).
Consequently left multiplication by \(n\in N\) preserves the
integer coordinates of every point. In particular \(N\) is a
group, and its left action on \(F\) commutes with all deck
transformations. It acts simply transitively on each real component
by triangularity. Write a point as
\[
 x=n*\iota(z)=(n,z)_{\rm split},\qquad z\in\qsZ^u ,
\]
where \(u\) is the number of integer coordinates and \(\iota\)
puts zero in the real coordinates. This change and its inverse
are weighted polynomial with the preceding bounds.

Write \(N_i\) for elements supported at weights at least \(i\).
An element of \(N_i\) acts by a height-\(i\) translation, since
each added polynomial in coordinate \(j\) has degree at most
\(w_j-i\). It acts on \(Y\) as well. Acting on any
codimension-\(i\) face of a cube preserves Haar cube measure.
Indeed the map on each successive fiber of lifts of a given
lower cube is translation by an array determined by the lower
cube, hence preserves the uniform conditional law. The same
argument on points proves preservation of Haar measure on \(Y\).

For Lie group terminology we follow~\cite{Hall}. The group \(N\) is a real triangular nilpotent group with
Lebesgue Haar measure. Its exponential and logarithm are weighted
polynomial with the same type of coefficient bounds. To see this
directly, the differential equation for \(n(t)=\exp(tX)\) is
\(n'(t)=\partial_2(n(t)*0)X\), where the derivative is in the
second variable evaluated at zero. Solve successively in weight,
integrating polynomials in \(t\). The leading terms are \(tX_i\)
and inversion at \(t=1\) is triangular. Throughout, a ball will
mean a sup-norm coordinate box centered at zero in \(N\). Images
of small balls under products, inverses and the paths
\(\exp(t\log n)\), \(0\le t\le1\), have radii at most
\(T^{C_r}\) times the original radius. In the proof a bounded
number of shrinkings by such factors is allowed.

For \(a_0\in N_i\) close to zero, the face translation on a
Haar cube moves the real coordinates of canonical lifts by at
most \(T^{C_r}|a_0|_\infty\) before reduction into the box.
Integer coordinates are unchanged. The probability that any
vertex crosses a table wall, including a boundary of the box,
is at most \(2^{r+2}b(L+1)T^{C_r}|a_0|_\infty\), using just
the vertex marginals. This proves the mean-change assertion
for \(\rho\) on a ball of radius \(T^{-C_r}\), by Haar invariance
and the two approximation errors.

\subsection{The derivative of an arbitrary splitting}

Give the Borel extension its compact nilspace topology as in
\cite[Propositions~2.4.2 and 2.4.4]{Ctop}. Pull it back to \(F\).
The quotient \(F\to Y\) is a continuous fibration by the deck
parameter argument in Section~\ref{sec:alignment}. The pullback
is a locally compact continuous extension of degree \(r\)
by the abelian Lie group \(Z\), by \cite[Lemma~2.18]{Free}, as in the
proof of \cite[Theorem~4.4]{Free}. The Borel label convention is
\(\qsD_{r+1}t=\rho\). More explicitly, in \cite[Definition~2.4.3]{Ctop} take
\(M(-\rho)\) and write the point with label \(t\) as
\((-\rho)_y+t\) over \(y\). In that definition the discrepancy
from the point to the section is \(-t\), so that the two
minus signs cancel. The section is Borel. The defining tests
of its function-space coordinates are integrals of Borel
functions against the rooted Haar kernels. These are Borel
in \(y\), and a countable collection of continuous tests
suffices on the compact metric spaces in question. Thus
the parametrization by \((y,t)\) is a Borel bijection of
standard Borel spaces, with Borel inverse.
The free splitting theorem \cite[Theorem~4.1]{Free}, in the precise form used in
\cite[Section~4.1]{CGS}, gives a Borel map \(\phi:F\to Z\) with
\[
             \qsD_{r+1}\phi(c)=\rho(\pi c)
                   \quad(c\in C^{r+1}(F)).
\]
Indeed take the zero section in a continuous splitting of the
pullback and read its original Borel fiber labels. To use the theorem
with a free base of step exactly \(r\), one may first take the
product of both spaces in this pullback extension with
\(\mathcal D_r(\qsR)\), using the identity on the added factor.
Restrict a splitting to zero in that factor and project it away.
No extra coordinate is needed in the resulting presentation.
We use no quantitative information about the splitting.

For small \(a_0\in N_i\) consider
\(\Delta_{a_0}\phi(x)=\phi(a_0*x)-\phi(x)\).
Its \((r+1-i)\)-cube difference descends to a cocycle on \(Y\).
To see this, repeat a cube constantly in \(i\) extra directions
and apply \(a_0\) to their common zero face. Evaluating \(\rho\)
on the result gives precisely that difference. The resulting
function of the original cube satisfies the cocycle identities
by concatenating or permuting its original axes. Its Haar mean
norm is at most \(3\xi\). Indeed apply the same face translation
to a Haar \((r+1)\)-cube and subtract the old value of \(\rho\).
The difference is the same function evaluated on its zero
face, which has Haar law. This avoids conditioning the original
approximation error on a degenerate cube.

Apply the small-cocycle assertion following \hyperref[eq:CC2]{(CC2)}, with the
parameter \(a_0\). We obtain jointly Borel functions satisfying
\[
 \Delta_{a_0}\phi(x)=P_{a_0}(x)+h_{a_0}(\pi x),\qquad
 \qsE_Y\|h_{a_0}\|\le\eta,\qquad
 P_{a_0}\in\qsP_{r-i}(F,Z),
 \qquad \eta=3\cdot 2^{30(r+2)}\xi .
\]
Here and throughout this section \(\qsP_j\) consists of
\emph{Borel} maps of degree at most \(j\) in the nilspace sense.
Use the largest applicable \(i\) for each nonidentity element and
zero functions at the identity. A function on \(F\) with all
\((j+1)\)-differences zero has this degree, since vanishing on
all such faces characterizes a degree-\(j\) cube in the target.

For small \(a_0,b_0,a_0 b_0\in N\), writing juxtaposition for
the group law, the polynomial
\[
 P_{a_0 b_0}(x)-P_{a_0}(b_0*x)-P_{b_0}(x)
\]
descends to \(Y\), of degree at most \(r-1\), and there has
mean norm at most \(3\eta\). This follows by cancellation and
Haar invariance. Such a polynomial is constant. In fact for
each root, the alternating identity on a Haar \(r\)-cube through
that root bounds its value in norm by \(3(2^r-1)\eta\), since
all other vertices have Haar marginals. The finite component is
therefore zero, and the centered torus lifts have identically
vanishing real alternating sums, by smallness. Averaging the same
identity over the other vertices proves constancy.
Denote this constant by \(c(a_0,b_0)\), now lifting it to
\(\qsR^a\) with sup norm at most \(3\eta\). By associativity it
satisfies the real cocycle identity
\[
      c(v,w)+c(vw,t)=c(v,wt)+c(w,t)
\]
on the local domain, since the four terms sum with signs to an
integer vector of norm less than one.

\paragraph{Polynomial classes.}
In the rest of the proof write \(x=(n,z)_{\rm split}\).
A Borel polynomial of degree \(j\) into the torus is a sum
modulo one of terms
\[
        c_{\beta\gamma} n^\beta \binom z\gamma ,
        \qquad |\beta|_w+|\gamma|_w\le j .
\]
The coefficients with \(\beta\ne0\) are unique real vectors.
Those with \(\beta=0\) are unique modulo one. Finite-valued
polynomials into \(B\) use only \(\beta=0\), with coefficients
in \(B\). Here \(\binom z\gamma\) is a product of binomial
polynomials. For verification, differences in coordinate
directions of total weight exceeding \(j\) vanish, by putting
each change on a disjoint upper face of codimension its weight.
First take integer differences to obtain the binomial expansion,
then treat the real variables. The top ordinary difference is
symmetric, multiadditive, independent of the base point, and
Borel. A Borel homomorphism from a real vector space to a torus
is linear modulo one, and one into a finite group is zero.
Applying this fact in one argument at a time gives a unique
real multilinear lift of a positive-order multiadditive map.
Indeed the linear coefficients in the first variable are recovered
by limits along rational steps and hence are Borel and additive
over the reals in the others. Subtract the diagonal of this
lift divided by the factorial and descend in order. Coordinate
differences of excessive weight remove all terms of excessive
weight. This also proves Borel dependence of the coefficients
on Borel parameters.

Let \(M=\qsP_{r-1}(F,Z)/\{\text{constants}\}\).
It is a product of real vector spaces, tori and finite groups
by this description. Its real covering vector space on the
identity component is
\(\widetilde M=\qsP_{r-1}(F,\qsR^a)/\{\text{constants}\}\).
Precomposition by \(x\mapsto v*x\) defines a smooth right action
on these groups, denoted \(R_v\). In fact the discrete variable
\(z\) is unchanged, and substitution in the real polynomial
is triangular in the weighted degrees. The polynomial classes
\(p_v=[P_v]\) satisfy
\[
                       p_{vw}=R_w p_v+p_w .
\]
They depend continuously on \(v\) near the identity. Indeed
\(v\mapsto (v,p_v)\) is a Borel local homomorphism into the
semidirect product with law
\((v,p)(w,q)=(vw,R_w p+q)\).
For any identity neighborhood in the target, cover it and the
rest of the target by countably many translates of a smaller
neighborhood whose pairwise quotients within a translate lie
in the given one. Some preimage in a small compact domain
has positive Haar measure. Its difference set contains an
identity neighborhood by continuity of translation in \(L^1\).
This proves continuity at the identity and then locally.

Lift \(p_v\) continuously to \(\widetilde M\) very near zero,
with lift zero at zero. The displayed identity holds exactly
there after shrinking, since discrepancies lie in a discrete
kernel. Along each one-parameter subgroup \(v(t)=\exp(tX)\),
the lifted function \(q(t)\) is smooth. Indeed
\(q(t+s)=R_{v(s)}q(t)+q(s)\), and integrating this equation
against a smooth compactly supported density in \(t\) expresses
\(q(s)\) as a difference of smooth functions. Products of basis
one-parameter subgroups give smoothness in a neighborhood of
the identity, since their product map has invertible differential there. If \(A\) is the differential of the lift at zero,
then
\[
          q(t)=\int_0^t R_{\exp(sX)} A(X)\,ds .
\]
For a coordinate of weight \(i\), its image under \(A\) has
degree at most \(r-i\) in \((n,z)\) modulo constants, by the
choice on \(N_i\). Thus the formula at \(t=1\), with
\(X=\log v\), is a polynomial in \((v,n,z)\) of total weight
at most \(r\), modulo constants in \((n,z)\).
Use the representative \(Q_v\) equal to zero at \((0,0)\).
Indeed each component of \(X\) of weight \(i\) is multiplied by
a polynomial of weight at most \(r-i\), and the substitutions
preserve the weight bounds. No bound on the coefficients of
\(A\) is assumed.

This same polynomial represents \(p_v\) on a ball of radius
at least \(T^{-C_r}\), even if the initial continuity neighborhood
was much smaller. The formula for \(Q_{vw}\) modulo constants
is a polynomial identity, hence holds everywhere. For any \(v\)
in the stated ball the path \(\exp(t\log v)\) stays inside the
original domain of the small derivatives. Put \(u=\exp((\log v)/m)\), choosing \(m\) large enough for the
initial agreement to hold at \(u\). The two recursions
\[
 p_{u^{j+1}}=R_u p_{u^j}+p_u,\qquad
 [Q_{u^{j+1}}]=R_u[Q_{u^j}]+[Q_u]
\]
hold at every intermediate point, since \(u^j\) and \(u^{j+1}\)
are in the original domain. They give \([Q_v]=p_v\) exactly.
There is no accumulation of error and no size bound uses \(m\).
The finite components of the classes vanish by the same argument.
Thus
\[
 P_v=Q_v+\lambda(v)\pmod1,\qquad
 c_Q(v,w)=Q_{vw}-R_w Q_v-Q_w=-Q_v(w,0),
\]
where \(\lambda\) is a Borel constant in the spatial variables,
and \(c_Q\) is an ordinary real polynomial in \((v,w)\) of
weight at most \(r\). We have suppressed the finite component
in this formula. On that component \(P_v\) is a constant and
these constants form a Borel local homomorphism from \(N\) to
\(B\). They vanish on the controlled ball by continuity at the
identity and subdivision.

\subsection{Bounding the change of splitting}

Use \(\partial f(v,w)=f(vw)-f(v)-f(w)\).
So far \(c=c_Q+\partial\lambda\) modulo one. Although
\(c_Q\) may have very large coefficients, \(c\) has a uniformly
small real lift. We exploit this distinction by smoothing in one
group variable only. Let \(\omega\) be a smooth probability
density supported on a small ball of radius \(T^{-C_r}\) where
all the preceding identities are valid together with the needed
products. Set
\[
 b_1(v)=\int c(v,t)\omega(t)\,dt,\qquad
 c_1=c+\partial b_1,\qquad \lambda_1=\lambda+b_1\pmod1 .
\]
The real cocycle identity gives
\[
    c_1(v,w)=\int [c(v,wt)-c(v,t)]\omega(t)\,dt .
\]
Hence \(\|b_1\|_\infty\le3\eta\), \(\|c_1\|_\infty\le6\eta\).
The function \(c_1\) is smooth in its second variable with first
derivatives bounded by \(T^{C_r}\) uniformly in the first.
Indeed change variables by left invariance and differentiate
\(\omega(w^{-1}t)\). For a product of copies of a fixed scaled
one-dimensional bump, each partial derivative of the density has
\(L^1\) norm at most a constant times the reciprocal radius,
independently of dimension. The other derivatives here are of
group operations on a bounded box. The same reasoning bounds
every fixed order of differentiation in the second variable.

The map \(\lambda_1\) is smooth in the small ball.
To verify this without assuming regularity of \(\lambda\), take
one circle component and write \(e(t)=\exp(2\pi i t)\).
The equation gives
\[
 e(\lambda_1(vw))=e(\lambda_1(v))e(\lambda_1(w))
               e(c_1(v,w)-c_Q(v,w)).
\]
Integrate in \(v\) against a smooth compactly supported test
for which the integral of \(e(\lambda_1(v))\) is nonzero.
The integral on the left is smooth in \(w\) by a change of
variables. The coefficient of \(e(\lambda_1(w))\) on the right
is smooth and nonzero at the identity. This proves smoothness
near zero. For each fixed \(v\) the same equation propagates
smoothness to a neighborhood of \(v\). The nonzero integral was needed
only for smoothness. We require no lower bound on it and take no
derivative estimate from the quotient of these two integrals. We may thus use a smooth
real lift of \(\lambda_1\) normalized at zero in a smaller ball,
still of radius at least \(T^{-C_r}\), since that ball is
contractible. There
\(c_1=c_Q+\partial\lambda_1\) holds over the reals for
\(v,w\) in a suitably smaller box. For fixed \(v\) the integer
discrepancy is continuous in \(w\) and vanishes at zero.

Put \(X=\log v\) and differentiate in the second variable
at the identity along \(\exp(tX)\). Integrating gives
\[
 \begin{split}
 p(v)&=d\lambda_1(0)X-
     \int_0^1\partial_2 c_Q(\exp(tX),0)X\,dt,\\
 \lambda_1(v)-p(v)&=\int_0^1\partial_2 c_1(\exp(tX),0)X\,dt .
 \end{split}
\]
Thus \(p\) is a real polynomial of weight at most \(r\), since
differentiating in a coordinate removes its weight and multiplication
by that coordinate of \(X\) restores it at most. The second
line has norm at most \(T^{C_r}|v|_\infty\).
Consequently
\[
   c_*(v,w)=c_Q(v,w)+\partial p(v,w)
\]
has coefficients bounded by \(T^{C_r}\). In fact on a box
of radius at least \(T^{-C_r}\) the polynomial equals
\(c_1-\partial(\lambda_1-p)\), bounded by \(T^{C_r}\).
Interpolate at most \(r\) variables at a time with all other
variables set to zero, using \(r+1\) equally spaced nodes per
variable. This bounds each coefficient with a loss polynomial
in the reciprocal radius for fixed \(r\).
We also have
\[
           \|\lambda(v)-p(v)\|\le 3\eta+T^{C_r}|v|_\infty .
\]

Write \(Q_v^*=Q_v+p(v)\), and change the splitting by
\[
        P(n,z)=Q_n^*(0,z),\qquad \phi_* =\phi-P\pmod1
\]
on the torus factors only. Here \(P\) is a globally defined
polynomial of weight at most \(r\). Thus the cube equation for
\(\phi_*\) is unchanged. The polynomial identity
\(Q^*_{vn}=R_n Q_v^*+Q_n^*+c_*(v,n)\) gives, for every
\((n,z)\) and small \(v\),
\[
 \Delta_v\phi_*(n,z)=
   -c_*(v,n)+\lambda(v)-p(v)+h_v(\pi(n,z)).
\]
Terms before \(h_v\) are zero in the finite component.
The coefficients of \(c_*\) are controlled and \(c_*(0,n)=0\).
On the bounded representatives \(x\in D\), the split variable
\(n\) has size at most \(T^{C_r}\). Shrink the radius once more
to \(T^{-C_r}\) so the polynomial term and the size-dependent
part of the preceding bound for \(\lambda-p\) each cost at most
\(\xi\). We have proved
\[
            \qsE_{x\in D}\|\phi_*(v*x)-\phi_*(x)\|
                               \le 4\eta+2\xi
\]
uniformly for these \(v\). If \(N\) is trivial all arguments
with real derivatives are vacuous and we may simply take
\(\phi_*=\phi\).

\paragraph{Recovery of the original section.}
Set \(g(y)=\phi_*(s(y))\).
Embed \(Z\) in a real space with the sup norm by using the
sine and cosine of each angle and the unit-vector indicators
of the finite components separately. This distorts distances
by absolute factors only. Average this embedded \(\phi_*\) at
\(v*x\) against a smooth product probability bump in the last
small ball. The resulting function has mean sup-norm error
\(O(\eta+\xi)\) on \(D\) by the displayed bound. On each
fixed discrete slice its Lipschitz constant in the real coordinates
is at most \(T^{C_r}\), by changing variables from \(v\) to
\(vn\) in the split coordinates and using the same derivative
estimate for the density. A grid of resolution \(T^{C_r}\)
therefore approximates this function uniformly within \(\xi\).
Project the value at each grid box to a nearest element of the
embedded group, at a cost at most twice the previous error
against the true values. More explicitly, if \(j\) denotes the embedding, \(A(x)\) the smoothed
function and \(x_C\) the center in the same discrete slice, a nearest
value \(j(z_C)\) to \(A(x_C)\) satisfies
\[
 \|j(z_C)-j(\phi_*(x))\|_\infty
 \le 2\xi+2\|A(x)-j(\phi_*(x))\|_\infty \quad(x\in C).
\]
Integrate over \(D\) once. This proves the table claim with no factor
for the number of cells or the dimension of the embedded group.

\subsection{Bounding the deck transformations and the extension}

For the left action of a lattice element \(h\), put
\[
      d(h,x)=\phi_*(x)-\phi_*(hx).
\]
This is the fiber displacement on passing to the splitting.
It is a joint polynomial of weight at most \(r\) on the free
variables \((h,x)\), with \(h\) in its ordered integer coordinates.
Indeed \((h,x)\mapsto hx\) preserves cubes by its polynomial
formula, and the two arrays project to the same cube in \(Y\).
Their \((r+1)\)-differences under \(\phi_*\) therefore agree.
Also \(d(gh,x)=d(h,x)+d(g,hx)\).

\begin{auxlem}[Displacement under a deck transformation]
In ordered lattice coordinates there is a polynomial lift
\[
 D(h,x)\in\widetilde Z=\qsR^a\times\qsZ^c,\qquad
 D\bmod\Lambda=d,\qquad D(1,x)=0,\qquad
 \Lambda=\qsZ^a\times\prod_{j=1}^c q_j\qsZ .
\]
It has total weight at most \(r\) in \((h,x)\) and coefficients bounded by
\(T^{C_r}\).
\end{auxlem}

\begin{proof}
Write \(x=(n,z)\), \(hx=(n',z')\) in split coordinates.
For every small \(v\in N\) we have
\[
 \begin{split}
 d(h,v*x)-d(h,x)
 &=\Delta_v\phi_*(x)-\Delta_v\phi_*(hx)\\
 &=-c_*(v,n)+c_*(v,n')\pmod{\Lambda}.
 \end{split}
\]
In this formula include zero finite components in \(c_*\).
Indeed left translation by \(v\) commutes with \(h\).
The two occurrences of \(\lambda(v)-p(v)\) cancel, as do those of
\(h_v\), since \(\pi(hx)=\pi(x)\). This uses the identity for the derivative
at \emph{every} point. Its mean estimate would not suffice.

Let \(b_h(z)\) denote the \(N\)-component of \(h\iota(z)\) in split
coordinates. It is a weighted polynomial in \(h,z\) with coefficients
bounded by \(T^{C_r}\), by the ordered powers and the split coordinate
change. Set \(n=0\) above and use \(c_*(v,0)=0\). We obtain
\[
 d(h,(v,z))=d(h,(0,z))+c_*(v,b_h(z))\pmod{\Lambda}.
 \tag{D1}\label{eq:deckchange}
\]
For fixed integer \(h,z\) the difference on the left after subtracting
\(d(h,(0,z))\) has a real polynomial lift vanishing at \(v=0\)
on the torus factors, by the polynomial description above. Its finite
component vanishes. The real lift agrees with the displayed polynomial
on the small ball, since the difference there is continuous,
lattice-valued and zero at \(0\). Hence \hyperref[eq:deckchange]{(D1)}
holds for all \(v\). In particular the polynomial supplying the
dependence on \(v\) has bounded coefficients by substitution into
\(c_*\). No coefficient of \(Q_v\) or \(p\) is estimated separately.

The remaining term \(d(h,(0,z))\) is a polynomial of weight at most
\(r\) on integer variables alone. In its binomial expansion lift each
coefficient to a centered torus representative and to integer representatives
of size at most \(Q\) in the finite coordinates. Terms independent of
\(h\) vanish since the identity has lattice coordinates zero. Also
\(b_h(z)=0\) for \(h=1\) and \(c_*(v,0)=0\).
Adding the two lifts in \hyperref[eq:deckchange]{(D1)} and returning
from split coordinates gives the required \(D\).
\end{proof}

We need only the deck identity modulo \(\Lambda\). Its discrepancy
for \(D\) takes values in \(\Lambda\), and will be recorded in
additional integer coordinates.

\paragraph{The polynomial coordinates of the new free space.}
We spell out the rest of the construction in \cite[Sections~4.2--4.5]{CGS}
to track size. Let \(V\) be all \(\Lambda\)-valued polynomials
on \(\Gamma\) of weight at most \(r-1\), and \(U\) those vanishing
at the identity. Use the integral coefficients of the binomial
basis in a lattice basis of \(\Lambda\). In \(U\) a coefficient
at \(\beta\) has weight \(r-|\beta|_w\).
Form the free space with coordinates
\[
          (x,t,u)\in F\times\mathcal D_r(\widetilde Z)\times U
\]
and associate to it the polynomial
\(f(g)=t+D(g,x)+u(g)\) of the lattice variable \(g\).
The old generators act by \((x,f)\mapsto(hx,f(\cdot h))\),
and \(w\in V\) acts by \((x,f)\mapsto(x,f+w)\).
The first action in coordinates reads
\[
 \begin{split}
 x'&=hx,\qquad t'=t+D(h,x)+u(h),\\
 u'(g)&=D(gh,x)+u(gh)-D(h,x)-u(h)-D(g,hx).
 \end{split}
\]
The function \(u'\) is lattice-valued by the deck cocycle
identity, is zero at the identity, and has degree at most
\(r-1\) in \(g\). For the degree, the terms at \(g\)-weight
\(r\) cancel because right multiplication shifts each coordinate
of \(g\) by a polynomial of lower weight and the top \(g\)-terms
of \(D\) are independent of \(x\).
All formulas are polynomial of the required coordinate weights.
Indeed the right side for \(u'\) has total weight at most \(r\),
including the lattice variables \(g,h\).
Extracting the binomial coefficient at \(\beta\) leaves weight
at most \(r-|\beta|_w\) in the other variables.
On subtracting the old coordinates the differences vanish
at \(h=1\). For \(h\) of height \(i\) this lowers all the
remaining degree bounds by at least \(i\), giving a translation
of that height. The action of \(V\) simply adds its constant
in the \(t\)-coordinate and the other coefficients in \(U\).
In particular no choice of a bounded section for the orbit relation
is needed to bound these polynomials. To obtain a coefficient at
\(\beta\) evaluate the corresponding finite difference at \(g=1\)
(the zero lattice parameter). This uses at most \(2^{|\beta|_1}\)
values with integral arguments of size at most \(r\), and then divides
by the relevant period in the lattice basis. The same operation on
each real monomial in the remaining variables preserves the bound
\(T^{C_r}\).

These transformations give a pure normalized lattice. At each
weight lift the old generators and cancel their possible
constant shifts in \(U\) at that weight by using the corresponding
generators of \(V\). The resulting leading shifts are precisely
the old ones, the unit shifts of the coordinates of \(U\),
and the top period shifts of \(\Lambda\). There are no additional
ones. Indeed each group element is a reindexing by \(h\) followed
by addition of a polynomial \(w\in V\), since reindexing
preserves \(V\). If all lower weights are fixed, the old action
forces \(h\) to have at least the current height, and the lower
coefficients of \(w\) in the new grading must then be zero.
All coefficients of these generators are bounded by \(T^{C_r}\)
by the formulas and finite differences of orders at most \(r\). In
using a presentation later we include the polynomial lift \(D\)
in the bound on the tower height. Equivalently we may recover such a lift
by applying the ordered powers of the lifted old generators
to \((x,0,0)\) and taking the new top coordinate. This gives
the same displacement modulo the periods and has polynomial
bounds by the ordered generator calculation.

The map from these coordinates to the original extension is
\[
                (x,t,u)\longmapsto
                     (\pi x,t\bmod\Lambda+\phi_*(x)).
\]
To see that the fibers are precisely the orbits just described,
first align
the base lifts and then use the period and \(U\)-shifts.
It takes cubes to cubes by the equation for \(\phi_*\).
Conversely lift any base cube to \(F\), subtract \(\phi_*\)
at its vertices, and lift each multilinear coefficient of the
remaining degree-\(r\) group cube to \(\widetilde Z\), taking
the auxiliary coordinates zero. This gives a lift of every
cube. The map is continuous in the compact extension topology
by the initial free splitting and continuity of the polynomial
change of splitting. The normalized presentation and the
ambient construction at the start now give the claimed toral
embedding and the representative formula.

\paragraph{Dependence on the parameters.}
All sizes above are polynomial in \(T\) for fixed \(r\).
For clarity, in counting coefficients one weighted substitution,
derivative, finite difference or interpolation on \(r+1\)
nodes per variable of a monomial has at most
\((2+m)^{O_r(1)}\) summands in dimension \(m\). For
interpolation use only the variables of the desired monomial.
The dimensions are at most
\((2+b+a+c)^{r+2}\). Triangular inversion, the exponential
formula and the generator-power calculation have at most
\(O(r)\) stages, since weights strictly increase or the residual
degree strictly decreases. The analytically uncontrolled
coefficients of \(Q_v\) and \(p(v)\) never occur in the size
bounds. We use only the interpolated polynomial \(c_*\).
The inverse radii of the finitely many smaller balls used in
the argument are obtained by multiplying the preceding inverse
radius by polynomial derivative bounds for fixed-degree maps.
These observations also give an elementary bound when the
rank or the periods vary.
\hfill\(\square\)
\endgroup
\begingroup
\subsection{Alignment, translated charts and conditional Haar laws}
\label{sec:alignment}

We record the metric details used for the two changes of cube
law below. Work in any of the normalized pure presentations
just constructed and use \hyperref[eq:M3]{(M3)} in the coordinates $J^{-1}$,
with mesh $1/8$ including endpoints, maximum norm and no
rescaling. Products may also use the maximum of the separate
metrics. All constants $K$ in this subsection can be taken at
most $(10+b+H+2^m)^{C_r}$, increasing the exponent at a bounded
number of steps. Here $b,H$ bound all dimensions, heights and
periods being compared, $r$ bounds the weights, and $m$ is
the largest cube dimension used. Write $G$ for the ambient
group in the original free coordinates, before applying
$J^{-1}$, so that deck transformations are right multiplications
by $J(\mathbb Z^b)$.

\paragraph{Free lifts and layers.}
If two free cubes $x,\hat x$ project to the same cube, the deck
parameters taking $\hat x$ to $x$ are the integer array
$J^{-1}(\hat x^{-1}*x)$. This is a cube of the indicated weights
by polynomiality. The same holds on each face of a corner.
In particular the quotient map is a fibration. Given a corner
lift over a whole quotient cube, compare it with the restriction
of any complete free lift. Extend the deck parameters from
the corner by setting the missing full-support multilinear
coefficient to zero, after reflecting to place the missing vertex
at the all-ones vertex. This is an integer cube, since all
proper-support coefficients satisfy the degree bounds on the
given faces. Apply it to the complete lift.

The layer at weight $j$ is the product of the circles and
cyclic groups of periods $l_i$ in that weight. Indeed after
fixing a lower lift, the remaining freedom at weight $j$
is precisely addition of these periods. On cubes one may
align any two lower lifts by the same deck argument on the
truncation, extending the deck parameters by zeros in higher
weights. Thus the difference in that layer is a Boolean
polynomial of degree at most $j$ modulo the periods, and every
such difference is allowed by lifting its coefficients.
This also proves the successive uniform-coefficient description
of Haar cubes. Integer coordinates of period one add trivial
factors. In the presentation of the extension the coordinates
in $U$ all have this property.

A cube has free lifts bounded by $2^m H$. Reduce its
multilinear coefficients successively by weight. In each
coordinate subtract integer multiples of $l_i$ from each
coefficient of allowed support, by applying the corresponding
generator powers on the upper faces of those supports.
These are cube-preserving actions by weighted polynomiality
and do not affect earlier weights.

\paragraph{Quantitative alignment.}
Projection is $K$-Lipschitz on boxes of this size, allowing
a fixed polynomial increase of the size. Indeed in a comparison
of the two sums in \hyperref[eq:M3]{(M3)} there are at most two contributing
lattice elements per center. Their coordinates are bounded
by applying group division to the given representative and
a point in a box of radius two. All polynomial operations
on these boxes are bounded in value and derivative by the
stated estimates. Conversely if the quotient distance is
$e<1/32$, choose a translate of one point in the unit box
in $J^{-1}$ coordinates. Some tent has value at least $1/8$,
and the other point has value at least $1/16$ there.
Division of its vector sum by its scalar sum recovers a
translate of each point, with difference at most $64e$.
Undo the first lattice translation on both points and return
by $J$ to obtain a translate of the second lift within $Ke$
of the first. These arguments also work on products by aligning
the factors separately. They imply a Lipschitz bound for
projection between truncations by projecting the aligned lifts.

Let $x,\hat x$ be bounded free lifts of two quotient cubes
within $e$ vertexwise. If $e$ is sufficiently small, say
$e<1/K$ after increasing $K$, take lattice parameters $p_v$
giving the preceding alignment at each vertex. Then
\[
 \|p_v-J^{-1}(\hat x_v^{-1}*x_v)\|_\infty\le K_0 e
\]
with $2^m K_0 e<1$. Every coefficient of excessive support
in $p$ is therefore an integer of modulus less than one.
Thus $p$ is a cube, and
\[
      u_v=(\hat x_v*J(p_v))*x_v^{-1}
\]
is a group cube with $\|u_v\|_\infty\le K e$.
It lies in $N$. Indeed the aligned lifts have identical
integer coordinates by their closeness, and the action of $N$
is transitive on each such component. This also proves the
small correction assertion for two points.

Extend $u$ constantly on any additional axes. Left multiplication
by this array transports Haar continuations of the first cube
to Haar continuations of the second, moving all points by at
most $Ke$. For the metric bound use bounded representatives
of each point. The action respects deck identifications,
preserves cubes by the polynomial group law and has inverse
given by $u^{-1}$. In weight $j$ its change to the coordinates
is determined by $u$ and the lower coordinates. Consequently
on every fiber of possible lifts of a lower array it translates
the free polynomial coefficients of that layer, with prescribed
coefficients transported to the new prescribed values.
This preserves the conditional uniform law successively at
each layer, including for a single prescribed vertex.

\paragraph{Lifting the translations and recovering a section.}
For an extension as above write $G'$ and $J'$ for its larger
group and coordinate map, and $p$ for projection to the
original coordinates. Order the new generators compatibly
with the old order. Each projects either to its old generator
or to the identity, so $pJ'=Jp$ on lattice parameters and
hence by polynomial identity on real parameters.
The action formula then gives $p:G'\to G$ as a homomorphism.
A small cube in $N$ lifts to a small cube in $N'$ by setting
all extra coordinates to zero. Thus the same transport lifts
to the extension. Also projection on the quotients is
$K$-Lipschitz by alignment upstairs.

Use any half-open fundamental intervals of length one with
initial points in $[0,1]$ for the continuous base coordinates.
Keep the usual representatives of the discrete coordinates.
If $y$ is at coordinate distance at least $t>0$ from every
continuous cut and $d(y,\hat y)<\min(t,1)/K$, alignment forces
the two chosen representatives themselves to be within
$K d(y,\hat y)$. Otherwise the first nonzero deck parameter
would move a coordinate by a nonzero multiple of its period.
Such a move cannot be close to the interior representative
at that weight, or within one in an integer coordinate.
For points upstairs written $(x,\tilde z,0)$ over these base
representatives the same argument forces the old deck parameters
to vanish. All remaining translations are additions of a
polynomial in $V$. Its shifts in $U$ must vanish as well, by
integrality, leaving only top periods. Therefore the top chart
labels of two close points differ by at most $K$ times their
distance, provided the base is away from the cuts as above.
Conversely close labels over close representatives give close
points, by choosing close bounded lifts of the torus entries.

In particular the alternating sum of the top chart labels
on an exact $(r+1)$-cube changes by at most $Ke$ for a change
of base cube by $e$ away from these cuts. Lift one cube and
transport it by the lifted small group cube. Its alternating
sum depends only on its base and the chart, so no continuity
assumption on the initial Borel splitting is required.
For a change between two such charts the displacement of
fiber labels is $d(h,x)$ for the deck map taking one base
representative to the other. On the overlap away from the
cuts the deck parameter is locally fixed, by alignment and
integer separation, and its size is bounded by group division
on the two boxes. The controlled polynomial lift $D(h,x)$
thus gives the same Lipschitz estimate for this displacement.
\endgroup
\begingroup
\newcommand{\qeE}{\mathbb E}
\newcommand{\qeP}{\mathbb P}
\newcommand{\qeT}{\mathbb T}
\newcommand{\qeR}{\mathbb R}
\newcommand{\qeZ}{\mathbb Z}
\newcommand{\qeD}{\mathrm D}
\newcommand{\qeV}[1]{\{0,1\}^{#1}}
\newcommand{\qeC}{\mathcal C}
\newcommand{\qeM}{\mathcal M}
\newcommand{\qedist}{\operatorname{dist}}
\section{Improving the accuracy of a lift on finite cube laws}
\label{sec:empirical-lift}

We prove a finite counterpart of small-cocycle splitting for a
function on an approximately consistent system. The issue is that
auxiliary cubes sharing a root or sharing some of the original
axes are not given to be conditionally independent. A second
moment argument using rows and columns supplies the needed
comparisons.

\paragraph{Finite laws and auxiliary axes.}
Write \(V_j=\qeV j\), and let the laws of vertex labels through
dimension \(N\) be \(\rho\)-consistent. This means that restriction
along any injective cube morphism changes the corresponding law
by at most \(\rho\) in total variation. Each output bit of such
a morphism is constant, an input bit or its complement, and every
input bit occurs. A vertex rule may use arbitrary labels or
a fixed finite table on the labels. Applying a common rule to
the auxiliary block \((z_{v,w})_{w\in V_h}\) at each \(v\)
costs \(h\) dimensions and preserves \(\rho\)-consistency in the
remaining dimensions, by keeping all the auxiliary axes unchanged.

\begin{thm}[Improving the accuracy of a lift]\label{thm:emp}
Let \(s=r+1\ge2\), and let \(X\to Y\) be a degree-\(r\)
extension by \(Z=\qeT^a\times B\) with a controlled pure
presentation as in Section~\ref{sec:quantfree}. Use the maximum
of the torus and discrete metrics in \(Z\). Write \(p\in X\)
for the vertex variable, \(y\in Y\) for its projection. On an
\(s\)-cube define \(E(p)\in Z\) as its vertical defect over a
nearby exact base cube, with alternating signs
\(\chi(v)=(-1)^{|v|}\). The definition and stability bounds are
given below. Given an output dimension \(D\ge s\) and
\(0<\eta,\sigma\le1\), suppose
\[
 \qeE\|E(p)\|\le\eta,\qquad
 \qeE\qedist(y,C^j(Y))\le\sigma'
             \quad(1\le j\le d_0:=\max(D,3s)).
\]
Then for sufficiently small \(\sigma',\rho\) and sufficiently
large \(N\) there is a new vertex rule on finitely many auxiliary
axes with output \(p_*\) satisfying
\[
                 \qeE\qedist(p_*,C^j(X))\le\sigma
                                   \quad (1\le j\le D).
\]
The rule supplies a binary selector. On its good value the
base is unchanged and the mean vertical displacement, integrated
on this event, is at most \(C_s\eta\). On its bad value the
output is constant. The bad value has mass at most \(C_s\eta\).
The probability of a mixed selector on any of the displayed
output cubes can be made at most \(\sigma\). The constants
\(C_s\) depend only on \(s\), including when \(\sigma\) is
chosen after the presentation. For fixed \(s\) the required
number of dimensions, reciprocal input tolerances and number of
auxiliary axes are polynomial in \(2^D,\sigma^{-1},\eta^{-1}\)
and in the dimension, period and height bounds of the presentation.

The result also holds for a finite list of presentations with an
existing selector. Interpret cubes as belonging to a single
component, and give arrays using different components distance
one to the cube set. The base hypothesis includes the existing
selector. In this version the bad output can be a constant
depending on the existing selector, or a single common constant
with a new dummy component.
\end{thm}

\subsection{Vertical defects in presentation coordinates}

The extension has the intermediate description
\[
     (x,t)\sim(hx,t+d(h,x)),\qquad x\in F,\quad t\in Z,
                   \quad h\in\Gamma ,
\]
where \(d\) has a bounded polynomial lift on \(\Gamma\times F\).
Here \(h\) has ordered integer coordinates. If \(x\)
is a free cube and \(t\) an array, the points represented by
\((x_v,t_v)\) form a cube whenever the labels \(t\) have
Boolean degree at most \(r\). With exact base cube and
\(s=r+1\), the intrinsic vertical defect is \(\qeD_s t\).

Use the maximum distance induced by the ambient metrics \hyperref[eq:M3]{(M3)}.
Below \(K\ge2\) can be increased by fixed powers and factors
\(2^{O_s(d_0)}\). It is at most
\((2^{d_0}+\text{dimension}+\text{height}+\text{period bound})^{C_s}\).
For a \(j\)-array put
\(\delta_j=\qedist(y,C^j(Y))\).
We describe a Borel rule for \(E\) with the following properties.
\begin{enumerate}
\item On \(s\)-arrays with \(\delta_s<1/K\), vertical changes
\(p_v\mapsto p_v+q_v\) change \(E\) by \(\qeD_s q\) exactly.
\item On any array of dimension \(s\le j\le d_0\), there are
labels \(t_v\in Z\) such that simultaneously for every injective
cube morphism \(\theta:V_s\to V_j\),
\[
        \|E(p\circ\theta)-\qeD_s(t\circ\theta)\|
                                            \le K\delta_j .
\]
\item For every \(1\le j\le d_0\),
\[
 \qedist(p,C^j(X))\le K\left(\delta_j+
                   \sum_{\theta}\|E(p\circ\theta)\|\right),
\]
where this sum uses only the ordinary coordinate \(s\)-faces
and is empty for \(j<s\).
\end{enumerate}

Here is a verification including the quantitative choices.
Lift a nearest exact base cube to a bounded free cube \(x\).
A bound \(2^{d_0}\max_i l_i\) is enough. Reduce its multilinear
coefficients one weight at a time by applying the appropriate
generator powers on upper faces. A coefficient at a support of
size at most \(w_i\) is reduced by an integral multiple of
\(l_i\), preserving all earlier weights and cubeness.
For each vertex take a lift \(x'_v\) of the actual base point
near \(x_v\). The alignment bound for \hyperref[eq:M3]{(M3)} gives
\(|x'_v-x_v|_\infty\le K_0\delta_j\), for \(K_0\) of the stated
size. Indeed after applying the coordinate change \(J^{-1}\)
of Section~\ref{sec:quantfree} two nearby cosets have nearby
representatives by dividing the tent sums in a chart of tent
value at least \(1/8\). Translating back on the right and
applying \(J\) has polynomial Lipschitz cost on the bounded
boxes. The deck transformation used is integral, so preserves
the original free space. Two different lifts of a point differ
by at least one in their first differing coordinate.

When \(\delta_j\) is sufficiently small, say below \(1/K\)
after increasing \(K\), the close lift is therefore unambiguous.
Read \(p_v=(x'_v,t_v)\). For \(j=s\) define
\(E(p)=\qeD_s t\), choosing the nearest cube and bounded lift
using the base points alone. For larger errors take zero.
All choices admit Borel rules by compact-valued measurable selection~\cite{Kec}. This proves the first property.

To compare the bounded lift restricted to a subcube with the
lift chosen there separately, write the two exact lifts as
\(x,\hat x\). They project within \(2\delta_j\).
The lattice elements \(h_v\) aligning them have integer
coordinates within \(K_1\delta_j\) of the polynomial array
\[
                 J^{-1}(x_v^{-1}*\hat x_v).
\]
This follows by the same alignment estimate and the polynomial
group operations on bounded boxes. Here and below each \(K_i\)
is of the allowed size. Every multilinear coefficient above its
assigned weight in the array \(h_v\) is an integer of modulus
at most \(2^s K_1\delta_j\), and so is zero for sufficiently
small \(\delta_j\). Thus \(h\) is a lattice cube. Moreover
the corresponding nearby actual lifts satisfy
\(\hat x'_v=h_v x'_v\), by closeness and separation of distinct
lifts. Their labels differ by \(d(h_v,x'_v)\). Replacing
\(x'_v\) by \(x_v\) costs at most \(K_2\delta_j\) per vertex,
with no change in any integer variable for small enough error.
Now \(\qeD_s d(h_v,x_v)=0\) by joint polynomiality.
This proves the second property, increasing \(K\) to allow
the trivial bound for larger errors.

For the last property, use these simultaneous labels and replace
their multilinear coefficients above degree \(r\) by zero.
Each removed coefficient is a signed sum of at most \(2^j\)
alternating sums on coordinate \(s\)-faces. Consequently the
change at each vertex is at most \(4^j\) times the maximum
of those norms. Project the resulting exact cube with base
lift \(x\). Comparing to \((x'_v,t_v)\) costs a polynomial
factor by the presentation formulas and \hyperref[eq:M3]{(M3)}. One can use
the representatives \((x'_v,\tilde t_v,0)\), with bounded
lifts of the torus labels chosen to realize the circular
distances. A change in the discrete fiber component already
costs one in the group metric. This proves the assertion.
It also shows that a defect computed by any other choice of
nearby exact base cube and close, bounded free lifts of the stated size has mean discrepancy at
most the same polynomial factor times the base error, provided
the distance to the chosen base cube is controlled by its stated
accuracy. In particular, suppose one moves the original points
to nearby points over the chosen exact base cube, measuring the
moves in the ambient metric of \(X\). Align the resulting free
lifts in the larger presentation by the same tent argument.
Starting with bounded representatives \((x'_v,\tilde t_v,0)\),
the auxiliary integer coordinates remain zero for sufficiently
small moves. The base lift over the chosen cube is forced by
separation, and the new top labels differ from \(t_v\) by at
most a polynomial times the size of the moves. Larger moves
are covered by the diameter bound.

\subsection{Two empirical second moment estimates}

We give the finite averaging argument in detail. Consider a
bounded real function \(F\) of an ordered \(s\)-cube of labels,
with \(|F|\le1\). For an auxiliary batch use private coordinates
reading \(u_1,\ldots,u_s\) for \(u\in V_s\). In the
\emph{switch} version include also a private coordinate reading
\(1-u_i\) at some fixed slot \(i\). All private coordinates
of other batches are zero. The old coordinates of a cube
rooted at \(v\in V_j\) are constant \(v\).
We also allow a tied version in which selected old coordinates
equal to one at the root read \(1-u_l\) for selected slots
\(l\). We will only use at most one such extra coordinate for
each slot. All other old coordinates remain unchanged.
The set of ties and the assignment to slots are the same in
every batch of a given tied family.
Rooting here refers to the pattern on old coordinates.
A switch version has a fresh bit on even at \(u=0\).

Use \(M\ge2\) disjoint batches. For either version, the mean of
\(F\) over tied copies and the mean over a separate collection
of untied copies at the same root differ in \(L^2\) by at most
\[
                        C(M^{-1/2}+\sqrt\rho).
\]
For switch copies alone the same bound holds between untied
averages at two different roots, using disjoint batches or
the same batches. These assertions require only
\(O((s+1)^2M^2+j)\) dimensions for the comparisons.
The same estimates hold for the untied switch average indexed
by ordered distinct pairs of batches, whenever pairs with
disjoint batch indices have disjoint private coordinates.
Such a pair average may be compared to a separate ordinary
switch average at the same root.

\paragraph{Proof.}
For two copies, a law of their labels is determined up to
\(2\rho\) in total variation by a reduced list of bit pairs.
Start by listing the pairs of bit functions seen on the two copies by
each ambient coordinate. Delete constant pairs \((0,0),(1,1)\)
and all duplicates, identifying a pair with its simultaneous
complement. Indeed use one ambient axis for each remaining pair.
Reading either original pattern from this reduced one uses
an injective cube morphism by construction. This comparison
requires no extension of the function \(F\) to higher cubes.

Let \(m_0\) be the expectation of the product for two untied
copies with disjoint private coordinates at the same root.
In the switch case let \(m_1\) be the corresponding expectation
with one additional coordinate of pattern \((1,0)\), as occurs
for distinct roots. Use the reduced patterns to specify these
expectations. For \(e=0\), and also for \(e=1\) in the switch
case, suppose extra shared coordinates of patterns \((u_l,u'_l)\)
are added to the pair defining \(m_e\), with \(u,u'\) the
two cube inputs. We claim that the new expectation is at most
\(m_e+O(1/M+\rho)\).

Make \(M\) row copies and \(M\) column copies, all with their
own private coordinates. For \(e=1\) give each copy an additional
private coordinate fixed at one there and zero elsewhere.
For every extra shared slot \(l\) append an \(M\)-by-\(M\) grid
of coordinates. In coordinate \((a,b)\) row \(a\) reads \(u_l\)
and column \(b\) reads \(u'_l\), while all other rows and
columns read zero. Within either family the grids only duplicate
private coordinates. Across the families every pair has exactly
the required shared pattern in addition to duplicates. Thus
the two averages \(R,C\) of \(F\) satisfy
\[
     \qeE[RC]\le(\qeE R^2+\qeE C^2)/2
                         \le m_e+O(1/M+\rho).
\]
This proves the claim. The same simultaneous-complement rule
handles tied coordinates of the form \(1-u_l\).

To compare a tied average against an untied one at the same
root, the cross pattern contributes only private coordinates
since \((1-u_l,1)\) is equivalent to \((u_l,0)\).
The two second moments are at most \(m_0+O(1/M+\rho)\) by
the claim, and the cross moment is \(m_0+O(\rho)\). This proves
the first estimate. For pair averages, the fraction of terms
with overlapping indices in the square is \(O(1/M)\), giving
the stated variant.

In the switch case one also has
\(m_0\le m_1+O(1/M+\rho)\).
Start again with separate row and column copies with switch
slot \(i\). Give each row a coordinate equal to one on that row,
zero on other rows, and \(u'_i\) on every column. Do the
reverse for every column. Within each family, distinct copies
have the pattern for \(m_1\) with the extra shared slot \(i\).
Across families, the new pairs \((1,u'_i)\) and \((0,u'_i)\)
are duplicates of private coordinates up to complementation,
since both orientations of slot \(i\) are present. The same
holds with rows and columns interchanged. Thus every cross
moment is \(m_0+O(\rho)\). Apply the preceding second moment
inequality and the claim for \(e=1\). This proves the desired
bound and hence the estimate for two roots. Matching indices
when batches are reused contribute at most \(O(1/M)\).
\hfill\(\square\)

\subsection{First correction by rooted values}

Write \(\kappa=M^{-1/2}+\sqrt\rho\). In estimates on individual
configurations of at most \(3s\) axes use the abbreviation
\[
                    e_0=K(\kappa+\sigma').
\]
All relations below between disjoint batches refer only to their
coordinate sets, with no probabilistic independence assumed.
In a large array with \(j\le d_0\) old axes and auxiliary axes,
let \(v\) be an old vertex. At this root use \(s\) disjoint
collections of \(M\) private switch batches each. In collection
\(i\) take the average \(T_{v,i}\) of \(\|E\|\) on the untied
switch cubes with switch at \(i\), and let
\(T_v=\sum_i T_{v,i}\). Thus
\[
 \qeE T_v\le s(\eta+2\rho),\qquad
 \qeE|T_v-T_{v'}|\le C_s\kappa
\]
by consistency and the switch estimate.
Take \(b=2^{-2s-15}\), and classify \(v\) as good when
\(T_v\le b_*\) for a single threshold \(b_*\in[b,2b]\).
Averaging the threshold over this interval, the probability
that a particular pair disagrees is at most \(C_s\kappa/b\).
Choose one threshold giving this bound for the endpoints in
dimension one. By consistency, on a \(j\)-cube the probability
of mixed classifications is at most \(2^j C_s\kappa\), comparing
each vertex with the zero vertex. The bad mass at a vertex is
at most \(C_s(\eta+\rho)\).

In a further disjoint collection of \(M\) batches of \(s\)
coordinates take ordinary auxiliary \(s\)-cubes rooted at \(v\)
with the old bits held fixed. Let \(e_{v,k}\in Z\) be their
defects. Choose \(a_v\) among these \(M\) values minimizing
the average distance to the list, breaking ties by first index.
In particular
\[
 \frac1M\sum_k\|e_{v,k}-a_v\|
       \le\frac1{M^2}\sum_{k,l}\|e_{v,k}-e_{v,l}\|,
          \qquad \qeE\|a_v\|\le3(\eta+2\rho).
\]
The rule uses the same auxiliary axes at every old vertex.
The function \(p^{(1)}_v\) is \(p_v-a_v\) on the good value
and a fixed point on the bad value. Retain the classification
as part of the new label.

\paragraph{Dispersion estimates on a main \(s\)-cube.}
For this verification take \(s\) old axes and an additional
disjoint collection of \(M\) batches of \(s\) fresh axes.
For \(v\in V_s\) and batch \(k\) define the tied cube
\[
          c^*_{v,k}(u)=\big((v_i(1-u_i))_{i=1}^s,u\big),
                       \qquad u\in V_s .
\]
The second part occupies batch \(k\) alone. Put
\(e^*_{v,k}=E(p\circ c^*_{v,k})\).
We claim
\[
 \qeE\left(\frac1M\sum_k\|e^*_{v,k}-a_v\|-2T_v\right)_+
                                                     \le C_s e_0 .
\]
First compare distinct ordinary batches \(k,l\) in the list
defining \(a_v\). Change one direction at a time from the first
batch to the second, keeping the common zero end of that direction.
The difference of defects across a change is the defect on the
cube joining the two far ends, up to sign and error controlled
by the base approximation. Indeed for an actual alternating sum
of point labels this is an identity. The second geometric property
applies simultaneously to these cubes inside the array using the
old axes and the two batches. This array has dimension at most
\(3s\), so its mean base error is at most \(\sigma'+2\rho\).
The joining cube has private coordinates \(1-u_i,u_i\) at
the changed slot and one private bit for each other slot.
It is an untied switch cube. By the pair-average estimate, the
mean over \(k\ne l\) of its defect norms differs from \(T_{v,i}\)
in \(L^1\) by at most \(C\kappa\). Sum over \(i\), use the
preceding minimizing property and omit the zero diagonal.
This bounds the expected positive excess of the mean distance
from the ordinary list to \(a_v\) over \(T_v\) by \(C_s e_0\).

Next compare ordinary batch \(k\) to tied batch \(k\).
Again change one direction at a time. The two far ends in a
changed slot have old bit \(v_i\) and zero, respectively.
Their joining cube therefore has private switch bits
\(1-u_i,u_i\), and the old bit in that slot reads
\(v_i(1-u_i)\). The other old bits are constant or of the
same tied form at their respective slots. The tied switch
estimate applies to the average over \(k\). The same geometric
bound on the error and summation over \(i\) prove the claim
by the triangle inequality.

For each batch the alternating sum identity for the new directions gives
\[
 \qeE\left\|E(p_{\rm main})-\sum_v\chi(v)e^*_{v,k}\right\|
                                      \le C_s K(\sigma'+2\rho).
\]
For point labels this identity follows from
\[
 \sum_{v,u}\chi(v)\chi(u)t(v(1-u),u)=\sum_v\chi(v)t(v,0).
\]
Indeed, every nonzero \(u\) leaves at least one bit of \(v\)
unused. For the defects apply the second geometric property inside
a \(2s\)-cube. Average in \(k\) and use the claim. On the event
all vertices are good one has
\(\sum_v 2T_v\le 2^{s+2}b\). When the main base error is
less than \(1/K\), the first geometric property changes the main
defect by precisely \(-\qeD_s a\).
When all vertices are bad the output is constant.
Using Markov's inequality for the positive excess, the base
error and the mixed event, we get, with \(\theta=2^{-s-4}\),
\[
     \qeP[\|E(p^{(1)})\|>\theta]\le C_s e_0,\qquad
     \qeE\|E(p^{(1)})\|\le C_s(\eta+\rho+e_0).
\]
The second bound follows directly from the old mean bound and
the mean size of \(a_v\). These inequalities hold in dimension
\(s\) of the new laws, with a further \(2\rho\) cost if needed
to drop the verification axes. At each \(j\le d_0\) the new
mean base error is at most
\(\sigma'+2\rho+2^j C_s\kappa\), by considering the two
constant classifications separately.

\subsection{A second correction by real averaging}

In the new laws let \(F\) of an \(s\)-cube be the centered
real lift of the torus coordinates of \(E(p^{(1)})\) if that
defect has norm at most \(\theta\), and zero otherwise.
On the retained event the finite component vanishes.
The preceding estimates give
\[
  \qeE\left|F_{\rm main}-
               \sum_{v\in V_s}\chi(v)F(c^*_{v,k})\right|_\infty
                                            \le C_s e_0 .
\]
Here the tied cubes use newly reserved axes. In fact the
probability that any indicated defect is discarded is at most
\(C_s(e_0+\rho)\) by consistency. On the complementary event the
real difference has sup norm at most
\((2^s+1)\theta<1/2\), so its norm is exactly the circular
sup norm after reduction. Use the second geometric property
on \(p^{(1)}\) inside the \(2s\)-cube and the new base estimate.
This proves the bound in real coordinates.

At every vertex average \(F\) on \(M\) untied ordinary auxiliary
batches to get \(b_v\), using disjoint batches from those in the
displayed verification. The first second moment comparison,
without switches, applies to each real component of \(F\).
Consequently
\[
 \qeE\left|\frac1M\sum_k F(c^*_{v,k})-b_v\right|_\infty
                                                  \le C a\kappa .
\]
We may set \(b_v=0\) when the recorded classification at \(v\)
is bad. The extra mean error is at most \(C_s(\kappa+\rho)\)
because on each such auxiliary cube the labels \(p^{(1)}\)
are constant when all classifications are bad. Write \(b_v\)
for the result with this convention and let
\(p_{*,v}=p^{(1)}_v-(b_v\bmod\qeZ^a,0)\).
The mean size of this second change is at most
\(C_s(\eta+\rho+e_0)\) by the mean bound for
\(\|E(p^{(1)})\|\). The displayed estimates and the first
geometric property imply
\[
       \qeE\|E(p_*)\|\le C_s(1+a)e_0 .
\]
Here we charge at most one for a discarded main defect or
a main base cube too far for the first property. The new
function is a vertex rule on the two successive auxiliary blocks.
Its laws retain consistency on all remaining dimensions.

The third geometric property, the base bound and consistency
on each coordinate \(s\)-face now give
\[
     \qeE\qedist(p_*,C^j(X))\le
            C_s 4^{d_0} K^2(1+a)(\kappa+\sigma')
                                \qquad(1\le j\le D).
\]
There are at most \(3^j\) coordinate faces to charge.
The cost for discarding any unused verification axes in any
one expectation above is at most \(2\rho\).
For the version with several components, use the maximum of
the geometric constants and torus dimensions. Pad torus
coordinates with zeros when taking real averages and put
defect zero on arrays using different components. In any
comparison needing a common fiber group the probability of
different components on the relevant array of at most \(3s\)
axes is bounded by its mean base error. The preliminary
minimization at a root uses its own group, treating any
mixed batch as contributing zero. All the scalar comparisons
are unchanged, and each of the geometric comparisons already
allows charging the base error. When using a common bad
constant, retain the bad flag so that no fiber adjustment is
needed there.

For example, let \(R=C_s 4^{d_0}K^2(1+a)\) with \(C_s\)
sufficiently large. The above error counts permit
\(C_s=2^{100(s+2)^2}\), increasing \(K\) first for the three
geometric properties. Take
\[
 M=\left\lceil(R/(\eta\sigma))^4\right\rceil,\qquad
 \rho,\sigma'\le(\eta\sigma/R)^4,\qquad
 N\ge d_0+100(s+1)^2 M^2 .
\]
These choices allow the grids and both stages even after the
first auxiliary block is consumed. The final rule itself
uses at most \(4(s+1)^2M\) auxiliary axes. They make the
output errors at most \(\sigma\), and the contributions
\(e_0,\rho\) to the average vertical cost at most \(\eta\).
This proves the assertion.
\hfill\(\square\)
\endgroup
\begingroup
\newcommand{\qlE}{\mathbb E}
\newcommand{\qlP}{\mathbb P}
\newcommand{\qlT}{\mathbb T}
\newcommand{\qlC}{\mathcal C}
\newcommand{\qlD}{\mathrm D}
\newcommand{\qlV}[1]{\{0,1\}^{#1}}
\newcommand{\qlHS}{\mathrm{HS}}
\newcommand{\qltr}{\operatorname{tr}}
\section{The order-two inverse theorem for finite laws}
\label{sec:finite-linear}

\begin{thm}[The finite assertion at order two]\label{thm:ord2}
Let a \(\rho\)-consistent system of vertex laws be given through
dimension \(N\). A bounded function \(f\) at a vertex may include
an arbitrary auxiliary alphabet, with the same extra axes at
each vertex. As before the dimension bound counts the remaining
axes. Suppose \(|f|\le1\) and
\[
  \Re\qlE f_{00}\overline{f_{10} f_{01}} f_{11}\ge\eta>0 .
\]
There is a vertex table \(P\) into the two-dimensional torus
with affine cubes, and a fixed disk-valued Lipschitz function
\(G\), for which
\[
                 \Re\qlE \bar f\,G(P)\ge c\eta^2
\]
with an absolute \(c>0\). The mean cube errors of \(P\) can
be made smaller than any prescribed \(\sigma>0\) through
any prescribed dimension \(D\). It suffices to take \(N\)
and \(\rho^{-1}\) sufficiently large, with elementary bounds
in \(1/\eta,1/\sigma,2^D\). The table uses only a bounded
number of auxiliary axes with the same dependence.
\end{thm}
We use the empirical lifting result of
Section~\ref{sec:empirical-lift} only for the final precision
improvement.

\subsection{A finite-dimensional spectral estimate}
For approximation of almost commuting matrices in normalized Hilbert--Schmidt
norm see Glebsky~\cite{Gleb}. Here we seek one approximate common eigenvector
with prescribed overlap, under a bound on the \emph{mean} squared norm of a commutator
in the unnormalized norm.

Matrices below act on a finite-dimensional complex Hilbert space.
Write \(\|\cdot\|_{\qlHS}\) for the Hilbert--Schmidt norm and
\(\|\cdot\|\) for the Euclidean norm on vectors.
Suppose \(C\ge zz^*\), \(\qltr C\le1\), and
\(\|z\|^2\ge\eta/4\). Let \(U_j\) be contractions, \(1\le j\le n\).
Form a distribution of Hermitian contractions \(A\), giving
mass \(1/2\) to \(C\) and mass \(1/(4n)\) to each
\(\Re U_j=(U_j+U_j^*)/2\) and \(\Im U_j=(U_j-U_j^*)/(2i)\).
Put \(\beta=\eta/100\) and \(0<\gamma<\beta^2\).
For independent \(A,B\) of this law suppose
\[
            \qlE\|[A,B]\|_{\qlHS}^2\le\delta .
\]
It suffices to take
\(\delta=(\beta\gamma/C_0)^{C_0/\beta}\) for a sufficiently
large absolute \(C_0\) in order to obtain a unit vector \(u\)
satisfying, with \(P_u=uu^*\),
\[
 \begin{split}
 \Re(u^*z)&\ge 2\beta,\qquad u^*Cu\ge2\beta,\qquad
                       \|(1-P_u)Cu\|\le\gamma,\\
 \frac1n\sum_j\big(\|(1-P_u)U_ju\|^2+
                         \|(1-P_u)U_j^*u\|^2\big)&\le\gamma^2 .
 \end{split}                                                   \tag{FL1}\label{eq:FL1}
\]

Indeed choose a spectral cut of \(C\) in
\([\eta/32,\eta/16]\) at distance at least \(c_0\eta^2\)
from its spectrum. Only \(O(1/\eta)\) eigenvalues can lie
above \(\eta/64\), giving such a cut. The upper spectral space
\(P\) has rank at most \(R=\lceil32/\eta\rceil\). For any
orthogonal projection \(S\) put
\(e(S)=\qlE\|[S,A]\|_{\qlHS}^2\).
By reading entries between the two spectral blocks,
\(e(P)\le C_1\eta^{-4}\delta\). Also
\(\|(1-P)z\|^2\le\eta/16\), since \(zz^*\le C\).

Split \(P\) recursively. At a current subspace \(S\) of \(P\),
write \(A_S=SAS|_S\) and let \(d(A_S)\) be its spectral
diameter. The compressed mean squared commutator is at most
\(C_1(\delta+e(S))\), by inserting \(S+(1-S)\) between the
factors in \(S[A,B]S\) and bounding the off-diagonal parts.
If \(\qlE d(A_S)^2\le t=\gamma^2/1000\), stop at that block.
Otherwise \(d(A_S)\ge\sqrt{t/2}\) on mass at least \(t/8\).
Choose one such \(A\) with
\(\qlE_B\|[A_S,B_S]\|_{\qlHS}^2\le C_2(\delta+e(S))/t\).
Split the spectrum at a gap of size at least
\(\sqrt{t/2}/R\). Each child \(S'\) then satisfies
\[
             e(S')\le C_3 R^2t^{-2}(\delta+e(S)).
\]
The cost inside \(S\) follows by reading the off-diagonal
entries of the commutator, and the cost outside it is bounded
by \(e(S)\). With at most \(R\) steps on any branch the
choice of \(\delta\) ensures \(e(S)\le t\) throughout.
In each terminal block any unit vector has
\(\qlE\|(1-P_u)Au\|^2\le t+e(S)\). Thus the squared
residual for \(C\) is at most \(4t\), and the mean sum of
the squared residuals for \(U_j,U_j^*\) is at most \(16t\)
by the parallelogram identity. Take an orthonormal
basis of all terminal blocks. Since
\(\|Pz\|^2\ge3\eta/16\), some basis vector has
\(|u^*z|\ge\sqrt{3\eta/(16R)}>2\beta\).
Rotate it to obtain \hyperref[eq:FL1]{(FL1)}.

\subsection{Empirical matrices and parallel edges}

We use vertex notation \(v+i\) for turning on a fresh singleton
axis \(i\) from a vertex with that bit zero. All auxiliary
batches mentioned below are disjoint except when the same
batch is explicitly used in two expressions. For a batch
of \(m\) fresh singleton axes put
\[
                x_v=m^{-1/2}(f_{v+i})_{i=1}^m .
\]
This vector has norm at most one. The kernel \(x_w^*x_v\)
represents the average of \(f_{v+i}\bar f_{w+i}\).
On a square with opposite edges \((v,w),(v',w')\),
\[
      \qlE|x_w^*x_v-x_{w'}^*x_{v'}|^2\le C(1/m+\rho).
                                                               \tag{FL2}\label{eq:FL2}
\]
Indeed in the square of the difference every off-diagonal
expectation is, up to \(O(\rho)\), the same four-vertex
moment. The two distinct singleton positions give a switch
between them. The bit distinguishing the two parallel edges
is constant or duplicates that switch. Thus the configurations
are the images of a square under injective cube morphisms. This argument applies with any
previously used auxiliary alphabet held fixed.

In a second batch of \(M\) singleton axes define
\[
 C_v=\frac1M\sum_h x_{v+h}x_{v+h}^*,\qquad
 z_v=\frac1M\sum_h x_{v+h}\bar f_{v+h},\qquad
 U_{v,w}=\frac1M\sum_h x_{w+h}x_{v+h}^* .
\]
We have \(z_v z_v^*\le C_v\), \(\qltr C_v\le1\),
\(\|U_{v,w}\|_{\qlHS}\le1\). The hypothesis and the
off-diagonal terms in \(\|z_v\|^2\) give
\[
                   \qlE\|z_v\|^2\ge\eta-O(1/M+\rho).
\]
In each such term the two \(h\)'s switch the base points,
and one axis \(i\) gives the other square direction.

Put \(e=m^{-1/2}+M^{-1/2}+\sqrt\rho\),
\(e'=M^{-1/2}+\sqrt\rho\).
On an edge \(v,w\), the mean distances of \(C_v,C_w\)
and of \(z_v,z_w\) are \(O(e')\), using Hilbert--Schmidt
distance for matrices. On parallel edges as in \hyperref[eq:FL2]{(FL2)},
\[
                  \qlE\|U_{v,w}-U_{v',w'}\|_{\qlHS}\le C e'.
\]
For the first two claims, the two distinct singleton samples
in any off-diagonal inner product are a pair of distinct
vertices, so have the same edge law up to consistency.
For the third, apply the square argument of \hyperref[eq:FL2]{(FL2)} to the two
columns of vectors, testing the Hilbert--Schmidt inner product
of their outer products. All tested inner products have
modulus at most one. These estimates are independent of \(m\).

The following identities hold up to mean norm \(O(e)\), with
Hilbert--Schmidt norm for matrices.
\[
 \begin{split}
 U_{v,w} x_v&\simeq C_w x_w,\\
 U_{v,w}^*U_{v,w}&\simeq C_v^2,\qquad
       U_{v,w}U_{v,w}^*\simeq C_w^2,\\
 U_{v,w}C_v&\simeq C_w U_{v,w}.
 \end{split}                                                    \tag{FL3}\label{eq:FL3}
\]
For the first identity apply \hyperref[eq:FL2]{(FL2)} to the two inner products
\(x_{v+h}^*x_v,x_{w+h}^*x_w\). For each remaining identity
expand both products as double averages in \(h,k\). The only
change in the summand is between
\(x_{v+h}^*x_{v+k}\) and \(x_{w+h}^*x_{w+k}\), up to
interchanging the indices. Apply \hyperref[eq:FL2]{(FL2)} for \(h\ne k\) and
bound the diagonal by at most \(2/M\).

Take a third batch of \(n\) singleton axes and write
\(U_j=U_{v,v+j}\) at a fixed root \(v\). We claim
\[
             \qlE\|[U_j,U_k]\|_{\qlHS}^2\le C\sqrt e
                                                   \quad(j\ne k).
                                                               \tag{FL4}\label{eq:FL4}
\]
First, \(U_kU_j x_v\) is within \(O(e)\) in mean norm of
\(C_v^2 x_{v+j+k}\). Use \hyperref[eq:FL3]{(FL3)} for the \(j\)-edge, replace
\(U_k\) by its parallel copy at \(v+j\), commute the covariance
through that copy by \hyperref[eq:FL3]{(FL3)}, apply it to the vector at \(v+j\),
and use covariance agreement. The same argument with the
directions interchanged gives
\(\qlE\|[U_j,U_k]x_v\|\le C e\).
Let \(W=[U_j,U_k]\). At a further fresh singleton \(v+t\)
the shifted commutator agrees with \(W\) to mean error
\(O(e')\) by parallel agreement, so
\(\qlE\|Wx_{v+t}\|^2\le C e\).
Average over a new batch of \(M\) such singletons. Its covariance
matrix is within \(O(e')\) of \(C_v\) in mean Hilbert--Schmidt
norm, again by the off-diagonal comparison at distinct vertices.
Since \(\|W\|_{\qlHS}\le2\), this proves
\(\qlE\|W C_v^{1/2}\|_{\qlHS}^2\le C e\).
On the spectral subspace \(C_v\ge\sqrt e\) the claim follows.
On its orthogonal complement \(Q\), \hyperref[eq:FL3]{(FL3)} gives
\(\qlE\|U_jQ\|_{\rm op}^2\le C e\), and likewise for \(k\).
Bound the remaining factor of each product by its
Hilbert--Schmidt norm to finish \hyperref[eq:FL4]{(FL4)}.

The same bound holds for \([U_j,U_k^*]\), also when \(j=k\).
For a single matrix \hyperref[eq:FL3]{(FL3)} gives
\(\qlE\|U_j^*U_j-U_jU_j^*\|_{\qlHS}\le C e\).
For two matrices use
\[
 \|[A,B^*]\|_{\qlHS}^2-\|[A,B]\|_{\qlHS}^2
        =\qltr((A^*A-AA^*)(B^*B-BB^*)),
\]
by expansion and cyclicity. Commutators with \(C_v\) are
already small by \hyperref[eq:FL3]{(FL3)}. Thus the expectation over the array
of the mean squared commutator used for \hyperref[eq:FL1]{(FL1)} is at most
\(C\sqrt e\).

\subsection{Choosing one line and testing it on a fresh edge}

Take \(\gamma=c_1\eta^{50}\) for a sufficiently small absolute
constant \(c_1\), and choose \(\delta\) as above.
Choose \(m,\rho^{-1},M\) large enough that \(e\le\delta^8\).
Then on mass at least \(\eta/4\) both \(\|z_v\|^2\ge\eta/4\)
and the commutator condition in \hyperref[eq:FL1]{(FL1)} hold, by the lower bound
for the mean and Markov's inequality.

The line must be selected coherently across vertices.
Round the real and imaginary entries of \(C_v,z_v,(U_j)_j\)
to a translated grid of mesh \(\gamma^4/(100m)\).
The Euclidean or Hilbert--Schmidt change in each object is
at most \(\gamma^4\). Put
\[
          n=\lceil(100/\gamma)^{10}\rceil,\qquad
          m=\lceil(100/\delta)^{20}\rceil,\qquad
          M=\lceil(100mn/\gamma)^{30}\rceil
\]
and take \(\rho\le M^{-2}\), decreasing it further if needed.
All the data agree on the two ends of an edge after rounding
except with probability at most \(\gamma^2\), for a suitable
translation of the grid. In fact the expected disagreement
probability over the grid shift is at most
\(C(n+1)m^3e'/\gamma^4\) by the edge and parallel estimates.
For each possible rounded list choose one vector satisfying
\hyperref[eq:FL1]{(FL1)} on that list with \(2\beta\) replaced by \(\beta\) and
\(\gamma\) by \(2\gamma\), taking zero if none exists.
For the rounded covariance use the real part of the quadratic
form in the lower bound. This is a finite table.
Perturbation of the inequalities shows that a nonzero
\(u_v\) is chosen on at least \(\eta/4\) mass. Whenever it is
nonzero it satisfies \hyperref[eq:FL1]{(FL1)} on the original data with lower
bounds \(\beta/2\) and error parameter \(3\gamma\).

Set \(h_v=u_v^*x_v\), with value zero on inactive vertices.
Then
\[
                      \Re\qlE\bar f_v h_v\ge\beta\eta/10 .
                                                               \tag{FL5}\label{eq:FL5}
\]
Indeed \(\Re\qlE u_v^*z_v\ge\beta\eta/8\). Replace the average
defining \(z_v\) by a disjoint batch of \(M\) fresh singletons.
The mean norm change is \(O(e')\) by the two-point comparison.
Replace \(u_v\) in each summand by the value at that singleton.
The error is at most \(2\gamma^2+O(\rho)\) since the rounded
data agree on an edge with the stated probability, and now
consistency gives \hyperref[eq:FL5]{(FL5)}.

To use the approximate eigenvector condition on a fresh edge
\(v,w\), one must account for the dependence of \(u_v\)
on the training matrices. For any \(U\) use the tuple
\[
             \mathcal K(U)=(U^*U,UU^*,U\otimes\overline U)
\]
of Hilbert--Schmidt norms at most one. For a unit vector \(u\)
the quantity
\(\|(1-P_u)Uu\|^2+\|(1-P_u)U^*u\|^2\)
is a linear functional of this tuple of norm at most four,
since it equals \(u^*(U^*U+UU^*)u-2|u^*Uu|^2\).
The formula gives zero also for \(u=0\).
The mean of the tuples over the \(n\) training shifts differs
in expected Hilbert--Schmidt norm by \(O(n^{-1/2}+\sqrt\rho)\)
from the mean over a disjoint batch of \(n\) fresh shifts.
All off-diagonal pair expectations agree up to consistency
by permutation of the shift axes, leaving the first two batches
in place. Thus even with the chosen \(u_v\), averaging the
linear functional on the second batch and then using consistency
gives
\[
 \qlE\big(\|(1-P_{u_v})U_{v,w}u_v\|^2+
              \|(1-P_{u_v})U_{v,w}^*u_v\|^2\big)\le C\gamma^2 .
\]
No dimension factor occurs in the transfer.

Put \(a_{v,w}=u_v^*U_{v,w}u_v\) and
\(\lambda_v=u_v^*C_v u_v\). The last bound, \hyperref[eq:FL3]{(FL3)}, and
agreement of rounded data on an edge yield
\[
 \begin{split}
 \qlE|a_{v,w}h_v-\lambda_v h_w|&\le C\gamma,\\
 \qlE\big||a_{v,w}|^2-\lambda_v^2\big|&\le C\gamma^2 .
 \end{split}                                                   \tag{FL6}\label{eq:FL6}
\]
For the first line compare \(u_v^*U_{v,w}x_v\) with
\(u_v^* C_w x_w\), replacing \(C_w\) by \(C_v\), and then
use the eigenvector estimates and \(u_w=u_v\) except on the
small event. For the second compare \(\|U_{v,w}u_v\|^2\)
with \(\|C_vu_v\|^2\) and remove the squared norms of the two
orthogonal residuals. It follows that
\[
 \qlE\big||h_v|-|h_w|\big|\le C\gamma/\beta,\qquad
 \qlE|h_{00}h_{11}-h_{10}h_{01}|\le C\gamma/\beta .
                                                               \tag{FL7}\label{eq:FL7}
\]
For the first inequality use \((|a|-\lambda)^2\le
||a|^2-\lambda^2|\), then divide by \(\lambda_v\ge\beta/2\)
on the active event. For the second, on the square the two
horizontal values of \(a\) agree in mean to \(O(e'+\gamma^2)\)
by the parallel and rounded-data estimates, and so do the
two \(\lambda\)'s at their starting vertices. Multiply the
first relation of \hyperref[eq:FL6]{(FL6)} for each horizontal edge by \(h\)
at the start of the other and subtract. Divide by
\(\lambda_{00}\) on the active event. If the root is inactive
all terms vanish except on a disagreement event of probability
\(O(\gamma^2+\rho)\).

\subsection{Passing to phases}

Choose \(t\) uniformly in \([t_0,1]\) with \(t_0=\beta\eta/100\).
Let \(h^{(t)}=1_{\{|h|\ge t\}}h/|h|\), taking zero at zeros.
By \hyperref[eq:FL5]{(FL5)} its real correlation averaged over \(t\) is at least
\(\beta\eta/20\). By the first inequality of \hyperref[eq:FL7]{(FL7)}, the average
probability of a square with mixed threshold indicators is at most
\(C\gamma/\beta\). Discard thresholds for which this probability
exceeds \(\sqrt\gamma\). Taking \(c_1\) sufficiently small leaves
one threshold with real correlation at least \(\beta\eta/40\).

Use \((\theta,b)\in\qlT^2\) given by
\(e(\theta)=h/|h|\), \(b=1/2\) on the retained vertices,
and \((0,0)\) elsewhere. Then
\[
      G(\theta,b)=e(\theta)\sin^2(\pi b)=h^{(t)},\qquad
      \qlE\|\qlD_2(\theta,b)\|\le
          \sqrt\gamma+C\gamma/(\beta t_0^2)\le 2\sqrt\gamma .
\]
Indeed on a fully retained square the second estimate in \hyperref[eq:FL7]{(FL7)}
controls the product of the normalized phases by dividing by
a modulus of at least \(t_0^2\), up to an absolute factor.
The fully discarded squares have zero defect.
Apply Section~\ref{sec:empirical-lift} over a one-point base
with fiber \(\qlT^2\). The output has any prescribed mean
precision through dimension \(D\). The change in correlation
against \(G\) is at most \(C\sqrt\gamma+O(\rho)\) by its
absolute Lipschitz bound and the estimate for the bad mass.
Choosing \(c_1\) small finishes the proof. The construction
before this last application uses at most \(10(m+n+M+D)\)
axes for the stated comparisons, and all further requirements
are polynomial in \(2^D,\gamma^{-1},\sigma^{-1}\).
\hfill\(\square\)
\endgroup

\section{Extracting a phase from parallel faces}
\label{sec:vertical}

Our goal is to find a phase \(\phi\) correlating with the function
such that its alternating product on an \(s\)-cube is predictable
from models of step at most \(s-2\). The precise inequality is
\hyperref[eq:V1]{(V1)}. An alternating product can have large mean without
being close to constant. Here is the extra structure that we
exploit.

Write \(s=d+1\). Average the alternating product on a \(d\)-face
over many parallel translates. Call the average \(T\).
The order-\(s\) hypothesis yields a correlation with \(T\).
The second moment shows that \(T\) barely changes on passing
to a parallel face. We will use this invariance after conditioning
on finitely many lower-order observations. At that point \(T\)
can be treated as a tensor on a product of \(2^d\) individual
probability spaces.

\paragraph{Conditional independence of the vertical edges.}
View an \(s\)-cube as two \(d\)-faces joined by vertical edges.
At each position of a face there is a \emph{pair} of vertex
variables. We want the different pairs to be independent upon
conditioning on their new labels. This is the role of \hyperref[eq:B2]{(B2)}.
Dependence within one pair is allowed. It is described by a
coupling of the two marginal laws. We also need to know how
this coupling changes when the label is forgotten. In \hyperref[eq:B3]{(B3)}
we forget two labels, at the root and at a neighbor. This
makes the mean coupling at the root nearly independent.
Resampling those two labels and composing the resulting
couplings gives a random transformation of two tensor factors
that nearly preserves \(T\). These transformations supply the
hypotheses \hyperref[eq:TA1]{(TA1)} of the tensor argument.

\paragraph{Two faces with a common vertex.}
With two different partners the transformations at a common
root approximately commute. We also need commutation between
two draws using the same partner. A third family makes this
possible by a second moment calculation. When \(d=2\), one
square offers only two neighbors at a root. Working on two
squares meeting just at that root gives four choices of a
pair of neighbors. Each pair gives one family acting on the
same root space. More generally, we use two $d$-cubes with a common root and disjoint sets of directions.
We call each of the two cubes a leaf, with the shared vertex as root.

The tensor calculation yields lists of one-dimensional spaces
spanned approximately by phases. We match these lists along
edges and choose one index coherently. A separate prediction
argument recovers the chosen index from lower-order data.
Finally we show that the alternating product of the chosen
phase is predictable, including on cubes on which the original
list construction did not detect the chosen index. The last
subsection traces all sizes and accuracies.

\begingroup
\newcommand{\qaE}{\mathbb E}
\newcommand{\qaP}{\mathbb P}
\newcommand{\qaC}{\mathcal C}
\newcommand{\qaB}{\mathcal B}
\newcommand{\qaV}[1]{\{0,1\}^{#1}}
\newcommand{\qaU}{\mathcal U}
\newcommand{\qaTV}{\mathrm{TV}}
\subsection{Finite auxiliary tables and independent vertical variables}

We give the details of the lower-order inputs used here. In
a $\rho$-consistent system through dimension $N$ a vertex variable
is allowed to be any table of the array on extra, or auxiliary,
directions through that vertex. At different vertices we use the
same directions. Entire families of old directions can be treated
as auxiliary when applying an estimate in the remaining directions.
New tables use additional directions unless specified otherwise.
The law of any finite set of such variables is read in the
indicated dimension. Switching between two such observations using
an injective cube map costs at most $2\rho$ per bounded expectation.
In particular a bounded number of fixed vertex variables can be
treated as a new alphabet, with the same consistency error in
the remaining dimensions. Extra directions in a statement about
this new alphabet can be implemented by a product of binary cubes.

In this section $s=d+1$ and we assume the inverse theorem
in dimensions $1\le j\le d$. In detail, if
$|g|\le1$ is a vertex table and
\[
 U_j(g):=\Re\qaE\prod_{v\in\qaV j}\qaC^{|v|}g_v\ge\theta,
\]
it yields a nonzero lower bound for the correlation of $g$ with
a bounded Lipschitz observable of a new vertex table $P$ into a
step at most $j-1$ toral model. The target and observable bounds
depend only on $j,\theta$ (one can first round $g$ to a finite net in the unit disk).
The mean cube defects of $P$ may be requested arbitrarily small
after these bounds are fixed. For $j=1$ allow a finite selector
which agrees with high probability on an edge. Indeed averages
over many extra singletons have the desired correlation and are
approximately equal across an edge by comparing second moments
at distinct vertices. Round with a translated grid having small
boundary mass. Such selectors are permitted in all positive-step
models by inclusion in a circle. All bounds here are elementary
for fixed $d$ provided these lower inputs have elementary bounds,
including the cube completion estimates below.

We use the following elementary consequence of the model
presentations. A bounded Lipschitz observable of a step $<j$
model, at any corner of a $j$-cube, can be approximated to prescribed
mean error by a bounded finite sum of products of bounded tables
at the other corners, provided the mean defect is sufficiently
small. On exact cubes use uniqueness of completion and its modulus
of continuity, cover the other coordinates by sufficiently
small balls and choose a representative completion, using zero
if no nearby cube exists. Use products of Lipschitz partitions
of unity on the balls, obtained by normalizing tent functions
on fine nets, so that every factor is itself Lipschitz. For approximate cubes use Markov's
inequality. In a filtered toral presentation the modulus can be
taken elementary. In order of the weights, on bounded lifts of
each of the other vertices the missing coordinate is given by the
alternating difference identity for that weight, with polynomial
changes of charts by the lattice. For a direct verification,
compare the two cubes one layer at a time.
In the first torus layer the missing entries are close by the
alternating identity. Lift the small differences of the whole
lower cube to a small real cube, using that an integer alternating
difference of small entries is zero, then adjust one cube by
this small cube in the filtered group. At the next layer the
differences are central torus entries and the same calculation
applies. Bounded chart and multiplication constants and $2^j$
at each of the at most $j-1$ layers suffice.

Here and below one can record an observable at a vertex by a
finite label, using a sufficiently fine translated grid on its
range. Each such label can later be read to any specified small
error probability by Lipschitz cutoffs in the observable. For
example if the mesh is $u$, a displacement of the grid makes
the mass within $v$ of any grid boundary at most $4v/u$ for
a complex observable. When necessary take one displacement
working at a finer boundary scale and use a dyadic union bound
with square-root losses to achieve this at all smaller scales.
Thus no condition on the masses of atoms at boundaries is needed.

\paragraph{A general elimination estimate.}
For a simplicial family of vertices (subsets closed under
subsets) of maximum height $j$, a mixed product of bounded
vertex tests with a distinguished test $g$ at a maximal vertex
of height $j$ has modulus at most
\[
       \big(U_j(g)+2\rho+2j/R\big)^{1/2^j}+2\rho          \tag{B1}\label{eq:B1}
\]
for any available $R$. More generally the height here is that
of the maximal vertex itself, regardless of other incomparable
vertices. Replace each of its $j$ bits by $R$ bits
$\omega_i1_{l=a_i}$, $1\le l\le R$, with independent uniform
$a_i$. This is injective on the original cube. On a fixed
larger array every other factor misses at least one $a_i$.
Ordinary box Cauchy--Schwarz and Jensen give the bound because,
when the paired choices $a_i^0,a_i^1$ all differ, the distinguished
vertices form an injective cube using bits and complements.

The following consequence applies to any fixed such family of
height at most $d$, with a distinguished vertex $u$ anywhere.
A mixed moment of modulus at least $\zeta$ implies correlation of
the test at $u$ with a bounded product of lower-order model observables,
of step $\le d-1$, of complexity bounded in terms of $\zeta$ and
the family alone. The lower bound, number and observable bounds
are independent of the other tests and of their auxiliary sizes.
The model errors can be required arbitrarily small after the
observable bounds have been determined.

To see this, remove vertices strictly containing $u$ one at a
time, largest first. At a vertex of height $j$ decompose its
test as a bounded linear combination of products of step $<j$
observables plus a remainder with small $U_j$ after division by
two. Here is one precise implementation. Starting with the
constant partition, if half the difference from the current
conditional mean has $U_j$ at least the given threshold, append
to the partition a sufficiently fine discretization of the witness
provided by the induction hypothesis. The squared norm of the conditional mean increases
by at least a fixed square of the correlation lower bound,
up to $O(\rho)$ from the extended reading. A final conditional
mean is a bounded function of a bounded list of such grids.
Use Lipschitz cutoffs as above. The remainder contributes little
by \hyperref[eq:B1]{(B1)}, with the original conditional mean used before the
cutoff approximation. Predict each retained observable from
the strictly lower vertices in this face by cube completion.
Expand the resulting finite tables into products. At least
one term has a controlled mixed moment, with the vertex now
removed. Once $u$ is maximal, apply \hyperref[eq:B1]{(B1)} and the induction
hypothesis to its modified test, or take the mean if its height is zero. In the latter case integrate out any
unrelated vertices by first removing them the same way.
All factors accumulated at $u$ are bounded observables of
lower-order models (for grids one may again use cutoffs). There is
only a fixed number of vertex eliminations. A star consisting
of one or two $d$-cubes on disjoint direction sets through
their common root is a simplicial family of this type.

We will also use the following variant of the row and column
argument in Section~\ref{sec:empirical-lift}.

\begin{auxlem}[Sharing directions between two readings]
Consider two \(j\)-cubes through zero on disjoint directions.
Allow disk-valued tests \(A,B\) on the respective arrays and a
disk-valued test \(W\) at the common root. All may read a common
auxiliary block. Replace the two readings \((x,0),(0,y)\) by
\[
                     (x,0,x),\qquad (0,y,y).
\]
The change in \(\qaE WAB\) is \(O(M^{-1/2}+\sqrt\rho)\), provided
\(O(jM^2)\) additional directions are available. One may do this
only in selected slots and include further private directions in
either reading, with \(O(M)\) copies of each such direction.
\end{auxlem}
\begin{proof}
In each selected slot use an \(M\)-by-\(M\) grid of axes. Trial
\(i\) for \(A\) repeats its bit on row \(i\) and on a private
axis. Trial \(k\) for \(B\) uses column \(k\) and a private axis.
Unused axes are zero. Each cross pair gives the second reading
up to \(2\rho\) in expectation. The intersection cell carries
the shared bit, and all other active axes repeat the respective
private bits. This is an injective reading of the ambient cube
with three blocks. We do not identify the two readings themselves
by a cube morphism.

Write \(\bar A,\bar B\) for the trial means and
\(\bar A',\bar B'\) for means on two further disjoint families
of \(M\) private batches. Within the rows and the private batches
for \(A\) every two different trials are disjoint. Expanding the
square therefore gives
\(\|\bar A-\bar A'\|_2^2=O(1/M+\rho)\), since the off-diagonal
moments agree to \(O(\rho)\). The same holds for \(B\).
Consequently
\[
 |\qaE W(\bar A\bar B-\bar A'\bar B')|
 \le\|\bar A-\bar A'\|_2+\|\bar B-\bar B'\|_2 .
\]
Each primed cross pair gives the first reading, as desired.
All restrictions retain the common auxiliary block.
\end{proof}

\paragraph{Conditional estimates and energy.}
We record two conventions about changes of the finite law. If two laws
$\nu,\nu'$ of $(A,W)$ are within $e$ in variation, then
\[
 \sum_a\nu_A(a)
 \|\nu(W\mid a)-\nu'(W\mid a)\|_{\qaTV}\le 2e .
\]
Insert the law with marginal $\nu_A$ followed by the second kernel
and use contraction of variation under projection. Thus we can forget
any subset of the conditioning labels and then disintegrate, with no
division by an atom mass. If the conditioning marginals agree the
left hand side is the joint variation exactly.

We use an energy increment as in the weak regularity method of Frieze
and Kannan~\cite{Weak}. Since the law may change when we add axes, we
keep track of the loss in the old energy.

For any partition $\mathcal F$ and finite $W$ let
$p=\qaE[\mathbf e_W\mid\mathcal F]$, where $\mathbf e_w$ is a unit coordinate
vector. Its energy is
\[
 \qaE\|p\|_2^2=\sup_a\qaE\big(2a_W-\|a\|_2^2\big)\le1
\]
over real $\mathcal F$-measurable vectors, by completing the square.
The maximizer is a probability vector. Evaluating the old maximizer
after adjoining new axes costs at most $6\rho$ by consistency.
If an enlarged partition provides a real test $|H|\le1$ with
$\qaE[(1_{W=w}-p_w)H]\ge\gamma/2$, use
$a=p+(\gamma/2)H\mathbf e_w$ in the enlarged partition.
The gain is at least $\gamma^2/4-6\rho$. A complex test of absolute
correlation $\gamma$ may first be rotated and its real part taken,
allowing mean error $\gamma/2$ for discretization and the change of
reading. This estimate is uniform in the number and sizes of the
old atoms.

\paragraph{Relative product estimates.}
For a finite-valued random variable $W$ and a fixed finite marker $L$, on
each of the above families one can find a finite refinement
$D$ of $L$ such that
\begin{equation*}
 \qaE_{D_S}\left\| {\cal L}(W_S\mid D_S)-
       \bigotimes_{v\in S}\mathcal L(W\mid D=D_v)
                   \right\|_{\qaTV}\le\delta.                 \tag{B2}\label{eq:B2}
\end{equation*}
Here $W_S$ denotes the tuple over the family. The label $D$
can be made a function of $L$ and quantized lower observables
of bounded complexity. All tables for these observables can
be taken on the alphabet $(W,L)$, with additional auxiliary
size bounded independently of the original realization of
that alphabet. In this assertion no low complexity for $L$
is needed.

Indeed, first choose a fine partition $\mathcal F$ refining
$L$ and let $p_w=\qaE[1_{W=w}\mid\mathcal F]$. Require each
$r_w=1_{W=w}-p_w$ times \emph{any} bounded multiplier measurable
in $\mathcal F$ to have small mixed moment in the distinguished
position against any bounded vertex tests. A violation supplies
one witness by the preceding elimination estimate. Append
its quantized factors. The energy $\sum_w\qaE p_w^2\le1$ grows
by at least a fixed positive amount, since the multiplier is
already measurable. One can use arbitrary new auxiliary directions
in these tests up to the dimension needed for the applications,
but to obtain \hyperref[eq:B2]{(B2)} it suffices to test functions of the existing
vertex data. Now let $D$ consist of $L$ and the vector $p$
rounded to mesh $u$. The range of $D$ is bounded in advance by
$|L|(2+1/u)^{|W|}$, where $|W|,|L|$ denote range sizes. For
each pattern of $D_S,W_S$ telescope its indicators, replacing
$1_{W=w}$ by $p_w$. The accumulated mixed moment error after
summing over all patterns is as small as desired by the above
test. Only after this summation replace probability vectors $p$
by their conditional means on $D$. This last replacement costs
at most $|S|\cdot|W|u$ in variation and uses no factor for the
number of patterns. These estimates prove \hyperref[eq:B2]{(B2)}. In particular
choose $u$ first, then the threshold for a violation. Explicitly, with $K=|L|(2+1/u)^{|W|}$, the telescope has at most
$|S|(K|W|)^{|S|}$ summands. The rounding error may be bounded by coupling the product laws one marginal at a time
conditional on the fine observations. Every probability in one bin differs from its conditional mean by at most $u$.
Averaging this coupling over the observations proves the stated error without the pattern count.

\paragraph{The two layers of labels.}
The paired construction is repeated as the single-vertex factor grows.
We specify which parts of it have to be bounded before this iteration.

\begin{auxprop}[Two layers of labels]

Fix a finite-valued random variable $Z$ and a desired error $\delta$.
There is a lower label $B$ (a tuple of quantized lower observables)
and a coarse label $b=b(B)$ with
$\mu_b=\mathcal L(Z\mid b)$. Take $b$ to be the vector of
conditional probabilities of $Z$ on $B$ rounded to a preassigned
mesh $u_0$, with $|Z|u_0\ll\delta$. The initial label $B$ may
include any preassigned lower data. Allow also a marker $q$
at each vertex which is a finite function of a bounded number
of shifted copies of $b$ on fixed extra directions. Its range
and its number of shifts may be specified in terms of $|b|,|Z|$
and the desired estimates. Write $l=(b,q)$.

Use one further direction called the edge direction. A main
vertex carries two values $Z^0,Z^1$ and two labels $l^0,l^1$.
Use \hyperref[eq:B2]{(B2)} on the main variables with
$W=(Z^0,Z^1)$ and $L=(l^0,l^1)$ obtaining a label $D$ on
the edge and the probability kernel
$\pi_D=\mathcal L((Z^0,Z^1)\mid D)$.
For \hyperref[eq:B2]{(B2)} use one and two $d$-cube stars, all their faces and
the finitely many reflected versions used. The following
statements hold with errors at most $\delta$ in mean total
variation, in addition to \hyperref[eq:B2]{(B2)}. They also hold when requesting
any smaller fixed error after the coarse mesh has been chosen,
\emph{except} for the separate additive cost $O_d(|Z|u_0)$
in statements involving $\mu_b$.
\begin{enumerate}
\item[(i)] The marginal of $\pi_D$ on each side is $\mu_{b^i}$
to the stated accuracy. The same estimate applies to the law
of a single endpoint conditional on the labels $D$ of all
three edges of a triangle of vertices $0,e_1,e_2$, three distinct singleton vertices, or any
injective copies, with any orientations.
\item[(ii)] In the main directions, consider a $d$-cube or two $d$-cubes meeting at one vertex.
Let $o$ be the root and choose one neighbor $u_p$ of $o$ in
each leaf. Condition on all the $l$ labels in the two layers
and on all $D$ except at $o$ and the chosen neighbors. Then
\[
          \qaE[\pi_{D_o}\mid\text{this data}]
                 \simeq \mu_{b_o^0}\otimes\mu_{b_o^1}.           \tag{B3}\label{eq:B3}
\]
Every orientation of a single leaf and every choice of root
in it are permitted.
\item[(iii)] On a $(d-1)$-cube of main directions, conditional
on all $l$ labels, the mean of $\bigotimes_v\pi_{D_v}$ is
close to the product of the endpoint marginals $\mu_b$.
Condition also on $D_e$ at one main vertex $e$ and omit that
factor. The same conclusion holds on the other vertices.
\end{enumerate}
For fixed $d$, range of $Z$, mesh, marker bounds and prescribed errors,
the range of $D$ and its number $h_D$ of \emph{additional} axes on the
paired alphabet are bounded independently of the size and realization
of $B$. Here the errors include the fixed accuracies for recovering
the paired grids specified below. Any new single-vertex factors
can be requested at arbitrary subsequent cube precision, with unchanged
model bounds. A preassigned input keeps its original precision, up to
the consistency error when shifted. If it is to be part of the final
model, it must be supplied with the precision required there.
\end{auxprop}

We may modify $\pi_D$ to have the designated marginals exactly
at cost at most the sum of the marginal errors, by optimal
recoupling on each side. This modification costs at most
$|S|$ times the same mean error in \hyperref[eq:B2]{(B2)} or any of the uses
of the product. Labels of zero mass can be filled arbitrarily.

\paragraph{Proof of the proposition.}
Fix the bounds on $b$ and its marker rule, including its number of shifts,
before starting the energy increment. At each trial apply \hyperref[eq:B2]{(B2)} at fixed small error with fixed
model accuracies, using only the bounds on $|Z|,|b|,|q|$.
The fine partition for this application has a bounded number $G$ of
joint grid patterns, since its energy threshold uses only the paired
alphabet and the error in \hyperref[eq:B2]{(B2)}. First fix $G$ and the
model bounds. Next choose the fixed precisions needed for (i) and
the later recovery of a fixed number of edge observations, as detailed
below. This fixes an upper bound on $h_D$. An indicator of $D$ is then a
sum of at most
\[
              S=(2|Z||l|)^{2^{h_D+1}}
\]
products of endpoint tests, by specifying the two arrays on $h_D$ axes.
This counts values of $(Z,l)$, even if reading one such value uses a
longer block. We use $G$ in (i), and can now use $S$ in (ii) and (iii). The terms at one endpoint are arbitrary bounded vertex
tables in the enlarged list of auxiliary directions. This
expansion is not used to analyze an endpoint which is itself
being tested for a small residual unless explicitly indicated.

For the construction of $B$, keep the energy
$\sum_z\|p_z\|_2^2$ with $p_z=\qaE[1_{Z=z}\mid B]$
and use $r_z=1_{Z=z}-p_z$. A correlation of size $c$
of $r_z$ with any bounded function of
\begin{itemize}
\item a bounded number of shifts of the current $B$,
including $B$ itself, and
\item a bounded list of fixed-complexity lower observables,
read on translated grids with bounded boundary mass,
\end{itemize}
can be used to increase energy by $c^2$ up to rounding and
$O(\rho)$ errors. Append all these shifted labels and observables.
Shift means taking the old table at a specified vertex of
new auxiliary directions. Each shift is the same model on
a different evaluation, with the same defect bounds up to
$O(\rho)$. Thus the number of factors grows at worst
multiplicatively in a step. We will check that violations
of (i)--(iii) yield such a correlation at a threshold and
with shift counts independent of the current $B$.

We give the order of subtraction. In (ii) and (iii) first project
\hyperref[eq:B2]{(B2)} onto the retained labels $A$ and the actual
variables at the endpoints $I$ in question. In (ii) these are just the
root endpoints and in (iii) they exclude the endpoints of any retained
edge. For (i) start directly with the actual variable. We must bound
the sum over $a,(z_i)$ of the absolute values of
\[
   \qaE\,1_{A=a}\left(\prod_{i\in I}1_{Z_i=z_i}
                          -\prod_{i\in I}\mu_{b_i}(z_i)\right).
\]
Insert $\prod_{i\in I}p_{z_i}(B_i)$. For the second difference move
the absolute value inside the expectation and sum over $a$ there.
Coupling the product probabilities costs at most
$|I||Z|u_0$ in the sum, up to $O_d(\rho)$, with no pattern count.
For the first difference telescope against the fine $p$'s, then fix
one pattern giving a large term. This order does not require $p$ to
be measurable on the retained labels.

In (i), reflect so the tested endpoint is the origin. The edge
directions, or both triangle directions, are now auxiliary. Expand
the at most three $D$ labels only into their $l$ and joint grid
patterns. This gives a correlation of $r_z$ times a function of
shifted $B$ with a product of at most three grid tests. Its threshold
uses $G$ and the coarse ranges, independently of $h_D$. We explain
below how to append an accurate witness in this case.

In (iii) there are $d$ directions in all.

Expand the one $D_e$ if present as
separate endpoint tables. A violation yields a large mixed
$d$-moment with $r_z$ at the distinguished endpoint times
a bounded function of shifted $B$ labels there. The distinguished
endpoint is not one of the two endpoints of $e$.
Use \hyperref[eq:B1]{(B1)} after reflection, then the inverse theorem in dimension
$d$. This again supplies the energy increment. The number of
patterns in these arguments depends on $l,D,Z$ alone.

\paragraph{Two missing edge labels.}
For (ii), return by \hyperref[eq:B2]{(B2)} to the actual variables at the root.
Expand all the specified $D$'s into products of endpoint
tables. After telescoping the two endpoint indicators at
the root a violation gives a correlation of fixed size between
\[
       R=r_z(x)H(x)H'(x')                                      \tag{B4}\label{eq:B4}
\]
and the leaf tests. Here $x,x'$ denote the two endpoints of
the root, $H$ is a function of shifted $B$ labels alone and
$H'$ is arbitrary, with the sides exchanged if necessary.
All functions in this display have modulus at most one.
Each leaf involves $d$ new directions and a product of tests
on the other edge pairs. At the chosen neighbor in that leaf,
the tests at \emph{both} endpoints are functions just of shifted
$B$ labels. The other edge tests are arbitrary. Importantly
none of the auxiliary data used to read these tests includes
the new directions of any leaf.

For clarity we justify the removal of these leaves, including
the error incurred by simultaneous tests on two of them.
Replace each leaf product by its empirical average $H_p$ over
$L$ disjoint batches of its $d$ directions, with different
leaves using disjoint batches. The expectation of the full
product changes by at most $2\rho$ by injectivity. An empirical
average of this kind differs from a second average on fresh
disjoint batches by $O(L^{-1/2}+\sqrt\rho)$ in $L^2$, by
expanding the square and using that all cross terms with
disjoint batches have the same expectation up to $O(\rho)$.

We can approximate $H_p$ to any required fixed $L^2$ error by
a bounded sum of products
\[
          H_0(x)H_1(x')K(x,x'),                               \tag{B5}\label{eq:B5}
\]
where $H_i$ are functions of shifted $B$ on their respective
sides, and $K$ is a product of bounded lower observables of
step at most $d-2$ in the remaining main directions, on the
\emph{paired} alphabet. All counts, lower complexities and
accuracy requirements here are independent of $B$.
Indeed project $H_p$ onto a finite growing partition. If
the squared residual is at least $v$, its correlation with
$H_p$ is at least $v$, so its correlation with the fresh
empirical average is at least $v/2$ for $L$ sufficiently large.
Fix a successful fresh batch. Of its $d$ directions place the
one going to the chosen neighbor in the auxiliary list.
The remaining moment is on a $(d-1)$-cube. Its root test is
the residual multiplied by the two shifted $B$ tests at the
neighbor. Apply \hyperref[eq:B1]{(B1)} and the inverse theorem in dimension $d-1$,
dividing the residual by two. Appending the shifted $B$ labels
and a fine grid of the resulting lower observable increases
the projection energy by a fixed amount. All new directions
can be chosen disjoint from the other leaves and their batches.
The residual used here is fixed before introducing the new batches,
and has modulus at most two. Thus the change in its correlation
costs $O(L^{-1/2}+\sqrt\rho)$ by Cauchy--Schwarz. In particular
$L$ can be chosen in terms of $v$ alone. After a bounded number of
increments the approximation is a bounded function of the shifted
labels and the new grids.
To see that its expansion in \hyperref[eq:B5]{(B5)} costs independently of $B$,
add only the \emph{coarse} shifted $b,q$ labels occurring at
the chosen neighbor at each step, along with the bounded grid.
Approximate grids by Lipschitz cutoffs and expand these finite
tables. The errors of the new step $d-2$ observables can be
chosen sufficiently small for the next use of cube completion,
after the number and complexity estimates are fixed.

Write $P_p$ for the bounded conditional means before expanding.
On the common enlarged cube we have
\[
  \left|\qaE R(H_1H_2-P_1P_2)\right|
       \le \|H_1-P_1\|_2+\|H_2-P_2\|_2 .
\]
Each squared norm changes by $O(\rho)$ on passing to this common
reading. Thus take $\sqrt v$ small compared with the correlation in
\hyperref[eq:B4]{(B4)} and only then expand the two $P_p$ as in
\hyperref[eq:B5]{(B5)}, allowing also for the cutoff errors. No
independence between a residual and the other leaf is needed. At least one term gives
a fixed correlation of
$R_0(x,x')=r_z(x)H_*(x)H_*'(x')$
with a bounded product $K_*$ of step $\le d-2$ observables
on paired data. Here $H_*$ still uses only shifted $B$ labels.
Predict $K_*$ at the root of a fresh $(d-1)$-cube from its
other vertices by completion. Expansion and \hyperref[eq:B1]{(B1)} give a fixed
positive lower bound for $U_{d-1}(R_0)$. This quantity is a
mixed moment on a $d$-cube of single endpoints, since the edge
direction is still free. All the auxiliary shifts of $B$ in
$H_*$ were on the same endpoint side and all are disjoint
from that direction. Consequently \hyperref[eq:B1]{(B1)} applied after reflection
gives a fixed positive lower bound for $U_d(r_z H_*)$.
The inverse theorem in dimension $d$ yields the required increment.
This proves (ii).

\paragraph{A second proof of the two-leaf estimate.}
One can also pass directly from \hyperref[eq:B4]{(B4)} to the
single-endpoint moment, avoiding the projection in
\hyperref[eq:B5]{(B5)}. In each leaf carry its chosen neighbor
direction as an auxiliary axis. Combine the tests at horizontal
zero on the distinguished side into \(g=r_z H_*\), and on the
opposite side into \(H_*'\). The omitted labels ensure that
\(H_*\) still uses only shifted \(B\). We have two horizontal
\((d-1)\)-cubes, with the edge direction common to them.

Apply the sharing lemma to these horizontal cubes, keeping the
edge direction and both neighbor directions in the common block
and taking \(W=gH_*'\). Now complement the \(d-1\) shared bits,
orient the edge with the distinguished endpoint at one, and
duplicate just these \(d\) slots as in \hyperref[eq:B1]{(B1)}.
Every opposite-side test misses the edge index. Every other
distinguished-side test outside \(g\) misses a shared index,
since its horizontal vertex is nonzero. All private horizontal
bits are zero at \(g\). Hence the doubled readings of \(g\)
on distinct choices give an injective \(d\)-cube, carrying the
neighbor axes unchanged. The bound is
\[
 O_d(M^{-1/2}+\sqrt\rho)+
             \big(U_d(g)+2\rho+2d/R\big)^{1/2^d}.
\]
Choose \(M,R\) in terms of the correlation in
\hyperref[eq:B4]{(B4)}, then take \(\rho\) small. This gives
the same increment. For \(d=2\) only one shared horizontal bit
is needed. Duplicating the two original private blocks together
would not give the missing-index property.

Since every failure costs a fixed energy increment, this
construction terminates in a bounded number of steps. At each
step try the paired construction anew. Its size bounds were
fixed first. The tests for failure above give lower bounds for
the energy increments using only these fixed sizes, $|l|$,
$|Z|$ and the indicated errors. In particular there is no
iteration of an inverse theorem with an input depending on
the number of factors in $B$.

\paragraph{Accuracy of the final lower labels.}
There is a distinction between a lower table used for constructing
$D$ and a lower-order model to be used in a final correction argument.
The former had fixed error requirements, needed to bound its
table size before the construction of $B$. Here is a way to
recover arbitrarily small model defects later without a cycle
of parameter dependencies.

If a finite quantized label $A$ is read on a bounded list of
lower observables of step at most $d-1$, request defects small
enough that the indicators of its grid values are predicted
in mean square to the chosen accuracy from the other vertices
of a $d$-cube by bounded sums of products, as above.
For any new defect requirement the same indicators can then
be approximated in mean square, up to a fixed multiple of
that accuracy, by bounded Lipschitz functions of new lower-order models
of this smaller defect and complexity independent of the new
defect. In fact form a partition by appending fine grids of the
new lower-order witnesses. If an indicator has substantial squared
residual, its correlation with its predictor on a fresh
$d$-cube is substantial. Use \hyperref[eq:B1]{(B1)} and the inverse theorem in dimension $d$ to increase the energy as before, then approximate
the final grids by cutoffs. The sizes only use the former
predictor bounds, not the new defects. In this use one
approximates individual grid tests, or a bounded list of
patterns of them. For a large list one may instead require
accurate mean prediction of the \emph{label} on the other
vertices and test a violating pattern or a union of patterns.

In the construction above $B$ consists of shifts and products
of the quantized lower-order witnesses used in the energy increments.
The witnesses obtained at the last dimension-$d$ inverse
in (ii) and (iii) can have arbitrarily small errors once their
complexities are fixed. In (i) the appended witnesses from
the construction of $D$ have only fixed accuracy. For these
one must avoid requiring a later approximation per copy at
an accuracy depending on how often they were appended.
One may avoid appending these copies altogether, as follows.
For (i) expand only the coarse label and new grid patterns of
the at most three $D$'s. All their range bounds are fixed by
\hyperref[eq:B2]{(B2)} independently of the initial $D$ defects. A violation
gives a fixed correlation of $r_z$ times a function of shifted
$B$ with a product of these at most three bounded grid tests
of lower observables. Choose the $D$ defects and the boundary
bounds sufficiently good to predict this product by cube
completion, then \hyperref[eq:B1]{(B1)} and the inverse theorem in dimension $d$
give a \emph{new} witness of freely chosen accuracy. Append
this witness and the required shifted $B$ labels. Thus $B$
uses only witnesses with freely chosen accuracy. At the end,
to recover $D$ as a lower observable on a specified finite
number of auxiliary shifts, use the preceding approximation argument for the grid tests giving these labels. Their needed
error and the number of edge observations for the application must
be specified before choosing the fixed $D$ defects.

More precisely, for $n_D$ readings and total error $\zeta$, choose
$v$ with $4n_D Gv<\zeta/2$. Require a disk-valued corner predictor
with mean error at most $v/4$ for each original grid pattern indicator
$I$. If $p$ is its current conditional mean and
$\|I-p\|_2^2\ge v$, then $\qaE[(I-p)I]\ge v$. Substitution of the
predictor on a fresh cube leaves at least $v/2$, allowing for
consistency. Apply the preceding argument to this predictor.
At termination threshold $p$ at $1/2$, with error probability
at most $4v$. Resolve ties or inconsistent patterns arbitrarily.
A union bound, with the remaining allowance for consistency and
cutoffs, recovers all the original readings. In particular every
bounded test using them, even with other data, changes in mean by
at most $2\zeta$. We retain the old conditional probabilities as
tables throughout. Only the number $G$ of patterns and $n_D$ occur
in this prescription for $v$, before $h_D$ or $S$ is chosen.
\hfill$\square$
\endgroup
\begingroup
\newcommand{\qaE}{\mathbb E}
\newcommand{\qaD}{\mathcal D}
\newcommand{\qaH}{\mathcal H}
\newcommand{\qaO}{\mathcal O}
\newcommand{\qaV}{\{0,1\}^d}
\subsection{A finite tensor calculation}
Here $d\ge2$, $m=2^d$ and the legs of a tensor are indexed by
$\qaV$. Two legs are neighbors when they differ in one bit.
Each leg carries a finite probability space $X_i$ and
$H_i=L^2(X_i)$. Ignore atoms of mass zero. A coupling between
two such spaces, also denoted $M$, acts by conditional expectation
from the second space to the first. Its adjoint is the reverse
coupling. All these operators are contractions. Denote the
independent coupling by $J$.

Suppose $T$ is a convex combination of tensor products of
functions of modulus at most one (allow complex scalar coefficients
of total absolute value at most one). Suppose for each neighboring
pair $i,j$ there is a random pair of self-couplings $(M_i,M_j)$
such that
\begin{equation*}
 \qaE\|(M_i\otimes M_j)T-T\|_2\le e,
 \qquad \|\qaE M_i-J\|_{\rm TV},\
          \|\qaE M_j-J\|_{\rm TV}\le e .                     \tag{TA1}\label{eq:TA1}
\end{equation*}
The variation bound concerns the joint probability measure, not
the operator norm. We suppress the identities on other legs.
For $0<a<1/10$, write $o_a(1)$ for an error bounded by
$C_d a^{-C_d}e^{1/C_d}$, with a possibly different finite constant
at each occurrence. All the estimates below use finitely many
powers and square roots, a bounded number depending only on $d$.
We always take $e$ small enough that the errors used are smaller
than the indicated gaps.

\begin{lem}[Tensor decomposition and transport]\label{lem:trans}
Use two such tensors $T^A,T^B$ on different sets of legs
having just their root $o$ in common. Suppose for each choice of
one neighbor in each tensor we also have random simultaneous
stabilizers at the root and these two neighbors. This means that
the norm bound of \hyperref[eq:TA1]{(TA1)} holds on each tensor and the mean coupling
at the root has the variation bound there. For these additional
stabilizers no mean bound is needed at the two neighbors.

Write $C_A,C_B$ for the positive marginal matrices of the tensors
on the root, the product of each flattening with its adjoint.
Let $Q=C_A C_B C_A$. There is $b\in[a,2a]$ and an orthonormal
basis $\psi_{ot}$ of the spectral subspace $Q\ge b$, of size
at most $1/a$, with the following properties. Each $\psi_{ot}$
is an approximate eigenvector of $Q$ with eigenvalue
$w_t=\langle Q\psi_{ot},\psi_{ot}\rangle$. In each of the two
tensors it extends to a tuple of unit vectors $\psi_{it}$,
and a coefficient $z_t$ (depending on the tensor), such that
on \emph{every} leg $i$ the corresponding slice satisfies
\begin{equation*}
 \left\|\langle T,\psi_{it}\rangle_i-
               z_t\bigotimes_{j\ne i}\psi_{jt}\right\|_2
      =o_a(1), \qquad |z_t|^2\ge a-o_a(1).                 \tag{TA2}\label{eq:TA2}
\end{equation*}
Here the partial inner product conjugates its second argument.
Different terms have inner product $o_a(1)$ on each leg.
Every displayed vector has supremum norm polynomial in $1/a$
and is within $o_a(1)$ in $L^2$ of a phase. A phase of a
vector is its radial normalization, using $1$ on zeros.

We record three additional assertions.
\begin{enumerate}
\item If another pair of self-couplings stabilizes $T$ to within
$e$ on two legs, its maps take each displayed line on these legs
to itself up to $o_a(1)$, with scalar of modulus one.
Consequently, if two such tensors share a leg, and there is a
random simultaneous stabilizer with mean within $e$ in variation
of $J$ at that leg and error as in \hyperref[eq:TA1]{(TA1)} for each tensor, acting
on only two legs of each, any two displayed lines on that leg are
either within $o_a(1)$ of each other or have inner product $o_a(1)$.
Distances between lines are measured on unit vectors up to rotation.
\item Suppose there is a tuple of couplings $N_i:X_i\leftarrow X_i'$
with
$\qaE_{\prod N_i}|T(x)-T'(x')|^2\le e$
on each of the two leaves, with the same root coupling,
where the other pair of tensors also satisfies the hypotheses.
Then every term with $w_t\ge4a$ matches uniquely to a term
of the other pair with all line distances in the respective
couplings $o_a(1)$. The weights and moduli of matched coefficients
differ by $o_a(1)$. The assertion applies in either direction, with consistent
matches. Moreover a phase product over a matched tuple transforms
under the couplings by the ratio of its coefficients up to
$L^2$ error $o_a(1)$ (normalize that ratio to a phase).
\item If $T$ is constant in two variables $x_i,x_j$ along a
random coupling $N$ between them, for independent remaining arguments,
to mean squared error $e$, and $\|\qaE N-J\|_{\rm TV}\le e$, then
$\psi_{it}(x_i)\psi_{jt}(x_j)$ is nearly constant in $L^2(N)$
to mean error $o_a(1)$, for every displayed term. The constant
can depend on the realized coupling.
\end{enumerate}
\end{lem}
We isolate the observation needed for singular couplings in the
last assertion and in its use below.

\begin{auxlem}[Testing a finite list before sampling a coupling]
Given data $\mathcal A$, fix a product probability $J$ and a finite list
of residuals $R_t$ on its two factors with $|R_t|\le B_t$.
Let $N$ be a random coupling of these factors. Then
\[
 \qaE\left[\max_t\int |R_t|^2\,dN\ \middle|\ \mathcal A\right]
 \le \sum_t\left(\|R_t\|_{L^2(J)}^2+
 B_t^2\|\qaE[N\mid\mathcal A]-J\|_{\rm TV}\right).
\]
\end{auxlem}
\begin{proof}
Bound the maximum by the sum and integrate each fixed
$0\le |R_t|^2\le B_t^2$ against the conditional mean coupling.
\end{proof}
The choice of an index may thus depend on $N$ after the list has
been fixed. There is no estimate here for arbitrary two-variable
residuals chosen after observing $N$.

\paragraph{Covariances.}
Write $C_i$ for the positive marginal matrix of $T$ on leg $i$,
that is the product of its flattening with the adjoint flattening.
Its trace is at most one, its kernel is bounded by one, and
$\operatorname{tr}\sqrt{C_i}\le1$ by the projective representation.
For any stabilizing tuple $N$ of contractions on $T$, with
$\|NT-T\|\le u$, its adjoint stabilizes to error at most
$\sqrt{2u}$. Also
\[
 \|(I-N_i^*N_i)^{1/2} C_i^{1/2}\|_{\rm HS}^2\le2u,\qquad
 \|N_i C_i N_i^*-C_i\|_1\le4u.
\]
Indeed the squared norm drops by at most $2u$ on applying each
subtuple, and the difference between the marginal after just $N_i$
and after the whole tuple is positive of trace at most $2u$.
The trace distance between marginals of two tensors of norm at
most one is at most twice their distance, by the Hilbert--Schmidt
product inequality. These estimates imply
$\|[N_i,C_i]\|_{\rm HS}\le4u+\sqrt{2u}$. The same statements
in intertwining form hold for maps between tensors as in assertion
2, by applying the estimate also to the reverse tuple.

Choose $b\in[a,2a]$ at distance at least $a^2/20$ from
the spectrum of $Q$, by counting eigenvalues above $a/2$.
Put $P=1_{[b,1]}(Q)$. Since $Q\le C_A$, every unit vector
in its image is bounded by $a^{-1/2}$. The root maps $N$
from simultaneous stabilizers commute with $Q$ up to $o_a(1)$
in mean Hilbert--Schmidt norm, by the product rule for commutators.
Their off-diagonal blocks relative to $P$ are bounded by
$20a^{-2}\|[N,Q]\|_{\rm HS}$ and their norm loss on $P$
is small using $C_A\ge aP$. Thus their compressions are
within $o_a(1)$ in mean Hilbert--Schmidt norm of unitaries,
by singular value decomposition~\cite{HJ}.

If two stabilizers have only leg $i$ in common, apply the two
products to $T$ in both orders. The results differ by at most the
sum of twice their errors. Applying the adjoints on the other two
legs removes their common factors to additional error bounded by
twice the sum of the square roots of twice the errors, by norm loss on
$T$. Thus the commutator on $i$ applied to $C_i^{1/2}$ is small
in Hilbert--Schmidt norm. This applies also to independent
choices of simultaneous stabilizers with different partners in
one leaf, on that leaf. Hence the compressed unitaries of any
two distinct simultaneous families commute up to $o_a(1)$ in
mean. Indeed if the partners differ in leaf $A$, use
$C_A\ge aP$. If they differ in $B$, their commutator $D$
satisfies $D C_B=o_a(1)$ and $[D,C_A]=o_a(1)$ in mean
Hilbert--Schmidt norm. Hence $D Q=o_a(1)$, as required.
There are $d^2\ge4$ families. The use of two leaves here
includes the case of squares.

\paragraph{Three commuting families.}
Write $r=\operatorname{rank}P$ and let $v(x)$
be the column of values of an orthonormal basis of its image.
When $r=0$ there is nothing to prove. Use unitaries $U$ in the
value-vector convention (transpose all the compressed matrices,
including that of $Q$), so for the corresponding coupling
$(x,y)$ we have
\[
 \qaE\|v(y)-Uv(x)\|^2=o_a(1).
\]
This follows by expanding the square using the compression and
its unitary approximation. We have $\|v(x)\|\le a^{-1/2}$
and $\qaE_x v(x)v(x)^*=I$. For each simultaneous family \hyperref[eq:TA1]{(TA1)} implies
\[
 \qaE_x\left\|\qaE_U U v(x)v(x)^* U^*-I\right\|_{\rm HS}=o_a(1).
\]
Indeed compare with the conditional second moment of $v(y)$
in the mean coupling, using the uniform bound and total variation.

Given a family $A$, choose two other distinct families $B,C$.
Fix $x$ good for the last display simultaneously for $B$ and $C$.
For $S,T$ drawn from $A$ or $C$, including coincident choices,
\[
 \langle S v(x),T v(x)\rangle=\operatorname{tr}(T^* S)+o_a(1)
\]
in mean absolute error. To see this, insert the second moment for $B$ into
the trace and commute its unitaries past $S,T$. The same holds
when $S,T$ are different draws from $C$ since only commutations
with $B$ are used. The second moment for $C$ now gives
\[
 U=\qaE_{W\in C}\langle U v(x),W v(x)\rangle W+o_a(1)
      \qquad(U\in A)
\]
in mean Hilbert--Schmidt norm. Indeed the difference applied
to $v(x)$ is small by that second moment, and on expanding its
squared norm the Gram comparison applies. More explicitly, put
$c_W=\langle Uv(x),Wv(x)\rangle$ and $D=U-\qaE_W c_W W$.
The difference $\|D\|_{\rm HS}^2-\|Dv(x)\|^2$ is a sum of
Gram errors on $(U,U),(U,W),(W,W')$ and their reversals,
with $W,W'$ independent. The coefficients have modulus at most
$a^{-2}$, even though they depend on these same draws. The mean
absolute bound therefore suffices. Consequently two independent unitaries of $A$
also commute up to $o_a(1)$, using commutation with $C$.

\paragraph{Simultaneous diagonalization.}
Here are details ensuring polynomial precision in this step.
Use the mixture of all the simultaneous families together with $Q$
compressed to $P$, with equal probabilities. Denote a draw by
$U$, and its vectorization as an $r\times r$ matrix by $u$.
Pairwise commutators, also with adjoints, are $o_a(1)$ in mean
squared norm. Take an orthonormal eigenbasis $H_l$ of
$\qaE uu^*$, with eigenvalues $\lambda_l$. Thus
$\qaE\|[U,V]\|_{\rm HS}^2=\sum_{l,t}\lambda_l\lambda_t
\|[H_l,H_t]\|_{\rm HS}^2$ for independent draws. The corresponding
formula holds for the adjoint commutator. Discard eigenvalues below
a sufficiently small fixed power of the maximum mean commutator
error (one may use its fourth root). This discards squared mass
at most $r^2$ times the threshold. The Hermitian real and imaginary
parts of all the remaining $H_l$ have pairwise commutator norm
at most $\gamma=o_a(1)$.

To approximately diagonalize these Hermitian contractions, split
a block whenever some compressed spectrum has a gap
$\ge t=\gamma^{1/4}$, at such a gap. If the current pairwise
Hilbert--Schmidt commutator bound is $L$, the off-block part
of any matrix has norm at most $L/t$, by writing entries in
the splitting eigenbasis. The new commutator bound is at most
$L+2(L/t)^2$. Over at most $r$ splittings along any path this
remains $\le2\gamma$ when $8r\gamma^{1/2}<1$. On the final
blocks every matrix is within $rt$ of a scalar in operator
norm. Taking any bases there gives the desired errors, since
the number of matrices and all dimension factors are polynomial
in $1/a$. In the case of zero errors, use exact simultaneous
diagonalization. Returning to the original family by its second
moment yields orthonormal vectors $\psi_{ot}$ that diagonalize
$Q$ up to $o_a(1)$, and are eigenvectors up to $o_a(1)$ in
mean for every simultaneous family, with eigenvalues of modulus one
after rounding. Indeed in the chosen basis the expected sum of squared
off-diagonal entries is $\sum_l\lambda_l\|\operatorname{off}(H_l)\|_{\rm HS}^2$,
where $\operatorname{off}$ deletes the diagonal. Each family and $Q$
have fixed positive mixture mass. In a unitary column the loss
$1-|U_{ii}|^2$ is exactly the sum of the other squared entries.

We use the following elementary separation rule repeatedly.
If for a family of couplings with mean within $e$ of $J$, two
bounded unit vectors $u,v$ transform up to $o_a(1)$ in mean
square on those couplings by the same scalars of modulus one,
then $|u|,|v|$ are close to one and $u\overline v$ is close
to a constant in $L^2$. This follows by taking absolute values
or multiplying the two equations and comparing to independent
draws in the mean coupling. The bounds remain $o_a(1)$ when
supremum norms are polynomial in $1/a$. In particular the two
lines are close. All the displayed eigenvectors are thus close
to phases. The eigenvalue functions of two distinct eigenlines
within one family have $L^2$ distance bounded below by a constant. To check this, replace the eigenvectors by phases, and average the squared
difference of their ratios across the coupling. For independent
points this tends to two by orthogonality. Each $C_A\psi_{ot}$ and $C_B\psi_{ot}$ transforms
by the same scalars as $\psi_{ot}$ since the operators commute
with all simultaneous families up to small errors. Thus each
is approximately proportional to $\psi_{ot}$ by the separation
rule. To justify this even for a small vector, normalize only
if its norm exceeds a small power of the error, absorbing
the normalization cost. In such uses the estimates in the
separation rule are polynomial in the supremum bounds and
the reciprocals of the normalizing constants. Since
$w_t\ge a$, the marginal eigenvalue on each leaf is at least
$a-o_a(1)$.

Now any additional stabilizer acting on two tensor factors in a leaf maps this
root line approximately to itself. Indeed it commutes on
the line with each simultaneous family whose partner in
that leaf differs from its own, by the commutator estimate
on the marginal and the lower bound on the eigenvalue.
Its image therefore transforms with the same scalars as
the original line and has almost full norm by norm loss.
Apply separation. The argument also holds for a random
stabilizer with mean norm error $e$, by Markov's inequality.
For simultaneous stabilizers of two tensors, take their
two line equations on the common leg. If the inner product of
their unit vectors is $w$, the two scalars differ by
$o_a(1)/|w|$ in mean, by taking inner products in the coupling.
Thus either $|w|$ is small or the separation rule applies,
using a square root of the error as the threshold.

\paragraph{Matching the tensor factors.}
Consider the slice $W$ obtained by contracting on one displayed
unit vector on leg $i$ and dividing by the norm $t$ of the slice,
where $t^2\ge a-o_a(1)$ and $t\le1$. For a neighboring leg $j$, the
random maps on $j$ from \hyperref[eq:TA1]{(TA1)} act on $W$ up to $o_a(1)$ by the
reciprocal eigenvalue on $i$. This follows by contracting the
stabilizer equation and using the adjoint eigenvector estimate.
The flattening of $W$ on $j$ has nuclear norm at most $1/t$.
Its largest singular value is therefore at least $t$. A left
singular vector for a singular value $s$ has supremum norm at
most $1/(ts)$ by the pointwise bound on the original tensor
and Cauchy--Schwarz. Contracting on its right singular vector
shows that this left vector transforms in $L^2$ up to error
$o_a(1)/s$ by the same scalar. Here and below a near eigenvector
for a contraction with unit eigenvalue in modulus is also a
near eigenvector in the coupling, by expanding the square.
The separation rule shows that the second singular value is
$o_a(1)$. Indeed, if it exceeds a small fixed power
of the error, all divisions by the two singular values and
the supremum norm costs in the rule are dominated by a positive
power of the error, contradicting orthogonality. The sum of
squares of the other singular values is at most $1/t$ times
the second. Thus $W$ has a unit factor $g$ on $j$ to error
$o_a(1)$.

The vector $C_jg$ transforms with the same scalars by the
commutation estimates. Its component orthogonal to $g$ has norm
$o_a(1)$ by the same separation rule, normalizing that component
if it has larger norm. Its supremum norm before normalization is
polynomial in $1/a$. Moreover $\langle C_j g,g\rangle\ge
t^2-o_a(1)$ by testing against the original slice.
At $j$ any stabilizer acting on two tensor factors with a different partner
commutes on $g$ with the family just used, since $C_jg$
is approximately proportional to $g$ with eigenvalue at
least $a-o_a(1)$. Hence it takes $g$ approximately to its
own line by separation, as at the root. This proves the
assertion for two tensor factors and gives the eigenvector hypothesis on
the next leg needed for continuing the argument. For a
stabilizer with the original partner use a different family
at $j$ (there are at least two). Going back across the edge
now recovers the original line on $i$ because the two successive
scalars are reciprocal to the same eigenvalue function, so
the separation rule applies. In particular projection to the
matched line on either leg and to the corresponding orthogonal
complement on the other has norm $o_a(1)$ on $T$.
Distinct starting lines give almost orthogonal matched lines,
by the separation of their eigenvalues on this pair and
taking inner products in the coupling.

Propagate these matches along a spanning tree of the cube
graph. Projecting on one of the designated lines forces the
projections on all the others up to $o_a(1)$, by using the
commuting leg projections along each path. Contract on all
of them to define $z_t$. This proves \hyperref[eq:TA2]{(TA2)} at every leg.
The propagation has only $m-1$ steps.

\paragraph{Transport and constancy on pairs of tensor factors.}
For assertion 2 view both tensors on the product of the leg
couplings, by pulling back each coordinate. They are within
$\sqrt e$ in $L^2$, hence their marginals are close in operator
norm. Comparing both root marginals and then their products,
the root line of a term with $w_t\ge4a$ is therefore
within $o_a(1)$ of the high span of the other pair,
by the spectral gap between $4a$ and $2a$. Contract $T$ at that
one line. The result is the matched product on the other legs
times $z_t$, up to $o_a(1)$. The same contraction of $T'$ is
a sum of its matched products up to $o_a(1)$. The nearly
orthogonal systems on each leg can be made orthonormal by
Gram matrix correction at cost $o_a(1)$ in product $L^2$,
since their sizes are at most $1/a$. A sum of these
orthogonal products has distance to rank one at least the
square root of the sum of all but its largest squared coefficient. This follows by flattening across any nontrivial split of the remaining legs.
Thus one product is close, up to a scalar. Contract back on
that product to obtain the match on the first leg as well,
the modulus comparison and the claimed phase transformation
by taking inner products. The root line match is the same
on both leaves by orthogonality. The weight comparison follows
by comparing $Q,Q^{\prime}$ on these lines.

For assertion 3 choose another leg $k$ outside $i,j$. Contract
on $\psi_{kt}$ and then on the other designated vectors outside
$i,j,k$. The error remaining in the two-variable kernel is
$o_a(1)$ in product $L^2$. Apply the finite-list lemma to this residual, fixing the tensors
before drawing $N$. Its supremum bound is polynomial in $1/a$ by
the bounds on the displayed vectors and the contraction. The number
of displayed terms is at most $1/a$.

Contracting the constancy estimate costs
at most its original mean squared error by Cauchy--Schwarz on the independent remaining legs. Subtracting the contracted
error and dividing by $z_t$ proves assertion 3 in mean. This argument will be applied to a fixed list before making any
choice that depends on $N$.
\endgroup
\begingroup
\newcommand{\qaE}{\mathbb E}
\newcommand{\qaP}{\mathbb P}
\newcommand{\qaC}{\mathcal C}
\newcommand{\qaV}[1]{\{0,1\}^{#1}}
\newcommand{\qaT}{\mathbb T}
\newcommand{\qaTV}{\mathrm{TV}}
\newcommand{\qaD}{\mathcal D}
\subsection{Extracting a phase with a lower-order derivative}

\begin{prop}[A phase with predictable derivative]\label{prop:tensor}
Assume the induction hypothesis for finite distributions of the auxiliary
table argument through dimension $d\ge2$. Set $s=d+1$, $m=2^d$.
If $|f|\le1$ is a finite-valued vertex function with
$U_s(f)\ge\eta>0$, there is a phase $\phi$, read from finitely
many auxiliary directions, with
\[
 \Re\qaE f\overline\phi\ge c_d(\eta)>0.
\]
For an arbitrarily prescribed $0<\epsilon\le1$, one can require
\begin{equation*}
 \qaE\left|\prod_{v\in\qaV s}\qaC^{|v|}\phi_v-
         H\big((P_v)_{v\in\qaV s}\big)\right|\le\epsilon,       \tag{V1}\label{eq:V1}
\end{equation*}
where $P$ is a tuple of models of step at most $d-1$,
and $H$ is a bounded Lipschitz function to the disk.
The complexity of these models and this observable can be
fixed before requesting arbitrarily small mean model defects.
The auxiliary size and all other bounds are elementary for
fixed $d$ under the corresponding lower hypothesis. One can
use $c_d(\eta)=2^{-60}\eta^{18}$, decreasing it if necessary
for the initial rounding. No ergodicity assumption is used.
\end{prop}

We give bounds by powers. First fix
\[
       a=2^{-15}\eta^6,\qquad
       p=(2^{-18}\eta^6)^2,\qquad R=\lceil 4/p\rceil .
\]
Write $\mathfrak e$ for positive errors bounded by
$C_d(ap)^{-C_d}\delta^{1/C_d}$, where $\delta$ can be
chosen arbitrarily small after $a,p,\epsilon$ are fixed.
Constants in this convention may change. The number of
uses of roots and polynomial losses in this notation is
bounded in terms of $d$ only. For finite arrays, claims of
error $\mathfrak e$ in mean may be used pointwise after
discarding probability $\mathfrak e$, by Markov's inequality
with a square-root loss. The rates $\rho$ and dimension $N$
of the hypothesis on the finite distributions are taken at the end. Thus
errors incurred in moving finite tables along injective
cube maps can be as small as specified, even when summing
over a preassigned finite number of atoms.

\paragraph{The invariant tensor.}
Take $h\ge\delta^{-2}$ auxiliary directions.
At a vertex let
$Z=(f_0,f_1,\dots,f_h)$ where $f_0$ is the original function
and $f_j$ the function at the $j$-th auxiliary singleton.
If $f$ is already a table, carry the old directions unchanged.
For a $d$-cube $c$ form
\[
     T(Z_c)=\frac1h\sum_{j=1}^h
                 \prod_{v\in\qaV d}\qaC^{|v|} f_j(v).
\]
Then
\begin{align*}
 \Re\qaE\left(\prod_v\qaC^{|v|}f_0(v)\right)
                  \overline{T(Z_c)}&\ge\eta-O(\rho),\notag\\
 \qaE|T(Z_c)-T(Z_{c'})|^2&\le 4/h+O(\rho)                 \tag{V2}\label{eq:V2}
\end{align*}
when $c,c'$ are parallel faces of an $s$-cube with corresponding
orientations. Indeed every pair of distinct summands on one
face or on opposite faces has the same mixed second moment
up to $O(\rho)$ since the two translates are related by one extra
bit, possibly repeated or complemented. The diagonal terms
cost at most $4/h$. We will use this identity in every
orientation, also after common auxiliary shifts.

Apply the two-layer label construction to $Z$, at accuracy
$\delta$, including the separate mesh cost. Thus $b$ has a
fixed finite range and $\mu_b$ is the designated marginal.
For each $d$-cube of these labels $c=(b_v)_v$, also write
$T_c$ for the same formula as above as a tensor on the product
$\bigotimes_v L^2(\mu_{b_v})$. Its projective bound is one.
Let $C_c$ denote its root marginal matrix. We use the marker
$q$ at a vertex defined by the empirical distribution of the
nonroot pattern $(b_v)_{v\ne0}$ on $L$ disjoint fresh
$d$-cubes through it. The full root label is $l=(b,q)$.
All shifted copies of the original lower label giving $l$
are permissible. The number $L$ can be prescribed in terms of
$|b|,d,\delta$ alone, hence before the refinement producing
the actual $b$. Let $q_l$ be the distribution of $c$ obtained
by adjoining the fixed root $b$ to this empirical distribution.

Here are two sampling facts used below. For root data $\mathcal O$
and a fresh pattern $C$, the relevant estimate is a bound on
\[
 \sum_c\ \sup_{|H|\le1}
   \left|\qaE H(\mathcal O)
        \big(1_{C=c}-q_l(c)\big)\right|
\]
or its version with several leaves. Maximizing separately in each
summand gives the mean conditional $\ell^1$ error. Thus the number
of patterns $c$ matters, whereas the range size of $\mathcal O$
does not.
\begin{enumerate}
\item Condition on any data containing $l$ at the root,
using directions disjoint from a new star of one or two leaves.
The data may even include the paired label $D$ on another edge.
Reserve room for the empirical batches in this comparison.
Then the distribution
of its $b$-patterns differs in mean variation from $q_l$ or
$q_l^{\otimes2}$ by at most $\delta$. Indeed replace the one
or two fresh leaves by one or two disjoint new empirical batches.
Each empirical frequency differs from the original by
$O_{L^2}(L^{-1/2}+\sqrt\rho)$, by expanding the square.
A sum over the prescribed pattern range suffices. The comparisons
hold against every bounded test of the conditioned data by
injectivity, so this proof gives the conditional estimate. The
fresh star directions must be disjoint from the data but
the data may include the original empirical batches themselves.
\item In a fixed large array one may also translate a main
$d$-cube by a fresh auxiliary $d$-cube, with bit $i$ repeated on
the new direction $i$. The root stays fixed. Empirical frequencies
of such translated patterns can be compared with disjoint
frequencies, even though repeated trials share the same main bits.
For two trials, apply the sharing lemma with the main directions as
shared slots. Each trial has a private auxiliary copy of these slots
and a second leaf on private directions. The common root data
$\mathcal O$ include $l$ and use only an auxiliary block disjoint from
all shared and private trial directions.

For a test $0\le U\le1$ of $\mathcal O$ and the two patterns, let
$u=\int U\,dq_l^{\otimes2}$ with $\mathcal O$ fixed, and write $U_i$
for its value in trial $i$. Then
$\qaE|J^{-1}\sum_{i=1}^J U_i-u|^2\le 1/J+O(\delta)$.
Indeed for $i\ne j$ take $A=U_i-u$, $B=U_j-u$ and $W=1$ in the lemma.
Both tests are bounded by one and may read the common root block.
Replacing the trials by disjoint ones in $\qaE[AB]$ costs
$O_d(M^{-1/2}+\sqrt\rho)$, which we take at most $\delta$.
The first sampling fact applies to four disjoint leaves by the same
proof with four empirical batches. In the resulting product law, conditional on $\mathcal O$,
the pair of patterns for each trial has law $q_l^{\otimes2}$,
and the pairs for the two trials are independent.
The integral of the centered product is therefore zero for every
$\mathcal O$. The conditional variation error, averaged over $\mathcal O$,
gives $|\qaE[(U_i-u)(U_j-u)]|=O(\delta)$ for the original trials.
The diagonal terms are at most one. Summing and dividing by $J^2$
proves the asserted mean square bound.
\end{enumerate}

\paragraph{Stabilizers from the vertical couplings.}
For a $d$-cube, or a star of two such cubes, add an edge
direction transverse to all its axes. Condition on the two
layers of $l$ labels and all the paired labels $D_v$. Replace
the conditional law of the vertical variables by the independent
edge couplings $\prod_v\pi_{D_v}$ of the two-layer construction.
By \hyperref[eq:B2]{(B2)} and \hyperref[eq:V2]{(V2)},
\begin{equation*}
    \qaE_{\prod_v\pi_{D_v}}|T_c-T_{c'}|^2\le\mathfrak e          \tag{V3}\label{eq:V3}
\end{equation*}
for each leaf, outside an exceptional set, with the two faces
in the two layers denoted by $c,c'$. Recall the convention that
each $\pi_D$ has the prescribed marginals exactly, following
the correction in the label construction.

Fix the two layers of labels and all $D$ except the root
and one specified neighbor per leaf. Draw the unspecified
labels twice independently from their conditional law.
For each leg let $M_i=N_i\widetilde N_i^*$, the composition
of the first edge coupling with the reverse second one.
On each leaf the product of these contractions stabilizes
the lower tensor to error $\mathfrak e$ by \hyperref[eq:V3]{(V3)}. At legs
with the same edge coupling on both draws one can omit
$N_i N_i^*$ since its action changes the tensor by $\mathfrak e$
by \hyperref[eq:V3]{(V3)} and contraction, or the norm loss estimate in the
tensor lemma. Thus only the root and the designated neighbor
act in each leaf. The mean at the root is independent to
variation error $\mathfrak e$ by \hyperref[eq:B3]{(B3)}, since composing an
approximately independent coupling with its adjoint costs
at most twice its variation error. In fact, given the retained
labels $\mathcal A$, this mean is $\bar N_o\bar N_o^*$ with
$\bar N_o=\qaE[N_o\mid\mathcal A]$, by independent resampling of
the \emph{whole} missing tuple. The two endpoint marginals are
already fixed by $\mathcal A$. Replace each kernel by independence
in turn, using contraction of variation. We apply this estimate
in mean over $\mathcal A$ before discarding any bad patterns. For a single leaf one
can interchange the two designated vertices in \hyperref[eq:B3]{(B3)}, so
the mean at the neighbor is also approximately independent.
Integrate out the fixed second layer and the other conditioned
data, keeping only the first layer of $b$ labels. This proves
\hyperref[eq:TA1]{(TA1)} in all orientations on almost all single leaves and
the simultaneous hypotheses on almost all pairs of cubes meeting at a vertex.
All the errors here are in the power convention, by a union
bound over the bounded number of choices. For use in \hyperref[eq:TA1]{(TA1)}
we may enlarge its input error to dominate these bounds.

\paragraph{Reading a neighboring pair.}
There is an additional conclusion on every typical $d$-cube
pattern $c$. Take one direction of it for the edge direction,
so $c$ is a $(d-1)$-cube of edges. Extend by one fresh main
direction and condition on all the paired data $D$ in the
resulting $d$-cube of edges. Under their product coupling
the original tensor and its parallel translate depend on
disjoint sets of edges. By \hyperref[eq:V2]{(V2)} and \hyperref[eq:B2]{(B2)} the conditional
variance of the former is therefore small in mean. In particular
the variance when varying just one edge in its coupling, with
all others fixed, is small in mean. Now marginalize the paired
labels on the added layer. By consistency, returning to the
original $(d-1)$-array of edges in this bounded test costs
$O(\rho)$. By (iii) of the label
construction we can average the other edges to independent
endpoint laws, retaining $D_e$ on the one edge and all $b$
labels of $c$. In other words, conditional on $c$ the random
coupling $N=\pi_{D_e}$ has mean within $\mathfrak e$ of
independence and $T_c$ is constant on this pair in the sense
of assertion 3 of the tensor lemma, with error $\mathfrak e$.
For this last comparison the integrand is the variance over
the one coupling, a bounded test of $D_e$ and the remaining
vertical variables. This explains why only the first moments
of the other edge kernels were required.

One can use that assertion simultaneously for terms obtained
by adjoining \emph{any} good second leaf to $c$, even one
correlated with $D_e$. Indeed any two root lines arising
this way are close or nearly orthogonal by the same single-leaf
pair stabilizers of $c$ and assertion 1. If root lines are
close the whole matched tuples are close up to rotations,
by contracting \hyperref[eq:TA2]{(TA2)} on the root. Take a maximal separated
sublist at distance $1/2$, chosen given $c$ alone, before observing $D_e$. Its size is at most $3/a$. Indeed for
$n=\lceil3/a\rceil$ separated vectors let $U$ have those unit vectors as columns. If their pairwise inner products have
moduli at most $\delta_0$, the Gram matrix has norm at most $1+(n-1)\delta_0$. Hence
\[
 n(a-\mathfrak e)\le \operatorname{tr}(U^* C_c U)
 \le (1+(n-1)\delta_0)\operatorname{tr} C_c
 \le 1+(n-1)\delta_0 ,
\]
which fails for the chosen errors. Apply assertion 3 to each of these representatives and take a union bound.
Here the conditioning in the finite-list lemma is on $c$ alone.
The representative second leaves are fixed functions of $c$ and
do not further restrict the law of $D_e$. For every
other tuple, replace its phase factors by the corresponding ones of the representative, up to rotations. The cost in
$L^2(N)$ is bounded by the sum of the two one-variable costs, since the marginals of $N$ are exact and the factors have
modulus one. This last estimate holds for every realized coupling, so the second leaf may now depend on $D_e$. Thus
outside probability $\mathfrak e$ all terms
under consideration satisfy
\begin{equation*}
      \psi_{it}(z_i)\psi_{jt}(z_j)
          \ \text{is within }\mathfrak e\text{ of a constant
             phase in }L^2(\pi_{D_e})                         \tag{V4}\label{eq:V4}
\end{equation*}
for adjacent legs $i,j$. We can and do replace each
$\psi$ here by its phase.

\paragraph{Local lists with positive weight.}
For a root label $l$, draw two independent patterns $A,B$
from $q_l$. On good pairs use the tensor lemma with the
two leaves and let their root lines carry weights
\[
               (w_t-4a)_+,\qquad
       w_t=\langle C_A C_B C_A\psi_{ot},\psi_{ot}\rangle .
\]
Use no lines on bad pairs. Let $\Lambda_l$ be the average of
these weighted lists, using the normalized phases on the root
modulo constant rotations. This is a measure of mass at most
one on unit lines in $L^2(\mu_b)$. All choices can be made
once for each finite pattern. Three facts about these measures
will be useful.

First, writing $f_0$ also for the coordinate function of $Z$,
\begin{equation*}
       \qaE_l\int|\langle f_0,u\rangle_{\mu_b}|^2\,d\Lambda_l(u)
                         \ge 2^{-8}\eta^6 .                   \tag{V5}\label{eq:V5}
\end{equation*}
Indeed by \hyperref[eq:V2]{(V2)}, the replacement by independent verticals on
a $d$-cube and Cauchy--Schwarz,
$\qaE_l\langle P_l f_0,f_0\rangle\ge\eta^2-\mathfrak e$
where $P_l=\qaE_{A\sim q_l} C_A$. To make that replacement
one may use (iii), or the first marginal of \hyperref[eq:B2]{(B2)} on a
$d$-cube with the extra edge direction. The first sampling
fact permits the $q_l$ average. By positivity,
\[
 \qaE_{A,B}\langle C_A C_B C_A f_0,f_0\rangle
    =\qaE_A\|P_l^{1/2}C_A f_0\|^2
    \ge \langle P_l^3 f_0,f_0\rangle
    \ge \langle P_l f_0,f_0\rangle^3.
\]
The first inequality is Jensen's inequality for the squared norm. For the second, put the missing mass $1-\|f_0\|_2^2$ at
zero in the scalar spectral measure of $P_l$ at $f_0$ and apply convexity of $x^3$ on $[0,1]$.
Use Jensen over $l$. The spectral truncation and weight
subtraction cost at most $6a+\mathfrak e$, by the tensor
lemma including its approximate diagonalization of $Q$. The discarded pairs have mass $\mathfrak e$. This proves \hyperref[eq:V5]{(V5)}.

Second, two draws from $\Lambda_l$ are close or nearly
orthogonal except on pair mass $\mathfrak e$, in mean over $l$.
Use the simultaneous stabilizers for the first leaves of
the two draws and assertion 1, then the first sampling fact.
This requires no stabilizers involving all four cubes.

Third, on a random edge with label $D$ and endpoint labels
$l,l'$, the measures $\Lambda_l,\Lambda_{l'}$ admit a coupling
of all but $\mathfrak e$ of their masses, in mean, matching
lines at distance $\mathfrak e$ in $L^2(\pi_D)$ up to rotation.
To see this use two fresh main leaves through this edge. On
each side their law conditional on the root edge data is
within small mean variation of $q_l^{\otimes2}$ or
$q_{l'}^{\otimes2}$ by the first sampling fact. Apply the transport result for two cubes with a common vertex
using \hyperref[eq:V3]{(V3)} to obtain the desired coupling. The
weight cutoff is continuous, so at most $\mathfrak e$ weight
is lost even at its boundary. This also applies with roles
reversed. Use exact marginals of $\pi_D$ when comparing
distances within each side.

\paragraph{A finite list at each vertex.}
We include the rounding details so that none of the estimates
depends on the dimension of the vertical space. Except on
probability $\mathfrak e$, delete mass $\mathfrak e$ from
each $\Lambda_l$ so that each remaining line sees exceptional
pair mass at most $\mathfrak e$, using the preceding second
fact and Markov. Let $t=\mathfrak e$ majorize the closeness
and orthogonality errors at this step. Call a line in the remaining support heavy if
its ball of radius $t$ has remaining mass at least $p/4$.
Choose a maximal set of heavy lines mutually more than
$4t$ apart. There are at most $4/p$ of them. Two such
centers have inner product $\mathfrak e$ because one can choose
a nonexceptional comparison in the other's ball. Cluster
all lines within $6t$ of each center, using their remaining
masses. These clusters are disjoint. Furthermore every good
line within distance $1/3$ of the center belongs to its cluster. To see this, compare it with the mass $p/4$ in the center's $t$-ball,
of which some comparison is nonexceptional. Every point
outside the clusters has mass less than $p/4$ within $t$.
For the remaining measure $\Lambda^{\rm rem}$ there,
\[
 \left\|\int uu^*\,d\Lambda^{\rm rem}\right\|_{\rm HS}^2
    =\iint |\langle u,v\rangle|^2\,d\Lambda^{\rm rem}(u)
               \,d\Lambda^{\rm rem}(v)\le p/4+\mathfrak e .
\]
Discard also clusters of mass below a common threshold
$\tau\in[p,2p]$. Their contribution to the integral in \hyperref[eq:V5]{(V5)}
is at most $2p(1+\mathfrak e)+\mathfrak e$ by the Gram
bound on the centers. Therefore, for every such threshold,
the retained list of phase representatives $u_{l,a}$, now
indexed by $1\le a\le n_l\le R$, satisfies
\begin{equation*}
 \qaE_l\sum_{a=1}^{n_l}|\langle f_0,u_{l,a}\rangle_{\mu_b}|
                   \ge 2^{-9}\eta^6.                          \tag{V6}\label{eq:V6}
\end{equation*}
Use empty lists on the exceptional labels. Rotate the centers
so these inner products are real and nonnegative.

By the third fact, before thresholding, every cluster of
mass at least $p/2$ on either side has a unique corresponding
cluster on the other side, with masses differing by
$\mathfrak e$ and centers at distance $\mathfrak e$ in
$L^2(\pi_D)$, except for probability $\mathfrak e$.
Indeed its transported mass is near a common line in
the coupling. Its good points on the other side are mutually
within $1/3$ there, hence in the endpoint space. Each sees
all but $\mathfrak e$ of this mass within $t$ by the good
point property. They therefore lie in one cluster. For the mass comparison, any good point in the receiving cluster
that is matched back within the error tolerance returns within
$1/3$ of the original center. It must therefore return to the
original cluster. Only the deleted and unmatched masses can
contribute to the discrepancy.
Averaging over the threshold gives a single $\tau$ for which
the retained lists are bijectively matched along all but
$\mathfrak e$ of the edges, using $R\mathfrak e/p$ as
a bound for the extra error. The resulting permutation
$\sigma_D$ takes indices at the first endpoint to indices
at the second. On matched pairs the functions agree up to
a scalar phase in $L^2(\pi_D)$ to error $\mathfrak e$.
Use the normalized inner product for that scalar. These
claims allow arbitrary failure on a small exceptional set.

\paragraph{Choosing one index across the vertices.}
First, the permutations agree around a triangle up to
exceptional probability $\mathfrak e$. Use the vertices
$0,e_1,e_2$ with the same auxiliary observations for each edge.
The line relations just obtained hold in mean square on
the actual endpoints, because conditional on $D$ the actual
joint distribution is the uncorrected $\pi_D$, whose mean
modification was small. Take a union over at most $R$
indices and the three edges. The composed relation and the
direct relation now give two unit vectors on the third
vertex close up to a phase which is fixed by the three
$D$ labels. Conditional on all three labels, the marginal
of the third vertex is close in mean variation to the
designated $\mu_b$, by (i). Since the centers are phases
and are mutually nearly orthogonal, the indices agree
outside the stated exceptional set. For the reverse edge, use the triangles in the orders
$(x,y,z)$ and $(y,x,z)$ on the same sample. On their common
good event,
$\sigma_{xz}=\sigma_{yz}\sigma_{xy}$ and
$\sigma_{yz}=\sigma_{xz}\sigma_{yx}$, giving
$\sigma_{xy}\sigma_{yx}=1$ by cancellation. Thus the proof
never requires (i) conditioned on both orientations of an
edge at once.

Here one must synchronize the choices of indices. A translated
auxiliary anchor at each vertex need not have the same index.
Let $X$ be the full finite vertex type, namely all the endpoint
arrays needed to evaluate $l$ and to compute $D$ on an edge
from its two endpoint types. Thus each edge permutation is
a deterministic function of the two types. Consider many
additional singleton directions, and the empirical distribution
$\nu$ of $X$ on them. The two empirical distributions at
the endpoints of a fresh edge have mean variation difference
as small as desired. Expand each squared frequency difference and use that any two distinct vertices have the same pair law up to
$O(\rho)$ by injectivity. Round these distributions with a
sufficiently fine translated grid to obtain an almost common
selector. Associate to its values probability vectors within
the desired variation error of $\nu$. Conditional on the
selector at the root, a root and a fresh singleton have
pair law near the product of this vector with itself,
in mean variation. Three distinct fresh singletons have
law near its third power. For the latter triangle the
permutation identity established above also holds. The proof uses only the edge laws and (i), and the latter
applies equally to three singletons by the same lower-model
test with all three bits auxiliary. There is no need to
identify this triangle law with that of $0,e_1,e_2$.

For a bounded test of
the selector and a fixed pair of types $a,b$, replace the
second type indicator on a fresh edge by its mean over a
new disjoint singleton batch, by consistency keeping the
root fixed. This differs from the estimated frequency of
$b$ by arbitrarily little in $L^1$. In the remaining expectation
the root type indicator can be replaced by the estimated
frequency of $a$. Indeed by reflection through a fresh bit the
joint law with the selector is the same as that of a fresh
singleton and the translated selector, and this selector is
unchanged with high probability. Average over singletons.
This proves the pair claim. For three distinct singletons
use three disjoint fresh empirical batches directly. Thus
conditional on the selector the pair error and the triangle
failure probability under independent draws are
$\mathfrak e$ in mean. This argument applies also to a triangle
in the reverse orientation.

For each selector value, choose a type as anchor by averaging
over this product law. Its mean fraction of bad connections
and bad triangles through it can be made at most their sum
under independent draws. More explicitly, for each selector sum
the probabilities of a bad link to either of two independent
types and a failed triangle with them. Minimize this sum over
anchors in the support. Its integral over selectors is bounded by
two bad-pair probabilities and one bad-triple probability. Returning
to the actual edge costs the mean pair variation and the probability
of selector disagreement. The same anchor works for every index.

For index $j\in[R]$, at each vertex
use the index transported from the anchor by its permutation. If the anchor lacks $j$ or the connection fails, put index
zero. Denote the resulting vertex choice by $A_j$. At the
two endpoints of a random edge, except on an event of probability
$\mathfrak e$, all these choices are either zero on both sides
or related by $\sigma_D$. Also, outside such an event at a
single vertex, as $j$ ranges over $[R]$ the nonzero choices
run once over the whole list. Hence
\[
 \sum_{j=1}^R\Re\qaE\big[
    1_{A_j\ne0} f_0\overline{u_{l,A_j}(Z)}\big]
     \ge 2^{-9}\eta^6-\mathfrak e
\]
by \hyperref[eq:V6]{(V6)} and the marginal estimate at a vertex given $l$.
This use of the sum avoids any assumption about the vertical
law given a chosen index. Fix a successful $j$ and put $A=A_j$.
Take $\phi=u_{l,A}(Z)$ on $A\ne0$ and a fixed phase on
$A=0$, chosen so that the contribution from that event is
nonnegative. This gives the claimed correlation. On a random
edge the phase ratio of the two endpoint values is within
$\mathfrak e$ in mean of a specified phase function of $D$
and the two indices. Indeed all the listed relations hold
simultaneously in mean, and on the inactive part use one.

\paragraph{Predicting the index from lower-order data.}
We prove that $A$ can be read with error probability
$\mathfrak e$ from $l$ and new quantized lower-order models.
For each nonzero $a_0\le R$ use a common refinement $\mathcal F$
of $l$, with
$r_{a_0}=1_{A=a_0}-\qaE[1_{A=a_0}\mid\mathcal F]$.
As in \hyperref[eq:B2]{(B2)}, arrange that every such residual has tiny mixed
moment at the root of two cubes with a common vertex, also after multiplication
by a bounded $\mathcal F$-measurable function. The required
threshold will only use the finite sizes $|l|,R,d$ and
the desired error, by expansion over patterns. The other
vertex tests may use $A$ and $l$. This again uses the general
elimination estimate and an energy increment, with freely
chosen lower defects. The complexity bounds are independent
of the size of the selector and the number of auxiliary
directions already used.

On a good pair of leaves through a root with index $a_0$
in its list, call the pattern a hit for $a_0$ if some term
of positive weight has root phase line within the cluster
radius $6t$ of $u_{l,a_0}$. This is a condition only on the
two patterns and the root label. The term is unique by
orthogonality. Its $q_l^{\otimes2}$ probability is at least
$p$, since the associated cluster has mass at least $p$
and the total weight per pattern is at most one.
Conditional on arbitrary root data this assertion holds up
to the mean variation error of the first sampling fact.

On a hit, the indicator of $A=a_0$ agrees to error probability
$\mathfrak e$ with a prediction from the pattern, the root
label, and the label and choice at one fixed neighbor on the
first leaf. Namely test whether the neighbor has a nonzero
choice and its phase line is within $1/4$ of the conjugate
line of the corresponding term there. By \hyperref[eq:V4]{(V4)} and the
permutation transport, the center at $a_0$ maps to that
conjugate line up to $\mathfrak e$. No other center does,
by orthogonality and the bijection. The error claimed is
absolute, counting disagreements on hits. This uses no
conditioning on a low probability occurrence of a hit.
Consequently
\[
   \qaE\big[r_{a_0}1_{A=a_0}1_{\rm hit}\big]\le\mathfrak e
\]
by expanding the prediction times the hit indicator and
using the mixed moment bounds. Since
$r_{a_0}1_{A=a_0}\ge0$, by the sampling fact the left side
is at least $p\qaE[r_{a_0}1_{A=a_0}]-\mathfrak e$.
Here the root data include the choice and the entire refinement,
and the leaves are fresh for both. The last expectation is exactly
$\|r_{a_0}\|_2^2$ by orthogonality to the conditional mean.
Summing over $a_0$ and including the complementary index
zero proves the claim by maximum conditional probability.
In particular the large auxiliary selector need not be
included in the final lower-order models.

\paragraph{Prediction of the multiplicative derivative.}
Start with a main $s$-cube, viewed as two parallel $d$-cubes
in direction $k$. On the first layer use the main $d$-cube
as the first leaf and adjoin a fresh second leaf through
the root. Copy the two leaves in the second layer by the
same direction $k$. Whenever the root on the first layer
is active and the first-layer pair is a hit for its choice,
the derivative on this main $s$-cube is predicted to error
$\mathfrak e$ from the $l$ labels and choices on the two
layers of the star, except on probability $\mathfrak e$.
Here is the verification.

The hit fixes the lower root line. By \hyperref[eq:V3]{(V3)} and tensor transport
there is a matched term on the upper layer, since the hit has
$w_t>4a$. Its root line is the unique one close to the selected
upper root center, by the permutation between the two roots.
It can thus be selected without knowing any edge label $D$,
using distance $1/4$. On each main leaf, propagating \hyperref[eq:V4]{(V4)}
and the edge permutations along a spanning tree shows that
the phase of the term at each leg is close, up to rotation,
to the selected center conjugated according to the parity
of that leg. To obtain the scalar rotations use the normalized
inner products on the respective spaces $L^2(\mu_b)$.
All these choices are determined by the patterns and indices. Explicitly, write $\Phi_i^b$ for the phase of the matched
term at leg $i$ in layer $b=0,1$, and $u_i^b$ for the selected
center. Let $R_b$ be the product of the phases of
$\langle\Phi_i^b,\qaC^{|i|}u_i^b\rangle$ over those legs.
With $z_b$ the coefficient of the term in this layer, predict
the derivative by the phase of $(z_1/z_0)R_1\overline{R_0}$,
using an arbitrary value for a zero denominator or a zero
inner product. Indeed the coefficient times the product of term
phases agrees between the two layers to small error.
By assertion 2 of the tensor lemma the two products of term
phases agree, up to the ratio of the coefficients, in the
independent product of vertical couplings. The rotations
just identified therefore give the prediction of the actual
alternating product. In this application the product law
can be replaced by the actual law using \hyperref[eq:B2]{(B2)}. In detail, fix all the transverse paired labels of the two
leaves. They determine the patterns and the entire table of
candidate matches. For a match $t$ let $E_t$ be the difference
between the two matched products of term phases after the
coefficient rotation. Let $E_{b,i,t,\alpha}$ be the one-variable
difference in layer $b$ between the term phase on leg $i$ and
the optimally rotated, parity-adjusted center $\alpha$.
Include this difference only for a center within the preceding
small line tolerance, setting it to zero otherwise. Test
\[
 \min\left(1,\ \sum_t |E_t|^2+
                \sum_{b,i,t,\alpha}|E_{b,i,t,\alpha}|^2\right).
\]
Its product-coupling mean is $\mathfrak e$ by transport and the
exact marginals, since there are at most $1/a$ matches and $R$
centers per leg. Use \hyperref[eq:B2]{(B2)} on this one bounded
test, then Markov. The geometric matching and the index agreements
were proved on events of large probability separately. Intersect
the events now, without conditioning on the chosen indices. The same argument works on the
exceptional-probability interpretation of \hyperref[eq:V4]{(V4)}.

A hit for a single unmodified main cube need not be likely.
For each of $J$ trials, repeat its $d$ first directions on
a fresh auxiliary $d$-cube, keeping $k$ unchanged. Adjoin a
fresh second leaf, all new directions disjoint across trials.
At a main vertex this first-leaf operation is a fixed shift
by the auxiliary bits corresponding to its nonzero horizontal
bits. The common root is unmodified. Each translated pair of
leaves with its second layer has exactly the law needed above
up to $O(\rho)$, by injectivity. The second sampling fact,
applied to the hit indicator with the choice at the root
held fixed, implies that the probability of an active root
and no hit is at most
\[
                     (1/J+O(\delta))/p^2 .
\]
Take $J$ so this is below $\epsilon/20$ and then $\delta$
sufficiently small for all $J$ trials. Use the first successful
prediction on the translated cube. To return to the original
vertices, each ratio of shifted to unshifted phase is read
from the edge label $D$ and the two choices, as proved above.
Such an edge uses only auxiliary directions at one main
vertex. Its single bit can be repeated on any required group
of the fresh directions by injectivity. Thus all these
$D$ labels are legitimate lower observables at individual
vertices. Use prediction one on an inactive root. By edge
matching the probability of an inactive root and some active
main vertex is at most $\mathfrak e$.

Finally replace every use of $A$ by its lower approximation.
The labels $l$ are functions of finitely many shifts of the
lower tables. In each auxiliary use of $D$, its extra model
grids beyond the endpoint labels can be approximated by a new model to the
required accuracy as in the auxiliary table argument. The
number of such observations is bounded by $2^s J$, independent
of their table sizes. At an individual main vertex the
extra models retain their lower step and defect bounds, as
all directions used for that edge are auxiliary. In particular, if
$\phi'_v$ denotes the shifted reading in a given trial, the exact
return formula is
\[
 \prod_v\qaC^{|v|}\phi_v
    =\left(\prod_v\qaC^{|v|}\phi'_v\right)
       \overline{\prod_v\qaC^{|v|}(\phi'_v/\phi_v)}.
\]
Use ratio one at unshifted vertices. Sum the prediction and ratio
errors over \emph{all} $J$ trials before selecting the first hit.
The mean cost before grid recovery is at most
$2(1/J+O(\delta))/p^2+O_s(J\mathfrak e)$, including inactive
roots. The subsequent recovery and cutoff errors can each be
made less than $\epsilon/4$. Use a single
product of the models at each vertex and the resulting bounded
finite table of all their grids across the main cube. Replace
grids by Lipschitz cutoffs on sets of small boundary probability
and project to the disk. The aggregate mean error is below
$\epsilon$ by taking the indicated errors small enough.
This proves \hyperref[eq:V1]{(V1)}.

\paragraph{Order of parameters.}
Choose $a,p,R,J$ first, then the power error $\delta$, then
$h,u_0,|b|,L,|q|$. The sampling errors for the overlap
comparison can use any further finite grids and batches
after that. Fix \hyperref[eq:B2]{(B2)} for the paired alphabet next, with the
defect requirements in the approximation argument there,
including the final $2^sJ$ observations. The size of its finite
table on that alphabet is now bounded, so the number of
shifts and the energy thresholds in the construction of $B$
are fixed. The new lower-order witnesses actually appended to $B$
may have arbitrarily small defects. The later lower labels
for $A$ use only the fixed sizes of the patterns above for
their complexity estimates. Bounds for all final grids,
Lipschitz tests and models are now available, independently
of the final target defect. After this defect has been
specified determine the auxiliary lengths for the lower-order
witnesses. Successive shifts add directions or reuse copies
of a table. For the auxiliary selector choosing indices,
record only the unpaired $(Z,l)$ values on the auxiliary cube
of $D$. Its number of types thus has the bound $S$ given
in the next subsection. Form the selector after fixing the
lengths for $B$ and $D$, with just one additional empirical
sampling step. It never enters the bounds for those lengths.
Thereafter the lower-order witnesses for $A$ can use the already
chosen lengths as old directions. All consistency requirements
used in advance can be met with one sufficiently large $N$
and sufficiently small $\rho$ by these bounds. The number
of nested elimination steps on stars is bounded in terms of
$d$ only, the number of multiplicative increases of the size
of $B$ has an independent energy bound, and all extra finite
tables on bounded alphabets have sizes of fixed exponential
height in their listed inputs. This gives the asserted
elementary dependence.
\endgroup
\begingroup
\newcommand{\qhE}{\mathcal E}
\newcommand{\qhU}{\mathcal U}
\newcommand{\qhP}{\mathcal P}
\newcommand{\qhR}{\mathcal R}
\subsection{Tower height in (V1)}

Repeated applications of the induction hypothesis need not increase the
tower height at every step. If the residual already depends on an array
of auxiliary directions, we include the array in the vertex variable.
The correlation and complexity bounds in Theorem~\ref{thm:FI} are uniform
in the alphabet, so we need only count the additional directions required
at each step.

Put $m_*=2^{d+1}$, which bounds
the vertex count of a star for elimination or \hyperref[eq:B2]{(B2)}.
The sampling comparison with four cubes uses separate empirical
batches as described below. Use an
elementary majorant
\[
                \qhE(t)=E_b((C_dt)^{C_d}),\qquad t\ge2,
\]
where $E_i$ denotes $i$ exponentials. Take $b$ at least twelve
plus the largest height needed for \hyperref[thm:FI]{(FI)} in orders at most $d$,
and increase $C_d$ to cover those assertions and the fixed-order
polynomial constants. We may enlarge this one majorant to
include the elementary metric and completion bounds for the
input presentations of step $<d$. Use $\qhE^{[j]}$ for $j$
successive applications. Use a current upper bound $t$ for
positive sizes and reciprocals of positive accuracies. One
application covers each of the following, with inputs at most $t$.
\begin{itemize}
\item Take fixed-order powers or products of at most $t$
numbers, or form the bound $(2t)^{2t+2}$ for multiplicative
growth. In particular $q_{i+1}\le t(1+q_i)$ for at most
$t$ steps starting at $q_0\le t$ costs one application.
\item Count a joint grid of at most $t$ observables of
dimension $\le t$ at mesh $\ge1/t$, count the entries of
a table on at most $t$ auxiliary directions with alphabet
size at most $t$, or expand a bounded function on that
table into indicators of complete patterns. For the latter
operation $t^{2^t}$ terms suffice. The bound also covers
a function on a family with at most $m_*$ vertices each
carrying such an array.
\item Bound the correlation reciprocal and the model and
test parameters in the induction hypothesis at a threshold
of at least $1/t$. When the precision and dimension have
also been specified, one application with all these arguments
bounded by $t$ bounds its direction count and reciprocal
consistency tolerance.
\item Obtain the model precision, number of terms and
Lipschitz bounds for predicting an observable at a missing
corner to accuracy $1/t$. This uses the completion estimates
and products of partitions of unity on nets. One can use a
net at half the allowed radius and normalized tent functions
at the allowed radius. The sum of the tents is bounded below
by a positive constant. Grid cutoffs of prescribed mean
accuracy are allowed at the same cost.
\end{itemize}
An application in one of these rules only counts dependence
on the preceding inputs. Independent bounds with the same
inputs can be taken in parallel, and bounding their sum requires one
more application. For order one use its direct selector bound.

\paragraph{Two recurring bounds.}
A weak decomposition in dimension $j\le d$, with $U_j$ of
half the residual at most $v$, uses a correlation lower
bound $c$ from \hyperref[thm:FI]{(FI)} at $v$. Mesh $c/20$ and at most
$100/c^2+1$ energy increments suffice for sufficiently small
consistency error. This number can be rounded up. For a list
of finitely many probability indicators, use the sum of
squares of their conditional probabilities as energy if they
are disjoint. For other lists one may sum the bounds for the
individual energies. After the count is fixed take the joint
grid, allocate the desired mean cutoff error across the grid
observations and take the product of the model bounds.
Ten applications of $\qhE$ suffice for all these operations,
including the number of terms in a finite expansion. In this
counting assertion model precision is still free.

For the general elimination estimate preceding \hyperref[eq:B2]{(B2)}, at a
mixed moment of modulus $\zeta$ use
$v=(\zeta/64)^{2^j}$ in the preceding bound, and take
$R$ in \hyperref[eq:B1]{(B1)} at least $10j/v$. All other approximation errors
at this elimination can total at most $\zeta/8$. In particular
after weak decomposition one can predict the entire bounded
conditional mean, approximated by a Lipschitz function of
the grid observables, at the missing corner. If the resultant
sum of products has coefficient sum $M$ and factors bounded
by one, retain a term at threshold
$\zeta/(4(1+M))$. Thus forty applications suffice per removed
vertex, with ten for the decomposition, and the rest for the
input threshold, the corner prediction, its precision and
the new threshold. There are fewer than $m_*$ removals.
At the end use the lower assertion once more, or the mean
at height zero. The resulting list of factors, required
intermediate accuracies and correlation bound cost at most
$50(m_*+1)$ applications. Every retained model can use the
minimum of its already required defect and a further requested
defect. These choices never increase $M$.

In \hyperref[eq:B2]{(B2)} take the coarsening mesh at most
$\delta/(20m_*|W|)$, and set $D_{\max}=|L|(2+1/u)^{|W|}$
with $u$ that mesh. A sufficient mixed test threshold is
\[
          \frac{\delta}{100m_*(2|W|D_{\max})^{m_*}} .
\]
This is chosen before appending any factors to the fine
partition. Use the general elimination bound at this one
threshold. Each failure appends one list of the bounded size
just found and increases energy by at least a fixed multiple
of the square of its correlation bound. There is no dependence
of that threshold on the growing fine partition. Counting
the grids of all the appended factors, including their
boundary allowances, costs at most $100(m_*+1)$ applications
in total for \hyperref[eq:B2]{(B2)}, apart from realization of the required
defects. The same bound applies to mixed moment testing of
the indicators of a chosen index in the argument following
\hyperref[eq:V6]{(V6)}, with the threshold specified by the finite tests there.

\paragraph{Choice of the remaining parameters.}
Start at
$t_0=10+\eta^{-1}+\epsilon^{-1}+|\operatorname{range} f|$.
If necessary first round the original function to a mesh
sufficient both for the initial moment and for the final
correlation. For example a finite net in the unit disk of radius at most
$\min(\eta/2^{d+4},2^{-65}(\eta/2)^{18})$ suffices by \hyperref[eq:V1]{(V1)}
for the rounded function at threshold $\eta/2$.
Consequently the alphabet term in $t_0$ can be bounded in
terms of $d,\eta$ alone. The following entries are upper
bounds on successive applications of $\qhE$ for determining
sizes, starting each row with the preceding rows' bounds.
\[
\begin{array}{lr}
 \text{quantities determined} & \text{applications} \\ \hline
 a,p,R,J,\delta,h,|Z|,u_0,|b|,L,|q| & 50\\
 \text{paired fine partition and the range of }D &100(m_*+1)\\
 \text{fixed model errors for }D\text{ and its auxiliary table}&100(m_*+1)\\
 \text{failure thresholds and witnesses in (i)--(iii)}&200(m_*+1)\\
 \text{number of factors and grids in }B\text{ and its shifts}&50\\
 \text{vertex lists, selection, and lower prediction of }A&150(m_*+1)\\
 \text{recovery of the auxiliary }D\text{ observations and the final cutoffs}&100(m_*+1)
\end{array}
\]
We give further details of the entries where the order of
choices matters.

\begin{enumerate}
\item In the first row one may take $J\ge100/(p^2\epsilon)$,
then $\delta$ a sufficiently small power of
$ap\epsilon/(100J)$, and $h=\lceil\delta^{-2}\rceil$.
The tensor estimates are independent of the cardinality
of $Z$. The spectral splitting there uses at most $1/a$
splits on a branch with a uniform doubled commutator bound,
so the power loss is independent of that count.
Use $|Z|\le|\operatorname{range} f|^{h+1}$,
$u_0=\delta/(100m_* |Z|)$,
$|b|\le(2+1/u_0)^{|Z|}$. For $L$ use, for instance,
$\lceil(100|b|^{m_*}/\delta)^4\rceil$ and
$|q|\le(L+1)^{|b|^{m_*}}$. The comparison of four disjoint
draws can be performed one empirical distribution at a time
by the variation bound on products. This does not require
estimating conditional probabilities separately for every
value of $q$.

\item In the paired row use the ranges of the function and the marker
$|Z|^2$ and $|l|^2$, where $|l|\le |b||q|$. After the fine
partition size bound has been taken, let $G$ bound the number
of joint grid patterns of its model observables.
To check (i) one can work before expanding the auxiliary
table. It suffices to detect a correlation of size
\[
       v_0=\delta/(100(2+|Z|+|l|+G)^{20})
\]
with a grid pattern on at most three edges times shifted
$B$ tests. Indeed choose the tested symbol and specify
the endpoint markers and the three grid patterns.
A pattern of $D$ is a function of these data.
Choose the fixed defects of these models sufficiently small
for the corresponding corner predictors, with aggregate
mean error below $v_0/10$. Also request prediction of each
grid pattern of one edge in mean square to accuracy
$(\delta/(100m_*J(1+G)))^4$ or smaller. This is enough for
the final approximation by a new model. All grid boundaries can be given
the corresponding tolerances. These choices are made before
computing the auxiliary size $h_D$ of the paired construction.
Apply the elimination estimate with this value of $h_D$ and the precision
chosen above. Sum the bounds for the applications of the inverse theorem
in each weak decomposition and at each energy increment. The preceding
bounds on the number of decompositions and increments control the number
of summands. There are at most $m_*$ nested eliminations, independently
of the size of the partition.

\item Only now count the endpoint expansion of the $D$ table.
Let $S=(2|Z||l|)^{2^{h_D+1}}$. At most $S$ endpoint products
suffice per edge. In (ii) and (iii) first compare the actual
conditional laws in total variation by \hyperref[eq:B2]{(B2)} to error
$\delta/100$, before any expansions. Use the fine $p_z$
in place of $\mu_b(z)$ until summing the variation errors.
If a required estimate fails at size $\delta$ after these
allowances, a sufficient surviving moment threshold is
\[
       v=\delta/(100m_*(2S|Z||l||D|)^{10m_*}).
\]
This bounds the cost of specifying the pattern, telescoping
and expanding the fixed $D$'s. Here $|D|$ means its range
size. In particular we never need to predict a $D$ grid
at accuracy $v$ for (ii) or (iii).

For \hyperref[eq:B5]{(B5)} approximate each empirical leaf average to
$L^2$ error $v/100$. Its batch size can be taken a fixed
power of $100/v$, since the squared residual threshold is
$(v/100)^2$. The energy increment used there has the cost
of one weak decomposition, with $U_{d-1}$ threshold
$((v/100)^2/64)^{2^{d-1}}$ and additional marker labels of
range at most $|l|^2$ per step. Expand both bounded approximants
after fixing these sizes. For coefficient sums at most $K$
keep a term at $v/(4(1+K)^2)$. Predict its product of lower
observables at one corner to less than a tenth of this last
threshold. We can now fix the defects for the observables in \hyperref[eq:B5]{(B5)}
and construct the corresponding models. The next two applications of
\hyperref[eq:B1]{(B1)} raise the bounds to powers at most $2^d$ after the
expansion. The induction hypothesis then gives the witness to append to $B$.
In the other two cases of failure, apply \hyperref[eq:B1]{(B1)} with or
without a predictor, as appropriate, and then use the induction hypothesis.
These operations are covered by the fourth row, even using
forty applications each for the two leaf estimates and their
realization and twenty each for the resulting expansion,
two \hyperref[eq:B1]{(B1)} estimates and the other failures.
\item If $c$ is a common lower bound for all the energy
witness correlations just obtained, use at most
$100/c^2+1$ increments. Only shifted copies of the current
$B$ and fresh witnesses of freely specified precision must
be appended. Bound their number in an increment by
$t(1+q_i)$ where $t$ covers the fourth row and $q_i$ is
the current number of factors. The first counting rule controls
the total. In particular one does not reapply the paired
table bound with the new alphabet of $B$ in place of the
coarse $l$.
\item The root lists have at most $R$ entries. For the
selection one can use endpoint types of cardinality at most
$S$. It is enough to record the unpaired $(Z,l)$ on the
auxiliary cube read by $D$, including its origin. The empirical
estimator and translated grid for the selector can use a
sample size polynomial in $S,1/\delta$ and a reciprocal grid
mesh polynomial in the same parameters. Indeed sum the
second moment estimates for individual frequencies, take
mesh at most $\delta/(100 S)$, and use the union bound on
disagreements. Tests with the estimated selector use the
whole selector as one bounded multiplier without summing
over its range. For the subsequent mixed tests of $A$,
specifying the configuration of two cubes meeting at a vertex and the choices uses at most
$(2|l|(1+R))^{m_*}$ cases. Thus the same elimination estimates apply. Finally approximate the at most $G$ indicators of grid patterns in the auxiliary $D$ observations to mean accuracy
$\delta/(10m_*J(1+G))$ using the already fixed predictors.
One weak energy argument for each indicator suffices, with
the same parameters in each application of the induction hypothesis. The union bound
over grid indicators and requested observations controls the
reconstruction error. Take the output product of all lower-order
models, including all shifts needed in the trials, and
Lipschitz cutoffs with the total allowed boundary error
divided by the resulting number of grid tests. Thus the
observable complexity is bounded before specifying the
output precision.
\end{enumerate}

\paragraph{Verification of the bounds.}
Let $t_1=\qhE^{[1000(m_*+1)]}(t_0)$. It bounds all quantities
in the first part of the argument. For prescribed final precision
$\sigma$ through dimension $D_0$ start the second pass with
$t_1+\sigma^{-1}+2^{D_0}$. Request each model in the final
product to have error at most $\sigma/(10t_1)$, or the
previously prescribed smaller error, and cover dimensions
through $\max(s,D_0)$. If necessary use precision
$\sigma/(10t_1^2)$ to account for shifted duplicates.
Thus all parameters in the induction hypothesis are bounded
independently of the size of the previous arrays. The number of
applications is bounded by the number of energy increments times the fixed number of nested elimination levels
and the number of requested tests, all covered in the first
pass. Thus one can sum their extra direction requirements.
Even if all shifted tables are allocated separate copies of
the old axes, use the multiplicative growth rule at the
bounded number of $B$-increments. The latter count is from
the first pass, independently of the precision. A variation
error from changing the reading of a bounded expectation
costs at most $2\rho$. For grid tests, pattern expansions
and empirical second moments, decrease $\rho$ to allow the
sum of these errors, with square-root losses at each second
moment comparison. We have already bounded the number of terms, the powers in these
comparisons and the parameters in the induction hypothesis. Equivalently one may
first charge all uses of consistency in a test on any old
array against its entire bounded function, incurring no
factor for that array's cardinality. The energy variational
formula in the proof of \hyperref[eq:X5]{(X5)} justifies using the same
increment bounds when the old law changes by $\rho$.

Combining these bounds with those in the first part of the argument gives
the common upper bound
\[
    \qhE^{[10000(m_*+1)^2]}
       (t_0+\sigma^{-1}+2^{D_0}).
\]
This includes the two further estimates for the number of directions
and the consistency tolerance. The number of compositions depends only
on the order, so the bounds in \hyperref[eq:V1]{(V1)} are elementary.
\endgroup
\begingroup
\newcommand{\jmT}{\mathbb T}
\newcommand{\jmZ}{\mathbb Z}
\newcommand{\jmE}{\mathbb E}
\newcommand{\jmP}{\mathbb P}
\newcommand{\jmD}{\mathrm D}
\newcommand{\jmV}{\{0,1\}}
\newcommand{\jmC}{\mathcal C}
\newcommand{\jmB}{\mathcal B}
\newcommand{\jmU}{U}
\newcommand{\jmM}{\mathcal M}
\newcommand{\jmL}{\mathcal L}
\newcommand{\jmA}{\mathcal A}
\newcommand{\jmF}{\mathcal F}
\newcommand{\jmN}{\mathcal N}
\newcommand{\jmX}{\mathcal X}
\newcommand{\jmY}{\mathcal Y}
\section{Joint approximation by Haar measures on nilspaces}
\label{sec:joint}

A map into a nilmanifold can satisfy every cube equation while
its image distribution is far from Haar. Nor does taking a tuple
of maps which separately have Haar distribution remedy this.
Here we show how to replace a tuple for a prescribed set of
experiments. We need experiments in which some old directions
are retained, since we will transfer a cocycle back to the given
table, in the original probability space.

\paragraph{The case of the circle group.}
Take a single angle \(z\) approximately affine on squares.
A Haar model for \(z\) need not be the whole circle, even
locally at a vertex. Consider a true affine map whose law is
uniform on a coset of the subgroup of \(q\)-th roots of
unity in multiplicative notation. At frequency \(\ell\),
the phase \(e(\ell z)\) is constant precisely when \(q\)
divides \(\ell\). To match tests of frequencies up to \(K\)
on a single point, a value \(q>K\) is invisible. On a cube
one must check sums of frequencies on faces as well, but
the list is still bounded before the model is constructed.

In higher step \(r\) we use the same finite list for the
top torus. The role of an almost constant frequency is taken
by one that can be predicted from step \(r-1\) data. Those
frequencies generate a lattice. Its annihilator is the top
group to be sampled by Haar measure. After locating the
lattice, we have to reconstruct the displacement of its cosets
over the base and the cube law between those cosets. We do
the reconstruction once for the whole list. This avoids
running an inverse theorem repeatedly at a threshold derived
from the complexity of the preceding output.

\paragraph{Setting.}
Throughout this section the data are vertex tables in a finite
consistent system as in the vertical extraction argument. Use
\(V_m=\jmV^m\), and write a vertex also as a subset of the axes.
The inputs may already use an arbitrary number of auxiliary bits.
The size bounds count only additional bits. We use \hyperref[eq:B1]{(B1)}, the
elementary duplication bound, and the inverse theorem for finite distributions
through order \(r\). That assertion gives, for a disk-valued
table with \(\jmU_j\ge\theta\), a positive correlation with a
Lipschitz observation of a model of step at most \(j-1\), for
\(j\le r\). The model and observation bounds are independent of
how small the final mean cube defects are requested to be.
At step zero use a finite almost invariant selector. In this
section a bound is elementary
if for fixed order it costs a fixed number of exponentials in
the numerical parameters and reciprocal accuracies. All uses of
the lower assertion are at this strength.

A \emph{model} consists of a finite selector \(i\), an approximately
constant label across cubes, and a table \(P\) with values in a
compact nilspace \(Y_i\) in the normalized pure presentations
of Section~\ref{sec:quantfree}. We count the number of labels,
dimensions, heights and periods. The metric on each model is
the metric induced by its toral embedding, and different labels
are at distance one. One can work with bounded multiples of these
metrics. For a list of observations include their Lipschitz bounds
and dimensions. The \emph{precision} measures the expected maximum
vertex distance to a single cube of the indicated dimension in
a single component. When needed, an array with several labels counts as
error one. We require this bound through a prescribed finite
dimension. For an input toral model of step \(r\) it suffices to
ask for precision in dimensions through \(r+1\). Indeed, a
higher-dimensional array can be filled in order of increasing
support size. Choose the coefficients of weights \(\ge j\) on
a support of size \(j\) freely, for \(j\le r\), using small
adjustments in lower layers fixed by previous supports. For
\(j>r\) use any \((r+1)\)-face with this vertex last, all other
vertices having already been filled. A detailed way to do the
first operation is to keep the real polynomial lifts of the
vertices already filled. The values in layers \(<j\) at the new
vertex are forced. Their distances from the given data follow
from uniqueness of completion in the order-\((j-1)\) quotient
on the \(j\)-face and the input errors there. In the higher
layers one may choose any point in the fiber, since the new
polynomial coefficients are still free. Fiber alignment at a
given accuracy follows by multiplication by a small lift of
the base discrepancy. Thus the elementary completion estimates
apply at each operation. The error is multiplied, at worst, by a
fixed polynomial in the presentation parameters and \(2^m\)
per vertex, for \(m\) directions. The argument also works for the
presentations with discrete coordinates, when errors are sufficiently
small to distinguish their periods. Use Markov's inequality first
if the hypotheses are mean estimates. In particular we may choose
the required input precision after the dimension of the experiments
is specified.

\paragraph{Conditional sampling of cubes.}
Let \(B\) take values in a fixed toral model \(X\) of step \(r\),
allowing products, and let \(D\) be a list of grid indices
of Lipschitz observations of \(B\). We use grids whose boundary
strips of specified sufficiently small width have specified small
probability, as obtained by translation. The width can always be
chosen in advance with elementary loss. We will also use finite
selectors among these inputs. A model \(P\) will have an observable
\(M_i:Y_i\to X\), or just the list of observations. For an experiment
of dimension \(m\), keep the array on the first \(j\) axes, with
the others set to zero, \(0\le j\le m\). Round its \(P\)-values
to a nearest \(Y_i\)-cube with the label of its root, with arbitrary
choices if necessary. Append \(m-j\) fresh axes by the conditional
Haar rule. Write \(y=(y_v)_{v\in V_m}\) for the resulting array.
The comparison required, for test \(F\), is
\[
 \left|\jmE H\,F((B_v)_v)-
     \jmE H\,\jmE_{\rm fresh}F((M_i(y_v))_v)\right|\le\eta .
                                                               \tag{JA1}\label{eq:JA1}
\]
Here \(H\) is any disk-valued test of the old array, including the
auxiliary coordinates common to the tables. The old data in the
two expectations have the same law up to the consistency error.
Any specified additional auxiliary coordinates in \(H\) are
permitted as long as the required number of directions remains
available. In other words one can reserve the axes of \(H\)
as additional old auxiliary data, distinct from the fresh
axes used for the comparisons and duplications. They may
include the auxiliary axes of the models themselves.
The size bounds do not depend on the number of values of \(H\). More precisely, there is an elementary reserve \(R_*\).
If the input and model tables and the additional old multiplier
together use \(h_*\) auxiliary directions, require \(h_*+R_*\le N\).
This condition concerns the union of the auxiliary axes. It does
not allow the multiplier to exhaust the system even when the
two displayed expectations could be written with fewer axes.
One can take \(R_*\) at least as large as the total number of directions needed for the comparisons,
duplications and verifications below, including those required by the induction hypothesis. The
required consistency tolerance is independent of \(h_*\).
We allow an additional experiment with \emph{no} old axes or
vertex. It gives the Haar law of the whole cube in the component
of the selector. In this case \(H\) may be an arbitrary function
of that selector. Equivalently the comparison error summed over
selector values is small for each fixed test. In applications we
also need this for different tests on a bounded list of classes
of labels chosen before the error. These follow by summing the
bounds for the list.

Let \(O\) denote the old data, or just the selector in the last experiment.
For a fixed \(F\), let \(U\) be its value on the original sample and \(V\)
its average over the additional directions in the model.
The exact form of the uniformity in \(H\) is
\[
 \sup_{|H|\le1}|\jmE H(O)U-\jmE H(O)V|
     =\sum_o\left|\jmE 1_{O=o}U-\jmE 1_{O=o}V\right|.
\]
Choose a phase separately for each difference. For a finite array
of observations, apply this formula once for each pattern of the
observations, taking its indicator as \(F\). The sum of the bounds
controls even a table chosen as a function of \(O\). Only the number
of observation patterns enters this loss. For rounded observations
use Lipschitz cutoffs and also test majorants of their boundary strips,
first bounding the slightly wider strips on the original sample.
Throughout, a conditional error obtained in this way is averaged
with the mass of the corresponding value of \(O\).

\begin{thm}[Joint approximation theorem]\label{thm:JA}
Fix \(L\ge1\), \(0<\eta<1\) and the input presentation \(X\).
There is a model as above of step at most \(r\), with an observable of bounded complexity, satisfying the following conditions.
Its observable predicts \(B\) to mean accuracy \(\eta\). It satisfies
\hyperref[eq:JA1]{(JA1)} for \(m\le L\) and every disk-valued \(1\)-Lipschitz test,
and hence for any prescribed finite list of grid indices as above,
with the corresponding adjustment of accuracy.
The complexity bounds for the model and the observable are independent
of a further requested precision \(\sigma>0\) for \(P\),
in any prescribed dimensions. The sufficiently small input
defect, consistency error and required numbers of directions
are chosen after \(\sigma\) and those dimensions. All bounds
are elementary. If \(X\) is a product with a finite selector,
one can require a function of the final selector to predict
the input selector to probability of error as small as the
prescribed comparison accuracy.
\end{thm}
No uniformity of the law of \(P\) on all the small sets of
\(Y_i\) is asserted. In particular the case
with no old vertex compares tests of the original input
and its observable. It does not claim total variation proximity
of \(P\) to Haar measure.

We first give two ingredients. The first explains how the cocycle
and the coordinates on its extension are read on the original
system. The second gives a way to locate important vertical
frequencies without an iteration of regularity estimates.

\subsection{Calibrating the fiber coordinates}
\label{sec:calibration}

Suppose the lower-order model \(P_0\), with components \(Y_i\), has
already been built. Use \(s\ge 2\) with base step at most \(s-2\).
In a fixed class of selector values let \(Z\) be a compact abelian
Lie group, with the maximum and discrete metrics of
Section~\ref{sec:quantfree}. There is a table \(u\) in \(Z\)
at each vertex and an observation \(D\) at each vertex. We take
\(D\) to be finite observations on translated grids of bounded
Lipschitz observations as in the mixed-sample hypothesis, including
any class selector. Assume strip control with small prescribed
widths and total strip probability at most \(\lambda\) on
the original inputs. Use the same notation \(D(y)\) for the
model value with \(y\in Y_i\). Let \(b\) be a table of the
\(D\)-values on an \(s\)-cube with values in \(Z\). Assume
\[
                   \jmE\|\jmD_s u-b((D_v)_v)\|\le\lambda .
                                                              \tag{JA2}\label{eq:JA2}
\]
One may use a different compact group and table on each of a
bounded number of classes, with \(\lambda\) bounding total error,
counting disagreements of the class label as error one.
Assume the full and mixed comparisons for the observations, through
dimension \(2s+1\), with total error at most \(\lambda\) for
the finitely many tests specified below, and an error at most
\(\lambda\) for predicting the observations. Use the class label as
an old multiplier or selector multiplier. The class choices
needed in this argument are specified before the lower-order model is
built. All errors may be summed with their original masses.
Below we suppress the class index. Constants multiplying the
errors here depend only on \(s\).

On \(Y_i\) put \(b_i(c)=b((D(c_v))_v)\).
By \hyperref[eq:JA2]{(JA2)} all the tests for transpositions and triples of faces in
Section~\ref{sec:cc} have error \(O_s(\lambda)\) in Haar mean,
averaged over the selector. Indeed the signed sum of the actual
\(\jmD_s u\)'s cancels exactly in each test, and every face
used is a restriction along an injective cube morphism of a cube. The full comparison
applies to its error as a bounded function of the observations.
Use \hyperref[eq:CC2]{(CC2)} and discard components with mean error larger than
\(\sqrt\lambda\), at total cost \(O_s(\sqrt\lambda)\).
On the remaining components take exact cocycles \(\rho_i\),
with weighted mean discrepancy from \(b_i\) at most
\(O_s(\lambda)\). Here and below take \(\lambda\) sufficiently small in terms of
\(s\). Before using the free presentation, include in the error
for each component the Haar mass of the strips at the cuts of
the observations \(D\). We can arrange weighted mass \(O(\lambda)\)
using the full comparison with Lipschitz majorants of the strips
and slightly wider strips on the original data. Discard components
where the conditional mass exceeds \(\sqrt\lambda\), at additional
cost \(O(\sqrt\lambda)\). Now a sufficiently fine uniform grid of
the canonical coordinates of \(Y_i\) predicts \(b_i\) except on
cubes with a vertex in a strip. Indeed outside those strips the
observations are constant under moving to a cell center. For strip
width \(w\), take mesh below \(w/(2K(1+L_D))\), with \(K\)
the projection Lipschitz bound of Section~\ref{sec:alignment}
and \(L_D\) the Lipschitz bound of the observations before
rounding. Thus \(\rho_i\) differs from this table by at most
\(C_s\sqrt\lambda\) in conditional Haar mean, with elementary
mesh bounds. Use \(\xi=C_s\sqrt\lambda\), below the threshold in
Section~\ref{sec:quantfree}. The free presentation result gives a controlled
extension \(Y'_i\to Y_i\). We use two coordinates for its top
group. In the original Borel coordinate \(t\) the cocycle is
\(\rho_i\). In the bounded presentation use a chart coordinate
\(t'=t-g_i(y)\), with cocycle
\[
                         \rho'_i=\rho_i-\jmD_s g_i .
\]
In this paragraph and below \(\rho'_i\) is evaluated on exact
cubes and all statements involving its continuity refer to
charts. A shifted base chart may be used, by applying the
corresponding change to \(g_i\). The only fact needed about
\(g_i\) at first is that it is Borel.

\paragraph{Why a change of gauge is necessary.}
An \(L^1\) approximation to \(g_i\) in Haar measure alone need not
work at points drawn by \(P_0\). We construct another gauge
function \(a_i\) in the bounded presentation. Write \(V=\jmV^s\)
and \(d_i=b_i-\rho'_i\).

\begin{auxlem}[Calibration at old vertices]
With the preceding hypotheses, on the retained components there are
Borel functions \(a_i:Y_i\to Z\) such that
\[
 \jmE_{\rm Haar}\|a_i-g_i\|+
 \jmE_{\rm old}\|d_i(c)-\jmD_s a_i(c)\|=O_s(\lambda)
\]
in the weighted sum. Here \(c\) is a nearest base cube to the old
\(s\)-array. The mixed tests used for this conclusion are functions of
\(D\) with class multipliers.
\end{auxlem}

\begin{proof}
For a point \(y\in Y_i\) draw an
\(s\)-cube \(A\) by Haar sampling through \(y\) at zero.
Consider the random variable
\[
                J_y(A)=d_i(A)-
                    \sum_{v\ne0}(-1)^{|v|}g_i(A_v).
\]
Substitution gives \(J_y(A)=g_i(y)+b_i(A)-\rho_i(A)\).
For Haar \(y\) this gives the first estimate for \(J_y\) on integrating.
At a prescribed root the last difference need not be small.
For a general \(y\), compare two independent samples through
that vertex by the path in \hyperref[eq:CC4]{(CC4)}. The increments of \(\rho'_i\)
are exact. The errors of \(b_i\) cost at most \(s\ell_i(y)\)
where \(\ell_i(y)\) sums the mean errors of the rooted \hyperref[eq:CC1]{(CC1)}
tests for \(b_i\). The joining cubes in the path each have
unconditioned Haar distribution, so the difference of the two
\(J_y\)'s has mean norm at most
\[
                  s\ell_i(y)+s\jmE_{\rm Haar}\|b_i-\rho_i\|.
                                                               \tag{JA3}\label{eq:JA3}
\]
The terms \(g_i\) cancel by the signed measure identity in each slot. In particular no approximation of $g_i(y)$ under
the actual law of the root has been made. For each nonzero vertex one singleton coefficient in some fresh direction is
uniform in each successive abelian layer, even after the root is prescribed. Hence that vertex has Haar marginal. This is
exactly where a Haar-mean approximation to $g_i$ is legitimate. With \(y=P_0\) the mean of \(\ell_i(y)\) is
\(O_s(\lambda)\), by the mixed comparison with a single old
vertex. Thus \hyperref[eq:JA3]{(JA3)} gives concentration both for the actual roots
and for Haar roots.

Let \(a_i(y)\) be a central value of \(J_y\), for instance a
minimizer of its mean distance, with a Borel choice as in
Section~\ref{sec:cc}. The minimum is at most the mean distance of
two independent draws. For Haar roots it is also bounded by the
cost of the competitor \(g_i(y)\). By the triangle inequality this
gives the first of the following estimates.
\[
 \begin{split}
     \jmE_{\rm Haar}\|a_i-g_i\|&\le O_s(\lambda),\\
     \jmE_{\rm old}\|b_i(c)-\rho'_i(c)-\jmD_s a_i(c)\|
                                       &\le O_s(\lambda)
 \end{split}                                                     \tag{JA4}\label{eq:JA4}
\]
in weighted mean, apart from discarded components. In the
second line \(c\) is the nearest cube to the old \(s\)-array of
\(P_0\). To verify it, append \(s\) fresh axes to \(c\) and use
the rooted cubes \(c_v^*\) in the proof of \hyperref[eq:CC5]{(CC5)}.
Write the enlarged cube as \(C\), so
\(c_v^*(w)=C(v(1-w),w)\) with coordinatewise multiplication.
Each is conditionally Haar through \(c_v\), by the successive-layer
rule. Indeed, in every abelian layer the free coefficients indexed
only by nonempty sets of new axes restrict to the corresponding
free coefficients in \(w\), with identity matrix. Use the mixed
comparison with \(s\) old directions on the single bounded test
\[
          \left\|b_i(c)-\sum_v\chi(v)b_i(c_v^*)\right\|.
\]
On the original array replace every table by \(\jmD_s u\) using
\hyperref[eq:JA2]{(JA2)}. The readings are injective and the resulting
difference vanishes identically. Thus this test costs \(O_s(\lambda)\).
Here \(\chi(v)=(-1)^{|v|}\). The corresponding identity for \(\rho'_i\) is exact.
The nonroot \(g_i\)-terms in the sum of the \(J\)'s cancel
pointwise, since a fresh bit equal to one makes the old
vertex bit in that slot irrelevant. Each rooted summand is close
in mean to its central value by \hyperref[eq:JA3]{(JA3)}. In applying \hyperref[eq:JA3]{(JA3)} to the
rounded rather than original old vertices one can also use the
same mixed comparison, appending \(s+1\) fresh directions to
the old \(s\)-cube and rooting the tests at the corresponding
old vertex. To summarize, the unrooted tests on at most \(s+1\) axes are
used for correction, the one-old-vertex test with \(s+1\) added
axes for rooted dispersion, and the old \(s\)-face tests with
\(s\) and \(s+1\) added axes for the signed identity and dispersion
after rounding, respectively. Each comparison is made on the full
array before restricting it. Neither \(g_i\) nor a corrected cocycle
is a test in \hyperref[eq:JA1]{(JA1)}.
\end{proof}

\paragraph{Bounded observables near the boundaries of coordinate charts.}
Here are details for making the central values in \hyperref[eq:JA4]{(JA4)}
usable at predetermined accuracy. In this paragraph replace
the right sides in \hyperref[eq:JA4]{(JA4)} by \(O_s(\sqrt\lambda)\).
All meshes and strip widths used in this paragraph may depend
on the lower presentation and bounds on the observable, as well as on
\(\lambda\), but not on the final precision. We may choose
translations of the grids in an observable so that its value is
stable under a prescribed sufficiently small perturbation
except for a set of probability \(O(\lambda)\) in either the
Haar or actual law. More precisely the observations used for \(b_i\)
come from cells in the original observations. Include their
boundary strips as tests of the lower-order model, taking a slightly
larger strip on the original data. Thus outside these exceptional
sets the observations are locally constant on balls of an elementary
radius. In subsequent uses one can replace any function of the grid indices by
bounded Lipschitz cutoffs, equal to its values outside its strips.

In a pure presentation use half-open fundamental intervals for
the continuous base coordinates. Translate each interval, in
increasing weight order, to put at most \(O(\lambda)\) total
mass in strips at the ends, for the actual and Haar distributions
together. This follows by averaging each offset with the earlier
offsets fixed. The width can be \(\lambda/(10+10b)\) where
\(b\) is the number of coordinates. There are no cuts to avoid
on the integer coordinates. Use the corresponding top coordinate
of the pure extension over that base representative. On bounded
boxes the coordinate changes, including the change of this top
group coordinate, have elementary Lipschitz bounds on each
piece where the deck choices are fixed. This follows by
successive lattice reductions, or by the triangular formulas
of Section~\ref{sec:quantfree}. In particular \(g_i\) in this
new gauge is approximable in Haar mean to \(O_s(\sqrt\lambda)\)
by a table on a controlled mesh in these coordinates. To see
this directly, use its table in the old gauge and the top
coordinate change. Outside narrow strips at the old and new
cuts and at the old grid lines all changes are Lipschitz on
the chosen chart. The discarded Haar mass is bounded by the
sum of the strip widths times twice the numbers of lines.
The weighted approximation error of the original table is
\(O_s(\sqrt\lambda)\) by the free presentation estimate, with
its accuracy parameter taken to be a fixed multiple of
\(\sqrt\lambda\). Since every nonroot vertex of a Haar cube
through a prescribed point is Haar, replacing \(g_i\) by this
table in \(J_y\) is valid even at an arbitrary root \(y\).

For clarity, let two roots in the same base chart be close,
away from the chart cuts and the instability set of the
observations. Small left translation in the real subgroup \(N\)
of Section~\ref{sec:quantfree} takes one to the other. This
couples their rooted Haar cubes, moving every point by at most
an elementary constant times the root distance. For points of
the image in the ambient metric, closeness away from the cuts
implies this chart closeness. To verify this, align the two bounded lifts by
a deck element in the ambient group, then read the coordinates
in increasing weights. The integer coordinates agree at
distance below half a unit in the aligned lifts. A change of
representative at a continuous coordinate would require being
near a cut. The translated cubes accordingly have the same
observations and the same nonroot gauge table entries, except at
a further cost from nonroot strips of \(O_s(\sqrt\lambda)\)
in each retained component and \(O_s(\lambda)\) in the weighted
average. This uses the Haar marginal at each nonroot vertex
even with the root fixed. The \(b_i\)-terms then agree. For the
\(\rho'_i\)-terms, lift the small base translation to a small
left translation of the extension. Such a lift exists by the
triangular formulas, retaining the old coordinates and setting
the auxiliary and top coordinates initially to zero. On the
old coordinates this acts by the original translation, since
the old deck action is a quotient of the new one. The top
labels of an exact lifted cube change by at most an elementary
constant times the size of the translation away from base cuts.
Their alternating sum is the new chart cocycle.
This proves the needed estimate for \(J_y\) by coupling.

Partition the base charts into additional small boxes, choosing
their widths so the preceding error on good roots in a box is
\(O_s(\sqrt\lambda)\). On each box use a central value for the
law with the gauge table at one good root in the box. Use an
arbitrary value if there is no such root. For every good root
the mean distance to this choice is bounded by twice the
coupling error plus the dispersion in \hyperref[eq:JA3]{(JA3)} and the gauge
table error. This follows by testing a minimizer at one root
against the other distribution. Make the cuts of this extra
partition avoid the actual and Haar laws by the same translation
argument. For example use shifted equal length grids intersected
with the original box. This gives \(a_i\) with the estimates
just proved, constant on these pieces. Closeness to a bounded
Lipschitz function is needed only after applying the desired
observations. These are obtained by tapering to zero inside
narrow boundary strips. For observables in a connected toral target
one may instead join a chosen value in each small box to a
common point by a path of bounded length, and use the parameter
given by the distance to its boundary. Uniformly fine grids for
the top coordinate may be chosen after its actual distribution
is known. The length bounds follow by projecting line segments
in a bounded real box. All the operations just described cost
an elementary function of the numerical parameters, using
the coordinates and metrics of Section~\ref{sec:quantfree}.
The same argument works when a short fixed list of distributions
is used for avoiding cuts, by averaging their sum.

\paragraph{Lifting the table.}
Give an input vertex the base \(P_0\) and top chart coordinate
\(u-a_i(P_0)\) in \(Y'_i\). On an old \(s\)-cube rounded to a
nearby exact base cube, its vertical error has mean
\(O_s(\sqrt\lambda)\) by \hyperref[eq:JA2]{(JA2)} and \hyperref[eq:JA4]{(JA4)}, now in the chart
gauge. Indeed lower precision can be required much finer than
all the preceding meshes. Outside the boundary exceptions
the actual and rounded observations agree. The small lift of a
base displacement changes the top coordinate in the chart by
an arbitrarily small amount away from the cuts. The same
argument counts the measure of exceptional vertices regardless
of the choice of nearest base cube. On discarded components
use the trivial group and arbitrary observations.

Apply Theorem~\ref{thm:emp} to this lift with input defect
\(C_s\sqrt\lambda\). Its bad mass and its integrated vertical
movement on the good event are both \(O_s(\sqrt\lambda)\), with
constants independent of the presentation. We obtain a table
\(P'\) with arbitrarily high prescribed precision, keeping the
base on the retained selector classes. Thus the top value read
as \(t'+a_i(y)\) differs from \(u\) in mean by \(O_s(\sqrt\lambda)\),
including the additional discarded mass. We may use the weaker
\(O_s(\lambda^{1/4})\) in all subsequent error budgets. We can use the old component itself
with a fixed default value where correction fails, marking
it by an extra selector. The total mass so marked is small. All movements estimated here
are in the prescribed top group over the same base. In particular
adding back \(a_i\) is an isometry there, regardless of the
Lipschitz bounds for chart observations.
In the controlled presentation, cubes of the extension are
described by
\[
                 \jmD_s(t'+a_i)=\rho'_i+\jmD_s a_i .
\]
Consequently on every \(s\)-face in a mixed sample this
alternating sum differs from \(b_i\) by \(O_s(\sqrt\lambda)\)
in weighted mean, with the same allowance for discarded mass.
Here is the verification for general mixed samples. Given old
axes, append all required new axes by Haar sampling and then
append \(s\) further axes. For the chosen face use the identity for the new directions in \hyperref[eq:JA4]{(JA4)}, and for \hyperref[eq:JA3]{(JA3)} allow instead \(s+1\) extra axes.
The lower comparison for this entire array bounds the errors
of the raw table, just as in \hyperref[eq:JA4]{(JA4)}. There are two possible roundings in this argument. We spell out
the comparison between them.

\begin{auxlem}[Changing the rounding of the old face]
Let \(c\) be the rounded base face, and \(\hat c\) the projection
of a rounded face in the extension. On components where the same
base is retained, write \(e_0,e_1\) for the two rounding distances,
using the maximum over the face. For an alignment constant \(K\ge1\),
the two conditional Haar extensions of the base may be coupled to
within distance \(Kt\) at every vertex except on an old event of
probability at most \(\jmE(e_0+K e_1)/t\), for \(0<t<1/K\).
\end{auxlem}
\begin{proof}
The projection is \(K\)-Lipschitz by Section~\ref{sec:alignment}.
Thus \(d(c,\hat c)\le e_0+K e_1\). Off the stated event, the
alignment there gives a small group cube carrying \(c\) to
\(\hat c\). Extend it constantly in the new axes and multiply
on the left. This is a bijection of the two fibers preserving
their conditional Haar laws, since in successive layers it acts
by translations once the earlier layers have been fixed.
\end{proof}

Take \(Kt\) below the stability radii for the observations.
For old vertices use the strips in the original law and the
distance to the original input, and for vertices using a fresh
axis use the Haar strips. A union bound over the finite array
then gives the same estimates for either rounding. This coupling
keeps all the old variables, hence also the old multiplier.
We choose the two mean rounding errors after \(K,t\) are bounded,
so no multiplier depending on \(K\) is applied to the fixed
error in \hyperref[eq:JA2]{(JA2)}.

For these applications of
\hyperref[eq:JA4]{(JA4)} to samples of dimension up to \(L\), use lower comparisons
through \(L+2s+1\). Any extra selector introduced in discarding
bad components affects the comparison with Haar measure on the entire cube space by at most twice
the discarded mass.

This proves the calibration step. In particular the accuracy
\(\lambda\) in \hyperref[eq:JA2]{(JA2)} is chosen in terms of the desired
error in the observable, before the lower-order model is known.
Only the precision of its cube equations is set after that
model has been bounded.

\subsection{Vertical Fourier tests}

We return to \hyperref[eq:JA1]{(JA1)} and prove the assertion by induction on \(r\).
At \(r=0\) the input is a finite selector. Retain it as the label
of a point model. If it has to be made more invariant than the
input table, use empirical averages of its indicators on fresh
singleton vertices. Their values agree across an edge to
arbitrary mean precision by the second moment calculation
below. Classify by a translated grid or by the largest entry
after small random independent offsets. The error of predicting
the input is small by the given edge bound. This also treats
an additional selector in a positive-step input, retaining it
through the lower induction. We now assume \(r>0\).

Use the top torus \(\jmT^a\) and the lower projection
\(X\to X_0\) of step \(r-1\). We may skip an empty layer.
In a bounded section write a vertex as \(B=(B_0,z)\).
Use translated base charts as in the calibration step, avoiding
a strip in the actual distribution. On true cubes the identities
are
\[
                  \jmD_{r+1}z=c_X((B_{0,v})_v)                \tag{JA5}\label{eq:JA5}
\]
on every \((r+1)\)-face. This is the usual top-fiber description,
or follows by subtracting the coordinates of one cube lift.
Here \(c_X\) is a controlled table to arbitrary accuracy away
from the chosen base cuts, in the following sense. On nearby
true cubes with corresponding vertices away from the cuts,
\(c_X\) changes by at most an elementary constant times their
distance. Align the lower lifts by a small group cube and
multiply a lifted array by a small lift of that cube. This
is the small-difference argument at the end of the preceding
subsection, now with an additional central coordinate initially
zero. Thus one can take a sufficiently fine net of tuples,
using actual lifts at each attainable cell. In applications of
\hyperref[eq:JA5]{(JA5)}, approximate cubes suffice by taking the input precision
small enough. All high-accuracy estimates involving section
coordinates are understood outside such strips. A single
translate can be chosen with small strip mass simultaneously
at all scales. To do this, apply Markov with square-root losses to dyadic
widths and sum the probabilities. In detail, for a grid of spacing
\(u\) and a strip of width \(w=2^{-j}u\), a uniform offset gives
expected strip mass at most \(2w/u\). Thus the probability of mass
greater than \(C\sqrt{w/u}\) is at most \(2^{1-j/2}/C\).
Sum over \(j\ge1\) and the prescribed charts, or select offsets
one coordinate at a time. A single offset then works at every
smaller width, with a factor two for intermediate widths.

\paragraph{Two empirical estimates.}
For a vertex variable \(q\) of modulus at most one define the
\(r\)-th empirical dual \(Dq\) at a vertex by averaging
\[
         \overline{\prod_{v\in V_r\setminus\{0\}}
                        \jmC^{|v|}q_v}
\]
on \(h\) sets of disjoint fresh axes through that vertex.
Here \(\jmC\) is conjugation. Such an average differs in
\(L^2\) from the version on a disjoint batch of the same
size by \(O(h^{-1/2}+\sqrt\rho)\), where \(\rho\) is the
consistency tolerance. Indeed all off-diagonal terms have the
same expectation up to \(2\rho\) by a permutation of fresh axes.
For a function \(q'\) one can likewise average \(q'\) at the
\(h\) neighboring vertices in fresh singleton directions.
Two such averages based at the two ends of a new edge agree
in \(L^2\) to the same accuracy because every off-diagonal pair is
at two distinct vertices, whose law is the one-edge law by
consistency. The statement includes a finite alphabet of
pre-existing auxiliary data at each vertex, by leaving those
axes in the evaluation. These estimates also show that an
average on one batch can be replaced by one on a larger
disjoint batch at cost governed by the smaller batch.

The following two types of functions are approximable to any
fixed positive mean accuracy by bounded Lipschitz observations
of \((r-1)\)-step models, whose cube precisions can then be
requested arbitrarily small.
\begin{enumerate}
\item \(Dq\), provided \(h\) is sufficiently large in terms
of the required accuracy.
\item For a fresh auxiliary bit with endpoints denoted \(x,x'\),
the ratio
\[
                   e(\ell\cdot(z(x)-z(x')))                    \tag{JA6}\label{eq:JA6}
\]
for a bounded integral vector \(\ell\). Here and below \(x\)
denotes a vertex with its function, not a group variable.
\end{enumerate}
For the first claim, approximate \(Dq\) by its conditional
expectation on a growing list of grid indices of lower-order
witnesses. If its squared \(L^2\) error exceeds \(\zeta\),
the residual correlates with \(Dq\) by at least \(\zeta\).
Use a disjoint fresh batch, of cost less than \(\zeta/4\)
in the empirical estimate, and then apply \hyperref[eq:B1]{(B1)} at that root
of the fresh \(r\)-cube, reversing all bits. The inverse theorem
of order \(r\) applied to half the residual supplies a new
witness with correlation bounded below independently of the
previous list. Quantization fine enough to preserve half that
correlation increases the squared norm of the conditional
expectation by a fixed positive amount. This proves the claim
by bounded energy. For \hyperref[eq:JA6]{(JA6)} use the same argument. On a fresh
\(r\)-cube of pairs the value of \hyperref[eq:JA6]{(JA6)} at the distinguished
vertex can be predicted to accuracy \(\zeta/4\) in mean
from the paired variables at the other vertices. First use
\(r\)-corner uniqueness in \(X_0\) on each of the two
\(r\)-faces to get the two missing base points. Then \hyperref[eq:JA5]{(JA5)}
gives the difference of their top entries. Quantizing all
the other entries and expanding the finite table into products
costs a bounded number of terms depending on the input model,
\(\ell,\zeta,r\), and not on the residual. Apply \hyperref[eq:B1]{(B1)} to
each such product. The same energy increment proves the claim.
A bounded cell function is replaced in mean by a Lipschitz
one by the grid estimates. In these two arguments auxiliary
bits already used for a previous test are simply part of
the vertex variable when the next fresh batch is appended.

\paragraph{Classifying frequencies.}
Fix a cutoff \(K\ge1\) for Fourier frequencies in the test
of \hyperref[eq:JA1]{(JA1)}. Its choice below depends only on \(L,\eta\) and
the initial presentation. Use the finite list
\[
                \mathcal P=\{\ell\in\jmZ^a:
                            |\ell|_\infty\le 2^L K\}.
\]
For \(q_\ell=e(\ell\cdot z)\), compute \(Dq_\ell\) and let
\(w_\ell\) be the empirical average of
\(\overline{q_\ell}Dq_\ell\) over fresh singleton shifts.
These are almost invariant across an edge, with errors as
small as desired by increasing the sample sizes. Use
a threshold between \(\tau\) and \(2\tau\), for \(0<\tau<1/4\).
Classify a frequency as high when \(|w_\ell|\) exceeds that
threshold and low otherwise. Select the threshold by averaging
so the classification changes across any of the required
bounded arrays with arbitrarily small probability. Entire
lists of high indices are finite selectors. For the low
selector \(E_\ell\),
\[
         \jmU_r(1_{E_\ell}q_\ell)\le 2\tau+o(1).                \tag{JA7}\label{eq:JA7}
\]
Indeed the product of the selectors can be replaced by
the root selector. Replace the other vertices by the empirical
dual, using independent fresh batches, and average the root
product on a disjoint singleton shift. The selector can be
moved to the unshifted root at a small cost. This gives the
identity
\[
 \jmU_r(1_{E_\ell}q_\ell)
   =\Re\jmE\,1_{E_\ell}\overline{w_\ell}+O_r(\kappa+\rho)
\]
with \(\kappa\) covering the empirical errors and selector changes.
Indeed the product at the root after inserting the empirical dual
is \(q_\ell\overline{Dq_\ell}\), and \(|w_\ell|\le2\tau\) on \(E_\ell\). Explicitly, form \(w'_\ell\) with
disjoint dual and singleton batches. Changing first the dual batch
inside each summand and then the singleton batch changes the mean
in \(L^2\) by \(O(h^{-1/2}+\sqrt\rho)\) if both sizes are at least
\(h\). One may therefore use \(w'_\ell\) in the calculation
against the original selector, so none of the newly used axes
occurs in that selector. All estimates
are on the original probability space, with the enlarged system
read by injective maps. Replacing one batch uses no simultaneous
estimate over its possible samples. All occurrences of \(o(1)\)
here and in these empirical comparisons denote errors at most
any prescribed \(\kappa\), with elementary choices. Each uses
a bounded number of errors \(O(h^{-1/2}+\sqrt\rho)\), a
threshold averaging cost \(O(1/\tau)\), and finite sums.
One can always take a finer batch to replace an existing average
provided the original batch was chosen sufficiently large
for that use.

On the high selector, the phase \(q_\ell\) can itself be
predicted in mean to arbitrary fixed accuracy by lower
observations. In fact \(q_\ell w_\ell\) is the mean over the
singleton shifts of the product of \hyperref[eq:JA6]{(JA6)} with \(Dq_\ell\)
on the shifted vertex. Both are covered by the two claims.
Divide by \(w_\ell\), which is an almost invariant observation
bounded below in modulus by \(\tau\) there. It can be replaced
by a finite approximately invariant grid, using the singleton
estimate. There is no need to control the precision of a lower-order
model by this fixed empirical sample size. If a grid or
classification already chosen is invariant with error \(\kappa\)
and a much smaller error in invariance is required, re-average
its indicators on new singleton axes and select their maximum
with small offsets. The expected error in recovering the old
label is \(O(\kappa)\), while the new edge error can be as small
as desired. Thus all model sizes can be fixed before the
requested output precision.

\paragraph{The affine case of the joint approximation.}
For the application at order three we have \(r=1\) here. Within a
fixed input component the top character \(q=q_\ell\) on an exact
square satisfies \(q_{00}q_{11}=q_{10}q_{01}\).
Take two disjoint singleton batches indexed by \(j\) and \(k\),
using \(j\) for the outer average in \(w_\ell\). Write \(q_j,q_k\)
for the singleton readings, \(q_{jk}\) for the reading with
both bits set, and \(m=h^{-1}\sum_k q_k\). Then
\[
 \jmE\left|q_0w_\ell-m\right|
 \le h^{-2}\sum_{j,k}\jmE
             \left|q_0\overline{q_j}q_{jk}-q_k\right|.
\]
The right side is as small as desired by the input square
precision, consistency and the fixed frequency bound. Both
\(m\) and \(w_\ell\) are almost invariant across an edge by
singleton averaging. On \(|w_\ell|\ge\tau\) their quotient
therefore predicts \(q_0\) in integrated error, with loss
at most \(1/\tau\) before gridding. One may project the quotient
to the disk. Thus in this first application the high characters
need only finite selectors. The low ones use
\hyperref[eq:JA7]{(JA7)} as before.

\paragraph{Cancellation in the presence of old data.}
Let \(\Lambda\) be the subgroup of \(\jmZ^a\) generated by the
high frequencies in a selector class, and \(H_0\subset\jmT^a\)
its annihilator. For a Fourier test \((\nu_v)_{v\in V_m}\)
with \(|\nu_v|_\infty\le K\), consider
\[
                 \ell_J=\sum_{v\supseteq J}\nu_v .
\]
Call \(J\) fresh if it contains an axis outside the old face. For the comparison with no vertices fixed include every \(J\), even
the empty set. If some fresh \(J\) of size at most \(r\)
has \(\ell_J\notin\Lambda\), the moment with these Fourier
factors is small on this selector class, even with an old
multiplier and bounded functions of the base coordinates at each vertex.
Here the latter may be any of a specified bounded list of
Lipschitz tests of \(B_0\) or their stable grid indices.
Let \(\mathcal B\) bound the length and Lipschitz constants of
this list, the reciprocal grid spacings and the reciprocals of
the strip widths used for the accuracy below. We require the strip masses at those widths
to fit the prediction error below. Equivalently one may specify
a common strip estimate as above. These are bounds on the
\emph{input} tests. The old multiplier only has a modulus bound.

Indeed extend to at least \(r\) axes by giving zero frequency
to new vertices and using no tests there. Split the face
\(v\supseteq J\) by fixing \(r-|J|\) additional bits in all
possible ways. The sum of frequencies on some resulting face
is not in \(\Lambda\). Denote that sum by \(\ell\).
Duplicate the \(r\) fixed bits as in \hyperref[eq:B1]{(B1)}, after orienting
them to be one on this face. Every vertex off the face
misses at least one duplicate choice, and so does the entire
old multiplier since one prescribed bit is a fresh one set
to one. The selector class can be moved off this face to an
arbitrary vertex elsewhere, at small error. The comparison with no vertices fixed allows a selector multiplier. Move that off the
face in the same way. On the face the product is \(q_\ell\)
at a distinguished vertex, times functions of the base coordinates and
ratios of the type \hyperref[eq:JA6]{(JA6)}, between the distinguished vertex
and the other vertices. A multi-bit shift here is just one
new bit read diagonally. Insert the low selector for \(\ell\)
at the distinguished vertex. This costs only the consistency
and classification error since \(\ell\notin\Lambda\) in the
current class.

For this application we need no estimate on the dual norm
of the approximants found by energy increment. Instead use
the direct prediction of \hyperref[eq:JA6]{(JA6)} and of the lower entries on
an \(r\)-cube in the duplicate choices. Append, for each
fixed bit, a second independent duplicate choice to give the
other endpoint. With probability at least \(1-r/R\) all
pairs differ when there are \(R\) choices per bit. The
resulting array is a restriction along an injective cube morphism. Expand each predictor
to fixed accuracy as a finite sum of products at the other
corners of this new \(r\)-cube. Each resulting factor misses
at least one of the original duplicate choices. To see the
coefficient cost, keep the predictors disk-valued and telescope
before expanding. With \(h_0\) factors on the face, take mean
error below \(v/(4(1+h_0))\) per factor. Base tests use completion
in \(X_0\), with precision set by \(\mathcal B\), and ratios use
the direct two-face prediction of \hyperref[eq:JA6]{(JA6)}. Thus if
each table has at most \(D_*\) joint grid patterns the sum of
absolute coefficients is at most \(\max(1,D_*)^{h_0}\).
No dual norm of a subsequently constructed model occurs.
For the distinguished vertex carry the free bits as auxiliary
directions, so its remaining test is \(1_{E_\ell}q_\ell\). Applying box Cauchy--Schwarz in the
original choices as in \hyperref[eq:B1]{(B1)} therefore gives, for every
target accuracy \(v>0\), the bound
\[
        v+C(X,K,L,v,\mathcal B)\big(2\tau+O(\kappa+\rho+r/R)\big)^{1/2^r}.
                                                               \tag{JA8}\label{eq:JA8}
\]
The same proof works if prescribed auxiliary bits of the
multiplier also occur in the newly built models. Those
coordinates are held throughout in the vertex alphabet,
not used as duplicates. The elementary constant in \hyperref[eq:JA8]{(JA8)}
counts grid patterns in the predictors at the bounded
number of face entries. In this argument first move the
class indicator and any selector test to a fixed vertex off the
face, for the particular reading being integrated. The resulting
cost is a mean error, unchanged by averaging over the first
duplicate choices. There is no union bound over these choices.
Condition on the second duplicate choices for the box inequality.
If a pair of choices coincides, one can still evaluate the same
bounded predictor table and charge the exceptional probability
\(r/R\) before expansion. This leaves the first choices
independent in the box inequality. The doubled choices for that
inequality have their own collision error at most \(r/R\).
The additive costs \(O_{r,L}(\kappa+\rho+r/R)\) before expansion
are absorbed in the unused part of \(v\). The coefficient bound is
independent of \(\tau\) and of any model built using the high
frequencies. The estimate includes the class indicator inside
the expectation, without normalizing by its probability.

\subsection{Building the model and checking the mixed comparisons}

Here is the rest of the induction. In particular, we specify
how to avoid a dependence of the cutoff in \hyperref[eq:JA8]{(JA8)} on the
complexity of the model subsequently constructed.

\paragraph{A finite family of tests at the prescribed accuracy.}
Work first at the original distribution of \(B\), choosing base
charts whose unstable strips have mass much less than
\(\eta/2^{L+10}\). For a bounded Lipschitz test of at most \(2^L\)
entries, freeze the base entries to points of a sufficiently
fine grid on these charts, and approximate the dependence on
the top torus by Fej\'er polynomials~\cite{SS}. The costs are elementary.
For instance the order-\(K\) one-dimensional kernel has mean
distance to zero at most \(C\log(2K)/K\), by integrating the
bound \(\min(K,C/(K\|t\|^2))\). Convolve on at most \(a2^L\)
coordinates and use the sum of these mean distances times
the Lipschitz bound in the chosen charts. The approximation
can be made uniform on the stable pieces to \(\eta/100\).
Use cutoffs with value zero on the strips and value one
outside slightly larger strips when needed. Use
nonnegative cutoffs on the separate grid cells with sum at most
one. Positivity and normalization of the Fej\'er kernel then
keep the combined approximation bounded by one everywhere.
Charge the event that a vertex is in an initial strip only
once, before expanding into Fourier products. This cost does
not acquire a factor for the number of terms in that expansion. The resulting
expansion has bounded coefficients and at most
\[
               C_0=(2K+1)^{a2^L}D_0^{2^L}
\]
terms where \(D_0\) counts the grid cells including a dummy
cell. Enlarge \(K,D_0\) for finitely many required cutoff
tests. Strip masses under the new sample will be controlled
using the lower comparison on the base. The number \(C_0\)
also covers single-vertex tests, including predictions of the
original grid indices to the specified accuracy by tightening
the initial strip and mesh choices.

There are at most \(2^{|\mathcal P|}\) classes determined by the high
frequencies. Take \(v=\eta/(200 C_0 2^{|\mathcal P|})\).
The initial cutoffs and, for grid readings, the strip estimate
at this accuracy now fix \(\mathcal B\). Narrowing the strips for
prediction of an existing grid index leaves its grid and the
expansion count \(C_0\) unchanged. Write \(C_*\) for the resulting
constant in \hyperref[eq:JA8]{(JA8)}. Choose \(\tau\) with
\(C_*(3\tau)^{1/2^r}<v\), then make the further errors inside
the parentheses at most \(\tau\). The total cancellation error
is below \(\eta/100\). No minimum class mass enters this choice.

\paragraph{The compact group and its section.}
For each possible class determined by the high frequencies consider
\[
         A:\jmT^a\longrightarrow\jmT^e,\qquad
         z\longmapsto(\ell\cdot z)_{\ell\ {\rm high}} .
\]
The kernel \(H_0\) is a product of circles and finite cyclic
groups in suitable coordinates. Write
\(\iota:Z\to H_0\) for this isomorphism, where \(Z\) has the
metric used in the calibration step. We use elementary
constants for the Lipschitz bounds of both maps, the orders
of the finite cyclic groups, the lifting error
\[
         \operatorname{dist}(t,H_0)\le C\|At\| ,
                                                               \tag{JA9}\label{eq:JA9}
\]
and integer representations of the bounded \(\ell_J\)'s
that lie in the row lattice. These are elementary integer linear algebra bounds. We use the Smith and Hermite normal
forms as in~\cite[Chapter~4]{Sch}. One explicit justification is as
follows. For a rank \(k\) matrix with entry bound \(N_0\)
all relevant minors have size at most \(D=(k+1)!(N_0+1)^{k+1}\).
A row basis in Hermite form in \(k\) pivot columns has entries
at most \(D\), and its lifts in other columns are bounded by
Cramer's rule. The saturation has a basis obtained in the
same manner, since the projected lattice contains the one
just considered. To complete a primitive basis to an
ambient unimodular matrix, project the ambient lattice onto
a rational complement along this primitive span. In nonpivot
coordinates this projection has denominator dividing a
nonzero pivot determinant and contains the integer lattice.
Take a Hermite basis after clearing that denominator. Each
basis element has a lift with the pivot entries reduced in
the fundamental parallelepiped of the primitive span.
These lifts and the primitive basis give a bounded unimodular
matrix, with bounded inverse by minors. Now the kernel splits
as a free torus and a finite subgroup in the pivot torus of
size at most \(D\). One may enumerate that subgroup and
use any cyclic decomposition. Nonzero entries of this finite
subgroup have distance at least \(1/D\) in the maximum metric
on the pivot torus. Bounded integer combinations of original
rows follow by first reducing in the finite quotient by
\(k\) independent rows, then solving in these rows by
Cramer's rule. Finally in the saturated coordinates the
square basis for the row lattice gives \hyperref[eq:JA9]{(JA9)} by lifting the
small residues to real representatives and applying its
inverse. The zero-rank case needs no linear algebra.

In particular \(H_0^\perp=\Lambda\) for the integral row
lattice itself. In Smith coordinates a nonzero diagonal entry
\(d\) leaves the kernel \(\frac1d\jmZ/\jmZ\), on which exactly
the multiples of \(d\) vanish as characters. A free circle
requires frequency zero. Undoing the unimodular changes gives
the assertion. Passing instead to the saturation would already
lose the two-point kernel for the single row \((2)\).

Use the lower observations predicting all the high entries
of \(Az\) to a sufficiently small accuracy. At each cell
of their output grid choose a nearest point of the image
of \(A\) and one of its lifts \(\bar z\). By \hyperref[eq:JA9]{(JA9)} we may,
with arbitrarily small prescribed mean error, write
\[
                         z=\bar z+\iota(u)+\text{error},
                         \qquad u\in Z .                         \tag{JA10}\label{eq:JA10}
\]
Take a nearest \(H_0\)-element to the difference. The observation
of \(\bar z\) is finite. Include all its input grids, the
selectors and a sufficiently fine discretization of \(B_0\) in one
lower input model. In particular the appearances of \(B_0\)
here use its actual coordinates, not a new proxy for each
Fourier coefficient. When \(\ell_J\in\Lambda\), the phase
\(e(\ell_J\cdot z)\) is now determined by \(\bar z\) to any
required mean accuracy, by \hyperref[eq:JA10]{(JA10)}. There is no division by
a small probability in this operation.

On an \((r+1)\)-cube, set the raw table \(b\) to the
\(\iota\)-inverse of a nearest \(H_0\)-element to
\[
                     c_X((B_{0,v})_v)-\jmD_{r+1}\bar z
\]
using the sufficiently fine base observations for \(c_X\).
Equations \hyperref[eq:JA5]{(JA5)} and \hyperref[eq:JA10]{(JA10)} give \hyperref[eq:JA2]{(JA2)} for \(s=r+1\) at
any prescribed accuracy \(\lambda\), by the Lipschitz bound
for \(\iota^{-1}\) and the triangle inequality. In particular
we choose \(\lambda\) so small that the errors in \hyperref[eq:JA4]{(JA4)},
the empirical correction, the chart comparisons and the
discards, multiplied by the input presentation and Fourier
constants and by the initial count \(C_0\) of tests and the number of classes, are below
the final error bound for observables. These costs before
multiplication are \(O_{r,L}(\lambda^{1/4})\). They are independent
of the size of the lower-order model. More precisely the constants
at this point may include both Lipschitz bounds for \(\iota\)
and the initial section moduli. We may require smaller
errors than stated in \hyperref[eq:JA10]{(JA10)}. All frequencies used in this
choice have already been bounded. The use of a fixed law
of the selectors is unnecessary because their reclassification
errors can be made less than any of the specified allowances
without changing the finite list of possibilities.
For precision about this order, use the coarse classification
in \hyperref[eq:JA7]{(JA7)}--\hyperref[eq:JA8]{(JA8)}. In forming the original observations \(D\) use the
re-averaged selector itself, with edge error as small as needed
for the lower assertion. Its disagreement with the coarse
classification affects the comparison with \hyperref[eq:JA8]{(JA8)} and the
prediction in \hyperref[eq:JA10]{(JA10)} at the previously specified input scale.
It is never necessary to multiply this disagreement by the
number of atoms of a later lower grid.

\paragraph{Lower induction and extension.}
Apply the joint assertion at order \(r-1\) to this product
of lower-order model inputs, with enough dimensions for calibration
and with sufficient accuracy on the prescribed grid indices.
A selector can be carried as a separate finite list of
components. Alternatively, for \(r-1>0\) combine the models
in a product with a discrete choice among equally spaced
points of a circle and condition the observations on this
selector. To retain its exact meaning in the test under Haar measure on the entire cube space,
carry the original selector through to the order-zero step. At a positive layer, form the joint classification of the
existing selector and the new high list, and use this
classification as an additional almost invariant input of
the next lower layer. At the bottom retain its finite value
as described there. When conditionally inactive components
are padded by constants, all the estimates apply to this
product without conditioning on a rare event.
The number of required comparison tests at this step is
finite and bounded before the lower induction. Indeed all
tests of \hyperref[eq:JA2]{(JA2)}--\hyperref[eq:JA4]{(JA4)} on the original observations can be controlled
by comparison of all atoms of the indicated finite arrays,
with their old multipliers. Include boundary strips using
Lipschitz majorants, or shifted grids as described above.
Applying calibration supplies \(Y'_i\) and \(P'\).
Read the base of \(X\) from the lower-order model, and read the
top entry by
\[
                 z^*=\bar z+\iota(t'+a_i).
                                                               \tag{JA11}\label{eq:JA11}
\]
The label \(i\) here includes the class. In \hyperref[eq:JA11]{(JA11)} we use
the observations of the lower-order model for \(\bar z\) and for the
base. A sufficiently fine stable base grid is allowed in
place of the exact base. The mean error at an input vertex
is small by calibration and \hyperref[eq:JA10]{(JA10)}. The top coordinate may
be left continuous in the fiber in \hyperref[eq:JA11]{(JA11)}. At this point
the observable to \(X\) can be made Lipschitz as in the argument for bounded observables above. The unstable set has small probability
under both the actual and Haar distributions and therefore
at every vertex of a mixed sample because vertices involving at least
one fresh direction are marginally Haar on each component.
Rounding the old cube can have arbitrarily small additional
cost by the choice of precision.

\paragraph{Verification of \hyperref[eq:JA1]{(JA1)}.}
Fix one Fourier product and a selector class. The experiment
with fresh axes is obtained by first extending the base cube according to conditional Haar measure and then filling its top entries. In the latter filling
there is a Haar \(Z\)-coefficient for each fresh \(J\) with
\(|J|\le r\). Indeed two lifts differ by a Boolean polynomial
of degree at most \(r\), and its coefficients supported
on the old face are precisely the prescribed ones.
Consequently if any such \(\ell_J\) lies outside \(\Lambda\)
the comparison term for \hyperref[eq:JA11]{(JA11)} has zero mean before the
small chart errors. The integral over that coefficient vanishes
since a character annihilates \(H_0\) precisely when its
frequency lies in \(\Lambda\). The original term is small
by \hyperref[eq:JA8]{(JA8)}. This also works when the entire cube is sampled
fresh and a selector multiplier is used. If the final selector
also records whether its component was discarded at this stage,
first evaluate the multiplier with that flag set to retained.
This costs at most twice the discarded probability in each
expectation. The modified multiplier is a function of the lower
selector, so we may apply the induction hypothesis with no vertices fixed.
Here the convention can equivalently be to keep every label and
assign a constant value on discarded components.

For a surviving term use the Boolean coefficients
\[
             z[J]=\sum_{v\subseteq J}(-1)^{|J|-|v|}z_v.
\]
Then \(\sum_v\nu_v\cdot z_v=\sum_J\ell_J\cdot z[J]\)
in the circle. Coefficients with \(|J|>r\) are computed
from \hyperref[eq:JA5]{(JA5)}. Indeed for \(I\subset J\) of size \(r+1\)
and \(c_W(v)=W\cup v\), \(v\subseteq I\), one has
\[
 z[J]=(-1)^{r+1}\sum_{W\subseteq J\setminus I}
       (-1)^{|J\setminus I|-|W|}
          \jmD_{r+1}(z\circ c_W).
\]
This follows by splitting the defining sum according to \(W\).
The substitution of the base table for these differences holds
to the required accuracy
both for the original cube and the model sample. For the
latter assertion, \hyperref[eq:JA4]{(JA4)} on the relevant faces and \hyperref[eq:JA11]{(JA11)}
replace \(\jmD_{r+1}(t'+a_i)\) by the raw \(b_i\).
The rounding loss in passing from the argument of this
raw table to its nearest \(H_0\)-element is small by
\hyperref[eq:JA5]{(JA5)} and \hyperref[eq:JA10]{(JA10)} on the original cube, and by the lower
comparison for this bounded function of the original observations.
Thus these coefficients require only lower observations.
For \(|J|\le r\) fresh, \(\ell_J\in\Lambda\), so each
appearance of \(z_v\) in \(\ell_J\cdot z[J]\) may be
replaced by its \(\bar z_v\), exactly for the model and
with small mean error on the original input.
For an old \(J\), the coefficient uses only old vertices.
In the model comparison it is close to that of the actual
old cube, by vertex prediction and rounding. Put these
phases into the old multiplier. There are no old terms
when the whole cube is fresh. The remaining quantities on
both sides are the same bounded test of the lower observations,
to which the lower mixed comparison applies. This argument
uses also the lower comparison for an old cube rounded
by projection of the chosen extension cube. The coupling
by a small group cube in the calibration step justifies
this choice. The number of summands at any stage here is
at most \(O((a+1)8^L)\) per Fourier product. Each norm
error becomes a phase error at cost at most \(2\pi\)
times the corresponding sum of absolute frequencies.
The stated accuracy choices therefore prove \hyperref[eq:JA1]{(JA1)}.

\paragraph{Order of the parameter choices.}
First bound the Fourier tests, the possible annihilators and the sizes
of the integer matrices. Apply \hyperref[eq:JA8]{(JA8)} and fix the errors
allowed in predicting the high frequencies and the original tables.
Each energy increment argument uses the induction hypothesis at a single
threshold, so it bounds both the number of applications and the sizes of
the resulting models. We apply the joint approximation theorem at the
preceding step once to all these models.

Section~\ref{sec:quantfree} bounds the sizes of the new presentations and
the Lipschitz constants of the observables. We now choose the accuracies
in reverse order. First specify the precision and dimensions needed for
joint approximation at the preceding step, then those needed in the
earlier applications of the induction hypothesis, and finally the
consistency and defect tolerances for the input. Only then do we
construct the tables. Adjoining a new batch of auxiliary directions
increases the dimension by the size of that batch. The size of the
alphabet used to encode the preceding batch has no effect on the number
of applications of the inverse theorem. Coarse empirical selectors are re-averaged when
needed, and all grid widths are fixed using their worst-case
shift estimates. Numerical losses use finite products, sums,
constant-depth substitutions of elementary bounds, and an
induction of depth at most \(r\). This proves the joint
model assertion. In the direction count, any subsequent
auxiliary axes required by a multiplier in a lower comparison
are counted among the original axes there. The requested precision part of
the lower assertion allows the remaining reserve to be added
before the current system is instantiated. For example, at
step \(r\) use the lower comparison through
\(L+2(r+1)+1\) directions. This allows an old experiment of
dimension \(L\) together with all auxiliary axes for a rooted
test in \hyperref[eq:JA3]{(JA3)} or the alternating identity in \hyperref[eq:JA4]{(JA4)}. Let
\(A_r\) bound the sum of all extra construction and checking
dimensions at this step except those used for joint approximation at
step \(r-1\). Include the axes for the empirical correction and for all
applications of the inverse theorem at this step. If \(R_{r-1}\) is the
number of directions reserved at step \(r-1\)
at its prescribed parameters, then
\[
   R_r=R_{r-1}+2A_r+L+2r+3
\]
suffices as a reserve at this step. Use the direct singleton
and verification counts at step zero. None of the laws used
to choose the tables in the comparison depends on the test
\(H\) that is subsequently used. The duplication argument
uses only the bound on its modulus.
\hfill\(\square\)
\endgroup

\section{Closing the finite induction}
\label{sec:closing}

Assume the inverse theorem through order \(d\). Put
\(s=d+1\), \(d\ge2\). Round the input once as in
Section~\ref{sec:finite-setup}. Apply Proposition~\ref{prop:tensor}
at moment threshold \(\eta/2\), writing \(\phi=e(u)\) and
\(c_0=2^{-60}(\eta/2)^{18}\) for the guaranteed correlation
with the rounded input. The following choices concern bounds on
the tables. We will specify their required precisions before
realizing them. Choose a small \(\lambda>0\) with
\(C_s\lambda^{1/4}<c_0/100\), where \(C_s\) dominates the
constants of the calibration and empirical correction at this
order, including the conversion of circle distance to chordal
distance. We may take \(\lambda=(c_0/C'_s)^{8}\) for a sufficiently
large effective constant \(C'_s\). Increase \(C'_s\) also to meet
the free presentation threshold \(C_s\sqrt{\lambda}
\le 2^{-200(s+1)^2}\). This choice precedes the
selection of any lower-order models.

Take the prediction error in \hyperref[eq:V1]{(V1)} at most \(\lambda/100\).
The output function \(H\) there is Lipschitz on a finite product
of lower-order models. Use a net of the model points, implemented by a
grid on \hyperref[eq:M3]{(M3)} with a translation avoiding boundary strips of
small mass. At each attainable pattern of cells use a value
of \(H\) at a representative and take a nearest point of the
unit circle. Use an arbitrary phase on the other patterns.
If \(z\) is in the disk and \(|w|=1\), a nearest phase to
\(z\) differs from \(w\) by at most \(2|z-w|\).
Consequently the angles \(b\) of these phase values satisfy
\[
             \E\|\mathrm D_s u-b\|_{\mathbb T}
                        \le\lambda/10 .
\]
Indeed choose the grid diameter at most
\(\lambda/(100(1+\operatorname{Lip} H))\), and use
\(4\|t\|_{\mathbb T}\le |1-e(t)|\).
The complexity of the observations is now bounded independently
of the final target precision.

Use the joint model assertion for the tuple of lower-order models
in \hyperref[eq:V1]{(V1)}, to step \(d-1\), with enough accuracy for the finite
observations and their boundary strips through dimension \(2s+1\).
One explicit rule is to request total variation error
\(\lambda/100\) on all finite patterns in each comparison by asking for accuracy divided by the number of patterns for the
individual indicators, after allowing another factor for
Lipschitz cutoffs. Use nonnegative cutoffs summing to at most
one, which agree simultaneously with all the indicators
outside the union of boundary strips. The sum of the absolute
errors over patterns is at most twice the indicator of that
union, even with a common bounded multiplier. Choose the
total strip error below \(\lambda/100\) by translations and
the strip comparison of Section~\ref{sec:joint}. This is a fixed number
of exponential operations since the tuple and the grids are
already bounded. The hypotheses of \hyperref[eq:JA2]{(JA2)} and its calibration
step now hold with the single new structure group \(\mathbb T\).
The output is a finite list of pure presentations of step at
most \(d\), with a selector, a table with arbitrarily high
requested cube precision, and an observable approximating \(e(u)\)
in mean to error at most \(c_0/4\). More explicitly the observable
on retained components is
\[
                            e(t'+a_i(y)).
\]
In estimating the correlation loss on good vertices use
\[
  |e(t'_{\rm new}+a_i(y))-e(t'_{\rm old}+a_i(y))|
       \le 2\pi\|t'_{\rm new}-t'_{\rm old}\|_{\mathbb T}.
\]
The base is unchanged there. Thus only the absolute factor \(2\pi\)
multiplies the integrated movement in Theorem~\ref{thm:emp}.
Use cutoffs at the chart cuts, at additional cost at most
\(c_0/8\). This is legitimate on the actual vertex distribution
by the approximation away from the grid boundaries in the proof of \hyperref[eq:JA4]{(JA4)}.
On discarded components use zero. The original correlation
is still at least \(c_0/2\).

Embed each pure presentation in its ambient toral presentation
as in Section~\ref{sec:quantfree}. The metrics used for the
pure presentations are induced by these embeddings. A Lipschitz
test on the image extends with at most twice its Lipschitz
constant. To do this, separately take the infimum extensions of the two
real coordinates, then project to the disk. Represent a
selector with \(m\) possible values by \(i/(m+1)\) on an affine
circle. On the product of that circle and all ambient models
use the selected coordinate at those nodes, with linear
interpolation between successive nodes and zero at the
unused node. This test is disk-valued and has Lipschitz
constant at most \(2(m+1)\) plus the largest constituent
bound. Fill unused components by fixed points. Every cube
with a common selector and small component error has the
same error in the product, using the maximum metric.
This proves \hyperref[thm:FI]{(FI)}. To check the displayed
correlation constant in \hyperref[thm:FI]{(FI)}, use the one rounding prescribed
in Section~\ref{sec:finite-setup}, so \hyperref[eq:V1]{(V1)} is used at
\(\eta/2\) with no further rounding. For \(s\ge3\) its
bound \(2^{-60}(\eta/2)^{18}\) loses at most a factor two
here, and returning to the unrounded function costs at most
\(2^{-70}(\eta/2)^{18}\). At order two the threshold argument
following \hyperref[eq:FL7]{(FL7)} gives \(\beta\eta/40\) before the last
correction, with \(\beta=\eta/100\) there, and the correction
loss can be set below half this bound. Thus the same choice
of \(c\) is valid at all orders.

\paragraph{Order of the induction.}
We record explicitly how this proof gives the quantifiers
in Theorem~\ref{thm:FI}.
\begin{enumerate}
\item For fixed \(s,\eta\), bound the prediction in
\hyperref[eq:V1]{(V1)} at the above fixed accuracy. In particular
the paired grids used to construct \(D\) have their own fixed
accuracy. Only their \emph{observations} are recovered in the
final tuple. Fix the input test counts and strip widths for
Theorem~\ref{thm:JA}. At each of its levels the joint lower theorem
is used once on the entire product. Its size bound gives the
presentation, chart and observable bounds at the next level.
This determines an upper bound for \(M\).
\item Given \(D_0,\sigma\), first request the precision and
dimensions for the last use of Theorem~\ref{thm:emp}, taking
the sum of its selector and cube errors below \(\sigma\).
Include \(\max(D_0,3s)\) among the base requirements. Propagate
the requests back through the joint comparisons, allowing for
alignments and their reserved axes, and then to the freely
accurate witnesses in \hyperref[eq:V1]{(V1)}. Use the maxima of
the direction counts over alternatives and the sums for blocks
required disjointly. Take the smallest of the resulting consistency
tolerances, also allowing for all uses of the old marginals.
\item Realize the constructions in forward order on this one
system. At an adaptive step the bounds cover every possible
earlier outcome. After adjoining axes, old tests are the same
functions of the old readings and their laws change by at most
the consistency error. In particular no conditional law for an
earlier table is reused for a different realization of that
table.
\end{enumerate}
For \(s=3\) we use the inverse theorem only at orders one and two. The joint approximation starts with affine targets, passes
to selectors, and builds the affine base over which we correct
a circle lift. At general \(s\) the same argument lowers the
order at each application of the induction hypothesis. Within an energy increment
argument all witnesses have a common size bound. For example
if the factor count satisfies \(n_{j+1}\le A(n_j+1)\) for
\(j<J\), then \(n_J+1\le(A+1)^J(n_0+1)\). Thus a single power suffices even when \(J\) depends on \(\eta\).
Section~\ref{sec:height} gives the resulting bound on the tower height.

\paragraph{From a correlating witness to a small residual.}
For later use let \(z\) be a disk-valued function and \(b>0\).
There are bounds for a single toral target \(Y_*\) of step
at most \(s-1\) and a disk-valued Lipschitz \(G\), independent
of \(\xi\), such that for any \(\xi>0\), sufficiently small
consistency error and sufficiently many available directions
give a table \(A\) satisfying
\[
 \begin{split}
 U_s(z-G(A))&<b/2,\\
 \E\operatorname{dist}((A_v)_{v\in V_j},C^j(Y_*))
                              &<\xi/2 \qquad (1\le j\le s).
 \end{split}                                                    \tag{X5}\label{eq:X5}
\]
Start with the trivial partition and let \(z_0\) be the
conditional expectation on the current partition.
If \(U_s(z-z_0)\ge b/4\), apply \hyperref[thm:FI]{(FI)} to \((z-z_0)/2\),
at the fixed threshold \(b/2^{2^s+2}\). Quantizing its
witness test to mesh one tenth of the guaranteed correlation
gives an energy increase at least a fixed multiple of the
square of that correlation. To justify this when new observations
are added, the marginal of the old data changes by variation
at most \(\rho\). For any partition the squared conditional
mean norm equals the supremum over disk-valued cell functions
\(w\) of \(2\Re\E z\bar w-\E |w|^2\). Thus such a change costs
at most \(6\rho\) in energy. Equivalently, before changing
the old cell mean use its residual and test an improved
predictor \(z_0+\lambda w\), projecting to the disk and
taking \(\lambda\) to be a small fixed multiple of the new
correlation. This proves the increment for small \(\rho\).
It follows that only a bounded number of witnesses are
needed, with the same size bounds for all of them. More
explicitly, for \(0<b\le1\) put
\(\theta=b/2^{2^s+2}\), \(c=2^{-90}\theta^{18}\).
After quantization choose a disk-valued representative on
each cell within \(c/4\) of the test. Then
\(\Re\E (z-z_0)\overline w\ge c\), allowing the extension
of the old reading and decreasing \(\rho\) if needed.
The predictor with \(\lambda=c/2\) gains at least
\(3c^2/4\) in the variational expression before allowing
for the old marginal. Hence \(1+\lceil 4/c^2\rceil\)
witnesses suffice. The size of a current partition never
enters this bound.

Use their product as \(Y_*\). A bounded function of their
grids can be replaced by a disk-valued Lipschitz function
by cutoffs, with mean error \(b/(100\cdot 2^{2^s+s})\).
To arrange this even though the number of witnesses is
known only by an upper bound, use boundary strips of width
at most that mean allowance times the grid mesh divided
by ten times the upper bound, choosing each offset when
the witness is appended. Later marginal changes cost
\(O(\rho)\) per step. Telescoping the moment, with each
residual bounded by two, proves the first assertion of
\hyperref[eq:X5]{(X5)}. Request mean cube errors less than \(\xi\) divided
by ten times the upper bound on the number of factors,
and choose the consistency tolerance accordingly. This gives
the second assertion. All costs are elementary.

\begingroup
\newcommand{\hsyE}{\mathbb E}
\newcommand{\hsyP}{\mathbb P}
\newcommand{\hsyC}{\mathcal C}
\newcommand{\hsyB}{\mathbb D}
\newcommand{\hsyT}{\mathbb T}
\newcommand{\hsyTV}{\operatorname{TV}}
\newcommand{\hsyR}{\mathcal R}
\newcommand{\hsyV}[1]{\{0,1\}^{#1}}
\newcommand{\hsyend}{\unskip\nobreak\hfill\(\square\)}

\section{Proof of the local inverse theorem for random boxes}
\label{sec:global-nilspace}

We combine the correction theorem with \hyperref[thm:FI]{(FI)} to prove Theorem~\ref{thm:B}.
For each nonzero vertex $\omega$, choose a direction $j$ with $\omega_j=1$.
In the block of coordinates assigned to $j$, this vertex uses the second letter of each sampled
pair. We can therefore sample its auxiliary directions in that block without using the first
letters. This gives a map defined on the entire product space. In each direction we reserve a
separate set of coordinates for the Cauchy--Schwarz argument.

\begin{thm}[Local inverse theorem in presentation coordinates]\label{thm:global}
Fix \(s\ge2\), \(0<p\le1/s\), \(\alpha>0\) and \(0<\eta\le1\).
Consider a product law with one-site masses at least \(\alpha\)
after null letters are removed. Let \(|f|\le1\) and
\(\hsyR_s(f;p)\ge\eta\). There exist a toral presentation \(X\)
of step \(d\le s-1\), a Lipschitz function \(F\) with values in the unit disk, a cube-preserving map \(\pi_*\) to \(X\) and \(u,a,\lambda>0\) such that
\[
 \hsyP_{U\ {\rm of\ rate}\ u}
       \left[\Re\hsyE_U f\overline{F\circ\pi_*}\ge\lambda\right]
                                   \ge a .                      \tag{X1}\label{eq:X1}
\]
The dimension, height, Lipschitz constant and
\(1/u,1/a,1/\lambda\) are bounded by elementary functions of
\(\alpha^{-1},p^{-1},\eta^{-1}\) at fixed \(s\).
\end{thm}
\subsection{Finding approximately consistent finite cube laws}
Put \(M=2^s\) and \(\epsilon_0=\eta/(16M)\).
Fix a finite \(\epsilon_0\)-net \(K\) in the closed unit disk
with points having rational real and imaginary parts. For instance use
the points of the square grid with denominator
\(\lceil2/\epsilon_0\rceil\) in the disk, rounding each coordinate
toward zero. Round \(f\) pointwise to \(f_0:W\to K\) with
\(\|f-f_0\|_\infty\le\epsilon_0\). We keep the original \(f\)
at the zero vertex of the final test.

For every integer \(m\ge1\) and every vector \(\mathbf t\)
of positive direction probabilities with \(\sum_i t_i\le1\), let
\(\lambda_{m,\mathbf t}\) be the law of
\((f_0(x_\omega))_{\omega\in V_m}\) on \(K^{V_m}\). Include the
one-vertex output law of \(f_0\) in dimension zero. Here the
\(x_\omega\) form a random cube in the product space with these possibly unequal
direction rates. For a single number \(t\) we write
\(\lambda_{m,t}\) for the law with every rate equal to \(t\).

Write \(\hsyTV\) for half the sum of the absolute atom discrepancies.
For \(N\ge s\), call a system of probability laws \(\lambda_j\) on
\(K^{V_j}\), \(0\le j\le N\), \(\rho\)-consistent if for every
injective cube morphism \(\theta:V_i\to V_j\) the law obtained from
\(\lambda_j\) by reading at \(\theta\) has distance at most \(\rho\)
in total variation from \(\lambda_i\). This includes \(i=j\).

\paragraph{The auxiliary bits.}
For functions \(g_\omega:K\to\hsyB\) consider the
mixed moment
\[
 \Lambda(\mathbf t)=\int\prod_{\omega\in V_m}
       \hsyC^{|\omega|}g_\omega(z_\omega)\,d\lambda_{m,\mathbf t}(z),
 \qquad \hsyC z=\overline z .
\]
Hold all rates
except \(t_i\) fixed. Expose the sets of sites and letter pairs of
the other directions. The unexposed sites carry two words \(y,y'\)
with the product law in each marginal. Independently at each site,
\(y'\) is obtained by refreshing \(y\) with probability
\(t_i/(1-\sum_{j\ne i}t_j)\).
The conditional moment is
\(\hsyE H_0(y)\overline{H_1(y')}\), where \(H_b\) is the alternating
product on the \(i\)-face with bit \(b\), using parity in the other
bits only. The refreshment operator has eigenvalue \((1-r)^l\) on
degree \(l\) for refreshment rate \(r\). Its difference at a smaller
and a larger rate, in that order, is positive semidefinite.
Writing \(\Delta_i\) for this difference of moments and
\(\Lambda_b\) for the moment with both faces using the tests on face \(b\),
Cauchy--Schwarz for that form and then over the exposed data gives
\[
                |\Delta_i \Lambda|^2\le (\Delta_i \Lambda_0)(\Delta_i \Lambda_1).
 \tag{X2}\label{eq:X2}
\]
Both factors are nonnegative.

To control \(\Lambda_b\) while the other rates also vary, attach an
independent pair of fair bits \(a_j^0,a_j^1\) to each \(j\ne i\).
On both \(i\)-faces use the original tests from face \(b\), indexed
at \(\omega\) by the string \((a_j^{\omega_j})_{j\ne i}\).
Call the mean of this tagged moment \(B_{i,b}(\mathbf t)\).
It is real, in \([0,1]\), and nonincreasing in every rate separately.
For \(i\) this follows from the same operator and the identical
tests on its two faces. For \(j\ne i\), condition as before, fixing
all auxiliary bits except \(a_j^0,a_j^1\). Averaging these two bits
independently gives identical averaged functions on the two
\(j\)-faces, again giving monotonicity. For every setting of the
bits the difference in direction \(i\) is nonnegative, and the
setting \((a_j^0,a_j^1)=(0,1)\) for all \(j\ne i\) gives \(\Lambda_b\).
Thus
\[
          0\le\Delta_i \Lambda_b\le 4^{m-1}\Delta_i B_{i,b}.
 \tag{X3}\label{eq:X3}
\]

The same refreshment calculation, applied with identical tests at
every vertex, proves monotonicity of the homogeneous random-box
average in each direction rate. This holds for the original \(f\)
as well, without rounding.

\paragraph{The scale bound.}
For any \(N\ge s\) and \(0<\rho<1\), set
\[
 C=2sN,\quad t_0=\frac{p}{2MN^2},\quad t_q=t_0 C^{-q},
 \qquad J_0=1+\left\lceil\frac{N^2 4^N |K|^{2^N}}{\rho}\right\rceil .
\]
For some \(0\le q<J_0\) the rate \(t=t_q\) satisfies
\[
 \hsyTV\big(\lambda_{m,t},\lambda_{m,\mathbf u}\big)
   \le\rho\qquad
    (1\le m\le N,\quad t/(2s)\le u_i\le Nt\text{ for all }i).
 \tag{X4}\label{eq:X4}
\]
All these rate vectors have sum at most \(N^2t_0<1\).
To see this, fix a dimension \(m\) and one atom in \(K^{V_m}\).
Use for its moment the indicators of its prescribed letters.
Let \(L_q=t_q/(2s)\), \(U_q=Nt_q\), and write
\(B_{i,b}(a)\) for the tagged moment with all rates \(a\).
For any two rate vectors in \([L_q,U_q]^m\), change one coordinate
at a time. By \hyperref[eq:X2]{(X2)}--\hyperref[eq:X3]{(X3)}, the arithmetic-geometric mean inequality
and monotonicity in all coordinates, the absolute change in atom
probability is at most
\[
        \frac{4^{m-1}}2\sum_{i=1}^m\sum_{b=0}^1
             \big(B_{i,b}(L_q)-B_{i,b}(U_q)\big).
\]
This bound holds simultaneously throughout the interval.
Since \(U_{q+1}=L_q\) and the moments lie in \([0,1]\), summing
over \(q\) costs at most \(m4^{m-1}\). Summing also over all atoms
and dimensions gives at most \(N^2 4^N |K|^{2^N}\).
The choice of \(J_0\) proves \hyperref[eq:X4]{(X4)}.

In particular the laws \((\lambda_{j,t})_{0\le j\le N}\) are
\(\rho\)-consistent. Indeed, on reading an injective image of \(V_i\)
inside \(V_j\), each new direction has probability equal to the sum
of between one and \(j\) copies of \(t\). Complemented bits exchange
two independent letters and output bits set to constants supply
frozen letters. Apply \hyperref[eq:X4]{(X4)}, noting that the zero-dimensional marginal
is exact.

\subsection{A finite test for transfer}
Put \(r=\epsilon_0^M\). Apply \hyperref[eq:X5]{(X5)} with \(b=r\)
and \(z\) the identity on \(K\), first bounding the dimension,
height and Lipschitz norm, independently of \(\xi\).
Let \(V_s^*=V_s\setminus\{0\}\). Fix
\[
   X=Y_*^{V_s^*},\qquad
   F((y_v)_v)=\overline{\prod_{v\in V_s^*}\hsyC^{|v|}G(y_v)} .
\]
This test is 1-bounded and Lipschitz. Uniformly over these bounds take \(0<\tau\le1\) as the allowed mean cube
defect in the correlation form of \hyperref[eq:N6]{(N6)}--\hyperref[eq:N7]{(N7)} with target \(X\),
test \(F\), atom bound \(\alpha\) and threshold \(\delta=\eta/4\).
The tolerance is independent of the restriction rate and the probability
of the family. Take
\[
                       \xi=\eta\tau/(64Ms) .
\]
The choice of \(\xi\) is made before choosing the map \(A\) in \hyperref[eq:X5]{(X5)}.
In particular it is independent of the number of auxiliary directions.

Indeed take \(d=s-1\), \(\lambda=(\eta/4)2^{-d(d+1)/2}/2\)
and request \(\sigma=\lambda/(1+ML)\) in \hyperref[eq:N7]{(N7)}, where \(L\)
bounds \(\operatorname{Lip}G\). The estimate just after the
transfer gives the required uniform \(\tau\).
A model consists of \(Y_*,G\) as above, an integer \(h\ge0\)
and a table \(A:K^{V_h}\to Y_*\). An arbitrary
finite-coordinate map as in \hyperref[eq:X5]{(X5)} is such a table, since we may include
all auxiliary coordinates through the largest one used. For an array
\(a\in K^{V_{j+h}}\), write \(a_v=(a_{v,\sigma})_{\sigma\in V_h}\)
for the auxiliary cube at \(v\in V_j\). Define the real tests
\[
 \begin{split}
 U(a)&=\Re\prod_{v\in V_s}\hsyC^{|v|}
                 (a_{v,0}-G(A(a_v)))\qquad (j=s),\\
 W_j(a)&=\operatorname{dist}\big((A(a_v))_{v\in V_j},C^j(Y_*)\big)
                              \qquad(1\le j\le s).
 \end{split}
\]
Thus \(|U|\le 2^M\) and \(0\le W_j\le1\).
A finite system \((\lambda_j)_{0\le j\le N}\) passes the model if
\(s+h\le N\) and
\[
       \int U\,d\lambda_{s+h}<r/2,\qquad
       \int W_j\,d\lambda_{j+h}<\xi/2\quad(1\le j\le s).
\]
We only need the real part in the first test since the actual error
estimate will involve a nonnegative box average.

By \hyperref[eq:X5]{(X5)} there are elementary \(N,\rho^{-1}\) such that every
\(\rho\)-consistent system through \(N\) passes some such model.
The number of auxiliary bits can be included in \(N-s\).
Decrease \(\rho\) further to be at most
\(\min(\xi/8,r/2^{M+3})\). This is the finite test lemma.
\subsection{Transferring the model to the whole product space}
Use \(N,\rho\) from the finite test lemma, choose \(t\) by \hyperref[eq:X4]{(X4)},
and take a passing model for the \(\rho\)-consistent laws
\((\lambda_{j,t})_{0\le j\le N}\) of the rounded function.
In dimension \(s+h\) its mean residual test is below \(r\).
In each dimension \(j+h\), \(1\le j\le s\), its mean defect
test remains below \(\xi\) if we use any vector of rates in
\([t/(2s),Nt]\), since this changes the mean by at most \(2\rho\).
The analogous change in the residual test would cost at most
\(2^{M+1}\rho\).

\paragraph{The sites used by each vertex.}
Fix \(i(v)\) with \(v_{i(v)}=1\) for each \(v\in V_s^*\).
Use the disjoint sets
\[
        A_1,\ldots,A_s,\qquad
        C_{v,b}\quad(v\in V_s^*,\ 1\le b\le h).
\]
At each site choose one of these labels, each with the same
probability \(t\), and otherwise use no label. Different sites
are independent. Write
\[
  B_i=A_i\ \cup\!\!\!\bigcup_{v:\, i(v)=i}\ \bigcup_{b=1}^h C_{v,b},
  \qquad B(v)=\bigcup_{i:\,v_i=1}B_i.
\]
Let \(m_i\) be the number of labels forming \(B_i\), and
\(m(v)=\sum_{i:v_i=1}m_i\).
Since \(s+h\le N\), there are \(s+(M-1)h\le MN\) site labels.
By the choice of \(t_0\) in \hyperref[eq:X4]{(X4)}, \(m_i t\le p\) and
\(m(v)t\le1/2\). In particular the following rate vectors lie in
the permitted interval, with room for frozen sites.
\[
 \begin{array}{ll}
  (t,\ldots,t) & \text{in dimension }s+h,\\[2pt]
  (\underbrace{(1-m(v)t)t/j,\ldots,(1-m(v)t)t/j}_{j},
        \underbrace{t,\ldots,t}_{h})
      & \text{in dimension }j+h,\quad v\in V_s^*,\ 1\le j\le s .
 \end{array}                                                     \tag{X6}\label{eq:X6}
\]
We have the bound \(r\) on the mean of \(U\) at the first
vector and the bound \(\xi\) on the mean of \(W_j\) at every
corresponding second vector.

Draw independent words \(x,y,z'\) of the original product law,
independent of the site labels. Form \(x_v\) using \(y\) on
\(B(v)\) and \(x\) elsewhere, in particular \(x_0=x\).
These words have the random-box law of rates \(m_it\). By
monotonicity of the homogeneous box moment its real value is at
least \(\eta\). At each \(v\ne0\) form the auxiliary array
\[
 Z_v(x)=\big(f_0(x_{v,\sigma})\big)_{\sigma\in V_h},\qquad
 x_{v,\sigma}=x_v\ \text{with letters replaced by }z'
               \text{ on }\bigcup_{b:\,\sigma_b=1} C_{v,b}.
\]
The use of \(Z_v\) here denotes the finite sampled array. Its
zero coordinate is \(f_0(x_v)\). Put
\[
                P_v(x)=A(Z_v(x)),\qquad P(x)=(P_v(x))_{v\ne0}.
\]
For any fixed site labels and words \(y,z'\), these are maps on
the whole space \(W\). Crucially \(C_{v,b}\subset B(v)\), so every
site used in the auxiliary cube of \(v\) is already independent of
the argument \(x\) of the map \(P_v\).

\paragraph{Replacing each nonzero vertex.}
In the large alternating moment first replace \(f\) by \(f_0\) at
every nonzero vertex, at cost at most \((M-1)\epsilon_0\).
Keep the original \(f(x)\) at zero throughout. Now replace
\(f_0(x_v)\) by \(G(P_v(x))\),
one nonzero vertex at a time, keeping the parity conjugations.
We show that the absolute change at each step is at most \(r^{1/M}\).
Fix the vertex \(v\) being replaced. Condition on the site labels,
on all of \(z'\), on \(x,y\) off \(\bigcup_i A_i\), and on the
unused one of the two words on each \(A_i\). That is, leave
\(x_{A_i}\) free if \(v_i=0\) and \(y_{A_i}\) free if \(v_i=1\).
Write \(a_1,\ldots,a_s\) for these independent free blocks. The
difference factor, up to conjugation, is
\[
                R_v(a_1,\ldots,a_s)=f_0(x_v)-G(P_v(x)).
\]
Every other factor misses at least one of the free blocks. Indeed
at \(w\ne v\) choose \(i\) with \(w_i\ne v_i\). The word \(x_w\)
uses the already fixed choice on \(A_i\), and all auxiliary
replacements are disjoint from every \(A_i\). This applies before
and after the replacement at \(w\).

For a function \(R\) of independent blocks its box average is
\[
 \mathcal B(R)=\hsyE_{a_i^0,a_i^1}
          \prod_{\theta\in V_s}\hsyC^{|\theta|}
                   R(a_1^{\theta_1},\ldots,a_s^{\theta_s}),
\]
with all draws independent. The conditional change is at most
\(\mathcal B(R_v)^{1/M}\) in modulus. To see this, group the other
1-bounded factors by a block they miss. Apply Cauchy--Schwarz
successively, each time squaring the modulus after averaging in the
current block and dropping the group independent of it. This doubles
the current block and leaves precisely the box average after \(s\)
steps. The same bound holds with the conjugated difference.
Thus the unconditional change is at most
\((\hsyE\mathcal B(R_v))^{1/M}\) by Jensen's inequality.

The last mean is real and equals the mean of the residual test
\(U\) at the first vector in \hyperref[eq:X6]{(X6)}. Indeed the two independent copies
on each \(A_i\) supply the \(i\)-th main direction. On \(C_{v,b}\)
the two independent letters from \(y,z'\) supply auxiliary direction
\(b\). All remaining sites supply just one letter to this whole
array, from \(x\) or \(y\) according to their labels. Conditional
on the displayed direction sets those letters have the original
independent laws, as is seen by conditioning first on all labels.
The specified sets \(A_i,C_{v,b}\) each have site probability \(t\).
This proves the claim. The auxiliary arrays at different vertices
need no joint representation as one larger cube.

Denote the site labels and the two words \(y,z'\) by \(\mathcal L\).
The product after all replacements gives
\[
   \Re\hsyE_{\mathcal L,x} f(x)\overline{F(P(x))}
              \ \ge\ \eta-(M-1)(\epsilon_0+r^{1/M})\ >\ 7\eta/8 .
                                                                  \tag{X7}\label{eq:X7}
\]

\paragraph{Testing the common map on random restrictions.}
Independently of \(\mathcal L\), take a restriction \(\mathcal U\) of the original
word by retaining each site at rate \(t\) and freezing the other
letters with their original laws. On its free sites take a fair
\(j\)-box, assigning directions with probabilities \(1/j\), for any
\(1\le j\le s\). Denote the resulting full words by \(x_\theta\)
for \(\theta\in V_j\). For fixed \(v\ne0\), the arrays
\((Z_v(x_\theta))_{\theta\in V_j}\) have, after averaging all
data, the ordinary \((j+h)\)-box law of the second vector in \hyperref[eq:X6]{(X6)}.
Here is the verification at one site.
\begin{enumerate}
\item On \(C_{v,b}\), the letters are \(y,z'\) according to the
auxiliary bit \(b\), regardless of any main test direction at
that site. This event has probability \(t\) for each \(b\).
\item On the rest of \(B(v)\), every letter is the common \(y\)-letter.
\item Outside \(B(v)\), the array follows the tested word. Each
main direction therefore has probability \((1-m(v)t)t/j\).
The remaining sites in this case have a common frozen letter.
\end{enumerate}
In every case different sites are independent and the single or
paired letters have the required laws. In particular intersections
of the new random restriction with the auxiliary masks cause no extra
term in the law.

Write \(D_j(P,\mathcal U)\) for the mean distance to \(C^j(X)\) in the
fair \(j\)-test on this restriction. Cubes in a product are products
of cubes. Bound the maximum of the component distances by their
sum and use \hyperref[eq:X6]{(X6)} to obtain
\[
      \hsyE_{\mathcal L,\mathcal U}\sum_{j=1}^s D_j(P,\mathcal U)
             \le s(M-1)\xi\le\eta\tau/64 .                       \tag{X8}\label{eq:X8}
\]
For fixed \(\mathcal L\), put \(H(x)=f(x)\overline{F(P(x))}\).
The expectation of its free-letter mean over \(\mathcal U\) is its original
mean. Thus by \hyperref[eq:X7]{(X7)} the real part of the conditional mean is at least \(\eta/4\)
with probability at least \(5\eta/8\) over \(\mathcal L,\mathcal U\).
By \hyperref[eq:X8]{(X8)} the probability that any defect exceeds \(\tau\) is
at most \(\eta/64\). We can fix a single \(\mathcal L\) for which
a family of restrictions of probability at least \(\eta/2\) satisfies
both requirements. The map \(P\) is now fixed on the whole product space, independently of the tested restriction.

Apply \hyperref[eq:N6]{(N6)}--\hyperref[eq:N7]{(N7)} with restriction rate \(t\) and the prescribed
\(\sigma\). The Lipschitz constant of \(F\) is at most
\(ML\), so replacing \(P\) by \(\pi_*\) on the new restrictions
reduces the real correlation by at most \(\lambda\). Thus
we obtain \hyperref[eq:X1]{(X1)}. The rate used before correction
is at least
\[
                 \frac{p}{2MN^2}(2sN)^{-J_0}.
\]
It remains to check the quantitative dependence in the restriction
correction, including the uniform choice of \(\tau\). \hsyend
\endgroup
\begingroup
\newcommand{\rqA}{\mathcal A}
\newcommand{\rqD}{\operatorname{dist}}
\newcommand{\rqT}{\mathbb T}
\subsection{Quantitative correction and transfer for a given model}
\label{sec:transfer-estimates}
We give explicit bounds for the steps surrounding the finite model theorem.
We use the notation and geometric estimates of Section~\ref{sec:geometry}.
In particular $b$ is the total dimension and $H$ bounds the coefficients
of the group law.

\paragraph{An error bound independent of the restriction rate.}
For \hyperref[eq:N6]{(N6)}--\hyperref[eq:N7]{(N7)} take \(0<\alpha,\delta,\sigma\le1\) and set
\[
 T=T_d^0+b+H+\alpha^{-1}+\delta^{-1}+\sigma^{-1},
 \qquad K=\rqA_d(T),\quad A=K^{100(d+2)^2}.
\]
One admissible input tolerance and the corresponding number of
changes of family are
\[
   e_0=A^{-100(d+2)2^d},\qquad m=d(d+3)/2 .
\]
Starting with family probability at least \(a\) and restriction rate at
least \(u\), define \(r_0=\min(a,u)\) and
\[
 r_{i+1}=2^{-\lceil (A^{300(d+2)2^d}/r_i^2)^{100}\rceil}
       \quad(0\le i<m).
\]
Both output probability and restriction rate can be taken at least \(r_m\).

Here are details of the propagation. In \hyperref[eq:S4]{(S4)} at rates \(1/l\),
\(l\le d+1\), all scalar constants \(K_l\) are at most \(K\).
Indeed with \(L=\lceil\log_2(2/\alpha)\rceil\) the exponent
\(2q/(2-q)\) in scalar stability is at most \(500(d+1)L\).
Substitution in \hyperref[eq:S4]{(S4)} bounds \(\log_2 K_l\) by
\(10^6(d+2)^5 2^{d+1} L\). The reciprocal of the constant in \hyperref[eq:E4]{(E4)}
is also at most \(K\), using
\(4^{-j}(j!/j^j)(\alpha^2/10^6)^j\). Every threshold
\(\delta'\) for the conditional mean during the proof is at least
\(\delta 2^{-d(d+1)/2}\ge 1/K\).

At the beginning of level \(j\) suppose that all cube errors
and the mean distance to the previous morphism are at most \(e\).
Take the global lift \(B\) and minimizing top adjustment \(\psi\)
of the proof of \hyperref[eq:N7]{(N7)}. The mean minimum distance is at most \(Ke\).
The mean distance of \(B+\psi\) to the \((j+1)\)-cube set is at
most \((1+2^{j+1})Ke\) by truncation and the vertex marginals.
By the last estimate in Section~\ref{sec:geometry} and scalar stability applied
coordinatewise, the mean squared clipped error of a polynomial fit on each restriction in \hyperref[eq:N3]{(N3)} is at most
\[
    b(\pi^2/4)K^3(1+2^{j+1})e .
\]
This uses that the square of a clipped error is bounded by the
error itself. Thus \(t=Ae\) bounds the squared fit error and all
auxiliary errors, which consist of the mean minimum distance and
the original cube errors.

After passing to the subfamily in \hyperref[eq:N1]{(N1)}, a further thinning
has expected auxiliary errors at most \((2K)^{d+1}t\).
Indeed, in each direction join the two faces to an independent
third face as in the proof of \hyperref[eq:N7]{(N7)}, and apply the gluing estimate.
Single-word errors are unchanged in expectation. For each step
reducing the degree in \hyperref[eq:N5]{(N5)}, set \(\xi^2=t'=A^4t\) and use \(t'\)
also for the new auxiliary tolerances. Provided \(t'\le1/K^2\),
the hypotheses \(t\le b_j/1000\) and
\(t\le\delta'\xi^2/1000\) hold, with \(b_j\) the constant in \hyperref[eq:E4]{(E4)}.
Markov's inequality costs at most \(\delta'/32\) in total for
all auxiliary errors. The remaining estimates in \hyperref[eq:N5]{(N5)} give
success probability at least \(\delta'/4\). At degree zero
use a constant net of radius \(\sqrt t\) for the current bound \(t\),
with at most \((1+4(1+b)/\sqrt t)^b\) points. The resulting
mean squared error is at most \(4t\). By the action bound and
Cauchy--Schwarz the next common bound for all retained errors can be
taken to be
\[
 e_j=A^{10(d+2)}\sqrt{e_{j-1}}.
\]
In fact \(t\le A^{1+4j}e_{j-1}\) at this endpoint.
Since \(e_j\le A^{20(d+2)} e_0^{1/2^j}\), all the stipulated
smallness conditions hold, and \(e_d\le\sigma\). We use the
displayed scheduled bounds even if some actual errors are zero.

\paragraph{Checking the family sizes.}
At a given step let \(a,u\) now denote the current lower bounds
for probability and restriction rate, and put \(Z=A^{300(d+2)2^d}/(au)\).
The erasure estimate at rate \(u/2\) in \hyperref[eq:N2]{(N2)} gives
\(\kappa^{-1}\le 1000\lceil\log_2(2/\alpha)\rceil/u\)
for \(\kappa=2\gamma-1\) of \hyperref[eq:A2]{(A2)}. One can use kernel radius
\(R=4/\sqrt\kappa\), distance bound \(C=4R\) and
\[
 \zeta=\exp\left(-\frac{2\log(8/a)}{\gamma\kappa}\right)
       \ge 2^{-Z^4},\qquad C\le Z^2 .
\]
Use \(v_0=\zeta^2/2\) for the independent comparison thinning
in \hyperref[eq:N2]{(N2)}, giving joint success at least \(z=a\zeta^2/8\).
For explicit accounting define
\[
 P_j(v,D,\beta)=2v^{-j}(D+D^2)+4j/(\beta v^{2j}),\qquad
 Q_j(v,D,\beta)=(j+1)(1+P_j(v,D,\beta)).
\]
The thinning removal in \hyperref[eq:N1]{(N1)} gives compatibility bound
\(Q_j(v,D,\beta)\), since one deletes at most \(jP_j\) sites
and the remaining norm is at most \(\sqrt{P_j}\).
The first edge bound is \(D_1=Q_j(v_0,2C,z/2)\) on an edge
set of density at least \(z/2\). The four-edge argument then
gives family mass and pairwise bound
\[
 a_0=z/8,\qquad D=Q_j(u^3,4D_1,(z/8)(z^2/4000)^2).
\]
The final array choice permits
\[
 B=1+96j/(a_0u^j)+8jD/u^j+6D/u^{j/2}.
\]
These formulas give \(B\le 2^{Z^{20}}\) directly. At \hyperref[eq:N5]{(N5)}
take retention \(v=\delta' t'/(256(1+B)^2)\), giving new rate
at least \(uv\) and mass at least \(a_0\delta'/4\).
The two bounds exceed \(2^{-Z^{100}}\), since \(t'\ge e_0\).
The same lower bound holds when taking a degree-zero net cell,
where the rate is unchanged. There are \(j+1\) changes of family
at level \(j\). This proves the claimed recurrence.

\paragraph{Application to a passing model.}
In the notation of \hyperref[eq:X1]{(X1)}--\hyperref[eq:X8]{(X8)} set \(s=d+1\), \(M=2^s\).
For a target \(Y_*\) and test \(G\) of Lipschitz constant \(L\),
apply the preceding bounds with
\[
 b=(M-1)\dim Y_*,\quad \delta=\eta/4,\quad
 \lambda=\delta 2^{-d(d+1)/2}/2,\qquad
 \sigma=\lambda/(1+ML).
\]
Use \(\tau=e_0\) in the finite model test, so its accuracy
\(\xi=\eta e_0/(64Ms)\) is independent of the auxiliary dimension
and of the size of the family of restrictions. For any passing model with
the margins required there, use
\[
 a=\eta/2,\qquad
 u=\frac{p}{2MN^2}(2sN)^{-J_0},\qquad
 J_0=1+\left\lceil N^2 4^N |K_{\rm out}|^{2^N}/\rho\right\rceil ,
\]
where \(K_{\rm out}\) is the rounding alphabet of \hyperref[eq:X4]{(X4)}.
If the rates in \hyperref[eq:X6]{(X6)} are supplied directly, the common scale \(t\)
may instead be used for \(u\).
In \hyperref[eq:X1]{(X1)} one may therefore take both the output probability
and the restriction rate at least \(r_m\), with \(\lambda\) as
displayed above. In these estimates the dimension, height
and \(L\) may all be replaced by their upper bounds from \hyperref[eq:X5]{(X5)}.
This proves the quantitative assertion.
\endgroup

\section{Bounds on the tower height}\label{sec:height}
We track the cost of the local theorem through \hyperref[eq:X1]{(X1)}
and then the additional cost of the global conclusion \hyperref[eq:height]{(3)}.
The count for density Hales--Jewett appears in Section~\ref{sec:dhjheight}.

\subsection{Order of the parameter choices}\label{sec:parameters}

We give the deduction for \(k\ge3\) in the order in
which the parameters are chosen. Write
\[
 s=k-1,\qquad d=s-1,\qquad M=2^s,\qquad
 \eta=\eps^M/2,\qquad p=\alpha^2/s .
\]
By \hyperref[eq:R4]{(R4)}, fibers of total mass at least \(\eta\) have random
box moment at least \(\eta\). Work on any one of them.

\paragraph{1. Bound the size of the model.}
Round to accuracy \(\epsilon_0=\eta/(16M)\).
To replace the \(M-1\) nonzero vertices we need residual
moment below \(\epsilon_0^M\). In the proof of \hyperref[eq:X5]{(X5)}, every application
of \hyperref[thm:FI]{(FI)} uses the same threshold \(\theta=\epsilon_0^M/2^{M+2}\). Each supplied
correlation is at least \(c_0=2^{-90}\theta^{18}\), so
the energy increment argument requires at most \(1+\lceil4/c_0^2\rceil\) applications.
This bounds the dimension, height and Lipschitz constant \(L\)
of the resulting model before asking how well it preserves cubes.

\paragraph{2. Fix the accuracy needed for correcting one map.}
Use \hyperref[eq:N6]{(N6)}--\hyperref[eq:N7]{(N7)} with the product of \(M-1\) copies of this
model. Take the following correlation and distance thresholds,
respectively,
\[
 \lambda=\frac{\eta}{8}2^{-d(d+1)/2},
 \qquad \sigma=\frac{\lambda}{1+ML}.
\]
Section~\ref{sec:global-nilspace} gives the required input
tolerance \(\tau\). It is independent of the fraction of sites
left free. Ask \hyperref[eq:X5]{(X5)} for accuracy \(\eta\tau/(64Ms)\). We can
now set the number of directions \(N\) and consistency error
\(\rho\) for that test.

\paragraph{3. Choose the restriction rate.}
Only now take the scale \(t\) from \hyperref[eq:X4]{(X4)}, with that \(N,\rho\).
On random restrictions at this rate, \hyperref[eq:X7]{(X7)}--\hyperref[eq:X8]{(X8)} give a family
of probability at least \(\eta/2\) on which the map passes the
correction test and gives real correlation at least \(\eta/4\).
Correcting the map gives \hyperref[eq:X1]{(X1)}, retaining real correlation
\(\lambda\). The new restriction rate and the probability of the resulting family are
at least \(r_m\) in Section~\ref{sec:global-nilspace}, after
\(m=d(d+3)/2\) changes of family.

\paragraph{4. Choose a phase and project onto low degrees.}
Use \hyperref[eq:J1]{(J1)} at error \(\lambda/2\). If \(K\) bounds both the number
of terms and the sum of the absolute values of the coefficients, we may take
\(q=r_m/K\) and \(b=\lambda/(2K)\) in \hyperref[eq:W1]{(W1)}.
Since \(u\ge r_m\), Lemma~\ref{lem:project} gives
\[
    c=\frac{\eta b\sqrt q}{2},
    \qquad
    D\le\left\lceil r_m^{-1}\log\frac{4}{b^2q}\right\rceil .
\]
The loss \(\eta\) in \(c\) accounts for the mass of the
selected fibers. The complexity \(R\) comes from \hyperref[eq:J1]{(J1)} and
one constant rotation. Section~\ref{sec:height} checks that
the number of successive exponentials depends only on \(k\).

\subsection{Height of the finite induction and the transfer}

To prove \hyperref[eq:height]{(3)}, we bound the height of the tower in
terms of $k$ alone. We show that one may take
\[
   h_k=2^{100(k+1)^2}.
\]

\paragraph{Composition of bounds.}
In this section $H_j$ refers to the height of the finite induction.
The heights in Section~\ref{sec:dhjheight} are for the separate induction
on alphabet size. In \hyperref[thm:FI]{(FI)} use \(H_j=2^{100(j+1)^2}\) as an upper bound for the
height at order \(j\), including the resource bounds for the
precision request. For \(s\ge3\) set
\[
 \mathcal E(t)= E_{H_{s-1}+12}((C_s t)^{C_s}),\qquad t\ge2.
\]
We may increase \(C_s\) to cover all the fixed-order powers
at this stage. Count a bound and the reciprocal of a tolerance
as sizes. All sizes in one use of a bound are first replaced
by a common upper bound \(t\), adding their sum if needed.
As in Section~\ref{sec:vertical}, one application of \(\mathcal E\)
covers a lower \hyperref[thm:FI]{(FI)} bound, a fixed-order power, a product
of \(t\) sizes, or the number \(t^{2^t}\) of complete patterns
of an alphabet of size \(t\) on a cube of dimension \(t\).
Within one use we can also take polynomial combinations of
the results, since we have left twelve extra exponentials.
All such rules refer to bounds, not to a search for a model.
In particular a Borel choice or the use of a continuous free
splitting does not require a decision algorithm.

A composition of \(J\) such bounds requires at most
\(J(H_{s-1}+15)\) exponentials applied to a power of the initial
argument, with an effective exponent depending on \(s,J\). This follows by absorbing a fixed power
after a positive-height exponential into one further exponential
and increasing the bottom power. Parallel applications with
the same input bounds use the same output bound. A sum or
product of their costs needs only the number of terms and
the largest cost. This is important for both the partitions
in \hyperref[eq:B2]{(B2)} and the tests in \hyperref[eq:JA1]{(JA1)}.

\paragraph{Base and vertical bounds.}
The order-one selector proof uses only a grid and a sample
size polynomial in the reciprocal requested accuracy and
\(2^{D_0}\). For order two the formula for \(\delta\)
in \hyperref[eq:FL1]{(FL1)} costs a single exponential of a power of \(1/\eta\)
with the specified \(\gamma\). The three batch sizes and
the empirical correction are polynomial in the resulting
bounds, \(2^{D_0}\), and \(1/\sigma\). All are covered by
\(H_1,H_2\), respectively. The estimates for the tower height
of Section~\ref{sec:vertical} use at most
\(10^4(2^s+1)^2\) applications of \(\mathcal E\) for \hyperref[eq:V1]{(V1)}.
One uses that estimate first for sizes and later for
realizing the required accuracies.

\paragraph{The joint model at step \(r\le s-2\).}
We detail the count for \hyperref[eq:JA1]{(JA1)}, where even the comparison
dimension \(L\) may be an input size. A list of observations,
if used, includes the reciprocal widths of the strips and
the reciprocal accuracies, as well as observation bounds.
In a request about \(P\), the dimension through which its
cube equations are to be tested is a separate parameter.
The following bounds per layer suffice. They count additional
uses of \(\mathcal E\), excluding the single joint assertion
in the preceding layer.
\[
\begin{array}{lr}
\text{operation} & \text{applications}\\ \hline
\text{grid indices, Fourier list, classes and lattices}&100\\
\text{tests in \hyperref[eq:JA8]{(JA8)}, tolerances and empirical batches}&100\\
\text{low-step predictors and the input to the preceding layer}&200\\
\text{presentation, calibration, chart grids and observation}&200\\
\text{precision requests and bounds on the number of directions}&400
\end{array}
\]
We verify these bounds in the order in which they are used.
\begin{enumerate}
\item For a requested test of a grid, use a cutoff with
Lipschitz constant at most twice the reciprocal strip width
per grid factor. For total variation on a list of patterns,
divide the desired error by the number of patterns. In
passing to a Fourier list, the inverse mesh, Fej\'er order
and number of base cells follow from the chart estimates,
the bound on the Lipschitz constant and the dimension.
For example, with all current inputs at most \(t\), the
number of torus variables is at most \(t2^t\), and
\(C\log(2K)/K\le C'/\sqrt K\). After counting the variables
and chart bounds, a square of a product of these bounds and
the reciprocal error suffices for the order. Next count
\(C_0,|\mathcal P|\) and \(2^{|\mathcal P|}\) in that order.
The integer operations in \hyperref[eq:JA9]{(JA9)} use a factorial and powers
for determinants, then at most three further determinants
of the resulting size for basis changes, representatives
and inverses. These operations use fewer than twenty successive
pattern counts, powers or products, even counting every
separate cutoff choice.
\item Divide the desired error by \(100 C_0 2^{|\mathcal P|}\)
before \hyperref[eq:JA8]{(JA8)}. Use half the resulting tolerance for \(v\).
The prediction there uses a corner estimate on the input base,
a chart calculation for \hyperref[eq:JA5]{(JA5)}, a grid on the other entries
and expansion of its table. All can be taken in parallel
over the entries, with the error divided by their number
beforehand. Include \(\mathcal B\) here. For a stable grid
with strip bound \(C\sqrt{w/u}\) and desired strip error \(e\)
it suffices to take \(w=u(e/(2C))^2\), with \(e\) divided by the
number of tests as needed. This bounds the coefficient cost in \hyperref[eq:JA8]{(JA8)}
before choosing \(\tau\). Raising the remaining allowance
divided by that cost to power \(2^r\), with a sufficiently
small constant factor, suffices for \(\tau\). The further
errors in \hyperref[eq:JA8]{(JA8)} are made smaller than \(\tau\). The choices
of \(\lambda\) and of the error in \hyperref[eq:JA10]{(JA10)} use the same list
of terms, the constants of \hyperref[eq:JA9]{(JA9)}, and the input geometry.
Allow \(O_{r,L}(\lambda^{1/4})\) by taking a fourth power
of the divided allowance, subject to the smallness threshold
in the free presentation. Here the dependence on \(L\)
comes from sums over vertices, faces and coefficients, bounded
by a fixed power of \(8^L\) per product. The sample sizes for
the dual and the singleton averages can be chosen in that
order. The latter needs only the variance estimate on distinct
vertices, uniformly over the former size. The two estimates
and the selector rounding cost fixed powers of these
reciprocal tolerances and of the number of indices.
\item All the predictions needed for the high frequencies
can now be bounded simultaneously, allowing for the number of
frequencies, division by \(\tau\) and the constants in \hyperref[eq:JA9]{(JA9)}.
For a single approximation with squared residual threshold
\(v'\), use a disjoint empirical batch or the completion
prediction for \hyperref[eq:JA6]{(JA6)} at error \(v'/4\). With coefficient
sum bounded by \(M'\), a sufficient threshold in the lower
inverse is \((v'/(16(1+M')))^{2^r}\) by \hyperref[eq:B1]{(B1)}. This is
independent of the current energy partition. Sum its costs
over the inverse squares of the correlation bounds and
the number of predictions. Use the joint grid for all these
outputs and the input base, then use one count of patterns
on dimensions through \(L+2(r+1)+1\) and one further division
of accuracies for the raw tests. This gives an input to
\emph{one} application of \hyperref[eq:JA1]{(JA1)} at step \(r-1\), regardless
of the number of frequencies or classes. The two weak
approximations use the same bound of ten applications as the
weak decomposition in Section~\ref{sec:vertical}, after
bounding the initial completion prediction. No earlier
approximation is a numerical input to the next one.
\item After bounding the output of that lower application,
take a grid in its charts for the observations of \(b_i\).
Discarding costs \(O_s(\sqrt\lambda)\) in total. The
quantitative free presentation uses only a fixed-order power
of the preceding sizes for dimensions, heights and resolution.
The change of chart, the additional mesh for the calibrated
function and the final Lipschitz cutoffs use only products
of geometry bounds, counts of grid lines and inverse
observational accuracies, as in \hyperref[eq:JA3]{(JA3)}--\hyperref[eq:JA4]{(JA4)}. For example,
to keep the total mass of cuts of a translated grid of mesh
\(u\) in \(b\) real coordinates below \(\lambda\) in two
laws, width \(u\lambda/(10+10b)\) suffices. For canonical
grids used only in Haar measure no translation is required.
One can first list all counts of cuts, then their widths,
then the chart and coupling estimates, then the observable
mesh and its own strips. Each uses at most ten applications
including the bound for the number of cells. This completes
the size computation. No output cube precision has entered.
\item In the reverse pass, start with the required precision
and dimension. The empirical correction uses its explicit
polynomial bounds in the presentations, \(2^{D_0}\) and the
reciprocal tolerances. Use also the precision for perturbing
old cubes and their conditional Haar extensions below the
fixed strip widths. This costs a chart bound and a union
bound over \(2^L\) vertices. Apply the precision estimate in the joint approximation theorem
at the preceding step with this common tolerance. Divide the resulting
input tolerance by the number of factors and use this smaller tolerance
in each earlier application of the induction hypothesis.
A selector needed more accurately can be re-averaged on
new singleton axes at the stated second moment cost.
Increasing the dimension used for an input cube check
costs at worst a fixed polynomial factor per vertex as in
the start of Section~\ref{sec:joint}, hence a single power
with exponent \(2^m\) in dimension \(m\). For the consistency
error sum the costs over the counts of tests, samples,
vertices and energy increments already obtained. Variation
against a bounded test costs at most \(2\rho\) regardless
of the number of old directions. A second moment or a
threshold estimate uses at most a square-root loss each
time. Taking the minimum of the lower requirements and a
sufficiently small fixed power of the reciprocal of these
counts suffices within each layer. The same calculation
bounds the sum of the necessary additional directions.
\end{enumerate}
At step zero only the selector calculation is needed.
The forward pass runs down the successive layers and back
up for the presentation and observation sizes. The reverse
pass uses those stored sizes. Thus even charging twice for
each pass, \(10^4(s+1)^2\) applications suffice for the
joint assertion through this order. All dimension parameters
in the induction hypothesis are included in the argument
of \(\mathcal E\).

\paragraph{Closing and transferring.}
For the final phase of \hyperref[eq:V1]{(V1)} the calibration step is used
one more time, over the joint model. There is no need for
another joint comparison in that step. Product embeddings,
interpolation on the selector circle and summation of the
accuracy requests are covered by the same counting rules.
Thus the number of successive applications of \(\mathcal E\) in the
proof of \hyperref[thm:FI]{(FI)} at order \(s\) is at most
\(10^7(s+1)^2(2^s+1)^2\). The elementary inequality
\[
        10^7(s+1)^2(2^s+1)^2(H_{s-1}+15)<H_s
                         \qquad (s\ge3)
\]
closes the induction. Indeed the ratio of the left side to
\(H_{s-1}\) is at most \(2^{27+4s}\), whereas
\(H_s/H_{s-1}=2^{100(2s+1)}\). All constants in polynomial losses
are effective. No continuity modulus of the initial splitting
or quantitative form of a compactness theorem occurs here.

In \hyperref[eq:X5]{(X5)} the lower bound on the energy increment is fixed
before any refinement. There is one product target, and
the tolerances in \hyperref[eq:N6]{(N6)} and \hyperref[eq:X5]{(X5)} can be chosen with only the
size part of \hyperref[thm:FI]{(FI)}. A further use of the resource bound
realizes the chosen precision. The formula \hyperref[eq:X4]{(X4)} adds a fixed
number of exponentials. The recurrence after \hyperref[eq:X8]{(X8)} adds at
most \(d(d+3)/2\) more up to fixed polynomial changes of
parameters. In particular, for $s=r\ge3$ the height through
\hyperref[eq:X1]{(X1)} is at most $100(r+2)^2(H_r+20)$. This is the
estimate used in Section~\ref{sec:dhjheight}.

\paragraph{The global conclusion.}
The subsequent bound for \hyperref[eq:J1]{(J1)} is double
exponential in a power of its inputs.

For $k\ge3$, let $K$ bound the term count and the sum of absolute
coefficients in \hyperref[eq:J1]{(J1)} at accuracy $\lambda/2$.
Taking $b=\lambda/(2K)$ and $q=r_m/K$ in \hyperref[eq:W1]{(W1)},
with $u\ge r_m$, we obtain from Lemma~\ref{lem:project}
\[
 c^{-1}=\frac{4K^{3/2}}{\eta\lambda\sqrt{r_m}},
 \qquad
 D\le\left\lceil r_m^{-1}\log\frac{16K^3}{\lambda^2 r_m}\right\rceil .
\]
Thus projection costs at most a fixed power of the preceding bounds.
The complexity $R$ is bounded by the phase complexity in
\hyperref[eq:J1]{(J1)} plus a constant for the rotation. Each fiber
has minimum positive one-site mass at least $\alpha$, so these estimates
hold uniformly and averaging over the fibers adds no further exponential.
The resulting height is at most $100(k+1)^2(H_{k-1}+20)<h_k$,
with bottom argument $(2/(\alpha\eps))^{C_k}$ for an effective $C_k$.
The two-player estimate in Section~\ref{sec:relativefull} gives the same bound for $k=2$.
This proves \hyperref[eq:height]{(3)} and completes the proof of Theorem~\ref{thm:C}. \finish

\clearpage
\renewcommand{\shorttitle}{Density Hales--Jewett and quantitative inverse theorems}
\phantomsection
\end{document}